\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=*,itemsep=3pt}
\usepackage[letterpaper,textwidth=6.1in,textheight=9.05in,centering,headheight=14pt,headsep=17pt]{geometry}
\usepackage[pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={Positive solutions of monostable elliptic equations on unbounded domains},
	pdfsubject={Uniqueness and multiplicity for Dirichlet and Robin problems},
	pdfkeywords={semilinear elliptic equation, uniqueness, multiplicity, Robin boundary
		condition, epigraph, half-cylinder}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}{Proposition}[section]
\newtheorem{corollary}{Corollary}[section]
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\hypersetup{bookmarksdepth=3,bookmarksopen=true,bookmarksopenlevel=1}
\newcommand{\proofstep}[1]{\par\smallskip\noindent\textit{#1}\nobreak\enspace\ignorespaces}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[Monostable elliptic equations on unbounded domains]{Positive solutions of monostable elliptic equations on unbounded domains}
\date{}

\author[W. Ao]{Weiwei Ao}
\address{School of Mathematics and Statistics,
	Wuhan University, Wuhan 430072, China}
\email{wwao@whu.edu.cn}

\author[Y. Guo]{Yahong Guo}
\address{School of Mathematical Sciences, Shanghai Jiao Tong University, Shanghai 200240, China}
\email{yhguo@sjtu.edu.cn}

\author[J. Jin]{Jiaming Jin}
\address{School of Mathematics and Computer Sciences,
	Nanchang University, Nanchang, China.}
\email{jinjiaming@ncu.edu.cn}

\author[M. Zhao]{Mingfeng Zhao}
\address{School of Mathematics, Southwestern University of Finance
	and Economics, Chengdu, China.}
\email{mingfengzhao@swufe.edu.cn}

\begin{document}
	\begin{abstract}
		We study bounded positive solutions of $-\Delta u=f(u)$ on unbounded
		domains. When $f'(0)>0$ and $f(s)/s$ decreases strictly, the Dirichlet problem has at
		most one solution in dimensions one and two. For $f(s)=s-s^{1+p}$
		on $[0,1]$, $p\geq1$ and $d>2+4/p$, we construct a domain with
		uncountably many solutions tending to zero at infinity.
		For Robin data with $f'(0)>0$ and $d\geq2$, we prove that every
		uniformly smooth, globally Lipschitz epigraph admits exactly one
		solution for each positive boundary parameter if and only if $f(s)/s$
		is nonincreasing. 
		We also study Dirichlet data when $f(s)\sim A s^\beta$ at zero, with
		$A>0$ and $\beta>1$. In dimension $d\geq3$ the sharp upper exponent for
		uniqueness outside compact strongly star-shaped obstacles is $d/(d-2)$.
		Wide strips admit at least two solutions for every such power.
		For each $d\geq3$ we construct one asymptotically flat epigraph that
		admits arbitrarily small solutions for every such reaction.
		On a half-cylinder, a strict energy inequality on the cross-section
		determines the number of solutions.
	\end{abstract}
	\maketitle
	\markboth{MONOSTABLE ELLIPTIC EQUATIONS}{POSITIVE SOLUTIONS ON UNBOUNDED DOMAINS}
	
	\tableofcontents
	
	\section{Introduction}\label{sec:1}
	
	\subsection{The problem}
	Let $\Omega\subset\mathbb R^d$ be open and connected, with $\partial\Omega\ne\varnothing$.
	We study
	\begin{equation}\label{eqn:1-1}
		-\Delta u=f(u)\quad\text{in }\Omega,\qquad
		u>0,\quad u\in L^\infty(\Omega).
	\end{equation}
	On $\partial\Omega$, we impose one of the conditions
	\begin{equation}\label{eqn:1-2}
		u=0
		\qquad\text{or}\qquad
		u+\alpha\partial_\nu u=0,\quad 0<\alpha<\infty ,
	\end{equation}
	where $\nu$ is the outer unit normal of $\Omega$. In an exterior problem, the vector $\nu$
	points into the obstacle. We often write the Robin condition as
	$\partial_\nu u+bu=0$, with $b=1/\alpha$.
	
	We assume that the boundary has uniform $C^{2,\gamma}$ charts for
	some $0<\gamma\leq1$, except at the edge of a half-cylinder. After
	rotations and translations, the charts have a common radius and their
	$C^{2,\gamma}$ norms have a common bound. Solutions are classical in
	the interior and satisfy the boundary conditions continuously.
	We use local regularity up to each smooth part of the boundary.
	Our basic assumptions are
	\begin{equation}\label{eqn:1-3}
		\begin{gathered}
			f\in C^{1,\gamma}([0,\infty)),\qquad f(0)=f(1)=0,\qquad
			f'(0)>0>f'(1),\\
			f(s)>0\quad(0<s<1),\qquad f(s)<0\quad(s>1).
		\end{gathered}
	\end{equation}
	Let us define the primitive $F$ and the quotient $q$ by
	\[
	F(s)=\int_0^s f(r)\,dr,\qquad q(s)=\frac{f(s)}s\quad(0<s\leq1),
	\qquad q(0)=f'(0).
	\]
	If we prescribe $f$ only up to $1$, we may take
	$f(s)=f'(1)(1-e^{1-s})$ for $s>1$. All solutions considered here
	take values below $1$ in the interior.
	
	Berestycki and Graham \cite[Section~8]{BG} asked how the shape of
	$\Omega$, the boundary condition and the behavior of $f$ near zero
	affect uniqueness. We refer to their Questions 3, 4, 6 and 7(i) as
	BG3, BG4, BG6 and BG7a, respectively.
	
	For the Dirichlet Laplacian on a ball, the first eigenvalue is positive
	by Poincar\'e's inequality. On the smooth connected ball $B_1$, we choose
	a positive first eigenfunction $\psi$ by \cite[Theorem~8.38]{GT}.
	The function $\psi_R(x)=\psi(x/R)$ vanishes on $\partial B_R$ and satisfies
	\[
	-\Delta\psi_R(x)=R^{-2}(-\Delta\psi)(x/R)
	=R^{-2}\lambda_1(B_1)\psi_R(x).
	\]
	Since $\psi_R$ is positive, it cannot be orthogonal to a positive first
	eigenfunction on $B_R$. Hence $\lambda_1(B_R)=R^{-2}\lambda_1(B_1)$.
	
	A calculation on a ball explains the role of $f'(0)$. Let $\phi>0$
	be the first Dirichlet eigenfunction on $B_R$, normalized by
	$\max\phi=1$. For $x\in B_R$ we have
	\[
	\frac{-\Delta(\varepsilon\phi)-f(\varepsilon\phi)}
	{\varepsilon\phi}
	=\frac{\lambda_1(B_1)}{R^2}-q(\varepsilon\phi)
	\longrightarrow \frac{\lambda_1(B_1)}{R^2}-f'(0),
	\]
	uniformly as $\varepsilon\downarrow0$. If $f'(0)>0$ and
	$R^2>\lambda_1(B_1)/f'(0)$, then $\varepsilon\phi$ is a subsolution
	for all sufficiently small $\varepsilon>0$. If $f'(0)=0$, the limit
	is positive for every fixed $R$. In this case the subsolution
	inequality fails even on a very large ball.
	
	\subsection{Previous work}
	Fisher \cite{Fisher} and Kolmogoroff, Petrovsky and Piscounoff
	\cite{KPP37} studied the spread of a population along a line.
	Aronson and Weinberger \cite{AW} considered spread in several
	dimensions. For KPP reactions, Berestycki, Hamel and Nadirashvili
	studied the speed of propagation in periodic and general domains
	\cite{BHN,BHNII}. Our question concerns the states that are
	independent of time. Even for $f(s)=s(1-s)$, the number of such
	states can depend on the dimension.
	
	On bounded domains strict decrease of $f(s)/s$ is a classical condition
	for uniqueness. See Brezis and Oswald \cite{BO} for the Dirichlet
	problem and Berestycki and Graham \cite[Theorem~7.1]{BG} for a
	comparison on bounded Lipschitz domains. On unbounded domains the
	comparison involves a cutoff. The integral containing its gradient
	need not tend to zero, even when $q$ decreases strictly.
	
	To study solutions at infinity, one can translate the equation
	and examine the limits. Berestycki, Hamel and Rossi
	\cite{BHRossi} used eigenvalues of limit operators to prove
	uniqueness in the whole space. We call a reaction satisfying \eqref{eqn:1-3} strong KPP if
	$q$ decreases strictly on $(0,1]$. For such reactions,
	Berestycki and Graham \cite{BGStrong} proved uniqueness when
	$f'(0)$ lies outside the closure of the principal eigenvalues
	of the connected limit domains. In Section~\ref{sec:3} we
	choose the periodic limit domain so that its principal eigenvalue
	equals $f'(0)$.
	
	For the logistic reaction, Rossi and Tough
	\cite[Theorems~1.5 and 1.8, Example~1.9]{KPP} proved uniqueness in
	dimensions at most six. They also constructed domains with more than
	one solution in higher dimensions. The radii of the holes in their
	examples can tend to zero. In dimensions one and two their Theorem~1.14
	requires only strict decrease of $q$. In higher dimensions their
	Theorem~1.5 assumes a quantitative bound on the decrease.
	
	Ji and Wang \cite[Theorem~1.2]{JW} constructed smooth epigraphs with
	more than one solution for $f(s)=s-s^{1+p}$ when $d>3+4/p$.
	For $p>4$ their examples answer BG3 negatively in every $d\geq4$.
	Our construction uses all $d$ coordinates in the periodic problem.
	It also works in dimension three, and the boundary charts have a
	common radius.
	
	For reactions satisfying \eqref{eqn:1-3}, the geometry alone can
	ensure Dirichlet uniqueness. Berestycki and Graham
	\cite[Theorems~1.1--1.3]{BG} treated domains with compact strongly
	star-shaped complement, large dilations of a fixed domain and
	asymptotically flat epigraphs. Ji and Wu \cite{JiWu} allowed a
	star-shaped complement that need not be compact. Liu and Zou
	\cite{LZ} studied the effect of a small bounded drift. They also
	proved strict stability at zero drift on asymptotically uniformly
	Lipschitz epigraphs.
	
	For Robin data the geometry of a convex domain also matters.
	In a half-space, Berestycki and Graham \cite{BGHalf} proved
	uniqueness under \eqref{eqn:1-3} for both Dirichlet and Robin data.
	For Robin data on large dilations, Sun and Zhang
	\cite[Theorem~1.1]{SZ} chose the dilation factor independently
	of the boundary parameter. For BG4 we study uniqueness on a given domain
	without dilating it.
	Our examples use the narrow part of a convex epigraph and the
	region near the equator of a thin ellipsoid.
	
	For the Dirichlet problem in a half-space, Berestycki, Caffarelli
	and Nirenberg \cite{BCN93,BCN} studied monotonicity and symmetry.
	Under our hypotheses their results imply one-dimensional symmetry
	in dimensions two and three, and in every dimension if $\sup u=1$.
	Qian, Wang and Wei \cite[Theorem~1.3]{QWW} proved in a recent
	preprint that every bounded positive solution for a Lipschitz
	reaction is one-dimensional and satisfies $f(\sup u)=0$.
	This result also applies when $f'(0)=0$.
	
	The corresponding problem on an epigraph requires information
	about the graph. Berestycki, Caffarelli and Nirenberg \cite{BCNL}
	studied monotonicity on Lipschitz epigraphs. Beuvin, Farina and
	Sciunzi \cite{BFS} obtained monotonicity results for epigraphs
	bounded from below. When $f'(0)=0$, Ji and Wang
	\cite[Theorem~1.1(i)]{JW} proved uniqueness on smooth planar
	epigraphs if $f(s)\geq c s^2$ near zero. For power growth this
	covers orders at most two. We exclude solutions with supremum
	less than one for every power in the plane. We can therefore
	apply their comparison of integrals over level curves.
	
	For a half-cylinder, Calsina, Sol\`a-Morales and Val\`encia
	\cite{CSV} studied uniqueness and decay for prescribed data on
	the base. Berestycki and Graham \cite[Section~8.5]{BG} explained
	why a unique, strictly stable positive equilibrium on the
	cross-section implies uniqueness whenever a solution exists.
	Our energy criterion also covers the case in which the first
	linearized eigenvalue is zero.
	
	\subsection{Main results}
	Theorems~\ref{thm:1-1}--\ref{thm:1-4} address BG3, BG4, BG6 and BG7a in that order.
	
	\begin{theorem}\label{thm:1-1}
		\leavevmode\pdfbookmark[3]{BG3}{result.kpp}%
		Assume \eqref{eqn:1-3} and suppose that $q$ is strictly decreasing on $(0,1]$.
		\begin{enumerate}
			\item If $d\leq2$, then the Dirichlet problem has at most one solution on every
			domain as above.
			\item Let $p\geq1$, $d>2+4/p$ and $f(s)=s-s^{1+p}$ on $[0,1]$.
			There is a connected domain
			\[
			\Omega=\mathbb R^d\setminus
			\bigcup_{z\in\ell\mathbb Z^d}\overline{B_{r_z}(z)}
			\quad\text{with}\quad 0<\inf_z r_z\leq\sup_z r_z<\ell/2
			\]
			with uncountably many Dirichlet solutions tending to zero at infinity.
		\end{enumerate}
	\end{theorem}
	
	In part~(ii) we have $q(s)=1-s^p$. If $p=5$, then the example
	works in every $d\geq3$. For the logistic reaction ($p=1$), the same
	construction applies in every $d\geq7$.
	The holes are uniformly separated and have comparable radii.
	Indeed, let $r_-=\inf_z r_z$ and $r_+=\sup_z r_z$. For distinct
	$z,z'\in\ell\mathbb Z^d$ we have
	\[
	|z-z'|-r_z-r_{z'}\geq\ell-2r_+>0,\qquad
	\frac{r_z}{r_{z'}}\leq\frac{r_+}{r_-}<\infty .
	\]
	
	\begin{theorem}\label{thm:1-2}
		\leavevmode\pdfbookmark[3]{BG4}{result.robin}%
		Let $d\geq2$.
		\begin{enumerate}
			\item Let $f$ satisfy \eqref{eqn:1-3}. There is exactly one solution
			for every $b>0$ on every uniformly smooth globally Lipschitz epigraph
			if and only if $q$ is nonincreasing on $[0,1]$.
			If $q(s_1)<q(s_2)$ for some $s_1<s_2$, then for each sufficiently small $b>0$
			there is a smooth convex Lipschitz epigraph with at least two solutions.
			\item For each $\alpha>0$ there is a smooth reaction satisfying
			\eqref{eqn:1-3} for which the Robin problem has at least two solutions
			on a smooth convex Lipschitz epigraph and at least three solutions
			outside a strictly convex ellipsoid. The same $f$ and $\alpha$ apply to both domains.
		\end{enumerate}
	\end{theorem}
	
	For BG6 we replace the condition $f'(0)>0$ in \eqref{eqn:1-3} by
	\begin{equation}\label{eqn:1-4}
		f'(0)=0,\qquad \lim_{s\downarrow0}s^{-\beta} f(s)=A>0,\qquad \beta>1 .
	\end{equation}
	We keep all other conditions in \eqref{eqn:1-3}. If $\gamma$ is fixed, then
	$|f'(s)|\leq C s^\gamma$ near zero. By integration, we have
	$f(s)\leq C s^{1+\gamma}/(1+\gamma)$, so $\beta\geq1+\gamma$.
	When comparing different powers we allow any compatible $\gamma$.
	
	A set is strongly star-shaped if it is star-shaped about every point in
	some nonempty open set. An epigraph has the form
	$\Omega_h=\{(X,t)\in\mathbb R^{d-1}\times\mathbb R:t>h(X)\}$ with $h$
	finite. Following \cite[Definition 1.2]{BG}, asymptotic flatness means
	\begin{equation}\label{eqn:1-5}
		\partial_i\left(\frac{\partial_j h}{\sqrt{1+|\nabla h|^2}}\right)
		\longrightarrow0\quad\text{as }|X|\longrightarrow\infty,
		\qquad 1\leq i,j\leq d-1 .
	\end{equation}
	There is no global bound on $|\nabla h|$ in this condition.
	
	\begin{theorem}\label{thm:1-3}
		\leavevmode\pdfbookmark[3]{BG6}{result.power}%
		Assume \eqref{eqn:1-4} and impose zero Dirichlet data.
		We consider only orders compatible with the H\"older exponent of $f'$.
		\begin{enumerate}
			\item Suppose the complement is nonempty, compact and strongly star-shaped.
			In the plane there is exactly one solution for every $\beta>1$.
			In dimension $d\geq3$ there is exactly one solution for every such domain
			and every reaction of order $\beta$ precisely in the range
			\[
			1<\beta\leq\frac{d}{d-2}.
			\]
			For $\beta>d/(d-2)$, even the exterior of a ball can admit two solutions.
			\item For every $\beta>1$ and every reaction of that order, all
			sufficiently wide strips admit at least two solutions. In dimension one a strip is an interval.
			\item On asymptotically flat epigraphs in dimensions one and two there is
			exactly one solution for every $\beta>1$. In each $d\geq3$ there is one such epigraph
			on which every admissible reaction has uncountably many solutions
			with arbitrarily small supremum. These solutions tend to zero at infinity.
			On the same domain there is a solution of supremum one.
			A half-space has exactly one solution for every order.
		\end{enumerate}
	\end{theorem}
	
	A wide strip is a dilation of the unit strip. Part~(ii) shows that
	uniqueness can fail under large dilations for every order $\beta>1$.
	The example in part~(iii) has unbounded slope, as the estimate
	for $h$ at the end of the proof of Theorem~\ref{thm:8-1} shows.
	Comparison with the half-space shows that the dimension and the order
	alone do not decide uniqueness on an asymptotically flat epigraph
	when $d\geq3$.
	
	For BG7a let $\omega\subset\mathbb R^{d-1}$ be a smooth bounded
	connected domain, with $d\geq2$. The domain $D$ is defined by
	\[
	D=\{(y,t): y\in\omega,\ t>\tau(y)\}.
	\]
	When $\tau=0$, $D$ is a half-cylinder with a flat base and an edge.
	We also allow a bounded function $\tau$, smooth in $\omega$, for which
	$D$ is uniformly smooth. We impose zero Dirichlet data on $\partial D$.
	For $v\in H^1_0(\omega)$ with $0\leq v\leq1$, the energy is defined by
	\begin{equation}\label{eqn:1-6}
		E(v)=\int_\omega\left(\frac12|\nabla_y v|^2-F(v)\right)\,dy.
	\end{equation}
	
	\begin{theorem}\label{thm:1-4}
		\leavevmode\pdfbookmark[3]{BG7a}{result.cylinder}%
		Assume \eqref{eqn:1-3}. The map
		\[
		u\longmapsto w=\lim_{t\to\infty}u(\cdot,t)
		\qquad\text{in }C^1(\overline\omega)
		\]
		is a bijection from the solutions on $D$ to the positive solutions
		of $-\Delta_y w=f(w)$ in $\omega$ with $w=0$ on $\partial\omega$
		that satisfy
		\begin{equation}\label{eqn:1-7}
			E(v)>E(w)\quad
			\text{for all }v\in H^1_0(\omega),\quad 0\leq v\leq w,\quad v\ne w .
		\end{equation}
		The order and equality of Sobolev functions are understood almost everywhere.
	\end{theorem}
	
	If $\omega$ has just one positive equilibrium $w$, then $D$ has
	exactly one solution when $E(w)<0$ and none when $E(w)\geq0$
	(Corollary~\ref{cor:9-1}). With two positive equilibria on an
	interval, the half-strip can have one solution or none
	(Proposition~\ref{prop:9-1}). For any fixed cross-section, the number of solutions on $D$ can be
	arbitrarily large as the reaction varies (Proposition~\ref{prop:9-2}).
	
	\subsection{Outline of the proofs}
	The comparison lemmas in Section~\ref{sec:2} apply to both boundary
	conditions. Section~\ref{sec:3} applies the uniqueness theorem of
	Rossi and Tough on smooth domains and treats the corners of a
	half-strip separately. To construct distinct solutions, we correct a
	periodic eigenfunction near each spherical hole.
	Section~\ref{sec:4} treats Robin data on epigraphs and outside
	ellipsoids.
	
	For reactions with $f'(0)=0$, we compute the width of a strip solution
	and study spherical minima outside a compact obstacle in
	Section~\ref{sec:5}. In Section~\ref{sec:6} we use half-space
	symmetry and an interior decay estimate. Integrating the stress
	tensor along a closed curve rules out solutions with supremum
	less than one in the plane. In Section~\ref{sec:7} we construct a single
	epigraph with annular rooms. To solve the equation there, we
	balance the vertical forces across the passages between rooms
	in Section~\ref{sec:8}. Section~\ref{sec:9} proves the
	energy criterion on a half-cylinder and applies it to count solutions.
	
	\section{Comparison and large interior balls}\label{sec:2}
	
	We denote the ball of radius $R$ centered at $x$ by $B_R(x)$.
	The depth of a point $x\in\Omega$ is defined by
	$\delta(x)=\operatorname{dist}(x,\partial\Omega)$.
	The positive constants $c$ and $C$ may change from line to line.
	For two nonnegative functions we write $a\asymp b$ if
	$c b\leq a\leq C b$ with constants independent of the variables in question.
	
	We use the local estimates and maximum principles in Gilbarg and
	Trudinger \cite{GT}. For the relation between the maximum principle
	and the principal eigenvalue, see Berestycki, Nirenberg and Varadhan
	\cite{BNV} and Berestycki and Rossi \cite{BR}. On an unbounded domain
	one must also control the behavior at infinity. Berestycki,
	Caffarelli and Nirenberg \cite{BCNI} studied this issue for
	second-order inequalities. The boundedness of our solutions allows
	a direct argument.
	
	\begin{lemma}\label{lem:2-1}
		Under either assumption at zero, each solution of \eqref{eqn:1-1}--\eqref{eqn:1-2}
		satisfies $0<u<1$ inside. With Robin data it is also positive on the boundary.
	\end{lemma}
	\begin{proof}
		Let $M=\sup u$. If $M>1$, then the function
		$u(x)-\varepsilon|x|^2$ attains its maximum on $\overline\Omega$ at
		some $x_\varepsilon$, since $u$ is bounded. For each $y\in\Omega$ we have
		\[
		u(y)-\varepsilon|y|^2
		\leq u(x_\varepsilon)-\varepsilon|x_\varepsilon|^2\leq M .
		\]
		For every fixed $y$ we obtain
		$\liminf_{\varepsilon\downarrow0}u(x_\varepsilon)\geq u(y)$.
		Taking the supremum over $y$ yields the lower bound $M$.
		Since the maximum is positive for small $\varepsilon$, we have
		\[
		u(x_\varepsilon)\to M,\qquad
		\varepsilon |x_\varepsilon|^2\leq M
		\]
		and $x_\varepsilon$ cannot lie on a Dirichlet boundary.
		At a Robin boundary maximum we would have
		\[
		0\leq\partial_\nu(u-\varepsilon |x|^2)
		\leq -b u(x_\varepsilon)+2\sqrt{\varepsilon M}<0 .
		\]
		At an interior maximum we have
		$f(u(x_\varepsilon))=-\Delta u(x_\varepsilon)\geq-2d\varepsilon$.
		In the limit this contradicts $f(M)<0$. We conclude that $M\leq1$.
		The nonnegative function $v=1-u$ satisfies
		\[
		-\Delta v=c(x)v,\qquad
		c(x)=\int_0^1 f'\big(u(x)+\theta(1-u(x))\big)\,d\theta .
		\]
		Since $c$ is bounded, the strong maximum principle implies that
		$v\equiv0$ if $v$ has an interior zero. But the constant function
		$u=1$ violates both boundary conditions. If $u$ vanishes at a Robin
		boundary point, then Hopf's lemma implies $\partial_\nu u<0$ there,
		contrary to the boundary condition.
	\end{proof}
	
	We use monotone iteration between ordered functions
	\cite{Amann,Sat}. For the weak formulation of Robin problems on
	general domains and comparison with a boundary coefficient that
	can change sign, see Daners \cite{DanersRobin,DanersPositive}.
	Here $b>0$, so the boundary term has a fixed sign. We include
	the estimate that permits iteration without prescribing data at
	infinity.
	
	\begin{lemma}\label{lem:2-2}
		Let $l,h\in H^1_{\rm loc}(\overline\Omega)\cap C(\overline\Omega)$,
		$0\leq l\leq h\leq1$. Suppose they are a weak subsolution and a weak
		supersolution, respectively, for the same boundary condition.
		The solutions between $l$ and $h$ have a least and a greatest element
		in the pointwise order. We allow the zero solution here when $l=0$.
		Every solution between the barriers belongs to
		$H^1_{\rm loc}(\overline\Omega)$ and satisfies the weak equation.
	\end{lemma}
	\begin{proof}
		For $C>1+\max_{[0,1]}|f'|$ we define
		\[
		a_C(v,\psi)=\int_\Omega(\nabla v\cdot\nabla\psi+Cv\psi)
		+b\int_{\partial\Omega}v\psi .
		\]
		For Dirichlet data we omit the boundary integral and use test functions
		with zero trace.
		The weak Robin inequality for $l$ means
		$a_C(l,\psi)\leq\int_\Omega(Cl+f(l))\psi$ for nonnegative tests
		of compact support in $\overline\Omega$. The inequality is reversed
		for $h$. With Dirichlet data we also require $l\leq0\leq h$ in the
		sense of traces.
		
		Let $z$ be a bounded weak subsolution of $(-\Delta+C)z\leq0$
		with the corresponding homogeneous boundary inequality. For a smooth
		cutoff $\eta$ of compact support, local $H^1$ approximation allows us
		to test with $\eta^2z_+$. After expanding the square, we obtain
		\[
		\int_\Omega \bigl(|\nabla(\eta z_+)|^2+C\eta^2z_+^2\bigr)
		+ b\int_{\partial\Omega}\eta^2 z_+^2
		\leq \int_\Omega z_+^2|\nabla\eta|^2 .
		\]
		We choose $\eta$ equal to one on $B_R$, supported in $B_{2R}$ and
		such that $|\nabla\eta|\leq2/R$. Let $A(R)=\int_{\Omega\cap B_R}z_+^2$.
		For any fixed integer $j>d/2$, iteration yields
		\[
		A(R)\leq\frac{4}{CR^2}A(2R)
		\leq\left(\frac4{CR^2}\right)^j |B_{2^jR}|\|z_+\|_\infty^2
		\longrightarrow0 .
		\]
		Since $A$ is nonnegative and nondecreasing, $A(R)=0$ for every $R$.
		We have proved $z\leq0$ on the whole domain.
		
		For bounded $g$ and $N>0$, consider the equation
		$(-\Delta+C)v_N=g\mathbf1_{B_N}$ with homogeneous data.
		The trace inequality in uniform charts bounds the boundary term in
		$a_C$. By the Lax--Milgram theorem there is a unique solution in
		$H^1(\Omega)$ for Robin data and in $H^1_0(\Omega)$ for Dirichlet data.
		For either sign, the function $\psi=(\pm v_N-\|g\|_\infty/C)_+$
		is an admissible test for the equation of $\pm v_N$. Since the
		boundary term is nonnegative, we have
		$\int_\Omega(|\nabla\psi|^2+C\psi^2)\leq0$. It follows that
		$|v_N|\leq\|g\|_\infty/C$.
		
		At a flat Dirichlet base we extend $v_N$ and the source
		$g_N=g\mathbf1_{B_N}$ oddly in $t$. The zero trace on $t=0$
		ensures that $\widetilde v_N$ belongs locally to $H^1$ across
		the base, with zero trace on the reflected lateral wall.
		For $\varphi\in C^\infty_c(\omega\times\mathbb R)$ define
		$\psi(y,t)=\varphi(y,t)-\varphi(y,-t)$ for $t\geq0$. Since
		$\psi(y,0)=0$, a change of variables on $t<0$ yields
		\[
		\begin{aligned}
			&\int_{\omega\times\mathbb R}
			\big(\nabla\widetilde v_N\cdot\nabla\varphi+
			C\widetilde v_N\varphi-\widetilde g_N\varphi\big)\\
			&\qquad=\int_{\omega\times(0,\infty)}
			\big(\nabla v_N\cdot\nabla\psi+Cv_N\psi-g_N\psi\big)=0 .
		\end{aligned}
		\]
		This identity applies also to local weak solutions with zero
		trace near a flat base. The reflected cylinder has a smooth wall.
		
		For $r>d$ the local $W^{2,r}$ estimates up to a smooth Dirichlet
		or Robin boundary \cite{ADN} now imply compactness in $C^1$ on
		smaller closed patches. Indeed the local $H^1$ bound follows by
		testing with $\eta^2v_N$ and using
		\[
		\tfrac12\int_\Omega\eta^2|\nabla v_N|^2
		\leq\int_\Omega\big(\eta^2|g_Nv_N|+2v_N^2|\nabla\eta|^2\big).
		\]
		In a Robin chart the trace theorem bounds the
		$W^{1-1/r,r}$ norm of $-bv_N$ by the local $W^{1,r}$ norm of
		$v_N$ times a constant. Starting at $r=2$, the boundary estimates
		yield $W^{2,r}$ bounds. The embedding into $W^{1,r_1}$ with
		$1/r_1=1/r-1/(2d)$ on smaller patches allows iteration while
		$r\leq d$. A diagonal subsequence converges to a bounded weak
		solution with source $g$. By comparison this solution is unique.
		We denote it by $G_Cg$. If $g$ is locally H\"older continuous in
		$\Omega$, the interior Schauder estimates imply $G_Cg\in C^2(\Omega)$.
		
		Let us define two sequences by $v_0=l$, $w_0=h$ and
		\[
		v_{j+1}=G_C(Cv_j+f(v_j)),\qquad
		w_{j+1}=G_C(Cw_j+f(w_j)).
		\]
		Comparison with the barriers yields $l\leq v_1$ and $w_1\leq h$.
		Since $s\mapsto Cs+f(s)$ is increasing and $G_C$ preserves order,
		induction yields
		\[
		l\leq v_j\leq v_{j+1}\leq w_{j+1}\leq w_j\leq h .
		\]
		Both sequences converge pointwise. Local compactness and dominated
		convergence in the weak equation show that their limits solve the
		equation with the prescribed boundary data. By interior regularity
		each limit $u$ is classical. Since $-\Delta u=f(u)\geq0$ and
		$\Omega$ is connected, the strong minimum principle implies that
		either $u\equiv0$ or $u>0$ throughout $\Omega$. The former case
		requires $l\equiv0$.
		
		For a classical solution $z$ between the barriers, define
		$y=z-G_C(Cz+f(z))$. The source is locally H\"older continuous
		in the interior. Hence $y$ solves $(-\Delta+C)y=0$ classically,
		is bounded and continuous up to the boundary and satisfies the
		homogeneous boundary condition. We do not need an energy bound
		on $z$ to prove $y=0$. If $M=\sup y>0$, the maximum of
		$y(x)-\varepsilon|x|^2$ occurs at $x_\varepsilon$ with
		$y(x_\varepsilon)\to M$ and $\varepsilon|x_\varepsilon|^2\leq M$,
		by comparison with each fixed point. For small $\varepsilon$
		a Dirichlet point is excluded by positivity. At a Robin point
		the outward one-sided derivative would satisfy
		\[
		0\leq-b y(x_\varepsilon)+2\sqrt{\varepsilon M}<0 .
		\]
		At an interior point we would have
		$0\geq Cy(x_\varepsilon)-2d\varepsilon>0$, since
		$\Delta y=Cy$. Applying the same argument to $-y$ proves $y=0$.
		Consequently $z=G_C(Cz+f(z))$ has the asserted local $H^1$
		regularity and weak equation. Order preservation yields
		\[
		v_j\leq z\leq w_j
		\quad\Longrightarrow\quad
		v_{j+1}\leq G_C(Cz+f(z))=z\leq w_{j+1}.
		\]
		The inequalities on the left hold for $j=0$. By induction they hold
		for every $j$, so the two limits are the least and greatest solutions.
	\end{proof}
	
	\begin{lemma}\label{lem:2-3}
		Assume \eqref{eqn:1-3}. If $\Omega$ contains a sufficiently large closed
		ball, a solution exists for either boundary condition. Every solution
		satisfies $u(x)\to1$ uniformly as $\delta(x)\to\infty$.
		More precisely, if $0<s<1$ and
		\[
		R^{-2}\lambda_1(B_1)<\min_{0\leq r\leq s} q(r),
		\]
		then $u(x)>s$ for every positive classical solution of
		$-\Delta u=f(u)$ in a neighborhood of $\overline{B_R(x)}$,
		regardless of the boundary data outside this ball.
		For such $R,s$ with $\overline{B_R(x)}\subset\Omega$, let $\phi$
		be the first Dirichlet eigenfunction on the ball with $\max\phi=1$.
		The zero extension of $s\phi$ is a weak subsolution in $\Omega$
		for either boundary condition.
	\end{lemma}
	\begin{proof}
		We use the interior comparison of \cite[Lemma~2.7]{BG}.
		Let $\phi>0$ be the first Dirichlet eigenfunction
		on $B_R(x)$, normalized by $\max\phi=1$. Smooth boundary
		regularity yields $\phi\in C^\infty(\overline{B_R(x)})$.
		By simplicity of the first eigenvalue, rotations and reflections
		fixing $x$ preserve $\phi$. Writing $\phi(y)=\Phi(|y-x|)$, we have
		$\Phi'(0)=0$. Integration of the radial equation yields
		\[
		r^{d-1}\Phi'(r)
		=-\lambda_1(B_R)\int_0^r t^{d-1}\Phi(t)\,dt<0
		\qquad(0<r\leq R).
		\]
		In particular $\phi(x)=1$ and $\partial_\nu\phi=\Phi'(R)<0$.
		Since $u$ has a positive
		minimum on the closed ball and $\phi$ vanishes on the sphere,
		$m=\min_{B_R(x)}u/\phi$ is attained at an interior point $y$.
		If $m\leq s$, then $u(y)=m\phi(y)\leq s$. At this minimum of
		$u-m\phi$ we would have
		\[
		0\geq-\Delta(u-m\phi)(y)
		=u(y)\big(q(u(y))-\lambda_1(B_R)\big)>0 .
		\]
		Hence $u(x)>s$. For each $s<1$ sufficiently close to one, such an
		$R$ exists since $q$ is continuous and strictly positive on $[0,s]$.
		If $\delta(x)>R$, the closed ball lies in $\Omega$. For either
		boundary condition, Lemma~\ref{lem:2-1} yields $u<1$, which proves
		uniform convergence as $s\uparrow1$.
		
		To verify the subsolution assertion, we extend $s\phi$ by zero
		outside the ball. Since $\phi\in H^1_0(B_R(x))$ is continuous up to the
		sphere and zero there, its scaled extension $l$ belongs to
		$H^1_0(\Omega)\cap C(\overline\Omega)$. For each nonnegative
		smooth test function $\psi$, integration by parts yields
		\[
		\int_\Omega\big(\nabla l\cdot\nabla\psi-f(l)\psi\big)
		=\int_{B_R}(\lambda_1(B_R)l-f(l))\psi
		+s\int_{\partial B_R}\psi\,\partial_\nu\phi\leq0 .
		\]
		The two signs follow from the choice of $R$ and the formula for
		$\Phi'(R)$. Since $l$ vanishes near $\partial\Omega$, there
		is no contribution from the Robin term.
		
		For existence we take $s=1/2$. The constant $h=1$ satisfies $-\Delta h=f(h)=0$.
		Its trace is positive and $\partial_\nu h+bh=b>0$ for Robin data.
		Since $0\leq l\leq h$ and $l\not\equiv0$, Lemma~\ref{lem:2-2}
		yields a positive solution for either boundary condition.
	\end{proof}
	
	\section{A decreasing reaction quotient and spherical holes}\label{sec:3}
	
	For part~(i) of Theorem~\ref{thm:1-1} on domains without an edge,
	we use the following case of
	Rossi and Tough \cite[Assumptions~1.1 and~1.12, Theorem~1.14]{KPP}.
	Let $d\leq2$ and let the open connected domain have locally
	$C^{2,\gamma'}$ boundary for some $0<\gamma'<1$. For the Laplacian
	and a reaction $g$ independent of position, their hypotheses require
	$g\in C^1([0,\infty))$ with locally bounded derivative,
	$g(0)=0$, $g(s)<0$ for all sufficiently large $s$, and local
	$C^{0,\gamma'}$ regularity. Conditions (9) and (10) in that paper
	require $g(s)/s$ to be nonincreasing for $s>0$, with strict
	decrease at spatial points in a subset of positive measure.
	In this case the positive bounded Dirichlet solution is unique
	whenever it exists. The coefficient matrix $I$ is uniformly elliptic
	and smooth, and their boundary condition on a locally Lipschitz
	domain is continuous vanishing on the boundary.
	
	By Lemma~\ref{lem:2-1} every solution
	also solves the equation with $\widetilde f=f$ on $[0,1]$ and
	$\widetilde f(s)=f'(1)(s-1)$ for $s>1$. The extension is $C^1$,
	vanishes at zero, is negative above one and has bounded derivative.
	For each fixed $0<\gamma'<\gamma$, the
	boundary is locally $C^{2,\gamma'}$ and $\widetilde f$ is locally
	$C^{0,\gamma'}$, since its derivative is bounded. For $s>1$ we have
	\[
	\frac{d}{ds}\frac{\widetilde f(s)}s=\frac{f'(1)}{s^2}<0 .
	\]
	Since $q$ decreases strictly to zero on $(0,1]$, the extended
	quotient decreases strictly on $(0,\infty)$. This verifies (9)
	and (10) of \cite{KPP} throughout $\Omega$, so any two
	solutions coincide.
	
	In dimension two the exceptional domain is a half-strip
	$\omega\times(0,\infty)$ with $\omega$ a bounded interval.
	If $u$ is a solution, Lemma~\ref{lem:2-2} with $l=0$ and $h=1$
	yields a greatest solution $v\geq u$. For $R>1$ choose
	$0\leq\eta(t)\leq1$ equal to one on $[0,R]$, zero on
	$[2R,\infty)$, with $|\eta'|\leq2/R$. For $\varepsilon>0$,
	the function $\eta^2v^2/(u+\varepsilon)$ is an admissible
	zero-trace test by the local $H^1$ bounds in the proof of
	Lemma~\ref{lem:2-2}. Completing the square and testing the
	equation for $v$ with $\eta^2v$, we obtain
	\[
	\begin{aligned}
		\int_\Omega\frac{f(u)}{u+\varepsilon}\eta^2v^2
		&=\int_\Omega|\nabla(\eta v)|^2
		-\int_\Omega\left|\nabla(\eta v)
		-\frac{\eta v}{u+\varepsilon}\nabla u\right|^2\\
		&\leq\int_\Omega\eta^2v^2q(v)+\int_\Omega v^2|\eta'|^2 .
	\end{aligned}
	\]
	Since $0\leq f(u)/(u+\varepsilon)\leq\max_{[0,1]}q$, dominated
	convergence as $\varepsilon\downarrow0$ yields
	\[
	0\leq\int_{\omega\times(0,R)}v^2\big(q(u)-q(v)\big)
	\leq\frac{4|\omega|}{R}.
	\]
	Letting $R\to\infty$ and using strict decrease proves $u=v$.
	
	The periodic problem helps explain our choice of holes.
	Berestycki, Hamel and Roques \cite{BHR} related persistence in a
	periodic environment to the sign of the first eigenvalue of the
	linearized equation. Guo and Hamel \cite{GH} studied periodic
	domains with zero Dirichlet data on their boundary. For a strong
	KPP reaction on a periodic domain, the criterion in \cite{BGStrong}
	is exact. A positive bounded solution exists precisely when
	$\lambda_1<f'(0)$, where $\lambda_1$ is the principal eigenvalue
	of $-\Delta$ on the periodic cell. In this case it is unique.
	
	For part~(ii) we vary the radii of the holes as suggested in
	\cite[Question~4.6]{KPP}. The periodic estimate of Ji and Wang
	\cite[Lemma~4.1]{JW} applies in all $d$ coordinates. Since the radius
	changes from one cell to another, we also need a correction near each
	sphere.
	
	\subsection{The cell and the change in radius}
	
	Throughout the rest of this section we assume $p\geq1$ and $d>2+4/p$.
	Let $Y$ be the open cell obtained by removing a closed
	ball of radius $\rho=\ell/8$ from the flat torus of side $\ell$.
	We denote the first Dirichlet eigenvalue for side one and radius $1/8$
	by $\lambda_*$. By scaling, the first eigenvalue on $Y$ is
	$\lambda_*/\ell^2$. If we choose $\ell=\sqrt{\lambda_*}$, then the
	operator $L=-\Delta-1$ has a positive Dirichlet eigenfunction $\phi$
	with eigenvalue zero. We normalize $\phi$ and define $\mu$ by
	\[
	\int_Y\phi^2=1,\qquad \mu=\int_Y\phi .
	\]
	All functions on $Y$ are periodic across opposite faces of the cube.
	Let $s$ denote distance from the center of the hole. By Hopf's lemma
	$h=\partial_s\phi>0$ on the sphere. Since the outer normal to $Y$
	points toward the center, $\partial_\nu\phi=-h$ there.
	
	We recall the periodic estimate of Ji and Wang
	\cite[Lemma~4.1, (4.1)--(4.3)]{JW} in our notation. Their horizontal
	dimension is $n=d>2+4/p$ and they add a variable $y\in\mathbb R$.
	Their cell has a hole of radius $\ell/8$, first eigenvalue one and the
	normalization $\int_Y\phi^2=1$. For $R\geq1$ define
	$r(x)=(R^2+|x|^2)^{1/2}$. The lemma provides a smooth periodic
	extension of $\phi$ that is negative inside the holes, together with
	smooth periodic functions $\chi_i,\chi_{ij}$ that vanish on the
	spheres. These functions depend only on $x$. For any positive
	$B\in C^4(\mathbb R^d\times\mathbb R)$ define
	\[
	P[B]=\phi B+\sum_{i=1}^d\chi_i\partial_iB+
	\sum_{i,j=1}^d\chi_{ij}\partial_{ij}B .
	\]
	For each fixed $C_0>0$, suppose that
	$|\partial^\beta B|\leq C_0Br^{-|\beta|}$ for $1\leq|\beta|\leq4$,
	including derivatives in $y$. Their lemma yields, for all
	sufficiently large $R$, on $\{\phi\geq-C_0r^{-2}\}\times\mathbb R$,
	\[
	\begin{aligned}
		|P[B]-\phi B|&\leq CBr^{-1}|\phi|,\\
		|(L-\partial_{yy})P[B]+c\Delta_xB+\phi\partial_{yy}B|
		&\leq CBr^{-3}.
	\end{aligned}
	\]
	Here $c=D/\mu>0$ depends only on the cell, and $C$ is independent
	of $R$ and $B$. The region in this estimate includes points
	inside the original holes, a fact we use when shrinking the radii.
	For our functions $B=B(x)$ we have
	$\partial_{yy}P[B]=\partial_{yy}B=0$. The estimates reduce to
	\begin{equation}\label{eqn:3-1}
		|P[B]-\phi B|\leq CBr^{-1}|\phi|,\qquad
		|LP[B]+c\Delta B|\leq CBr^{-3}.
	\end{equation}
	
	\begin{lemma}\label{lem:3-1}
		There is a smooth periodic function $H$ on $\overline Y$ such that
		\[
		LH=-k\quad\text{in }Y,\qquad H=h\quad\text{on }\partial B_\rho,\qquad
		k=\frac{1}{\mu}\int_{\partial B_\rho}h^2\,dS>0.
		\]
	\end{lemma}
	\begin{proof}
		Let $H_0$ be a smooth periodic extension of $h$. By Green's identity,
		we have
		\[
		\int_Y \phi LH_0
		=\int_{\partial B_\rho}H_0\,\partial_\nu\phi\,dS
		=-\int_{\partial B_\rho}h^2\,dS=-k\mu.
		\]
		Since the first eigenvalue is simple, the kernel of $L$ with
		zero Dirichlet data is $\mathbb R\phi$. The integral identity shows that
		$-k-LH_0$ is orthogonal to this kernel. By the Fredholm alternative,
		the equation $L(H-H_0)=-k-LH_0$ has a solution with zero trace.
		Elliptic regularity implies that $H$ is smooth.
	\end{proof}
	
	The coefficient $k$ measures the change of the eigenvalue.
	Let $\lambda_1(t)$ be the first eigenvalue for a hole of radius
	$t$ in the same torus. In a fixed collar of the sphere we use
	the radial change $s\mapsto s+(t-\rho)\chi(s)$, where $\chi$ is
	smooth, equals one near $\rho$ and vanishes outside the collar.
	For $|t-\rho|\|\chi'\|_\infty<1$ this is a diffeomorphism
	depending analytically on $t$. Since the eigenvalue is simple,
	Hadamard's formula applies \cite[Lemma~3.1 and Corollary~2.1]{ESI}. When the
	radius increases at speed one, the velocity in the outer normal
	direction of $Y$ is $-1$. Since $\int_Y\phi^2=1$, we have
	\[
	\lambda_1'(\rho)
	=-\int_{\partial B_\rho}(\partial_\nu\phi)^2(-1)\,dS
	=k\mu .
	\]
	Decreasing the radius by $g>0$ therefore lowers the first
	eigenvalue by $k\mu g+o(g)$. We use the function $H$ itself
	to control the error pointwise.
	
	\subsection{Choice of the domain}
	
	We define $\eta$ and choose $\alpha$
	so that
	\[
	\eta=\frac{d-2}{2},\qquad
	\frac2p<\alpha<\eta,\qquad
	\eta-\alpha<\min\{1,\alpha p-2\}.
	\]
	Such an $\alpha$ exists since $\eta p>2$.
	For a large parameter $R$, let us define
	\[
	r=(R^2+|x|^2)^{1/2},\qquad B_b=r^{-b},\qquad
	A=B_\alpha,\qquad J=B_\eta .
	\]
	Direct differentiation yields
	\[
	\partial_i B_b=-b x_i r^{-b-2},\qquad
	\partial_{ij}B_b=b(b+2)x_i x_j r^{-b-4}-b\delta_{ij} r^{-b-2}.
	\]
	Taking the trace and comparing the expressions for $b=\eta$ and
	$b=\alpha$, we obtain
	\begin{align*}
		E_b:=-c\,\frac{\Delta B_b}{B_b}
		&=cb\,\frac{dR^2+(d-2-b)|x|^2}{r^4},\\
		E_\eta-E_\alpha
		&=c(\eta-\alpha)
		\frac{dR^2+(\eta-\alpha)|x|^2}{r^4}
		\geq 4\varepsilon r^{-2},
	\end{align*}
	where we may take $4\varepsilon=c(\eta-\alpha)^2$.
	With $k$ as in Lemma~\ref{lem:3-1}, the decrease in radius is defined
	by $g=E_\alpha/k$. We take the domain
	\begin{equation}\label{eqn:3-2}
		\Omega_R=\mathbb R^d\setminus
		\bigcup_{z\in\ell\mathbb Z^d}\overline{B_{\rho-g(z)}(z)} .
	\end{equation}
	In fact,
	\[
	g=\frac{c\alpha}{k}
	\left((d-2-\alpha)r^{-2}+(2+\alpha)R^2r^{-4}\right)>0 .
	\]
	By the derivative formulas for $B_b$ with $b=2,4$ and the bound
	$R\leq r$, we have $|\nabla^j g|\leq Cr^{-2-j}$ for $j=0,1,2$. For all sufficiently
	large $R$, the constants below are independent of $R$.
	Since the radii lie in $[\rho/2,\rho]$ and adjacent spheres are
	at least $\ell-2\rho$ apart, the boundary charts are uniformly smooth.
	Each cube with its ball removed is connected and meets every face.
	The cells join along their common faces, so $\Omega_R$ is connected.
	
	In the perturbation problems of Rauch and Taylor \cite{RT} and
	Cioranescu and Murat \cite{CM}, the holes can shrink to points.
	In \eqref{eqn:3-2} only the change $g(z)$ tends to zero as
	$|z|\to\infty$. In fact $|z|^2g(z)\to c\alpha(d-2-\alpha)/k$
	for fixed $R$, so the limiting radius is $\rho>0$.
	
	\subsection{Estimates on the enlarged cells}
	
	We use the extensions in \eqref{eqn:3-1}. To extend $H$ into
	a collar inside each old sphere, we take its Taylor polynomial of
	degree four in $s-\rho$ along each radial line. This extension is
	$C^4$ across the sphere. In the cell centered at $z$ we have
	$|r(x)-r(z)|\leq|x-z|\leq\ell\sqrt d$, so $r(x)/r(z)\to1$
	uniformly as $R\to\infty$. In each added collar
	$\rho-g(z)\leq s\leq\rho$ it follows that
	\[
	|s-\rho|\leq Cr^{-2},\qquad |\phi(x)|\leq Cr^{-2},\qquad
	|LH(x)+k|\leq C|s-\rho|^2\leq Cr^{-4}.
	\]
	The last estimate uses the vanishing of $LH+k$ and its first derivatives
	on the old sphere. Outside the old holes $\phi\geq0$ and $LH+k=0$.
	One constant $C_0$ therefore suffices for all enlarged cells.
	
	For $B\in\{A,J\}$ we define
	\[
	V[B]=P[B]+gHB,\qquad a=\phi+gH .
	\]
	The function $H$ accounts for the change of radius.
	
	\begin{lemma}\label{lem:3-2}
		For $b\in\{\alpha,\eta\}$ and $B=B_b$, we have on $\overline{\Omega_R}$
		\begin{align}
			|LV[B]-(E_b-kg)B|&\leq CBr^{-3},\label{eqn:3-3}\\
			|V[B]/B-a|&\leq Cr^{-1}a_++Cr^{-3},\label{eqn:3-4}\\
			a&\geq-Cr^{-3},\qquad |a|\leq Cr^{-3}\ \text{on }\partial\Omega_R .
			\label{eqn:3-5}
		\end{align}
		Here $a_+=\max(a,0)$, and the lower bound on $a$ holds everywhere.
	\end{lemma}
	
	\begin{proof}
		Each derivative of order $j$ of $B=r^{-b}$ is a sum of terms
		$C x^\nu r^{-b-2m}$ with $2m-|\nu|=j$.
		This follows by differentiating the monomial and the power of $r$ separately.
		Since $|x|\leq r$, we have $|\nabla^j B|\leq CBr^{-j}$ for $1\leq j\leq4$.
		We choose $C_0$ large enough for both powers. By the last estimate
		in \eqref{eqn:3-1}, we have
		\[
		LP[B]=-c\Delta B+O(Br^{-3})=E_b B+O(Br^{-3}).
		\]
		The product rule yields $|\nabla(gB)|\leq CBr^{-3}$ and
		$|\Delta(gB)|\leq CBr^{-4}$. Since $H$ and $\nabla H$ are bounded,
		we obtain
		\[
		L(gHB)=gB LH-2\nabla H\cdot\nabla(gB)-H\Delta(gB)
		=-kgB+O(Br^{-3}).
		\]
		This proves \eqref{eqn:3-3}.
		
		Let $\theta$ be a unit vector and $x=z+(\rho-g(z))\theta$
		a point of the new sphere. With $h$ evaluated at $\rho\theta$
		in cell coordinates, we have
		\[
		\phi(x)=-g(z)h+O(r^{-4}),\quad H(x)=h+O(r^{-2}),\quad
		|g(x)-g(z)|\leq Cr^{-3}.
		\]
		Substitution yields $a(x)=(g(x)-g(z))h+O(r^{-4})$ on the new sphere.
		The radial derivative of $\phi$ is bounded below by a positive
		constant in a fixed collar of the old sphere. The $C^1$ norm of
		$gH$ there is $O(R^{-2})$. We may therefore integrate the positive
		radial derivative of $a$ from the new sphere out across the collar.
		Off these collars $\phi$ is uniformly positive. This proves
		\eqref{eqn:3-5}. By the first bound in \eqref{eqn:3-1},
		we have
		\[
		|V[B]/B-a|\leq Cr^{-1}|\phi|,\qquad
		|\phi|\leq |a|+|gH|\leq a_++Cr^{-2},
		\]
		which proves \eqref{eqn:3-4}.
	\end{proof}
	
	\begin{lemma}\label{lem:3-3}
		For $R$ sufficiently large the functions
		\[
		W=V[A],\qquad Z=V[J]+2\varepsilon Jr^{-2}
		\]
		on $\Omega_R$ satisfy
		\begin{align*}
			&0< Z\leq CJ,\qquad |W|\leq CA,\qquad |W|+Z\leq1,\\
			&W+Z>0,\qquad LZ\geq |LW|+|W|^{1+p}.
		\end{align*}
		On $\partial\Omega_R$ we also have $|W|<Z$.
	\end{lemma}
	
	\begin{proof}
		Since $kg=E_\alpha$, it follows from Lemma~\ref{lem:3-2} that
		\begin{align*}
			|LW|&\leq CAr^{-3},\\
			LZ&=(E_\eta-E_\alpha)J-2\varepsilon Jr^{-2}
			+O(Jr^{-3})\geq\varepsilon Jr^{-2}.
		\end{align*}
		Indeed, since $Jr^{-2}=B_{\eta+2}$, the trace formula above
		yields $L(Jr^{-2})=-Jr^{-2}+O(Jr^{-4})$. For large $R$,
		we obtain from \eqref{eqn:3-4} and \eqref{eqn:3-5} that
		\[
		\begin{aligned}
			|W|&\leq CA,\qquad W\geq-CAr^{-3},\\
			|W|&\leq CAr^{-3}\quad\text{on }\partial\Omega_R,\\
			Z&\geq J\big(\tfrac12a_++\varepsilon r^{-2}\big),\qquad Z\leq CJ .
		\end{aligned}
		\]
		Indeed $V[B]/B\geq (1-C/r)a_+-Cr^{-3}$ for both choices of $B$.
		The two errors relative to $Jr^{-2}$ satisfy
		\[
		\frac{Ar^{-3}}{Jr^{-2}}=r^{\eta-\alpha-1},\qquad
		\frac{A^{1+p}}{Jr^{-2}}=r^{\eta-\alpha+2-\alpha p}.
		\]
		Both exponents are negative. Since $r\geq R$, we may fix one $R$
		so large that $Z>|W|$ on the boundary and $Z>\max(-W,0)$ everywhere.
		For the same reason we can also require $|W|+Z\leq1$ and
		$|LW|+|W|^{1+p}\leq LZ$ throughout $\Omega_R$.
	\end{proof}
	
	\begin{proof}[Proof of Theorem~\ref{thm:1-1}]
		It remains to prove part~(ii). We fix the domain \eqref{eqn:3-2}
		and the functions $W,Z$ of Lemma~\ref{lem:3-3}. For each
		$0<\sigma\leq1$ we define
		\[
		\underline u_\sigma=\sigma(W-Z)_+,\qquad
		\overline u_\sigma=\sigma(W+Z).
		\]
		These functions satisfy $0\leq\underline u_\sigma\leq\overline u_\sigma\leq1$,
		and $\underline u_\sigma$ vanishes on the boundary. Both belong to
		$H^1_{\rm loc}(\overline{\Omega_R})\cap C(\overline{\Omega_R})$
		because $W,Z$ are $C^4$ up to each sphere and $s\mapsto s_+$ is
		Lipschitz. In this range the equation reads $Lu+u^{1+p}=0$. For the upper function we have
		\[
		L\overline u_\sigma+\overline u_\sigma^{1+p}
		\geq \sigma(LZ-|LW|)\geq0 .
		\]
		On $\{W>Z\}$ we have
		\[
		L\underline u_\sigma+\underline u_\sigma^{1+p}
		\leq \sigma\big(|LW|-LZ+|W|^{1+p}\big)\leq0.
		\]
		The inequality holds weakly throughout $\Omega_R$. To see this, we
		approximate $s_+$ by smooth convex functions $T$. By the chain rule,
		\[
		-\Delta T(w)=-T'(w)\Delta w-T''(w)|\nabla w|^2
		\leq -T'(w)\Delta w.
		\]
		For example, let $\chi$ be smooth and nondecreasing, zero on
		$(-\infty,0]$ and one on $[1,\infty)$. With
		$T_j(s)=\int_0^s\chi(jt)\,dt$ we have $|T_j(s)-s_+|\leq j^{-1}$
		and $T_j'(s)\to\mathbf1_{\{s>0\}}$. For $w=W-Z$ and
		$0\leq\psi\in C_c^\infty(\Omega_R)$, dominated convergence yields
		\[
		\int w_+(-\Delta\psi)
		=\lim_{j\to\infty}\int T_j(w)(-\Delta\psi)
		\leq\int_{\{w>0\}}(-\Delta w)\psi.
		\]
		Both lower order terms vanish where $w_+=0$, so the weak
		subsolution inequality follows.
		
		By Lemma~\ref{lem:2-2}, there is a nonnegative solution
		$u_\sigma$ between the barriers with zero Dirichlet data.
		Since $J\leq A$, the upper barrier is $O(r^{-\alpha})$, so
		$u_\sigma$ tends to zero at infinity. We can recover $\sigma$
		from its decay along the sequence $x_j=j\ell e_1+\ell e_2/3$.
		The point $\ell e_2/3$ stays away from the hole in the reference
		cell. By periodicity and the estimates above, we have
		\[
		\frac{W(x_j)}{A(x_j)}\longrightarrow\phi(\ell e_2/3)>0,\qquad
		\frac{Z(x_j)}{A(x_j)}=O(r(x_j)^{\alpha-\eta})\longrightarrow0.
		\]
		The two barriers imply
		\[
		\lim_{j\to\infty}\frac{u_\sigma(x_j)}{A(x_j)}
		=\sigma\phi(\ell e_2/3).
		\]
		This limit is positive and strictly increasing in $\sigma$.
		Each $u_\sigma$ is positive by the strong minimum principle on the
		connected domain $\Omega_R$. Distinct values of $\sigma$ therefore
		correspond to distinct solutions on this one domain.
	\end{proof}
	
	\section{Robin data on epigraphs and convex exteriors}\label{sec:4}
	
	Assume \eqref{eqn:1-3} and $d\geq2$. We use
	$\partial_\nu u+bu=0$ with $b=1/\alpha>0$.
	On an exterior domain $\nu$ points into the obstacle.
	
	The two examples use different features of the boundary. Above a convex
	graph, comparison with a function of one variable produces a solution
	that stays large in a narrow region. An energy minimizer takes smaller
	values there. Outside a thin ellipsoid, we solve a linear equation
	and modify the reaction near the value of this solution at the equator.
	For the modified reaction, one solution has a negative direction for
	the linearized quadratic form. Perturbations in opposite directions
	lead to two further solutions. We show how to choose a single reaction
	for both domains.
	
	\subsection{The quotient criterion on epigraphs}
	
	Small values of $b$ have different effects on a fixed domain and
	on a family of narrowing domains. For the equation $-\Delta u=u^p$
	on a fixed smooth bounded domain $D$, Chen, Grossi and Li
	\cite[Theorems~1.1 and~1.5]{CGLAsymptotic} proved uniqueness
	for small $b>0$ in the subcritical range. This means $p>1$
	in dimension two and $1<p<(d+2)/(d-2)$ in higher dimensions.
	Their asymptotic formula is
	\[
	u_b=\left(b\frac{|\partial D|}{|D|}\right)^{1/(p-1)}
	+o\bigl(b^{1/(p-1)}\bigr)\qquad (b\downarrow0).
	\]
	For fixed $b>0$ they also proved uniqueness and nondegeneracy
	for $p>1$ close to one \cite{CGLUniqueness}. For logistic reactions
	with a potential of changing sign, Hu and Papageorgiou
	\cite{HuPapageorgiou} studied extremal positive solutions.
	In our multiplicity result the epigraph depends on $b$.
	
	\begin{proposition}\label{prop:4-1}
		If $q(s)=f(s)/s$ is nonincreasing, then each uniformly smooth,
		globally Lipschitz epigraph has exactly one solution for every $b>0$.
		If $q$ increases between two points, then for every sufficiently
		small $b>0$ some smooth convex Lipschitz epigraph has at least two
		solutions.
		
		The second assertion also holds uniformly under small changes of the quotient.
		Let $q_0$ be continuous on $[0,1]$, with
		\begin{equation}\label{eqn:4-1}
			0<a<B<1,\qquad
			Q=q_0(B)=\max_{[a,1]}q_0>q_0(a),\qquad \min_{[0,B]}q_0>0.
		\end{equation}
		There are $\kappa,b_0>0$, depending only on $q_0,a,B$, such that
		for every reaction satisfying \eqref{eqn:1-3} with
		$\|q-q_0\|_{\infty}<\kappa$ and every $0<b<b_0$, there is a
		smooth convex Lipschitz epigraph with at least two solutions.
	\end{proposition}
	
	\begin{proof}
		\emph{Comparison.}
		We write the epigraph as $t>h(X)$, with Lipschitz constant $L$.
		For $|Y-X|\leq R$ we have $h(Y)\leq h(X)+LR$.
		Hence the closed ball of radius $R$ centered at $(X,h(X)+(L+2)R)$
		lies in the epigraph. By Lemma~\ref{lem:2-3}, a solution exists.
		Every solution tends uniformly to one as its distance from the boundary
		tends to infinity.
		
		For fixed $b$, each solution has positive infimum on the closed epigraph.
		Otherwise, we could translate a sequence of points where the solution
		tends to zero so that each point moves to the origin.
		Their boundary distances remain bounded. The translated height functions
		are uniformly Lipschitz and bounded at zero. In fact, for a point
		$(X,t)$ with nearest boundary point $(Y,h(Y))$,
		\[
		0\leq t-h(X)\leq |t-h(Y)|+L|Y-X|
		\leq \sqrt{1+L^2}\,\delta(X,t).
		\]
		A subsequence of these graphs converges locally uniformly to the
		graph of a finite height function. Its epigraph is connected.
		Along a further subsequence the uniform boundary charts converge locally
		in $C^2$. Interior and Robin boundary estimates yield local
		$C^1$ convergence up to the boundary in these charts. The limit
		satisfies the same equation and boundary condition.
		For large $R$, the ball with center $(0,(L+2)R)$ and radius
		$R$ lies in every translated domain, since the translated heights
		at zero are nonpositive. We choose $R$ so that
		$\lambda_1(B_1)/R^2<\min_{[0,1/2]}q$. By the interior estimate in
		Lemma~\ref{lem:2-3}, each solution exceeds $1/2$ at this center. The limit is therefore positive somewhere and
		vanishes at the origin.
		An interior zero contradicts the strong minimum principle.
		A boundary zero contradicts Hopf's lemma and the Robin condition.
		
		Assume $q$ is nonincreasing. Let $u,v$ be solutions with
		$k=\sup u/v>1$. For $kv\leq1$ we have
		\[
		-\Delta(kv)-f(kv)=kv\big(q(v)-q(kv)\big)\geq0.
		\]
		The sign also holds for $kv>1$, since $f(kv)<0$.
		We translate along a sequence with $u/v\to k$.
		The depths stay bounded by convergence to one.
		Let $U,V$ denote the limits of the translated $u,v$.
		By construction, $w=kV-U\geq0$, $w(0)=0$ and
		\[
		-\Delta w\geq f(kV)-f(U)
		=w\int_0^1 f'(U+\tau w)\,d\tau,\qquad
		\partial_\nu w+bw=0 .
		\]
		The coefficient is bounded because $0\leq U\leq kV\leq k$.
		By the strong maximum principle and Hopf's lemma, we have $kV=U$ everywhere. Both limiting solutions tend to one at large
		depth by the same ball argument. This forces $k=1$, a contradiction.
		Hence $u\leq v$. Interchanging $u$ and $v$ proves equality.
		
		\emph{Two ranges of values.}
		If $q$ increases between two points, we can take $q_0=q$ in
		\eqref{eqn:4-1}. We choose $a>0$ with $q(a)<q(s)$ for some $s>a$
		and maximize on $[a,1]$. Since $q(1)=0$, the maximum is interior.
		
		For $q_0,a,B$ as in \eqref{eqn:4-1}, let us define
		\[
		J_\lambda(s)=\tfrac12\lambda s^2-F(s),\qquad
		J^0_Q(s)=\int_0^s t(Q-q_0(t))\,dt .
		\]
		The second function is nondecreasing on $[a,1]$ and has positive
		derivative at $a$. We choose $c_0<a$ close to $a$ with
		$J^0_Q(a)-J^0_Q(c_0)=8\sigma>0$. Since
		\[
		\|J_\lambda-J^0_Q\|_\infty
		\leq \tfrac12\left(|Q-\lambda|+\|q-q_0\|_\infty\right),
		\]
		we can fix $0<\lambda<Q$ close to $Q$ and choose $\kappa>0$ small enough
		that the last bound is at most $2\sigma$.
		Every minimizer $c$ of $J_\lambda$ on $[0,1]$ satisfies
		\begin{equation}\label{eqn:4-2}
			c<a,\qquad J_\lambda(s)\geq J_\lambda(c)+4\sigma
			\quad(a\leq s\leq1).
		\end{equation}
		We choose $\delta>0$ with
		$8\delta<\min\{Q-\lambda,\min_{[0,B]}q_0\}$.
		We decrease $\kappa$, if necessary, so that $\kappa\leq\delta/8$.
		Let us write $\omega_0$ for the modulus of continuity of $q_0$.
		For all these perturbations we have $\|q\|_\infty\leq\|q_0\|_\infty+\kappa$ and
		\[
		q\geq 7\delta\quad\text{on }[0,B],\qquad
		|q(s)-q(t)|\leq 2\kappa+\omega_0(|s-t|).
		\]
		
		\emph{The domain.}
		In the plane we use coordinates $(x,t)$. Let $b>0$ be small and
		$w=b/\lambda$. To see this choice, consider the constant function
		$s$ on a straight strip of width $2w$. Its Robin energy per unit
		area, counting the two lateral sides, is
		\[
		\frac{2(b/2)s^2-2wF(s)}{2w}
		=\frac{b}{2w}s^2-F(s)=J_\lambda(s).
		\]
		Related boundary terms occur in diffusion equations on thin
		layers \cite{Bobrowski,BobrowskiLipniacki}. We now choose a smooth
		nondecreasing function $\rho$
		equal to zero on $(-\infty,0]$ and one on $[1,\infty)$, with
		$0<\rho<1$ in between. For a large finite $K$, we define
		\[
		h(x)=\int_0^{|x|}K\rho(2K(s-w))\,ds,\qquad
		\Omega=\{(x,t):t>h(x)\}.
		\]
		The graph is convex and flat on $[-w,w]$.
		Its slope has magnitude $K$ by $|x|=w+1/(2K)$, at height at most
		$1/2$. All derivatives of positive order are bounded for fixed
		parameters. The horizontal section at $t>0$ is $(-r(t),r(t))$, with
		\[
		w\leq r(t)\leq w+\frac{t+1}{K},\qquad
		0\leq\lambda-\frac b{r(t)}\leq\frac{\lambda(t+1)}{Kw}.
		\]
		For any fixed $T>1$, we can choose $K$ so large that $r\leq2w$
		and $|b/r-\lambda|\leq\sigma$ up to height $T+1$.
		
		\emph{The first solution.}
		We consider the initial value problem
		\[
		-W''=W(q(W)-\delta),\qquad W(0)=B,\qquad W'(0)=0.
		\]
		The equation has a unique even local solution since $Wq(W)=f(W)$.
		While $0<W\leq B$, we have $W''\leq -6\delta W<0$. On the right
		the solution decreases and lies below each of its tangent lines.
		It reaches zero in finite distance since $W''$ stays bounded
		and $W'(x)<0$ for $x>0$ before this zero. We extend the arch
		by zero beyond its two endpoints. On the positive right half of the arch, we define $g=-W'/W$.
		Since the right side of the equation for $W$ is uniformly bounded
		there, integration yields
		\[
		|W'(x)|\leq Cx,\qquad |W(x)-B|\leq Cx^2/2.
		\]
		For small $b$ the interval $[0,2w]$ is therefore in the positive
		arch and $q(W(x))\geq Q-\kappa-\omega_0(2Cw^2)\geq Q-2\delta$
		on that interval. It follows that
		\[
		g'=q(W)-\delta+g^2>0,\qquad
		\frac{g(w)}{b}=
		\frac1{\lambda w}\int_0^w (q(W)-\delta+g^2)\,dx
		\geq\frac{Q-3\delta}{\lambda}>1.
		\]
		
		Let us define $A(t)=1-4be^{-t}$ and $p(x,t)=A(t)W(x)$. Where $p>0$,
		\[
		-\frac{\Delta p}{p}
		=q(W)-\delta+\frac{4be^{-t}}{A(t)}
		\leq q(A(t)W).
		\]
		Indeed $4b/(1-4b)\leq\delta/2$ and
		$|q(AW)-q(W)|\leq2\kappa+\omega_0(4b)\leq\delta/2$
		for small $b$.
		The jumps of $W'$ at the two zeros are positive, so the singular
		part of $-\Delta p$ is nonpositive.
		
		On the right part of the boundary with $p>0$ we have
		\[
		\nu=\frac{(h',-1)}{\sqrt{1+(h')^2}},\qquad
		-\frac{\partial_\nu p}{p}
		=\frac{h'g+A'(h)/A(h)}{\sqrt{1+(h')^2}}.
		\]
		On the flat part $A'(0)/A(0)\geq b$. On the curved part we have
		$h\leq1/2$ and $x\geq w$. It follows that $A'(h)/A(h)\geq4be^{-1/2}>b$
		and $g(x)\geq g(w)>b$. The required boundary inequality follows from
		$1+h'\geq\sqrt{1+(h')^2}$. On the straight part, for large $K$ we have
		\[
		\frac{Kg(x)}{\sqrt{1+K^2}}\geq\frac{Kg(w)}{\sqrt{1+K^2}}\geq b.
		\]
		The same estimate holds on the left by reflection, so $p$ is a
		weak subsolution.
		
		For small $b$,
		\[
		\inf_{|x|\leq2w,\ t\geq0}p(x,t)\geq(1-4b)(B-2Cw^2)>a.
		\]
		The arch $W$ has bounded derivative up to each zero, so its zero
		extension is Lipschitz. Hence $p=AW$ is continuous and locally
		$H^1$ on $\overline\Omega$. Since $0\leq p\leq B<1$ and the
		constant one satisfies $-\Delta 1=f(1)=0$ and
		$\partial_\nu 1+b=b>0$, Lemma~\ref{lem:2-2} yields a solution
		$U\geq p$.
		
		\emph{The second solution.}
		Let $D_S=\Omega\cap\{t<S\}$. For $S>T+2$ we minimize the energy
		\[
		\mathcal E_S(v)=
		\int_{D_S}\left(\tfrac12|\nabla v|^2-F(v)\right)
		+\frac b2\int_{\partial\Omega\cap\{t<S\}}v^2\,dS_x
		\]
		in $H^1(D_S)$ with trace one on $t=S$.
		We extend $F$ constantly off $[0,1]$. By Poincar\'e's inequality
		for $v-1$, the energy is coercive on this bounded Lipschitz domain.
		A minimizing sequence has a subsequence $v_j$ converging weakly
		in $H^1(D_S)$ and strongly in $L^2(D_S)$ to some $v_*$. The
		continuous trace operator preserves weak convergence, so the top
		trace of $v_*$ is one. The squared norms of the gradient and the
		trace on the remaining boundary are weakly lower semicontinuous.
		The extended $F$ is Lipschitz, and
		\[
		\left|\int_{D_S}\big(F(v_j)-F(v_*)\big)\right|
		\leq\max_{[0,1]}|f|\, |D_S|^{1/2}\|v_j-v_*\|_2\longrightarrow0 .
		\]
		Hence $v_*$ minimizes the energy. Clipping $v_*$ to $[0,1]$
		cannot increase its energy. The clipped minimizer $v_S$
		still solves the Euler equation with the Robin condition, since the
		extended primitive is $C^1$. For every variation $\psi$ with
		zero trace at $t=S$, we obtain
		\[
		\int_{D_S}\nabla v_S\cdot\nabla\psi
		+b\int_{\partial\Omega\cap\{t<S\}}v_S\psi
		=\int_{D_S} f(v_S)\psi .
		\]
		The top data exclude the zero solution. By the strong minimum principle,
		$v_S>0$ in $D_S$. Each fixed interior or boundary patch of
		$\overline\Omega$ lies below the top when $S$ is large. As in the
		proof of Lemma~\ref{lem:2-2}, the bounds $0\leq v_S\leq1$ and
		$|f(v_S)|\leq\max_{[0,1]}|f|$ yield local $H^1$ bounds by testing
		with $\eta^2v_S$ for a cutoff $\eta$ on the patch. Interior and
		Robin estimates \cite{ADN} yield bounded $W^{2,r}$ norms on
		smaller patches for $r>2$. Along a diagonal subsequence as
		$S\to\infty$, $v_S$ converges in $C^1$ on compact subsets of
		$\overline\Omega$ to $v$. The Robin condition passes to the
		limit pointwise. Since $f(v_S)\to f(v)$ locally uniformly,
		the weak equation passes to the limit as well. Interior Schauder
		regularity yields $-\Delta v=f(v)$ classically.
		
		Fix a closed ball
		$\overline{B_R(z)}\subset\Omega$ with
		$\lambda_1(B_1)/R^2<\min_{[0,1/2]}q$. For $S>z_t+R$ this ball
		lies in $D_S$, where $z_t$ is the height of $z$.
		The interior estimate of Lemma~\ref{lem:2-3} applies to $v_S$
		regardless of the data at the top, so $v_S(z)>1/2$. Since
		$v(z)\geq1/2$, the strong minimum principle implies $v>0$.
		
		For a slice $z\in H^1(I)$, $0\leq z\leq1$, $I=(-r,r)$, we have
		\[
		\left|z(\pm r)^2-\frac1{2r}\int_I z^2\right|
		\leq 2\int_I|zz'|\leq2\sqrt{2r}\,\|z'\|_2.
		\]
		The possible loss in the two endpoint terms is at most
		$2b\sqrt{2r}\|z'\|_2$. We complete the square using
		\[
		\tfrac12 y^2-2b\sqrt{2r}\,y=\tfrac12(y-2b\sqrt{2r})^2-4b^2r .
		\]
		It follows that
		\[
		\frac12\int_I|z'|^2+\frac b2\big(z(-r)^2+z(r)^2\big)
		\geq \frac b{2r}\int_I z^2-4b^2r.
		\]
		We apply this estimate with $z=v_S(\cdot,t)$ for almost every $t$.
		The endpoint values are the side traces. This follows by smooth
		approximation on every truncated range $0<t_0<t<T$, since
		$(s,t)\mapsto (r(t)s,t)$ is bi-Lipschitz there for $-1<s<1$.
		On either side the arclength is
		$\sqrt{1+r'(t)^2}\,dt\geq dt$. We drop the nonnegative
		$t$ derivative term from the energy. Since $|b/r-\lambda|\leq\sigma$
		and $4b^2\leq\sigma$ for our choices of $K$ and $b$, the energy
		per unit height for $0<t<T$ is bounded below by
		\[
		\int_I J_\lambda(z)\,dx-r|b/r-\lambda|-4b^2r
		\ \geq\ \int_I J_\lambda(z)\,dx-2r\sigma.
		\]
		The bottom term is nonnegative.
		
		We compare $v_S$ with $c+\chi(t)(v_S-c)$, where
		$\chi(t)=\sin((\pi/2)\min\{1,(t-T)_+\})$.
		Each side below $T$ has length at most $T+r(T)-w$.
		The bottom has length $2w$. Hence the energy of the replacement
		below $T$ is at most
		\[
		\begin{aligned}
			-|D_T|F(c)+bc^2(T+r(T))
			&=\int_0^T2r(t)J_\lambda(c)\,dt\\
			&\quad+c^2\int_0^T(b-\lambda r(t))\,dt+bc^2r(T)\\
			&\leq |D_T|J_\lambda(c)+2bw.
		\end{aligned}
		\]
		Here $r(t)\geq w=b/\lambda$ and $r(T)\leq2w$. In the strip $T<t<T+1$, the Cauchy--Schwarz inequality yields
		\[
		\begin{aligned}
			|\nabla(c+\chi(v_S-c))|^2
			&\leq |\nabla v_S|^2+
			\frac{|\chi'|^2}{1-\chi^2}|v_S-c|^2\\
			&\leq |\nabla v_S|^2+\pi^2/4.
		\end{aligned}
		\]
		The area of this strip is at most $4w$ and its two sides have total
		length at most $2+2w$. For $w\leq1$ the increase in energy is at most
		\[
		4w(\pi^2/8+2\|F\|_\infty)+\tfrac b2(2+2w)\leq C_f(w+b).
		\]
		The constant depends only on a bound for $F$ on $[0,1]$.
		By minimality, we have
		\[
		\int_{D_T}\big(J_\lambda(v_S)-J_\lambda(c)\big)
		\leq \sigma |D_T|+2bw+C_f(w+b).
		\]
		By dominated convergence the same inequality holds for $v$.
		If $v=U$, then by \eqref{eqn:4-2} the left side is at least
		$4\sigma|D_T|$. Since $|D_T|\geq 2wT$ and $b=\lambda w$, it would
		follow that
		\[
		6\sigma T\leq2b+C_f(1+\lambda).
		\]
		All upper bounds on $b$ have been uniform in the stated class.
		The bound on $F$ is uniform since $F(s)=\int_0^s tq(t)\,dt$.
		With $b$ sufficiently small, we choose $T$ large enough to
		contradict this inequality. For these values of the parameters we
		can choose $K$ so large that
		\[
		\frac{T+2}{Kw}\leq\min\{1,\sigma/\lambda\},\qquad
		\frac{K}{\sqrt{1+K^2}}\frac{Q-3\delta}{\lambda}\geq1.
		\]
		In particular, the inequalities used to construct both solutions
		hold for the same $K$. The two solutions are distinct.
		For $d>2$ we take the product with $\mathbb R^{d-2}$ and keep both
		solutions independent of the extra coordinates.
	\end{proof}
	
	\subsection{A reference solution outside a thin ellipsoid}
	
	Dancer and Daners \cite{DancerDaners} studied changes of domain
	for elliptic equations with Robin data. In three dimensions,
	Piazza and Grebenkov \cite{PiazzaGrebenkov} studied partial
	absorption on a spheroid for the exterior Laplace equation.
	Grebenkov \cite{Grebenkov} analyzed the Dirichlet-to-Neumann
	operator as the spheroid approaches a disk. Here the operator
	near the obstacle is $-\Delta+1$. We need estimates that are
	uniform near the equator as the ellipsoid flattens.
	
	We take $b=1$ and use a reaction with a narrow positive peak.
	Let $H\geq0$ be a nonzero smooth function supported in a compact
	subset of $(1,2)$. We choose a bounded smooth reaction $f_0$ with
	the signs in the basic assumptions and $f_0(s)=1-s$ on $[1/2,1]$.
	For instance, a smooth convex combination can join $s$ near zero
	to $1-s$ by $1/2$. We can join $1-s$ above $3/2$ to $-1$
	by $2$ in the same way.
	For $0<\epsilon<e^{-1}$, the obstacle and its exterior are defined by
	\[
	K_\epsilon=\left\{(x',x_d):
	\frac{|x'|^2}{(2-\epsilon)^2}+\frac{x_d^2}{\epsilon^2}\leq1\right\},
	\qquad \Omega_\epsilon=\mathbb R^d\setminus K_\epsilon.
	\]
	We define the modified reaction using
	\[
	\ell=\log(1/\epsilon),\qquad \mu=\epsilon^2/\ell,\qquad
	f_a(s)=f_0(s)+\frac{\delta}{\mu}H\left(\frac{s-a}{\mu}\right).
	\]
	For a fixed small $\delta>0$, we choose the shift $a$ so that
	one solution has value $a$ at the equator.
	We keep $a$ fixed when we test the linearized equation.
	
	\emph{Coordinates.}
	With $\rho=1-\epsilon$, we define
	\[
	\begin{aligned}
		R(t)&=e^t+\rho e^{-t},& S(t)&=e^t-\rho e^{-t},\\
		X(t,\omega)&=(R\omega',S\omega_d),&
		(t,\omega)&\in[0,\infty)\times\mathbb S^{d-1}.
	\end{aligned}
	\]
	The ellipsoids expand strictly and cover the closed exterior.
	We write $\omega=(\cos\theta\,\zeta,\sin\theta)$ with
	$\zeta\in\mathbb S^{d-2}$, $|\theta|\leq\pi/2$.
	We use functions invariant under $O(d-1)$ in the first variables
	and even in the last. Each such function depends only on $t,\theta$
	and is even in $\theta$. For $d=2$ it is invariant under both reflections.
	Since $R'=S$, $S'=R$ and $R^2-S^2=4\rho$,
	\[
	\begin{aligned}
		X_t&=(S\cos\theta\,\zeta,R\sin\theta),\\
		X_\theta&=(-R\sin\theta\,\zeta,S\cos\theta),\\
		X_t\cdot X_\theta&=0,\qquad
		|X_t|^2=|X_\theta|^2=S^2+4\rho\sin^2\theta=:J^2.
	\end{aligned}
	\]
	In the $\zeta$ directions lengths are multiplied by $R\cos\theta$
	relative to the unit $(d-2)$-sphere. Away from the poles we obtain
	\[
	dx^2=J^2(dt^2+d\theta^2)+(R\cos\theta)^2\,d\zeta^2,\qquad
	d\omega=\cos^{d-2}\theta\,d\theta\,d\zeta .
	\]
	For $d=2$ the factor $d\zeta$ is counting measure on $\{-1,1\}$
	and the last metric term is absent. We define $M=R^{d-2}$ and
	$j=J(0,\theta)$. Volume and surface measure become
	\[
	dx=MJ^2\,dt\,d\omega,\qquad dS_x=M(0)j\,d\omega.
	\]
	In the product metric of the cylinder the energy of an invariant
	function $u(X(t,\omega))=U(t,\omega)$ satisfies
	\[
	\int_{\Omega_\epsilon}|\nabla u|^2\,dx
	=\int_0^\infty\int_{\mathbb S^{d-1}}M|\nabla U|^2\,d\omega\,dt.
	\]
	Here and below $\nabla U=(U_t,\nabla_\omega U)$ uses the product
	metric. In physical coordinates the two nonzero components of the
	gradient in an orthonormal frame are $U_t/J,U_\theta/J$.
	On the boundary $\nu=-X_t/J$, so $\partial_\nu u=-U_t/j$.
	The weak equation for a compactly supported invariant test $\phi$ reads
	\[
	\int M(\nabla U\cdot\nabla\phi-J^2 f(U)\phi)\,dt\,d\omega
	+ M(0)\int jU(0,\omega)\phi(0,\omega)\,d\omega=0 .
	\]
	Testing only with invariant functions suffices. Averaging a general
	test under rotations and reflections leaves every integral unchanged.
	Integration by parts yields
	\begin{equation}\label{eqn:4-3}
		\begin{aligned}
			\mathcal D&=\partial_{tt}+(M'/M)\partial_t+\Delta_{\mathbb S^{d-1}},\\
			-\mathcal D U&=J^2 f(U),\qquad U_t(0,\omega)=j U(0,\omega).
		\end{aligned}
	\end{equation}
	The angular operator on these functions is
	$\partial_{\theta\theta}-(d-2)\tan\theta\,\partial_\theta$.
	We use this expression only near the equator $\theta=0$.
	Elsewhere we use the smooth metric of the sphere.
	We write $(0,0)$ for any point with $t=\theta=0$.
	
	\emph{Boundary estimates.}
	Let $E'\Subset E$ be fixed patches in the closed cylinder.
	Let $E_0=E\cap\{t=0\}$. For $1<p<\infty$ we use the local
	Neumann estimate
	\[
	\|v\|_{W^{2,p}(E')}
	\leq C\big(\|\mathcal D v\|_{L^p(E)}
	+\|v\|_{W^{1,p}(E)}
	+\|v_t\|_{W^{1-1/p,p}(E_0)}\big).
	\]
	This follows from the boundary estimates of Agmon, Douglis and
	Nirenberg \cite{ADN} in product coordinates. It also holds for the
	flat Laplacian on half-disks. On fixed slabs $M'/M=(d-2)S/R$
	is uniformly bounded. The principal operator and boundary derivative
	are fixed, so the constant is independent of $\epsilon$.
	
	\begin{lemma}\label{lem:4-1}
		In these coordinates we define $U^0=1-v^0$, where $v^0$ is the
		finite energy solution of the exterior problem
		$(-\Delta+1)v^0=0$, $\partial_\nu v^0+v^0=1$. Let $a^0=U^0(0,0)$.
		We have $U^0\geq1/2$, and $a^0$ stays bounded away from one. The following estimates hold
		uniformly as $\epsilon\downarrow0$.
		
		\emph{(i)} For each $T>0$ the norms
		$\|U^0\|_{C^{1,\gamma_0}([0,T]\times\mathbb S^{d-1})}$ are bounded
		for some $\gamma_0>0$. For every fixed $\eta>0$ the trace on $|\theta|\geq\eta$ lies below $a^0$
		by a fixed positive amount. On compact subsets of $0<t<\infty$, $U^0_t$ has a positive
		lower bound. At large $t$, $U^0\to1$ uniformly in $\epsilon$.
		
		\emph{(ii)} Near $t=\theta=0$, with $c=4/\pi$ and $L_*=\log(1/(\epsilon+t+|\theta|))$, we have
		\[
		U^0_{tt}=c a^0 L_*+O(1),\qquad
		U^0_{\theta\theta}=-c a^0 L_*+O(1),\qquad
		|U^0_{t\theta}|\leq C.
		\]
	\end{lemma}
	
	\begin{proof}
		By the trace theorem and the Lax--Milgram theorem there is a unique
		$v^0\in H^1(\Omega_\epsilon)$ such that, for every
		$\phi\in H^1(\Omega_\epsilon)$,
		\[
		\int_{\Omega_\epsilon}(\nabla v^0\cdot\nabla\phi+v^0\phi)
		+\int_{\partial K_\epsilon}v^0\phi=\int_{\partial K_\epsilon}\phi .
		\]
		The form controls the squared $H^1$ norm. Uniqueness implies
		invariance. Testing with $\min(v^0,0)$ proves $v^0\geq0$.
		The strong minimum principle and the boundary condition imply
		$v^0>0$ up to the boundary. For
		$s=\operatorname{dist}(x,K_\epsilon)$ the function $e^{-s}/2$ is an upper barrier. In
		the normal coordinates at the nearest point, let
		$\kappa_i\geq0$ denote the principal curvatures of the obstacle.
		The tangential length factors at distance $s$ are $1+s\kappa_i$.
		For $p=e^{-s}/2$, we obtain
		\[
		\Delta s=\sum_{i=1}^{d-1}\frac{\kappa_i}{1+s\kappa_i},\qquad
		(-\Delta+1)p=p\Delta s\geq0,\qquad
		\partial_\nu p+p=2p=1\quad(s=0).
		\]
		By testing with the positive part of the difference, we obtain
		$v^0\leq e^{-s}/2$. It follows that $U^0$ solves the equation for
		$f_0$, has the stated lower bound and tends uniformly to one at infinity. On
		fixed closed slabs the coefficients of $\mathcal D$ and $J^2$ are uniformly smooth,
		and $j$ is uniformly Lipschitz.
		
		On each such slab we have uniform $C^{1,\gamma_0}$ bounds for some
		$\gamma_0>0$. To prove this, we obtain a local $H^1$ bound by
		testing \eqref{eqn:4-3} with $\xi^2 U^0$, where $\xi$ is a smooth
		cutoff supported in a slightly larger slab. The boundary term is
		nonnegative. Since $0\leq U^0\leq1$, we have
		\[
		\tfrac12\int M\xi^2|\nabla U^0|^2
		\leq \int M\big(J^2\xi^2+2|\nabla\xi|^2\big)\leq C_\xi .
		\]
		The local Neumann
		$W^{2,p}$ estimate requires a boundary bound in $W^{1-1/p,p}$.
		The trace theorem bounds this norm by a constant times the
		$W^{1,p}$ norm of the solution, since $j$ is uniformly Lipschitz.
		Starting with $p=2$, we can use Sobolev embedding on smaller patches
		until $p>d$. To check that the constants are uniform, we note that
		\[
		j=\sqrt{\epsilon^2+4\rho\sin^2\theta},\qquad
		|j'|=\frac{4\rho|\sin\theta\cos\theta|}{j}\leq 2.
		\]
		Consequently
		$\|jU^0\|_{W^{1-1/p,p}}\leq C_p\|U^0\|_{W^{1,p}}$
		on the indicated boundary and interior patches. Each bound in
		$W^{2,p}$ implies a $W^{1,p_1}$ bound with
		$1/p_1=1/p-1/(2d)$ while $p\leq d$. The claim follows from Morrey's inequality. Any limit $v$ of $1-U^0$ is nonnegative. It
		satisfies
		\[
		(-\mathcal D+J^2)v=0,\qquad v_t(0,\omega)=2|\omega_d|(v-1)
		\]
		with the limiting coefficients. Indeed $j(\theta)\to 2|\sin\theta|$ uniformly. The boundary condition
		off the equator rules out $v\equiv0$. At a zero on the equator the same condition would imply
		$v_t=0$, contrary to Hopf's lemma. By compactness, $a^0$
		stays uniformly below one.
		
		\emph{The limiting disk.} For any subsequential limit on compact slabs we write
		$v=1-U^0_{\rm lim}$ in physical coordinates at $\epsilon=0$. Its two traces on
		$D=\{x_d=0,\ |x'|<2\}$ agree by symmetry. In the measure formula we view $D$ as a disk
		in the supporting plane. The limit satisfies
		\[
		(-\Delta+1)v=2(1-v){\bf1}_{D}\,\delta_{x_d=0}.
		\]
		To verify this identity, we average a smooth test function of compact
		support over the symmetries and use its pullback in the limiting
		equation on the cylinder. At $t=0$ each hemisphere maps to
		$D$. Its measure becomes
		\[
		M(0)j\,d\omega
		=2^{d-1}|\sin\theta|\cos^{d-2}\theta\,d\theta\,d\zeta
		=s^{d-2}|ds|\,d\zeta,\quad s=2\cos\theta.
		\]
		Each copy contributes the same integral. The identity on the cylinder
		therefore reads
		\[
		\int_{\mathbb R^d\setminus\overline D}
		(\nabla v\cdot\nabla\phi+v\phi)\,dx
		=2\int_D (1-v)\phi\,dx' .
		\]
		To include the rim in this weak equation, let
		$B_R^+=B_R\cap\{x_d>0\}$. On $B_R^+$ the function $v$ is bounded
		and its gradient is square integrable by the metric formula.
		Hence $v\in H^1(B_R^+)$. By symmetry, its even reflection is $v$
		almost everywhere on $B_R$. The Sobolev reflection formula yields
		\[
		v\in H^1(B_R),\qquad
		\int_{B_R}|\nabla v|^2=2\int_{B_R^+}|\nabla v|^2 .
		\]
		The trace theorem on the plane $x_d=0$ yields
		\[
		\left|\int_D(1-v)\phi\,dx'\right|
		\leq \|1-v\|_{L^2(D)}\|\phi(\cdot,0)\|_{L^2(D)}
		\leq C\|\phi\|_{H^1(\mathbb R^d)} .
		\]
		Since $v$ is locally $H^1$, the volume integral is continuous
		on $H^1_0(B_R)$ for each $R$. By density the weak identity
		therefore holds for all compactly supported $H^1$ tests.
		By exponential decay, $v\in L^2(\mathbb R^d)$. We test with
		$\eta_R^2v$, where $\eta_R$ is one on $B_R$, zero outside
		$B_{2R}$ and $|\nabla\eta_R|\leq C/R$. We find
		\[
		\tfrac12\int\eta_R^2|\nabla v|^2
		\leq 2\int_D v(1-v)+2\int v^2|\nabla\eta_R|^2\leq C .
		\]
		The bound is independent of the radius, so $v\in H^1(\mathbb R^d)$.
		
		We use the positive fundamental solution
		\[
		\Gamma(x)=\int_0^\infty e^{-s}(4\pi s)^{-d/2}e^{-|x|^2/(4s)}\,ds
		\]
		to convolve the source. The convolution is locally integrable
		and decays at infinity, since the source is a finite measure of
		compact support. The difference from $v$ solves $(-\Delta+1)w=0$
		in distributions on $\mathbb R^d$. It is smooth by elliptic
		regularity and vanishes by the maximum principle on expanding
		balls. For $x_d>0$ we can differentiate the integral since $x$
		has positive distance from the source. We obtain
		\[
		\partial_{x_d}v(x)=
		2\int_{|y'|<2}(1-v(y',0))\,\partial_{x_d}\Gamma(x'-y',x_d)\,dy'<0 ,
		\]
		because the derivative of the heat kernel contains the factor
		$-x_d/(2s)$.
		
		We reflect in $x_1=l$ for $l>0$ and use a superscript $l$ for
		the reflected functions and domains.
		For $x_1>l$,
		\[
		|(x')^l|^2=|x'|^2-4l(x_1-l)<|x'|^2 .
		\]
		Hence $\mathbf1_{D^l}\geq\mathbf1_D$ on the supporting plane in that
		half-space. The difference is one on a set of positive measure
		near the farthest point of $D^l$ in the $x_1$ direction.
		The difference $w=v^l-v$ therefore satisfies
		\[
		(-\Delta+1)w+2{\bf1}_{D^l}w\,\delta_{x_d=0}
		=2({\bf1}_{D^l}-{\bf1}_D)(1-v)\,\delta_{x_d=0}\geq0.
		\]
		Since $v\in H^1(\mathbb R^d)$, the trace bound and density of
		$C_c^\infty(\mathbb R^d)$ now extend both disk identities to all
		$H^1(\mathbb R^d)$ tests. On $x_1=l$ the traces of $v^l$ and $v$
		coincide. Hence $w_-=\max\{-w,0\}$ has zero trace there and
		$\mathbf1_{\{x_1>l\}}w_-\in H^1(\mathbb R^d)$ by zero extension.
		Testing the difference with $-\mathbf1_{\{x_1>l\}}w_-$ yields
		\[
		\int_{x_1>l}(|\nabla w_-|^2+w_-^2)
		+2\int_{D^l\cap\{x_1>l\}}w_-^2\leq0.
		\]
		It follows that $w\geq0$. Since the source is nonzero, evenness and
		the strong maximum principle imply strict positivity for $x_d>0$.
		On the common interior of the disks the inequality is strict even at
		$x_d=0$, by Hopf's lemma and the condition $w_{x_d}=w$ from above. Boundary derivatives here
		exist by local Robin regularity away from the rims. Hence the trace of $v$ decreases
		strictly in $|x'|$ inside the disk, with continuity up to the rim by the cylinder
		convergence. At a point $(l,0,\ldots,0,x_d)$ with $x_d>0$, Hopf's lemma on
		the reflecting plane yields $0<w_{x_1}=-2v_{|x'|}$.
		This also holds for $x_d=0,\ l>2$, since the equation is smooth
		near such a point. For
		$t>0$, in the upper half we therefore have
		\[
		\partial_t v(X(t,\omega))
		=S\cos\theta\,v_{|x'|}+R\sin\theta\,v_{x_d}<0.
		\]
		At $\theta=0$ the first term is strictly negative.
		At the pole the second one is strictly negative.
		Reflection treats the lower half. Since the limit of $U^0$
		is $1-v$, compactness proves (i).
		
		\emph{Second derivatives.} Near the equator
		we use the flat Laplacian in $(t,\theta)$. By \eqref{eqn:4-3},
		\[
		G:=-(\partial_{tt}+\partial_{\theta\theta})U^0
		=J^2(1-U^0)+(M'/M)U^0_t-(d-2)\tan\theta\,U^0_\theta .
		\]
		The uniform $C^{1,\gamma_0}$ bound for $U^0$ bounds $G$ in
		$C^{0,\gamma_0}$ on a fixed closed half-disk centered at zero.
		On the full disk $B$ we solve
		\[
		-\Delta V=G(|t|,\theta)\quad\text{in }B,\qquad V=0\quad\text{on }\partial B .
		\]
		The even extension preserves the H\"older bound since
		$\big||t|-|t'|\big|\leq|t-t'|$. By the Dirichlet Schauder theorem
		\cite{GT}, the solution is unique and satisfies
		\[
		\|V\|_{C^{2,\gamma_0}(\overline B)}
		\leq C_B\|G\|_{C^{0,\gamma_0}(\overline B\cap\{t\geq0\})}\leq C .
		\]
		Reflection in $t=0$ preserves the data, so uniqueness implies
		$V(t,\theta)=V(-t,\theta)$ and $V_t(0,\theta)=0$.
		The remainder $U^0-V$ is harmonic with $t$ derivative $g=ju^0$ at $t=0$, where
		$u^0=U^0(0,\cdot)$. We extend the trace by reflection around the poles to the $2\pi$
		circle. With $\Lambda$ the multiplier $|k|$ and $P_t=e^{-t\Lambda}$, we obtain
		\[
		U^0_{tt}=-P_t\Lambda g+O(1),\qquad U^0_{t\theta}=P_t g'+O(1).
		\]
		In fact the difference between the harmonic $t$ derivative and $P_tg$
		is bounded, harmonic and zero on the flat part of the boundary.
		Odd reflection bounds its first derivatives. The mixed derivative
		is bounded since $\|P_tg'\|_\infty\leq\|g'\|_\infty\leq C$.
		For the first formula we use the periodic Poisson kernel
		\[
		P_tg(\theta)=\frac{1}{2\pi}\int_{-\pi}^{\pi}
		\frac{\sinh t}{\cosh t-\cos s}g(\theta+s)\,ds .
		\]
		We subtract $g(\theta)$ from $P_tg(\theta)$, using that $P_t$
		preserves constants, and divide by $t$.
		Pairing $s$ with $-s$ makes the numerator in the difference
		$O(|s|^{1+\gamma_0})$ for $C^{1,\gamma_0}$ data.
		Since $\cosh t-\cos s\geq c s^2$, dominated convergence yields
		the principal value formula for $-\Lambda$ below.
		
		We have $\Lambda(ju^0)=u^0\Lambda j+O(1)$ by the uniform $C^{1,\gamma_0}$ bound on
		$u^0$ and the Lipschitz bound on $j$. In fact, by the principal value formula,
		\[
		\begin{aligned}
			&-\Lambda(ju^0)+u^0\Lambda j+j\Lambda u^0\\
			&\qquad=\frac1{4\pi}\int_{-\pi}^{\pi}
			\frac{(j(\theta+s)-j(\theta))(u^0(\theta+s)-u^0(\theta))}
			{\sin^2(s/2)}\,ds.
		\end{aligned}
		\]
		The numerator is $O(s^2)$ and $\Lambda u^0$ is uniformly bounded
		by the preceding cancellation.
		
		The kernel formula also yields
		\[
		-\Lambda j(\theta)=\frac1{4\pi}\operatorname{pv}\int_{-\pi}^{\pi}
		\frac{j(\theta+s)-j(\theta)}{\sin^2(s/2)}\,ds
		=\frac4\pi\log(1/j(\theta))+O(1).
		\]
		To verify the last equality, we define
		$h=\epsilon+\operatorname{dist}(\theta,\pi\mathbb Z)$, which is
		comparable to $j$. On $|s|<h/2$ we use symmetry to cancel the
		linear term and estimate the remainder by $|j''|\leq C/h$.
		For $h/2\leq|s|\leq1$ the numerator is $2|\sin s|+O(h)$.
		Indeed $\big|j(u)-2|\sin u|\big|\leq\epsilon$ by
		$j(u)=|1-\rho e^{2iu}|$, and translating the sine by the
		distance of $\theta$ from $\pi\mathbb Z$ changes its absolute
		value by at most $h$.
		The integral of the $O(h)$ term is $O(1)$, and
		\[
		\frac{2}{4\pi}\int_{h/2}^1\frac{2\sin s}{\sin^2(s/2)}\,ds
		=\frac4\pi\log\frac{\sin(1/2)}{\sin(h/4)}
		=\frac4\pi\log(1/h)+O(1).
		\]
		The rest of the integral is bounded. By symmetry, the value at both tips is $a^0$. Since the trace is
		Lipschitz, replacing the factor $u^0$ in front of the logarithm by
		$a^0$ introduces only a bounded error. Since $j=|1-\rho
		e^{2i\theta}|$, we have
		\[
		P_t\log j=-\sum_{k\geq1}\frac{\rho^k e^{-2kt}}k\cos(2k\theta)
		=\log|1-\rho e^{-2t+2i\theta}|.
		\]
		The modulus on the right is comparable to $\epsilon+t+|\theta|$ near zero.
		The equation supplies the other second derivative in (ii).
	\end{proof}
	
	\subsection{The level surfaces of the added term}
	
	In the exterior construction we use $q\in[1,2]$ as a level
	parameter. Let us define
	\[
	\begin{gathered}
		r=\epsilon/\ell,\qquad \mu=\epsilon r,\qquad
		D=r+|\theta|,\qquad D_X=D+t,\\
		L(s)=1+\log^+\frac1{\epsilon+s},\qquad m(s)=s L(s).
	\end{gathered}
	\]
	Here $X$ in $D_X$ denotes a cylinder point $(t,\omega)$.
	In particular $m(r)\asymp\epsilon$. Constants in $\asymp$, upper and lower estimates
	below may depend on $d,H$ and fixed chart sizes. They are independent of $\epsilon$
	and of the small amplitude parameter $\delta$. The function $m$ is increasing and
	comparable at arguments differing by bounded factors. We use the product metric on
	cylinder slabs. Tangential gradients on the sphere can be viewed as vectors in $\mathbb
	R^d$ when taking differences.
	
	\begin{lemma}\label{lem:4-2}
		There are $T>1$, $\eta>0$ and $\epsilon_0>0$ such that the following
		assertions hold for every $0<\epsilon<\epsilon_0$. Let $U=U^0+W$ be invariant under the stated symmetries and $C^1$ on $0\leq t\leq T$ and
		suppose
		\[
		\|W\|_\infty\leq\eta,\qquad |\nabla W(X)|\leq\eta\,m(D_X).
		\]
		We define $a=U(0,0)$. For $1\leq q\leq2$ the equation $U(t,\omega)=a+\mu q$ on this slab
		has a unique root $t=T_q(\omega)$ for each $\omega$. The roots are strictly ordered in
		$q$ and
		\[
		\begin{gathered}
			C^{-1}D\leq T_q\leq C D,\qquad T_q<T-1,\\
			C^{-1}m(D)\leq U_t(T_q,\omega)\leq|\nabla U(T_q,\omega)|\leq C m(D).
		\end{gathered}
		\]
		In particular, the functions $T_q$ are uniformly Lipschitz. Also $U^0>a+2\mu$ throughout $t\geq T-1$.
	\end{lemma}
	
	\begin{proof}
		We apply Lemma~\ref{lem:4-1} in a fixed small collar
		$t+|\theta|\leq h_0$. Here $L_*$ is large and comparable to
		$L(t+|\theta|)$ for small $\epsilon$.
		At $t=0$ the first angular derivative vanishes at $\theta=0$.
		By evenness and integration in $t$ and $\theta$,
		\[
		\begin{aligned}
			a^0-U^0(0,\theta)
			&=-\int_0^{|\theta|}(|\theta|-s)\,U^0_{\theta\theta}(0,s)\,ds,\\
			U^0_t(t,\theta)&=j(\theta)U^0(0,\theta)+\int_0^t U^0_{tt}(s,\theta)\,ds,\\
			U^0_\theta(t,\theta)&=\int_0^\theta U^0_{\theta\theta}(t,s)\,ds .
		\end{aligned}
		\]
		Together with the derivative estimates, these identities yield
		\[
		\begin{aligned}
			a^0-U^0(0,\theta)&\asymp\theta^2 L(|\theta|),\\
			U^0_t(t,\theta)&\asymp\epsilon+|\theta|+t L(t+|\theta|),\\
			|\nabla U^0(t,\theta)|&\leq C m(D_X).
		\end{aligned}
		\]
		For instance, the integral in the first line is comparable to
		$\int_0^{|\theta|}(|\theta|-s)L(s)\,ds$. We bound $L(s)$
		from below by $L(|\theta|)$. For the upper bound we use
		\[
		h L(h)\leq\int_0^hL(s)\,ds
		\leq hL(h)+\int_0^h\log(h/s)\,ds=h(L(h)+1).
		\]
		Since $r^2 L(r)\asymp\mu$ and $D\asymp\max\{r,|\theta|\}$,
		\[
		\mu+\theta^2 L(|\theta|)\asymp Dm(D),\qquad
		|W(t,\theta)-W(0,0)|\leq\eta(t+|\theta|)m(D_X).
		\]
		For $1\leq q\leq2$ let
		$G_q=U(t,\theta)-a-\mu q$. For $0\leq t\leq c_1D$ with $c_1\leq1$,
		the preceding bounds imply
		\[
		G_q\leq -c Dm(D)+C(c_1+\eta)Dm(D).
		\]
		For $t=c_2D$ with $c_2>1$ we have
		\[
		\begin{aligned}
			G_q&\geq c t^2L(t+|\theta|)-CDm(D)-\eta(c_2+1)^2Dm(D)\\
			&\geq Dm(D)\left(\frac{c c_2^2}{1+\log(c_2+1)}
			-C-\eta(c_2+1)^2\right).
		\end{aligned}
		\]
		Here we used $L(D)\leq L((c_2+1)D)+\log(c_2+1)$ and $L\geq1$.
		We fix $c_1$ small and $c_2$ large, and take $\eta$ small enough
		to make the two signs strict. We restrict $|\theta|$ and $\epsilon$
		so that $(c_2+1)D\leq h_0$. For $t\geq c_1D$ in the collar,
		\[
		U_t\geq c tL(t+|\theta|)-\eta m(D_X)
		\geq \left(\frac{c c_1}{1+c_1}-\eta\right)m(D_X)>0
		\]
		after a further reduction of $\eta$. The unique root in this
		collar lies between $c_1D$ and $c_2D$, with the required bounds.
		
		We choose $T$ large and $\eta$ small enough that $U^0(t,\omega)>a^0+3\eta+2\mu$ for
		$t\geq T-1$, by the uniform tail and gap from one in Lemma~\ref{lem:4-1}. Fix an angular band $|\theta|<h_1<h_0/2$ where the collar
		argument applies. Outside this band Lemma~\ref{lem:4-1}(i) yields
		$a^0-U^0(0,\theta)\geq c_{h_1}>0$ and $|U^0_t|\leq C_T$ on the slab.
		Since $|a-a^0|\leq\eta$, we have
		\[
		G_q(t,\theta)\leq -c_{h_1}+C_Tt+2\eta<0
		\quad(0\leq t\leq t_0)
		\]
		for fixed $0<t_0<h_0/2$ and small $\eta$. On $[t_0,T]$
		the derivative $U^0_t$ has a uniform positive lower bound by
		Lemma~\ref{lem:4-1}(i), whereas $|W_t|\leq C_T\eta$. Reducing
		$\eta$ once more makes $U_t>0$ throughout this interval. Since
		$G_q(T-1,\theta)>0$, all remaining roots exist and are unique.
		Off the band $D$ is bounded below and $t_0<T_q<T-1$, so the
		same estimates apply with fixed constants. Implicit differentiation yields
		\[
		\nabla_\omega T_q=-\frac{\nabla_\omega U(T_q,\omega)}{U_t(T_q,\omega)},
		\qquad
		\partial_qT_q=\frac{\mu}{U_t(T_q,\omega)}>0.
		\]
		This proves the Lipschitz bound and the ordering.
	\end{proof}
	
	For equations with a measure on a hypersurface, M\"uller
	\cite{MuellerSurface} proved Lipschitz regularity for variable
	coefficients. For the Poisson equation, Erneta and Soria-Carro
	\cite{ErnetaSC} obtained a Lipschitz estimate for Dini continuous
	densities and unit normals. We need a H\"older bound for the
	gradient on each side of a level surface. Two levels can be
	arbitrarily close, so the constant must be independent of
	their separation.
	
	\begin{lemma}\label{lem:4-3}
		In a fixed Euclidean chart of dimension $n\geq2$, let $V$ be
		the Newtonian potential of $\zeta(x)\,dx$ on $(x,h(x))$,
		where $x\in\mathbb R^{n-1}$, $h\in C^{1,\sigma}$,
		$\zeta\in C^\sigma_c$ and $0<\sigma<1$. We assume that the
		support lies in a fixed compact subset of the base of the chart.
		The density is with respect to projected measure. On a
		smaller chart the potential and both one-sided $C^\sigma$
		norms of its gradient are bounded by $C\|\zeta\|_{C^\sigma}$.
		The constant uses only $n,\sigma$, the chart sizes, a bound on
		$\|h\|_{C^{1,\sigma}}$ and the fixed region containing the support.
		In particular the gradient on another Lipschitz graph on one side
		has a $C^\sigma$ bound that may depend on the Lipschitz constant
		of this graph but is independent of the separation.
	\end{lemma}
	
	\begin{proof}
		We use the transmission theorem of Caffarelli, Soria-Carro and Stinga
		\cite[Theorem 1.1]{CSS} in the variable coefficient form of
		Dong \cite[Theorem 1.2]{Dong}.
		We write $\Gamma_n$ for the fundamental solution of $-\Delta$,
		with $\Gamma_2(Z)=-(2\pi)^{-1}\log|Z|$. The potential is defined by
		\[
		V(Y)=\int \Gamma_n(Y-(x,h(x)))\,\zeta(x)\,dx .
		\]
		Since $|Y-(x,h(x))|\geq|Y'-x|$, the singular part of this
		integral is at most $C\|\zeta\|_\infty$ times
		$\int_0^1s^{n-2}s^{2-n}\,ds$ for $n>2$, or
		$\int_0^1|\log s|\,ds$ for $n=2$.
		
		We use a cutoff to extend $h$ by zero outside the chart, preserving it
		on the smaller chart and on the support of the density.
		We use the shear $\Phi(x,s)=(x,s+h(x))$, of determinant one.
		For the pullback of $-\Delta$ the divergence form matrix is
		\[
		A=(D\Phi)^{-1}(D\Phi)^{-T}
		=\begin{pmatrix}I&-\nabla h\\
			-(\nabla h)^T&1+|\nabla h|^2\end{pmatrix},
		\qquad
		\xi^T A\xi=|\xi'-\xi_n\nabla h|^2+\xi_n^2 .
		\]
		Both the ellipticity constants and the $C^\sigma$ norm are uniform.
		We choose a fixed smooth closed interface with a flat part in $s=0$
		covering the support of $\zeta$ and the chart under consideration.
		For example, we may round the edges of a larger cylinder away from
		this part. A fixed ball contains the interface and the entire region
		of comparison. We prescribe the measure $\zeta(x)\,dx$ on the flat part and
		zero on the rest of the interface.
		In \cite[(1.2)]{Dong} the normal $\nu$ points into the inner
		region $\mathcal U_+$. With $\mathcal U_-$ the outer region
		and $\psi$ vanishing on the boundary of the ball, integration
		by parts produces the interface term
		\[
		\int_{\partial\mathcal U_+}\psi\,
		\big((A\nabla w)_{-}-(A\nabla w)_{+}\big)\cdot\nu .
		\]
		We therefore use $g=-\zeta$ on the flat part and zero elsewhere.
		With zero volume source and zero outer boundary data, the cited
		theorem yields a solution $w$ with
		\[
		\int A\nabla w\cdot\nabla\psi
		=\int \zeta(x)\psi(x,0)\,dx,\qquad
		\sum_{\pm}\|w\|_{C^{1,\sigma}(\overline{\mathcal U_\pm})}
		\leq C\|\zeta\|_{C^\sigma}.
		\]
		Indeed, the interface is fixed and smooth, $A\in C^\sigma$,
		and the jump is $C^\sigma$ since it vanishes near the edge of the
		flat part. For a test function $\varphi$ in the image of the ball
		we take $\psi=\varphi\circ\Phi$ and obtain
		\[
		\int \nabla(w\circ\Phi^{-1})\cdot\nabla\varphi
		=\int \zeta(x)\varphi(x,h(x))\,dx .
		\]
		Hence $V-w\circ\Phi^{-1}$ is harmonic in that image. The
		preceding bounds control its supremum. Interior estimates and
		the uniform $C^{1,\sigma}$ bounds for $\Phi^{\pm1}$ prove the
		assertion. Restriction to another graph uses only
		$|(x,g(x))-(y,g(y))|\leq (1+\operatorname{Lip}g)|x-y|$
		and the estimate on that side.
	\end{proof}
	
	\subsection{Uniform estimates for the narrow peak}
	
	We take $\sigma=1/4$ and choose a small chart factor $\tau>0$.
	For an invariant function $Z$ and the graphs from Lemma~\ref{lem:4-2}, we define
	\[
	[Z]_{U}=\sup_{q,\omega}\frac{D^\sigma}{m(D)}
	\left[\,\nabla Z(T_q(\cdot),\cdot)\,\right]_{C^\sigma(B_{\tau D}(\omega))}.
	\]
	Here $B$ is a spherical ball, $D=r+|\theta(\omega)|$ and the bracket on the right is a
	seminorm. In a patch of radius $h$ we call
	$\|v\|_\infty+h^\sigma[v]_{C^\sigma}$ the scaled $C^\sigma$ norm,
	denoted by $\|v\|_{\sigma;h}$. It is the ordinary norm after scaling
	the patch to unit size. Since latitude is $1$-Lipschitz in spherical distance, taking
	$\tau<1/2$ ensures $D/2\leq r+|\theta(\omega')|\leq 3D/2$
	for $\omega'\in B_{\tau D}(\omega)$. By estimating the gradient
	along each graph separately, we allow rapid variation across the layer.
	
	\begin{lemma}\label{lem:4-4}
		Let $0<\epsilon<\epsilon_0$ and let $U=U^0+W$ satisfy the
		hypotheses of Lemma~\ref{lem:4-2}. Suppose also that $[W]_U\leq1$.
		Let $Z$ be the finite energy solution of
		\[
		\begin{gathered}
			(-\mathcal D+J^2)Z=P,\qquad Z_t=jZ\quad(t=0),\\
			P=\frac{J^2}{\mu} H\left(\frac{U-a}{\mu}\right){\bf1}_{t\leq T}.
		\end{gathered}
		\]
		Uniformly in $\epsilon$, we have
		\[
		\|Z\|_{L^\infty(0\leq t\leq T)}
		+\sup_{0\leq t\leq T}\frac{|\nabla Z|}{m(D_X)}+[Z]_U\leq C.
		\]
	\end{lemma}
	
	\begin{proof}
		\emph{The source as an integral of surface measures.} In the $t$ variable, for each $\omega$,
		\[
		\begin{aligned}
			P(t,\omega)\,dt
			&=\int_1^2 H(q)\,\zeta_q(\omega)\,\delta_{T_q(\omega)}(dt)\,dq,\\
			\zeta_q(\omega)&=\frac{J(T_q,\omega)^2}{U_t(T_q,\omega)}.
		\end{aligned}
		\]
		Here $\delta_s$ denotes the Dirac measure at $s$.
		Indeed, for fixed $\omega$ the part of the slab where
		$a+\mu\leq U\leq a+2\mu$ is the interval $[T_1,T_2]$.
		By Lemma~\ref{lem:4-2}, $q\mapsto T_q$ maps $[1,2]$ onto
		this interval and $dt=\mu\,dq/U_t(T_q,\omega)$. On a chart of radius
		comparable to $D$, we use local angular coordinates scaled by $D$ and divide heights by
		$D$. The graphs have uniformly bounded $C^{1,\sigma}$ norms and the densities have
		$C^\sigma$ norm at most
		\[
		C A(D),\qquad A(s)=\frac{(\epsilon+s)^2}{sL(s)}.
		\]
		Both estimates follow from the bounds on the derivatives of the solution.
		At a graph point $t\asymp D$ we have $|\nabla U^0|\leq Cm(D)$
		and $|\nabla^2 U^0|\leq C L(D)$ by Lemma~\ref{lem:4-1} near
		the equator. Away from it the heights are bounded below, so the same
		bounds follow from interior estimates. On the angular patch of
		radius $\tau D$ the graphs are uniformly Lipschitz. Hence
		\[
		\begin{aligned}
			\|\nabla U(T_q,\cdot)\|_{\sigma;D}
			&\leq C\big(m(D)+D L(D)+[W]_U m(D)\big)\leq C m(D),\\
			\|(U_t(T_q,\cdot))^{-1}\|_{\sigma;D}
			&\leq \frac{C}{m(D)}
			+\frac{C D^\sigma [U_t(T_q,\cdot)]_{C^\sigma}}{m(D)^2}
			\leq \frac{C'}{m(D)} .
		\end{aligned}
		\]
		By implicit differentiation, we obtain
		$\|\nabla_\omega T_q\|_{\sigma;D}\leq C$.
		Since $S(0)=\epsilon,\ S'=R$, the gradient of $J^2$ in this
		patch of the cylinder has size $O(\epsilon+D)$. It follows that
		\[
		\begin{aligned}
			\|J(T_q,\cdot)^2\|_{\sigma;D}
			&\leq C\big((\epsilon+D)^2+D(\epsilon+D)\big),\\
			\|\zeta_q\|_{\sigma;D}
			&\leq C\frac{(\epsilon+D)^2}{m(D)}=C A(D).
		\end{aligned}
		\]
		A bounded number of the smaller patches covers a patch of comparable
		radius. Since $m(D)\geq m(r)\asymp\epsilon$ and $m(D)\geq D$,
		we have $A(D)\leq C m(D)\leq C'$.
		
		To control the energy, we consider the quadratic form
		\[
		\int M(|\nabla Z|^2+J^2 Z^2)\,dt\,d\omega
		+M(0)\int j Z(0,\omega)^2\,d\omega.
		\]
		We have $M\geq1$ and $J^2\geq c>0$ for $t\geq1$.
		For $0\leq t\leq1\leq s\leq2$,
		\[
		|Z(t,\omega)|^2
		\leq 2|Z(s,\omega)|^2+4\int_0^2|Z_t(\tau,\omega)|^2\,d\tau.
		\]
		Integration in $s,t,\omega$ shows that the form controls the full
		$H^1$ norm uniformly. By the density estimate and the one-dimensional
		Sobolev inequality, we have
		\[
		\left|\int MP Z\,dt\,d\omega\right|
		\leq C\int_{\mathbb S^{d-1}}\sup_{0\leq t\leq T}|Z(t,\omega)|\,d\omega
		\leq C'\|Z\|_{H^1}.
		\]
		We work in the Hilbert space of functions of finite energy. Its norm
		is the square root of the displayed quadratic form. Equivalently, in the invariant class this is
		the physical $H^1(\Omega_\epsilon)$ norm with the boundary trace added.
		A unique solution exists by the Lax--Milgram theorem. Its energy
		$\mathcal A(Z)$ satisfies
		\[
		\mathcal A(Z)=\int MPZ\leq C\|Z\|_{H^1}
		\leq C'\mathcal A(Z)^{1/2}.
		\]
		With the test function $-Z_-$, we obtain
		$\mathcal A(Z_-)=-\int MPZ_-\leq0$, so
		$Z\geq0$.
		
		\emph{Off the rim.} We consider compact portions of the slab away from $t=\theta=0$.
		For $|\theta|\geq h>0$, the bound $T_q\geq cD\geq ch$ in
		Lemma~\ref{lem:4-2} places every source surface above $t=ch/2$.
		In this boundary collar the source vanishes and the coefficients
		are uniformly smooth for fixed $h$. By local Robin estimates,
		the energy controls the first derivatives and their H\"older norms there. In the interior away from the rim, physical coordinates have
		uniformly bounded smooth changes of variables and inverses on sufficiently small patches.
		In those coordinates $Z$ solves $(-\Delta+1)Z=P/J^2$. The equation holds for arbitrary
		physical tests by symmetry averaging. A smooth local cutoff of this source is an integral
		of graph measures as above, with uniformly bounded densities in $C^\sigma$ after the
		smooth changes of coordinates. In fact on a patch at positive distance from the rim every
		contributing graph has $D$ bounded below by the height comparison. The factor converting
		$P\,dt\,d\omega$ to the physical source measure is $M$, uniformly smooth on the slab.
		
		To apply Lemma~\ref{lem:4-3} in physical space we need
		a common vertical direction. In local coordinates $\xi$ on the
		sphere, let $\Pi$ be orthogonal projection onto the plane perpendicular
		to $X_t$ at the center of the chart. The projected graph map
		$G_q(\xi)=\Pi X(T_q(\xi),\xi)$ has derivative
		\[
		D G_q=\Pi D_\xi X+(\Pi X_t)\otimes D_\xi T_q.
		\]
		Write $P_0=X(t_0,0)$ for the chart center and
		$A_0=\Pi D_\xi X(t_0,0)$. Orthogonality to $X_t$ makes $A_0$
		invertible. For a graph meeting $B_{\beta_0s}(P_0)$ in physical
		space, the inverse coordinates and $T_q$ are uniformly Lipschitz.
		Hence $|T_q(0)-t_0|\leq C\beta_0s$ and $|T_q-t_0|\leq Cs$
		on the angular coordinate ball $B_s$, for $0<\beta_0<1$.
		Since $\Pi X_t(t_0,0)=0$, the map
		$E_q(\xi)=A_0^{-1}(G_q(\xi)-\Pi P_0)-\xi$ satisfies
		\[
		|E_q(0)|\leq C\beta_0s,\qquad
		\|D E_q\|_\infty\leq Cs .
		\]
		We choose $s$ small enough that $Cs\leq1/2$, and $\beta_0$
		so small that $|E_q(0)|\leq s/8$. For $|p|\leq s/4$,
		$\xi\mapsto p-E_q(\xi)$ is a contraction of $\overline B_s$
		into itself. Hence all these graphs have a common projected
		base $\Pi P_0+A_0 B_{s/4}$. The lower Lipschitz bound on $G_q$ is
		$1/(2\|A_0^{-1}\|)$, since $G_q$ differs from its affine part
		by $A_0 E_q$. With $K=2\|A_0^{-1}\|$ we have
		$\operatorname{Lip}(G_q^{-1})\leq K$. For $\xi_i=G_q^{-1}(p_i)$
		and $A_i=D G_q(\xi_i)$, the identity
		\[
		A_1^{-1}-A_2^{-1}=A_1^{-1}(A_2-A_1)A_2^{-1}
		\]
		yields
		\[
		\left|D G_q^{-1}(p_1)-D G_q^{-1}(p_2)\right|
		\leq K^2[D G_q]_{C^\sigma}|\xi_1-\xi_2|^\sigma
		\leq K^{2+\sigma}[D G_q]_{C^\sigma}|p_1-p_2|^\sigma .
		\]
		The formula for $D G_q$ and the uniform $C^{1,\sigma}$ bound on
		$T_q$ away from the rim bound $[D G_q]_{C^\sigma}$ independently
		of the level. We take $\beta_0$ even smaller so
		the projection of $B_{\beta_0s}(P_0)$ lies in $\Pi P_0+A_0 B_{s/8}$.
		With a cutoff $\psi$ supported in $B_{\beta_0s}(P_0)$ and $d\omega=\beta(\xi)d\xi$,
		the projected density, omitting $H(q)$, is
		\[
		\left(\frac{\psi(X(T_q,\xi))\,M(T_q)\,\zeta_q\,\beta}
		{|\det D G_q|}\right)\circ G_q^{-1}.
		\]
		It has bounded $C^\sigma$ norm since the denominator stays
		bounded away from zero. We use the Newtonian potential of this
		localized measure for each $q$.
		
		The graphs are disjoint, so the target graph of parameter $q_0$
		lies on one side of each graph of parameter $q\ne q_0$ over the
		common base. Denote the localized potentials by $V_q$. For two
		points $P_1,P_2$ of the target in the smaller patch, Lemma~\ref{lem:4-3}
		yields
		\[
		\int_1^2 |H(q)|\,|\nabla V_q(P_1)-\nabla V_q(P_2)|\,dq
		\leq C\|H\|_{L^1}|P_1-P_2|^\sigma .
		\]
		The exceptional parameter $q_0$ has measure zero. All the gradients
		are bounded on either side uniformly in $q$. At each point almost
		every $\nabla V_q$ is continuous. Dominated convergence therefore
		implies continuity of the average. By Fubini's theorem it equals
		the weak gradient of the averaged potential. If $V_{\rm loc}$ denotes the localized
		Newtonian potential, then on
		the smaller patch
		\[
		(-\Delta+1)(Z-V_{\rm loc})=-V_{\rm loc}.
		\]
		The right side is uniformly bounded. Starting from the $L^2$ bound
		and applying interior $W^{2,p}$ estimates and Sobolev embedding on
		smaller patches, we obtain a uniform $C^{1,\sigma}$ bound. The
		same argument applies at the poles by taking smooth sphere
		charts there. The coordinate derivatives on these patches are
		uniformly smooth. Since $m(D)$ is bounded below on the graph
		patches away from the rim, the bounds imply the desired estimates
		there in cylinder coordinates.
		
		\emph{Close to the rim.} By invariance, we can work in the two variables $(\theta,t)$.
		We localize $P$ by a fixed smooth cutoff even in $\theta$ and equal to one on a smaller
		neighborhood of zero. We reflect the result evenly across $t=0$ and let $V$ be its two-dimensional
		logarithmic potential for $-\Delta$. Here $P$ is the density with respect to
		$dt\,d\theta$ in the equation for the flat two-dimensional Laplacian. By the bound on
		$\zeta_q$, we obtain $|V|\leq C$ locally by integrating
		$1+\big|\log|\theta-\theta'|\big|$ in the projected variable. We show
		\[
		|\nabla V(X)|\leq C m(D_X)
		\]
		and the bound for $[V]_U$ on the graph patches here. In this
		region $\nabla_\omega V=V_\theta(-\sin\theta\,\zeta,\cos\theta)$.
		The vector factor is smooth with bounded first derivatives, so it
		suffices to estimate $(V_\theta,V_t)$.
		
		\emph{Summing the contributions.}
		We use an even smooth partition into angular bands
		$r+|\theta'|\asymp s$ for $s=2^k r$, $k\geq0$. With an even
		cutoff $\chi_0$ equal to one on $[-1,1]$ and zero off $[-2,2]$,
		we take $\psi_r=\chi_0(\theta'/r)$ and
		$\psi_s=\chi_0(\theta'/s)-\chi_0(2\theta'/s)$ for $s>r$.
		The sum through $s=2^k r$ is $\chi_0(\theta'/s)$. We stop when
		$s$ covers the support of the fixed local cutoff, so the sum there
		is one and the largest scale is bounded independently of $\epsilon$.
		Both signs and
		the reflected graphs stay together in each band. For a fixed
		band with cutoff $\psi_s$, the integral of the source over the band
		is at most $Cs A(s)$. Its support lies between distances
		$cs$ and $Cs$ from zero by the height bounds.
		In coordinates $X=s\widehat X$, the source on one upper graph is
		parametrized by $(s\xi,T_q(s\xi))$. Its gradient contribution is
		\[
		\int_{\mathbb R}
		\nabla\Gamma_2\!\left(\widehat X-
		\big(\xi,T_q(s\xi)/s\big)\right)
		\psi_s(s\xi)\,\zeta_q(s\xi)\,d\xi ,
		\]
		where the fixed local cutoff is included in the density.
		Indeed $\nabla\Gamma_2(sY)=s^{-1}\nabla\Gamma_2(Y)$, cancelling
		the factor $s$ in $d\theta'$.
		A bounded number of patches of size comparable to one covers each
		scaled band. The preceding bounds on the graphs and densities hold
		on each patch. If necessary, we subdivide the cutoff on these patches. The part whose projected
		support is separated from the evaluation patch is bounded directly
		by the kernel and its derivative.
		By Lemma~\ref{lem:4-3} the gradient of this band in a ball of
		radius $C's$ is bounded by $CA(s)$ after integrating in $q$ and
		adding the reflection. Its restriction to a target graph has the same
		scaled $C^\sigma$ bound by the ordering of the upper graphs.
		Lower reflected graphs stay on the opposite side of $t=0$.
		
		Let $h=D_X$. When $s$ is comparable to $h$, the preceding
		estimate suffices since $A(h)\leq C m(h)$. For $s\ll h$, the
		kernel estimate yields the bound $Cs A(s)/h$. For $s\gg h$, both
		reflections force the gradient of the band potential to vanish at zero.
		Since every point on the segment from zero to $X$ has distance
		at least $cs$ from the source, the bound
		$|\nabla^2\Gamma_2(P)|\leq C|P|^{-2}$ implies
		\[
		|\nabla V_s(X)|\leq C |X|\,s^{-2}\,s A(s)
		\leq C h A(s)/s
		\]
		for the potential $V_s$ of that band.
		The factors in these comparisons are fixed, so only a bounded number
		of bands belong to the middle group. Along each target graph $h$ is comparable to
		$D$. On graph patches of size comparable to $h$ the two separated groups obey the same
		bounds in scaled $C^\sigma$ by the Hessian bound and the uniform Lipschitz constants. In
		fact, the preceding kernel estimates yield
		\[
		\begin{array}{c|cc}
			& |\nabla V_s|& h\,|\nabla^2 V_s|\\ \hline
			s\ll h & C s A(s)/h& C s A(s)/h\\
			s\gg h & C h A(s)/s& C h A(s)/s
		\end{array}
		\]
		as upper bounds away from the comparable bands.
		The bound on $h|\nabla^2 V_s|$ controls the scaled Lipschitz
		seminorm on each small target patch.
		
		When $r\leq s\leq\epsilon$, we have $A(s)\leq C\epsilon^2/(s\ell)$.
		For $s\geq\epsilon$, we use $A(s)\leq Cs/L(s)$. The contribution from $s\leq h$
		is at most
		\[
		\sum_{s\leq h}\frac{C s A(s)}{h}
		\leq
		\frac{C\epsilon^2}{h\ell}\big(1+\log(h/r)\big)
		+\frac{C}{h}\sum_{\epsilon<s\leq h}s^2
		\leq C'(\epsilon+h).
		\]
		The last inequality follows from $\epsilon^2/\ell=\epsilon r$ and
		$(1+\log z)/z\leq1$ for $z\geq1$.
		For $s\geq h$ we obtain
		\[
		\begin{aligned}
			\sum_{s\geq h}\frac{C h A(s)}s
			&\leq \frac{C h\epsilon^2}{\ell}
			\sum_{h\leq s\leq\epsilon}\frac1{s^2}
			+C h\sum_{s\geq\max(h,\epsilon)}\frac1{L(s)}\\
			&\leq \frac{C'\epsilon^2}{h\ell}+C'h L(h)\leq C''m(h).
		\end{aligned}
		\]
		The second sum counts at most $C L(h)$ bands up to the fixed
		outer cutoff. These estimates prove the required bounds for $V$.
		
		\emph{The regular part and the Robin data.} Let $Y=Z-V$. On a smaller half-disk we have
		\[
		\begin{aligned}
			-(\partial_{tt}+\partial_{\theta\theta})Y
			&= -J^2 Z+(M'/M) Z_t-(d-2)\tan\theta\,Z_\theta=:B,\\
			Y_t(0,\theta)&=j(\theta)Z(0,\theta).
		\end{aligned}
		\]
		Here $V_t(0,\theta)=0$ by the even reflection. For each fixed
		$\epsilon$ the reflected source vanishes near $t=0$ since
		$T_q\geq c r>0$. The right side is bounded in $L^2$ by energy, since the spherical measure is comparable
		to $d\theta$ here after integration over the other angles. The boundary value of $Y_t$
		is bounded in $H^{1/2}$ by trace and the uniform Lipschitz norm of $j$. Local flat
		Neumann $W^{2,2}$ estimates yield a uniform bound in this space for
		$Y$ on a smaller patch. It follows that $Z$ is
		bounded in $W^{1,p}$ for every finite $p$ by two-dimensional embedding and the
		gradient bound for $V$. We repeat this argument with $B\in L^p$
		and $jZ$ in the trace space
		$W^{1-1/p,p}$. It follows that $\nabla Z$ and $B$ are bounded, and the trace of
		$Z$ is Lipschitz, uniformly.
		
		To sharpen the estimate, we extend $Y$ evenly. Its negative Laplacian equals the even
		extension of $B$ minus twice $jZ$ times arclength on the horizontal line. We localize
		both terms symmetrically and take their logarithmic potentials. The remainder is uniformly
		bounded and harmonic locally. By the two reflections the harmonic part has zero gradient
		at zero. For the volume potential $V_B$, we use the gradient kernel within
		distance $2l$ and the Hessian kernel beyond $2l$.
		For $|P-Q|=l<1/2$ we obtain
		\[
		|\nabla V_B(P)-\nabla V_B(Q)|
		\leq C\int_0^{3l}\frac{s}{s}\,ds
		+Cl\int_{2l}^{C_0}\frac{ds}{s}
		\leq C'l(1+|\log l|).
		\]
		Its gradient also vanishes at zero. For $0<l\leq h\ll1$,
		\[
		\frac{h^\sigma l(1+|\log l|)}{l^\sigma}
		=h(l/h)^{1-\sigma}\big(1+|\log h|+\log(h/l)\big)
		\leq C_\sigma h(1+|\log h|).
		\]
		For $h\geq\epsilon$ we have $1+|\log h|\leq C L(h)$.
		For $r\leq h\leq\epsilon$ we use
		$1+|\log h|\leq1+\ell+\log\ell\leq C L(h)$.
		These inequalities bound both the gradient and its scaled seminorm by
		$C m(h)$.
		
		The line density is uniformly Lipschitz and bounded by $C(\epsilon+|\theta|)$. We localize
		its part $|\theta|\lesssim h$ with a smooth cutoff equal to one on $|\theta|\leq 3h$.
		Its scaled $C^\sigma$ norm is $O(\epsilon+h)$. The same bound holds
		for the gradient and its scaled seminorm on the upper side by
		Lemma~\ref{lem:4-3}. For the rest of the line, symmetry and the
		Hessian estimate yield the bound
		\[
		C h\int_{2h}^{C_0}\frac{\epsilon+s}{s^2}\,ds
		\leq C(\epsilon+h L(h))
		\]
		for the gradient and its scaled seminorm, increasing the fixed cutoff radii if a larger
		comparable patch is needed. As $\epsilon\leq C m(h)$, all these terms have the required
		size. A cover of each scaled graph patch by a bounded number of smaller
		patches combines the near and far estimates and proves the claim.
	\end{proof}
	
	\begin{lemma}\label{lem:4-5}
		For all sufficiently small $\delta>0$ and $\epsilon>0$ there is a bounded invariant
		exterior Robin solution $U=U^0+W$ taking values in $[1/2,1)$ with reaction
		$f_0(s)+(\delta/\mu)H((s-a)/\mu)$ centered at $a=U(0,0)$. It satisfies
		\[
		W\geq0,\qquad
		\|W\|_{L^\infty(0\leq t\leq T)}
		+\sup_{0\leq t\leq T}\frac{|\nabla W|}{m(D_X)}+[W]_U\leq C\delta.
		\]
	\end{lemma}
	
	\begin{proof}
		We choose the shift $a$ together with the solution $U$. For fixed
		$\epsilon$ we work in the invariant subspace of $C^{1,1/2}$ on
		the closed slab. For each $W$ we define $U=U^0+W$ and $a=U(0,0)$.
		Let $\mathcal T(W)$ be
		the restriction of the finite energy solution $Z$ with the right side $P$ of
		Lemma~\ref{lem:4-4}. This map is defined also without graph conditions, using the
		formula for $P$ with the indicator $t\leq T$. It is continuous and compact on bounded
		sets. Indeed the forcing is bounded for fixed $\epsilon$ independently of $W$,
		vanishes off the slab and is continuous as a map into $L^\infty$ since $H$ is smooth.
		The energy estimate and local Robin and interior $W^{2,p}$ estimates on a slightly
		larger slab yield $\|\mathcal T(W)\|_{C^{1,3/4}}\leq C_\epsilon$
		when $p>4d$. The same linear estimates apply to
		$\mathcal T(W_1)-\mathcal T(W_2)$.
		
		We choose $C_\epsilon$ large enough to bound
		$\|\mathcal T(W)\|_{C^{1,1/2}}$ as well.
		Let $\mathcal O$ consist of all $W$ satisfying
		\[
		\begin{gathered}
			\|W\|_\infty<\eta,\qquad
			\sup_X\frac{|\nabla W(X)|}{m(D_X)}<\eta,\\
			[W]_U<1,\qquad \|W\|_{C^{1,1/2}}<1+C_\epsilon.
		\end{gathered}
		\]
		This set is bounded and contains zero. The graph functional is continuous
		where the first two bounds hold with non-strict inequalities. For fixed
		$\epsilon$ the implicit graphs depend continuously in $C^1$, uniformly in $q$, by
		the derivative lower bound. The composed gradients converge uniformly with a common
		$1/2$ H\"older bound on bounded subsets of the function space.
		For a difference $G$ of two such composed gradients,
		\[
		[G]_{C^{1/4}}\leq (2\|G\|_\infty)^{1/2}[G]_{C^{1/2}}^{1/2},
		\]
		by taking the geometric mean of the pointwise bounds for
		$|G(x)-G(y)|$. Since $D^\sigma/m(D)$ is bounded for fixed
		$\epsilon$, the seminorms converge uniformly in the parameters. It follows that $\mathcal O$ is open and the weak inequalities
		hold throughout its closure.
		
		Suppose $W\in\overline{\mathcal O}$ solves
		$W=\lambda\delta\mathcal T(W)$ for $0\leq\lambda\leq1$.
		By Lemma~\ref{lem:4-4}, we have
		\[
		\|W\|_\infty+\sup_X\frac{|\nabla W(X)|}{m(D_X)}
		+[W]_U\leq C\delta,\qquad
		\|W\|_{C^{1,1/2}}\leq\delta C_\epsilon.
		\]
		For $0<\delta<\min\{1,\eta/C,1/C\}$ these estimates are strict
		in all four constraints. No fixed point can lie on $\partial\mathcal O$.
		By normalization and homotopy invariance of the Leray--Schauder
		degree~\cite{Degree}, we obtain
		\[
		\deg(I-\delta\mathcal T,\mathcal O,0)
		=\deg(I,\mathcal O,0)=1.
		\]
		The compactness needed here is only for fixed $\epsilon$. A fixed point exists at $\lambda=1$.
		
		We extend $W$ to the full exterior by $\delta Z$, where $Z$
		is the solution defining $\mathcal T(W)$. The fixed point equation
		makes this extension agree with $W$ on the entire closed slab. By positivity
		we have $U\geq U^0\geq1/2$,
		and $U^0>a+2\mu$ on $t\geq T-1$ by Lemma~\ref{lem:4-2}. It follows that $a+2\mu<1$ and
		the cutoff in the source has no effect. In physical coordinates the two equations yield
		\[
		\begin{aligned}
			-\Delta U&=(1-U^0)-W+\frac{\delta}{\mu}H((U-a)/\mu)\\
			&=1-U+\frac{\delta}{\mu}H((U-a)/\mu),\\
			\partial_\nu U+U&=(\partial_\nu U^0+U^0)+(\partial_\nu W+W)=0 .
		\end{aligned}
		\]
		For fixed $\epsilon$ elliptic regularity makes the solution
		classical since the right side is now a smooth function of $U$. Outside the slab $(-\Delta+1)W=0$. For all large $|x|$,
		the physical interior estimate
		\[
		|W(x)|\leq C\|W\|_{L^2(B_1(x))}
		\leq C\|W\|_{L^2(\{|z|\geq |x|-1\})}\longrightarrow0
		\]
		follows from finite energy. Hence $U\to1$ at infinity. A maximum
		above one would occur at a finite point. The Robin condition
		excludes a positive boundary maximum, and $-\Delta U=1-U<0$
		excludes an interior maximum above one. If $U$ attains one,
		then $U>a+2\mu$ in a neighborhood of that interior point.
		There $1-U\geq0$ solves $(-\Delta+1)(1-U)=0$, so it vanishes
		throughout a smaller ball by the strong minimum principle.
		The points of equality therefore form an open and closed subset
		of the exterior. The Robin condition excludes $U\equiv1$,
		so $U<1$ up to the boundary.
		On this range $f_0(U)=1-U$.
		The estimates follow from Lemma~\ref{lem:4-4}.
	\end{proof}
	
	\subsection{An unstable direction at the equator}
	
	For Robin problems, the geometry of the boundary can affect
	stability. Bandle, Mastrolia, Monticelli and Punzo \cite{BMMP}
	studied this relation on bounded domains in Riemannian manifolds.
	For unbounded domains, Rossi \cite{RossiStability} used generalized
	principal eigenvalues to study stability under oblique derivative
	conditions. Nordmann \cite{NordmannRobin} related these eigenvalues
	to the maximum principle. In the present exterior problem we
	exhibit a test function on which the quadratic form is negative.
	
	\begin{lemma}\label{lem:4-6}
		Let $\delta>0$ be sufficiently small. For any sequence $\epsilon\to0$,
		let $U$ denote the corresponding solutions of Lemma~\ref{lem:4-5}. In the coordinates
		$x=\theta/r$, $y=t/r$ we define
		\[
		z_\epsilon(x,y)=\frac{U(ry,rx)-a}{\mu}.
		\]
		A subsequence converges to a function $z$ in $C^1$ on each compact
		subset of the closed upper half-plane. There is a radial, compactly supported
		Lipschitz function $\chi$ on that half-plane such that
		\[
		\int_{y>0}\left(|\nabla\chi|^2-\delta H'(z)\chi^2\right)\,dx\,dy<0 .
		\]
	\end{lemma}
	
	\begin{proof}
		\emph{The scaled equation.} We pass to a subsequence with $a\to a_*$ and $a^0\to a^0_*$.
		Since $S(ry)=\epsilon+O(r)$ on fixed compact sets, we have
		\[
		\frac{J^2(ry,rx)}{\epsilon^2}
		=\frac{S^2(ry)+4\rho\sin^2(rx)}{\epsilon^2}
		=1+O(\ell^{-1}),\qquad
		\frac{m(r\lambda)}{\epsilon}
		=\lambda\frac{1+\ell-\log(1+\lambda/\ell)}{\ell}
		\longrightarrow\lambda
		\]
		for $\lambda=1+|x|+y$. The gradient bounds of Lemma~\ref{lem:4-5}
		and Lemma~\ref{lem:4-1}, together with $z_\epsilon(0,0)=0$,
		yield locally uniform bounds on the function and its first derivatives.
		We write $A=M'/M$ and evaluate $J,U$ at $(ry,rx)$. In these
		coordinates the equation reads
		\[
		\begin{aligned}
			-\Delta z_\epsilon
			&=rA(ry)\partial_y z_\epsilon-r(d-2)\tan(rx)\partial_x z_\epsilon\\
			&\quad+\frac{r^2J^2}{\mu}(1-U)
			+\delta\,\frac{J^2}{\epsilon^2}H(z_\epsilon).
		\end{aligned}
		\]
		The first three terms tend to zero on compact sets since
		$r^2J^2/\mu=O(\mu)$. At $y=0$,
		\[
		\partial_y z_\epsilon(x,0)=\frac{j(rx)}{\epsilon}U(0,rx),\qquad
		\big|\partial_x(j(rx)/\epsilon)\big|\leq2r/\epsilon=2/\ell .
		\]
		The first expression is locally bounded in Lipschitz norm and tends
		to $a_*$ uniformly on compact intervals. Local Neumann
		estimates imply the stated compactness. The limit is even in $x$ and satisfies
		\[
		-\Delta z=\delta H(z),\qquad z_y(x,0)=a_*,\qquad z(0,0)=0.
		\]
		By Lemma~\ref{lem:4-1} the reference rescaling after subtraction of $a^0$ converges
		to $a^0_*[y+c(y^2-x^2)/2]$, $c=4/\pi$. Indeed $r^2/\mu=1/\ell$ and
		\[
		\frac{1}{\ell}\log\frac1{\epsilon+r|x|+ry}
		=1-\frac{\log(1+(|x|+y)/\ell)}{\ell}.
		\]
		The scaled gradient at the origin is $(0,a^0)$. The scaled Hessian
		in the order $x,y$ tends to
		$c a^0_*\operatorname{diag}(-1,1)$, uniformly on compact sets. Hence on the whole half-plane
		\begin{equation}\label{eqn:4-4}
			\left|\nabla z-a^0_*(-cx,1+cy)\right|
			\leq C\delta(1+|x|+y).
		\end{equation}
		This is a pointwise limit for each fixed $(x,y)$ with the same constant.
		In particular the limit grows at most quadratically.
		
		\emph{The error at large distances.} For small $\delta$, it follows from \eqref{eqn:4-4} that
		$z(x,y)<1$ for $0\leq y\leq c_1(1+|x|)$ with a sufficiently small fixed $c_1>0$.
		Indeed, integration along the segment from zero yields
		\[
		\left|z-a^0_*\left(y+\frac c2(y^2-x^2)\right)\right|
		\leq C\delta(|x|+y)(1+|x|+y).
		\]
		On $0\leq y\leq c_1(1+|x|)$, the upper bound for $z$ is therefore
		$-ca^0_*x^2/2+C'(c_1+\delta)(1+x^2)$. Since $a^0_*\geq1/2$, we can choose
		$c_1$ and $\delta$ small enough to make this bound less than one.
		On the rest of the half-plane $z_y\geq c_2(1+|x|+y)$ after reducing $\delta$ again.
		Consequently
		\[
		\int_0^\infty H(z(x,y))\,dy\leq C/(1+|x|).
		\]
		We extend $h=H(z)$ evenly in $y$. The normalized logarithmic potential
		\[
		N(P)=-\frac1{2\pi}\int_{\mathbb R^2}
		\log\frac{|P-Q|}{|Q|}\,h(Q)\,dQ
		\]
		is well defined, even in each coordinate, and has bounded gradient with a bound
		independent of small $\delta$. On $|P-Q|\leq1$ we use the boundedness of $h$ and
		the integrability of the gradient kernel. Elsewhere the kernel is
		bounded by $C/(1+|x-Q_1|)$. The vertical integral estimate and the
		Cauchy--Schwarz inequality yield a uniform bound. More precisely,
		for $P=(x,y)$ the tail of the gradient integral is at most
		\[
		C\int_{\mathbb R}\frac{ds}{(1+|x-s|)(1+|s|)}
		\leq C\int_{\mathbb R}\frac{ds}{(1+|s|)^2}.
		\]
		For $|Q|\geq 2|P|+1$, the absolute value of the normalized logarithm
		is at most $2|P|/|Q|$. The same estimate with $x=0$ controls
		this integral. On each fixed compact subset the potentials
		truncated to $|Q|\leq R$ therefore converge locally uniformly,
		as do their gradients. Each truncated source is bounded and has
		compact support. Passing to the limit in distributions yields
		$-\Delta N=h$. Since $N(0)=0$ and $|\nabla N|\leq C$, we have
		$|N(P)|\leq C|P|$.
		
		We extend $z-a_*y$ evenly from $y\geq0$ and subtract $\delta N$.
		The difference is harmonic on the whole plane because the normal
		derivative vanishes at $y=0$. It is even in both variables, vanishes
		at zero and grows at most quadratically. For $y\geq0$ we therefore have
		\[
		z=a_* y+\frac{k}{2}(y^2-x^2)+\delta N.
		\]
		Indeed, for the entire harmonic difference $G$, at any fixed $P$
		\[
		|\nabla^3G(P)|\leq C R^{-3}\sup_{B_R(P)}|G|
		\leq C'R^{-3}(1+(|P|+R)^2)\longrightarrow0 .
		\]
		Evenness eliminates the linear and mixed terms. Harmonicity makes
		the coefficients of $x^2$ and $y^2$ opposite. At $x=0$ we divide \eqref{eqn:4-4} by
		$y$ and let $y\to\infty$. We obtain $|k-ca^0_*|\leq C\delta$. In particular $k$ is bounded
		above and bounded away from zero.
		
		\emph{The sign.} For $1\leq q\leq2$, let $Y_q(x)$ be the unique height with
		$z(x,Y_q)=q$. To see existence and uniqueness, recall that $z<1$ for
		$y\leq c_1(1+|x|)$ and that $z_y\geq c_2(1+|x|+y)$ above this line.
		Since $\nabla N$ is bounded, the representation implies
		$z(x,C(1+|x|))>2$ for a sufficiently large $C$.
		It follows that $Y_q\asymp1+|x|$. From the same formula we obtain
		\[
		z_y(x,Y_q)=\sqrt{a_*^2+k^2x^2+2kq}+O(\delta),
		\qquad
		|\partial_q Y_q|\leq C/(1+|x|).
		\]
		Indeed the square of $a_*+kY_q$ differs from the quantity under the square root by $-2k\delta N(x,Y_q)$,
		bounded by $C\delta(1+|x|)$. Writing $D_q=\sqrt{a_*^2+k^2x^2+2kq}$, we have
		\[
		|z_y(x,Y_q)-D_q|
		\leq \delta |N_y(x,Y_q)|
		+\frac{2k\delta|N(x,Y_q)|}{a_*+kY_q+D_q}
		\leq C\delta .
		\]
		Both $D_q$ and $z_y(x,Y_q)$ are bounded below by $c'(1+|x|)$,
		so the reciprocal error is at most $C\delta/(1+x^2)$.
		
		For $B>2$ we write $s=|(x,y)|$ and define
		\[
		\chi_B(x,y)=
		\begin{cases}
			1 & s\leq B,\\
			\log(B^2/s)/\log B & B<s<B^2,\\
			0 & s\geq B^2.
		\end{cases}
		\]
		In polar coordinates its half-plane gradient energy is
		\[
		\int_{y>0}|\nabla\chi_B|^2\,dx\,dy
		=\frac{\pi}{(\log B)^2}\int_B^{B^2}\frac{ds}{s}
		=\frac{\pi}{\log B}.
		\]
		For finite $B$, the change of variables from $y$ to $q$ yields
		\[
		\int_{y>0} H'(z)\chi_B^2\,dx\,dy
		=\int_{\mathbb R}\int_1^2 H'(q)
		\frac{\chi_B(x,Y_q(x))^2}{z_y(x,Y_q(x))}\,dq\,dx.
		\]
		The cutoff satisfies $\|\nabla\chi_B\|_\infty\leq1/(B\log B)$.
		Since $|Y_q-Y_1|\leq C/(1+|x|)$ and $z_y(x,Y_q)\geq c_2(1+|x|)$,
		the error in replacing $\chi_B(x,Y_q)^2$ by $\chi_B(x,Y_1)^2$
		is at most
		\[
		\frac{C}{B\log B}\int_{\mathbb R}\frac{dx}{(1+|x|)^2}=o(1).
		\]
		When we replace $1/z_y$ by the reciprocal square root, the error
		is at most
		$C\delta\int_{\mathbb R}(1+x^2)^{-1}\,dx=O(\delta)$,
		uniformly in $B$. For each fixed $x$ we integrate by parts in $q$.
		If $A=a_*^2+k^2x^2$, then
		\[
		\int_1^2\frac{H'(q)}{\sqrt{A+2kq}}\,dq
		=\int_1^2\frac{kH(q)}{(A+2kq)^{3/2}}\,dq.
		\]
		With $L=a_*^2+2kq>0$, integration in $x$ yields
		\[
		\int_{\mathbb R}\frac{k\,dx}{(L+k^2x^2)^{3/2}}
		=\left[\frac{kx}{L\sqrt{L+k^2x^2}}\right]_{-\infty}^{\infty}
		=\frac2L.
		\]
		Combining these estimates, we obtain
		\[
		\begin{aligned}
			\int_{y>0} H'(z)\chi_B^2
			&=2\int_1^2\frac{H(q)}{a_*^2+2kq}\,dq\\
			&\quad+O(\delta)+o_{B\to\infty}(1).
		\end{aligned}
		\]
		After integration by parts the kernel is bounded by $C(1+|x|)^{-3}$.
		This order of integration avoids any assumption of absolute convergence
		for the original signed integral without the cutoff. For small $\delta$
		we have $a_*\leq1$ and $0<k\leq2c$, so the main term is at least
		$m_0=\frac{2}{1+8c}\int_1^2 H(q)\,dq>0$. We choose $\delta$ small
		enough to make the $O(\delta)$ error at most $m_0/4$. With this
		choice fixed, we take $B$ large enough that the remaining error is at
		most $m_0/4$ and $\pi/\log B<\delta m_0/2$. This proves the lemma.
	\end{proof}
	
	\subsection{Three solutions for the exterior problem}
	
	\begin{proposition}\label{prop:4-2}
		For each small fixed $\delta>0$ and all sufficiently small
		$\epsilon>0$ there is a number $1/2\leq a<a+2\mu<1$
		such that the equation with reaction $f_a$ has at least three
		bounded positive solutions in
		$\Omega_\epsilon$ with $\partial_\nu u+u=0$. One of them has a
		negative direction for the linearized Robin form.
	\end{proposition}
	
	\begin{proof}
		Choose $U=U^0+W$ as in Lemma~\ref{lem:4-5}. By
		Lemma~\ref{lem:4-1} we have $a^0\leq1-c_0$ for a fixed $c_0>0$
		and all small $\epsilon$. We take $\delta$ so small that
		$\|W\|_\infty\leq C\delta<c_0/4$ on the slab. Since
		$2\mu=2\epsilon^2/\log(1/\epsilon)\to0$, for small $\epsilon$ we have
		\[
		\tfrac12\leq a=U(0,0),\qquad
		a+2\mu\leq a^0+C\delta+2\mu<1-c_0/2 .
		\]
		The added term is nonnegative and supported in $(a+\mu,a+2\mu)$.
		Hence $f_a$ satisfies \eqref{eqn:1-3} with the same derivatives
		at zero and one as $f_0$. We keep $a$ fixed in the linearization. By
		Lemma~\ref{lem:4-6}, every sequence $\epsilon\to0$ has a
		subsequence along which we can test with $\psi_\epsilon=\chi(\theta/r,t/r)$, extended by zero outside the
		coordinate patch. This invariant test is admissible on the entire equatorial band,
		including both ends when $d=2$. For $f=f_a$, the Robin form is
		\[
		Q_\epsilon(\psi_\epsilon)
		=\int_{\Omega_\epsilon}\left(|\nabla\psi_\epsilon|^2
		-f'(U)\psi_\epsilon^2\right)
		+\int_{\partial K_\epsilon}\psi_\epsilon^2.
		\]
		We use $d\omega=\cos^{d-2}\theta\,d\theta\,d\omega_{d-2}$ and the
		coordinate formulas above. Since $f'(U)=-1+\delta H'(z_\epsilon)/\mu^2$,
		with $m_\epsilon(x,y)=M(ry)\cos^{d-2}(rx)$ we obtain
		\[
		\begin{aligned}
			\frac{Q_\epsilon(\psi_\epsilon)}{|\mathbb S^{d-2}|}
			&=\int_{y>0} m_\epsilon
			\left(|\nabla\chi|^2+r^2J^2\chi^2
			-\delta\frac{J^2}{\epsilon^2}H'(z_\epsilon)\chi^2\right)dx\,dy\\
			&\quad+r\int_{\mathbb R}m_\epsilon(x,0)j(rx)\chi(x,0)^2\,dx.
		\end{aligned}
		\]
		Here $J=J(ry,rx)$ and $|\mathbb S^0|=2$. After division by
		$2^{d-2}$, the right side tends to
		\[
		\int_{y>0} \big(|\nabla\chi|^2-\delta H'(z)\chi^2\big)<0.
		\]
		Indeed $M(ry)\to 2^{d-2}$, $r^2J^2/\mu^2\to1$, $r^2J^2\to0$ for the linear part of
		the reaction, and the boundary term has factor $r j(rx)\to0$. All limits are on the
		fixed compact support chosen after $\delta$. A sequence of nonnegative forms would contradict this limit, so the
		form has a negative direction for every sufficiently small $\epsilon$.
		
		Let $E=\Omega_\epsilon\cap B_N$ where $B_N$ contains the
		obstacle and the support of the test strictly inside. The first
		linearized eigenvalue satisfies
		\[
		\lambda_1=
		\min_{\substack{0\ne v\in H^1(E)\\v|_{\partial B_N}=0}}
		\frac{\int_E(|\nabla v|^2-f'(U)v^2)+\int_{\partial K_\epsilon}v^2}
		{\int_E v^2}<0 .
		\]
		A minimizer exists by compactness in $L^2(E)$ and weak lower
		semicontinuity of the nonnegative terms, after normalizing $\int_E v^2=1$.
		Its absolute value $\varphi$ is again a minimizer. The equation
		for its first variation is
		\[
		\int_E\nabla\varphi\cdot\nabla\psi+\int_{\partial K_\epsilon}\varphi\psi
		=\int_E(f'(U)+\lambda_1)\varphi\psi
		\quad\text{if }\psi\in H^1(E),\quad\psi|_{\partial B_N}=0 .
		\]
		The coefficient is bounded and the two smooth boundary components
		are disjoint. Each sufficiently small chart therefore has only one type of data.
		Starting with $p=2$, the Dirichlet and Robin estimates \cite{ADN}
		yield $W^{2,p}$ regularity. As in Lemma~\ref{lem:4-1}, the trace bound
		for the Robin term and the embedding into $W^{1,p_1}$ with
		$1/p_1=1/p-1/(2d)$ allow iteration while $p\leq d$.
		For $p>d$ we obtain $\varphi\in C^1(\overline E)$, and interior
		Schauder regularity yields $\varphi\in C^2(E)$.
		We normalize $\max_{\overline E}\varphi=1$. By the strong maximum
		principle $\varphi>0$ inside, and
		\[
		-\Delta\varphi=(f'(U)+\lambda_1)\varphi,\qquad
		\partial_\nu\varphi+\varphi=0\quad\text{on }\partial K_\epsilon,
		\qquad \partial_\nu\varphi<0\quad\text{on }\partial B_N .
		\]
		The last sign follows from Hopf's lemma. The zero trace on
		$\partial B_N$ makes the zero extension across this sphere
		continuous and locally $H^1$.
		
		We choose $0<s<\min_{\overline E}\{U,1-U\}$.
		For any nonnegative compactly supported test $\psi$ on the closed
		exterior, we define
		\[
		\mathcal R(v,\psi)=
		\int_{\Omega_\epsilon}(\nabla v\cdot\nabla\psi-f(v)\psi)
		+\int_{\partial K_\epsilon}v\psi .
		\]
		Integration by parts on $E$ yields
		\[
		\begin{aligned}
			\mathcal R(U\pm s\varphi,\psi)
			&=\pm s\left(\lambda_1\int_E\varphi\psi+
			\int_{\partial B_N}\partial_\nu\varphi\,\psi\right)
			-\int_E R_\pm\psi,\\
			R_\pm&=\pm s\varphi\int_0^1
			\big(f'(U\pm ts\varphi)-f'(U)\big)\,dt .
		\end{aligned}
		\]
		Writing $\omega_{f'}$ for the modulus of continuity of $f'$
		on $[0,1]$, we have
		$|R_\pm|\leq s\varphi\,\omega_{f'}(s)\leq s|\lambda_1|\varphi/2$
		for sufficiently small $s$. The signs in the
		preceding identity show that $U+s\varphi$ is a subsolution and
		$U-s\varphi$ is a supersolution. For every nonnegative test,
		\[
		\mathcal R(1,\psi)
		=-f(1)\int_{\Omega_\epsilon}\psi+\int_{\partial K_\epsilon}\psi
		=\int_{\partial K_\epsilon}\psi\geq0.
		\]
		Since $U+s\varphi\leq1$ by the choice of $s$, Lemma~\ref{lem:2-2}
		yields a solution between $U+s\varphi$ and one.
		For the smaller solution, choose a closed ball in $\Omega_\epsilon$
		disjoint from $\overline{B_N}$ with
		$\lambda_1(B_R)<\min_{0\leq z\leq1/2}f_a(z)/z$, where the
		quotient at zero means $f_a'(0)$. By Lemma~\ref{lem:2-3},
		the zero extension of half its normalized first eigenfunction
		is a weak subsolution. On the ball it lies below $U-s\varphi$,
		since $\varphi=0$ there and $U\geq1/2$. Outside the ball
		$U-s\varphi>0$. A second application of Lemma~\ref{lem:2-2} yields
		a positive solution below $U-s\varphi$. On $E$ the two new
		solutions lie strictly on opposite sides of $U$.
	\end{proof}
	
	\subsection{One reaction for both domains}
	
	\begin{proof}[Proof of Theorem~\ref{thm:1-2}]
		Proposition~\ref{prop:4-1} proves the quotient criterion.
		To construct both examples with the same data, we consider
		$\alpha=1$. We fix an ellipsoid and the reaction $f_*$ from Proposition~\ref{prop:4-2}.
		The unstable solution takes values in $[1/2,1)$. Its equation and
		linearized form depend only on the reaction in this range.
		
		Let $h(s)=s(1+12s)\xi(s)$ where $\xi$ is smooth, equals one on $[0,1/8]$, is
		positive on $[0,1/3)$ and vanishes on $[1/3,\infty)$. For large $L$ we define
		\[
		f_L=f_*+L^2h,\qquad g_L=L^{-2}f_L.
		\]
		Both reactions satisfy \eqref{eqn:1-3}. Indeed $h$ is smooth,
		nonnegative and supported in $[0,1/3]$, with $h(0)=0$ and
		$h'(0)=1$. Hence
		\[
		f_L(0)=f_L(1)=0,\qquad f_L'(0)=f_*'(0)+L^2>0,\qquad
		f_L'(1)=f_*'(1)<0 .
		\]
		On $(0,1)$ we have $f_L\geq f_*>0$, and above one we have
		$f_L=f_*<0$. Multiplication by $L^{-2}>0$ preserves these
		properties and smoothness. Since $f_L=f_*$ on $[1/2,\infty)$,
		the exterior argument applies to $f_L$ with the same unstable
		solution. The quotients satisfy
		\[
		q_0(s)=(1+12s)\xi(s),\qquad
		\left\|\frac{g_L(s)}s-q_0(s)\right\|_{L^\infty(0,1)}
		\leq L^{-2}\|f_*'\|_{L^\infty(0,1)} .
		\]
		Here the quotients are extended continuously to zero.
		We choose $a=1/16$ as the lower amplitude in \eqref{eqn:4-1}.
		This choice is independent of the shift already fixed in $f_*$. Since
		$q_0(1/8)>q_0(1/16)$, a maximizer $B$ on $[a,1]$ lies
		in $(a,1/3)$ and $\min_{[0,B]}q_0>0$. We choose $L$ so large that
		\[
		L^{-2}\|f_*'\|_\infty<\kappa,\qquad L^{-1}<b_0 .
		\]
		By the uniform assertion of Proposition~\ref{prop:4-1}, there
		are two solutions on an epigraph for $g_L$ and $b=1/L$.
		For any $\lambda>0$, the function $u_\lambda(x)=u(x/\lambda)$
		on $\lambda\Omega$ satisfies
		\[
		-\Delta u_\lambda=\lambda^{-2}f(u_\lambda),\qquad
		\partial_\nu u_\lambda+(b/\lambda)u_\lambda=0.
		\]
		We dilate this epigraph by $1/L$. Its new reaction is
		$L^2g_L=f_L$ and the boundary coefficient is one, as on the ellipsoid.
		
		For an arbitrary Robin parameter we choose $\lambda=\alpha$ for both
		examples with coefficient one. The common reaction is $\alpha^{-2}f_L$, and the boundary
		condition is $u+\alpha\partial_\nu u=0$.
	\end{proof}
	
	\section{Power growth on strips and exterior domains}\label{sec:5}
	
	We return to zero Dirichlet data. Throughout Sections 5--8 we assume
	\eqref{eqn:1-4} in place of $f'(0)>0$. For each $\beta>1$ we can take
	$f(s)=s^\beta(1-s)$ on $[0,1]$. Direct differentiation yields
	\[
	f'(s)=\beta s^{\beta-1}-(\beta+1)s^\beta,\qquad f'(1)=-1 .
	\]
	The derivative is H\"older continuous with exponent $\min(1,\beta-1)$.
	For larger arguments we may use the extension described after \eqref{eqn:1-3}.
	
	\subsection{The width of an arch}
	
	We call a positive solution of $-y''=f(y)$ on $(0,L)$ with
	$y(0)=y(L)=0$ an \emph{arch}. Its maximum determines both the length
	$L$ and the solution. The calculation applies under either
	\eqref{eqn:1-3} or \eqref{eqn:1-4}. By Lemma~\ref{lem:2-1}, we have $0<y<1$ in the
	interior. Since $y''=-f(y)<0$, the maximum $B$ is unique. We translate
	the point of maximum to $x=0$. For each $B\in(0,1)$ the initial
	conditions $y(0)=B$ and $y'(0)=0$ determine a unique local solution.
	Since reflection preserves these data and the equation, this solution
	is even. On its decreasing branch we have
	\[
	\frac{d}{dx}\left(\frac{(y')^2}2+F(y)\right)
	=y'(y''+f(y))=0,\qquad
	y'=-\sqrt{2(F(B)-F(y))}.
	\]
	While $y>0$ we have $0<y\leq B$ and
	$|y'|\leq\sqrt{2F(B)}$. We may extend $f$ by zero for negative
	arguments to obtain a locally Lipschitz function. The continuation
	theorem for the system $(y,y')'=(y',-f(y))$ rules out a finite
	endpoint of the solution while $(y,y')$ stays in this compact
	rectangle. For any $x_0>0$ before the first zero, concavity yields
	\[
	y(x)\leq y(x_0)+(x-x_0)y'(x_0),\qquad y'(x_0)<0
	\]
	for $x\geq x_0$ as long as $y$ stays positive. Hence the first zero
	occurs in finite time. By separation of variables the full width is
	\begin{equation}\label{eqn:5-1}
		T(B)=\sqrt{2}\int_0^B\frac{ds}{\sqrt{F(B)-F(s)}}
		=\sqrt{2}\,B\int_0^1\frac{dz}{\sqrt{\int_{Bz}^B f(s)\,ds}}.
	\end{equation}
	The function $T$ is the time map for the Dirichlet problem
	\cite{Schaaf}. By evenness the two zeros are equidistant from
	the maximum, so the maximum on $(0,L)$ occurs at $L/2$. Hence the
	positive Dirichlet equilibria on $(0,L)$ correspond one to one to
	the roots $B\in(0,1)$ of $T(B)=L$.
	
	For $0<b_0\leq B\leq b_1<1$, we define $c=\min_{[b_0/2,b_1]} f>0$. For this
	choice,
	\[
	F(B)-F(Bz)\geq \int_{B(1+z)/2}^B f(s)\,ds
	\geq cB(1-z)/2 .
	\]
	Since $C(1-z)^{-1/2}$ bounds the integrand, dominated convergence proves
	continuity of $T$. Near one we have $f(s)\leq C(1-s)$, so integration yields
	$F(B)-F(s)\leq C(1-s)^2/2$ for $1/2<s<B$. As a result,
	\begin{equation}\label{eqn:5-2}
		T(B)\geq c\int_{1/2}^B\frac{ds}{1-s}
		=c\log\frac1{2(1-B)}\longrightarrow\infty\qquad(B\uparrow1).
	\end{equation}
	
	\begin{proposition}\label{prop:5-1}
		Under \eqref{eqn:1-4}, for every $d\geq1$ and every $L>T(1/2)$,
		the strip $(0,L)\times\mathbb R^{d-1}$ has at least two solutions.
	\end{proposition}
	\begin{proof}
		Let us define $\varepsilon_B=\sup_{0<s\leq B}|f(s)/(As^\beta)-1|$. By the
		assumption at zero, this quantity tends to zero. Integrating the upper and
		lower bounds for $f$, we obtain
		\[
		\left|\frac{(\beta+1)(F(B)-F(Bz))}
		{AB^{\beta+1}(1-z^{\beta+1})}-1\right|
		\leq\varepsilon_B\qquad(0\leq z<1).
		\]
		Since $1-z^{\beta+1}\geq1-z$ for $0\leq z\leq1$, the
		rescaled integrand is bounded by $C(1-z)^{-1/2}$ as soon as
		$\varepsilon_B\leq1/2$. By dominated convergence in \eqref{eqn:5-1}
		we have
		\[
		\lim_{B\downarrow0}B^{(\beta-1)/2}T(B)
		=\sqrt{\frac{2(\beta+1)}{A}}\int_0^1
		\frac{dz}{\sqrt{1-z^{\beta+1}}}\in(0,\infty).
		\]
		In particular, $T(B)\to\infty$ at zero. For every $L>T(1/2)$,
		this limit and \eqref{eqn:5-2} allow us to apply the intermediate
		value theorem on each side of $1/2$. We obtain
		$0<B_-<1/2<B_+<1$ with $T(B_-)=T(B_+)=L$.
		The corresponding arches have different maxima. Their constant extensions in the other coordinates
		satisfy $-\Delta u=-y''=f(y)$.
	\end{proof}
	
	\subsection{A spherical minimum}
	
	The exponent $d/(d-2)$ for $d\geq3$ comes from an exterior
	inequality. Indeed, for $a=2/(\beta-1)$ and $r=|x|>0$ we have
	\[
	-\Delta r^{-a}=a(d-2-a)r^{-a-2},\qquad
	(r^{-a})^\beta=r^{-a-2}.
	\]
	The coefficient is positive exactly when $\beta>d/(d-2)$.
	At equality this test is inconclusive. We use an exterior
	nonexistence theorem that includes the critical exponent.
	
	For weighted quasilinear inequalities, related estimates appear
	in Bidaut-V\'eron and Pohozaev \cite{BP} and in Liskevich,
	Lyakhova and Moroz \cite{LLM}. Kondratiev, Liskevich and Moroz
	\cite{KLM} studied how the critical power depends on the cone.
	Armstrong and Sirakov \cite{ASpower} related it to the fundamental
	solution for fully nonlinear operators.
	
	\begin{lemma}\label{lem:5-1}
		Let $0<u\leq1$ solve $-\Delta u=f(u)$ outside a ball. If $d=2$,
		or if $d\geq3$ and $\beta\leq d/(d-2)$, then $u(x)\to1$ uniformly as
		$|x|\to\infty$.
	\end{lemma}
	\begin{proof}
		The spherical minimum is defined by $m(r)=\min_{|x|=r}u(x)$ for all
		sufficiently large $r$. Since $-\Delta u\geq0$, comparison with a constant on
		each annulus yields
		\[
		m(s)\geq\min\{m(r),m(t)\}\qquad (r<s<t).
		\]
		This inequality implies that $m$ has a limit at infinity. Otherwise, we could
		choose three increasing radii at which $m$ lies above, below and again above
		the midpoint of its lower and upper limits.
		
		If this limit is less than one, we can choose $\theta<1$ such that
		$m(r)\leq\theta$ for all large $r$. For these radii we have
		\[
		f(m(r))\geq c\,m(r)^\beta,\qquad
		c=\inf_{0<s\leq\theta}f(s)s^{-\beta}>0 .
		\]
		The bound applies to $W(x)=m(|x|)$ even if $u$ is close to one
		elsewhere on the sphere. On every compact interval of such radii,
		\[
		|m(r)-m(s)|\leq\max_{\omega\in\mathbb S^{d-1}}
		|u(r\omega)-u(s\omega)|\longrightarrow0
		\quad\text{as }|r-s|\to0
		\]
		by uniform continuity on the corresponding closed annulus.
		We claim that $-\Delta W\geq cW^\beta$ in the viscosity sense
		outside a larger ball. Indeed, let
		$\varphi\in C^2$ touch $W$ from below at $x_0$. We choose a rotation $Q$ such
		that $u(Qx_0)=W(x_0)$. Near $x_0$ we have $\varphi(x)\leq W(x)\leq u(Qx)$ with
		equality at $x_0$. The second derivative test yields
		\[
		-\Delta\varphi(x_0)\geq-\Delta(u\circ Q)(x_0)
		= f(W(x_0))\geq cW(x_0)^\beta .
		\]
		
		The exterior nonexistence theorems of Armstrong and Sirakov
		\cite[Theorems~2.1 and~2.8]{AS} apply to continuous positive
		viscosity supersolutions. The function $g(s)=cs^\beta$ is continuous
		and positive on $(0,\infty)$. For conditions (2.2) and (2.11)
		of that paper we compute
		\[
		\begin{aligned}
			d\geq3:\quad &\liminf_{s\downarrow0}s^{-d/(d-2)}g(s)
			=\liminf_{s\downarrow0}cs^{\beta-d/(d-2)}>0,\\
			d=2:\quad &\lim_{s\to\infty} e^{as}g(s)=\infty
			\quad\text{for every } a>0 .
		\end{aligned}
		\]
		In the first line, the limit equals $c$ at the critical exponent and $+\infty$
		below it. In both cases the cited results exclude a positive supersolution $W$.
		We conclude that $m(r)\to1$. Since $m(|x|)\leq u(x)\leq1$, the convergence is
		uniform.
	\end{proof}
	
	\subsection{Dilation and uniqueness outside an obstacle}
	
	Star-shapedness allows a comparison with dilations about one
	point. For two disjoint balls the geometry changes. Under
	\eqref{eqn:1-3} and the condition
	$\sup_{0<s\leq1}2F(s)/s^2>f'(0)$, Ji and Shuai
	\cite[Theorem~1.1]{JS} proved multiplicity outside two large
	equal balls with a distance between their boundaries chosen
	from $f$. This addresses Question~7(ii) of \cite{BG}. Our example
	outside a single ball uses $f'(0)=0$.
	
	We need a compactly supported subsolution both here and on epigraphs. For large
	$R$ and any center $z$, we use the function of Ji and Wang \cite[(2.4)]{JW}
	defined by
	\begin{equation}\label{eqn:5-3}
		w_z(x)=\frac12\left(1-\frac{|x-z|^2}{R^2}\right)_+^2,\qquad
		\frac{2d}{R^2}\leq\min_{[2/(d+2)^2,\,1/2]} f .
	\end{equation}
	Their proof of the weak inequality $-\Delta w_z\leq f(w_z)$ applies whenever
	$\overline{B_R(z)}\subset\Omega$. It uses only the positivity of $f$ on $(0,1)$
	and the identity $f(0)=0$.
	
	\begin{theorem}\label{thm:5-1}
		Outside a nonempty compact star-shaped obstacle with $C^{2,\gamma}$
		boundary, there is exactly one solution for every $\beta>1$ in dimension
		two and for $1<\beta\leq d/(d-2)$ in dimensions $d\geq3$.
		For every larger $\beta$ in dimensions $d\geq3$, some reaction of that
		order admits at least two solutions outside a ball.
	\end{theorem}
	
	\begin{proof}
		\proofstep{Existence and dilation.}
		We choose the origin at a star center of the obstacle $K$ and write
		$\Omega=\mathbb R^d\setminus K$. If $M\geq1$ and $Mx\in K$,
		then $x=M^{-1}(Mx)\in K$ by star-shapedness. Hence
		$M\Omega\subset\Omega$ and $M\overline\Omega\subset\overline\Omega$
		by continuity. The outward radial rays from any two points of $\Omega$
		meet a common large sphere contained in $\Omega$, so $\Omega$ is connected. It
		contains a closed ball as in \eqref{eqn:5-3}. By Lemma~\ref{lem:2-2}, a
		solution exists between $w_z$ and one. It is positive by the strong minimum
		principle.
		
		Let $u,v$ be solutions in the stated range of uniqueness. By
		Lemmas~\ref{lem:2-1} and \ref{lem:5-1}, both lie below one and tend to
		one at infinity. We define $w_M(x)=v(x)-u(Mx)$ for $M\geq1$.
		On $\partial\Omega$ we have $w_M=-u(Mx)\leq0$. On $\{w_M>0\}$ we have, with $L=\max_{[0,1]}|f'|$,
		\begin{equation}\label{eqn:5-4}
			-\Delta w_M=f(v)-M^2 f(u(Mx))\leq f(v)-f(u(Mx))\leq Lw_M.
		\end{equation}
		
		\proofstep{Comparison near the boundary.}
		In a thin collar $0<\delta(x)<\rho$ we define
		$\psi(x)=\cos(\delta(x)/(2\rho))$, where $\delta$ is the distance to the
		boundary. Since the boundary is compact and smooth, $|\nabla\delta|=1$ and
		$|\Delta\delta|\leq C$. Direct calculation yields
		\[
		-\frac{\Delta\psi}{\psi}
		=\frac{1}{4\rho^2}
		+\frac{\tan(\delta/(2\rho))}{2\rho}\Delta\delta
		\geq\frac{1}{4\rho^2}-\frac{C\tan(1/2)}{2\rho}>L
		\]
		for a fixed small $\rho$. If $w_M\leq0$ on $\{\delta=\rho\}$, then any positive
		maximum of $w_M/\psi$ must lie inside the collar. At such a maximum we would
		have $-\Delta w_M\geq (w_M/\psi)(-\Delta\psi)>Lw_M$, contrary to
		\eqref{eqn:5-4}.
		
		\proofstep{Decreasing the dilation.}
		We choose $\theta<1$ so that $f$ decreases strictly on $[\theta,1]$. By
		convergence at infinity we can choose $R_1$ large enough that
		$v(x),u(Mx)\geq\theta$ for $|x|\geq R_1$ and all $M\geq1$. We also require that
		the open ball of radius $R_1$ contain $K$ and the closed collar.
		On the compact set
		$D=\{\delta\geq\rho,\ |x|\leq R_1\}\cap\Omega$ we have $|x|\geq\rho$ since $0\in
		K$. It follows that
		\[
		\sup_D v<1,\qquad
		\inf_D u(Mx)\geq\inf_{\substack{y\in\Omega\\ |y|\geq M\rho}}u(y)
		\longrightarrow1 .
		\]
		For all large $M$ we have $w_M<0$ on $D$. The preceding comparison applies in
		the collar. Outside $B_{R_1}$, any positive supremum would be attained because
		$w_M\to0$. At that maximum, \eqref{eqn:5-4} and strict decrease of the
		reaction would imply $0\leq-\Delta w_M<0$.
		
		Let $M_*$ be the infimum of the numbers $b>1$ such that $w_M\leq0$ for every
		$M\geq b$. For each $M>M_*$ some such $b$ lies below $M$, so
		$w_M\leq0$. By continuity as $M\downarrow M_*$ we also have
		$w_{M_*}\leq0$. If $M_*>1$, then at any interior point
		of contact we would have
		\[
		0\leq -\Delta w_{M_*}=(1-M_*^2)f(v)<0.
		\]
		We must have $\max_D w_{M_*}<0$. By compactness, the inequality persists for
		$M$ close to $M_*$. The two comparisons outside $D$ would therefore also apply
		for $M$ slightly below $M_*$, contrary to the definition of the infimum. We
		conclude that $M_*=1$ and $v\leq u$. Exchanging $u,v$ proves equality.
		
		\proofstep{Two solutions outside a ball.}
		Suppose $d\geq3$ and $\beta>d/(d-2)$. We define
		\[
		a=\frac2{\beta-1}<d-2,\qquad m=\frac14,\qquad
		c_*=a(d-2-a)m^{1-\beta}>0 .
		\]
		Let $\xi$ be smooth with $0\leq\xi\leq1$, equal to one on $[0,1/2]$
		and zero on $[3/4,\infty)$. For $K_0>0$ we define
		\[
		f_{K_0}(s)=
		\begin{cases}
			\xi(s)\big(c_*s^\beta+K_0(s-m)_+^2\big)+(1-\xi(s))(1-s),
			&0\leq s\leq1,\\
			e^{1-s}-1,&s>1 .
		\end{cases}
		\]
		The derivative at one is $-1$ from both sides. Since $(s-m)_+^2$
		has Lipschitz derivative, $f_{K_0}$ is $C^{1,\min\{1,\beta-1\}}$.
		It has the required signs, and $f_{K_0}(s)=c_*s^\beta$ on $[0,m]$.
		
		For $r\geq1$ the function $u(r)=mr^{-a}$ satisfies
		\[
		-\Delta u=a(d-2-a)mr^{-a-2}=c_*m^\beta r^{-a\beta}
		=f_{K_0}(u).
		\]
		We continue this solution inward. The radial coordinate $t$ and
		the profile $y$ are defined by
		\[
		t=\frac{r^{2-d}-1}{d-2},\qquad
		r(t)=(1+(d-2)t)^{-1/(d-2)},\qquad y(t)=u(r(t)).
		\]
		As $r$ decreases from one to zero, $t$ increases from zero to
		infinity. Since $r'=-r^{d-1}$, we have
		\[
		\begin{aligned}
			y'&=-r^{d-1}u_r,\qquad
			y''=r^{d-1}(r^{d-1}u_r)_r=-r^{2d-2}f_{K_0}(y),\\
			y(0)&=m,\qquad y'(0)=am .
		\end{aligned}
		\]
		In particular $y$ is strictly concave while $0<y<1$. We show that
		for large $K_0$ it returns to $m$ before $t=1$.
		
		Let $F_{K_0}(s)=\int_0^s f_{K_0}(v)\,dv$. While $0<y<1/2$, the
		energy satisfies
		\[
		\begin{aligned}
			E(t)&=\tfrac12(y')^2+r(t)^{2d-2}F_{K_0}(y),\\
			E'(t)&=-(2d-2)r(t)^{3d-4}F_{K_0}(y)\leq0,\\
			E(0)&=\tfrac12a^2m^2+\frac{c_*m^{\beta+1}}{\beta+1}.
		\end{aligned}
		\]
		The initial energy does not depend on $K_0$. For $0\leq t\leq1$
		we have $r(t)^{2d-2}\geq b_*:=(d-1)^{-(2d-2)/(d-2)}>0$.
		As long as $m\leq y<1/2$, we obtain
		\[
		\frac{b_*K_0}3(y-m)^3\leq E(t)\leq E(0),\qquad
		|y'|\leq\sqrt{2E(0)},\qquad
		y''\leq-b_*c_*m^\beta=:-c_1<0 .
		\]
		Choose $K_0$ so large that
		$(3E(0)/(b_*K_0))^{1/3}<\min\{1/2-m,c_1/8\}$.
		These bounds exclude $y=1/2$. The right side of the system for
		$(y,y')$ is locally Lipschitz, so the bounded trajectory continues
		up to $t=1$ unless $y$ returns to $m$ earlier. If $y\geq m$ on
		$[0,1]$, then $y(t)+c_1 t^2/2$ is concave. At the midpoint we
		would have
		\[
		m+\frac{c_1}{8}>y(1/2)
		\geq\frac{y(0)+y(1)}2+\frac{c_1}{8}
		\geq m+\frac{c_1}{8},
		\]
		a contradiction.
		
		At the first return $t_1\in(0,1)$ strict concavity implies
		$y'(t_1)<(y(t_1)-y(0))/t_1=0$. While $y>0$ it now satisfies
		\[
		0<y(t)\leq m+(t-t_1)y'(t_1),\qquad
		|y'(t)|\leq\sqrt{2E(0)}.
		\]
		The same continuation theorem, with $f_{K_0}$ extended by zero
		on the negative axis, ensures a first zero at some finite
		$t_2>t_1$. Hence $r_0=r(t_2)>0$. At $r=1$ the inner and outer
		profiles match in value and first derivative. The radial equation
		then makes their second derivatives equal there. We have a positive
		solution on $r>r_0$ that vanishes at $r_0$ and tends to zero at infinity.
		
		The harmonic function $h(r)=1-(r_0/r)^{d-2}$ satisfies $h(r_0)=0$
		and $-\Delta h=0\leq f_{K_0}(h)$ for $r>r_0$. By
		Lemma~\ref{lem:2-2} there is a solution between $h$ and one.
		It tends to one, so the two solutions are distinct.
		
		To prescribe the leading coefficient $A>0$, let
		$\lambda=\sqrt{A/c_*}$ and $\widetilde f=\lambda^2 f_{K_0}$.
		For either solution $u$ the function $\widetilde u(x)=u(\lambda x)$
		satisfies
		\[
		-\Delta\widetilde u=\lambda^2 f_{K_0}(u(\lambda x))
		=\widetilde f(\widetilde u)\quad (|x|>r_0/\lambda),\qquad
		\widetilde u=0\quad (|x|=r_0/\lambda).
		\]
		Since $\widetilde f(s)=A s^\beta$ on $[0,m]$, this rescaling
		preserves the order and both limits at infinity.
	\end{proof}
	
	\section{The half-space and the plane}\label{sec:6}
	
	We call a solution \emph{low} if $m=\sup u<1$. In this section and
	Sections~\ref{sec:7} and~\ref{sec:8}, we write $p=\beta$ for the
	order in \eqref{eqn:1-4} and $a=2/(p-1)$ for the scaling exponent.
	By \eqref{eqn:1-4} and positivity of the reaction between its zeros, we have
	\begin{equation}\label{eqn:6-1}
		cs^p\leq f(s)\leq Cs^p,\qquad 0\leq F(s)\leq Cs^{p+1}
		\qquad (0\leq s\leq m).
	\end{equation}
	The constants may depend on $m$. We do not assume a power law for $f'$. The
	half-space problem is also useful in the plane, where a sequence of translated
	epigraphs can converge to a half-plane.
	
	\subsection{The half-space profile and large interior balls}
	
	Under sign conditions on the reaction, Dupaigne and Farina
	\cite{DF} obtained half-space symmetry through dimension eleven.
	Beuvin and Farina \cite{BF} also considered unbounded solutions.
	Sciunzi and Vuono \cite{SciVu} studied monotonicity under bounds
	on strips of finite height. Here boundedness allows us to use
	\cite[Theorem~1.3]{QWW} directly.
	
	It is useful to distinguish a power near zero from a power on
	the whole positive axis. For $-\Delta u=u^p$, the work of Gidas
	and Spruck \cite{GS,GSbounds} relates estimates for positive
	solutions to nonexistence in the whole space and in a half-space.
	Farina \cite{Farina} studied stable solutions and solutions of
	finite Morse index. For every $p>1$, the Dirichlet problem for
	this power in a half-space has no positive solution increasing in
	the normal direction \cite{DSS}, and none that is stable outside
	a compact subset \cite{DFP}. For the corresponding questions
	about systems, see \cite{CHZ,LiSouplet}. In our problem the zero
	of $f$ at one permits a bounded increasing profile.
	
	\begin{proposition}\label{prop:6-1}
		In a half-space of any dimension there is exactly one solution.
		On every uniformly smooth epigraph of a finite function there is a
		solution of supremum one. Every solution of supremum one satisfies
		$u(x)\to1$ uniformly as $\delta(x)\to\infty$ and dominates
		each $w_z$ from \eqref{eqn:5-3} with $\overline{B_R(z)}\subset\Omega$.
	\end{proposition}
	
	\begin{proof}
		\proofstep{The half-space.}
		By Lemma~\ref{lem:2-1}, $0<u<1$. We extend $f$ beyond one
		by $f'(1)(1-e^{1-s})$. This extension has bounded derivative
		on $[0,\infty)$ and agrees with $f$ on the range of $u$.
		After a rotation the half-space is $\{(X,t):t>0\}$. For $d\geq2$
		the solution is positive, bounded, classical in the interior and
		continuous with value zero on the boundary. By Qian, Wang and Wei
		\cite[Theorem~1.3]{QWW}, $u(X,t)=P(t)$ and $f(\sup u)=0$.
		In particular, $\sup u=1$ since zero and one are the only
		nonnegative zeros of $f$.
		
		We have $-P''=f(P)$ and $P(0)=0$. These equations also
		describe the problem on the half-line.
		Since $P''=-f(P)<0$, positivity and boundedness imply $P'>0$
		and $P'\to0$. The limit of $P$ must be one, since otherwise $P''$
		would stay below a negative constant for all large $t$.
		Multiplying by $P'$ and integrating from $t$ to infinity,
		we obtain the first integral. Separation of variables yields
		the second formula below.
		\begin{equation}\label{eqn:6-2}
			\tfrac12(P')^2+F(P)=F(1),\qquad
			t=\int_0^{P(t)}\frac{ds}{\sqrt{2(F(1)-F(s))}} .
		\end{equation}
		As the upper endpoint tends to one, the integral diverges because
		$F(1)-F(s)\sim -f'(1)(1-s)^2/2$. It determines a unique global profile with the
		prescribed boundary value. Differentiation verifies the equation.
		
		\proofstep{An epigraph.}
		Let $\Omega=\{(X,t):t>h(X)\}$. We allow vertical segments in the boundary.
		Since the epigraph is open, the height function is upper semicontinuous. It is
		also locally bounded below. Otherwise, for some bounded sequence $X_j$ with
		$h(X_j)\to-\infty$, we could choose interior tangent balls of fixed radius at
		$(X_j,h(X_j))$. A subsequence of their horizontal centers would converge to
		some $Y$. The balls would contain points above $Y$ at arbitrarily negative
		heights, contrary to the finiteness of $h(Y)$. The horizontal projection of the
		boundary is therefore proper. Indeed, above a compact
		$K\subset\mathbb R^{d-1}$, the boundary heights lie between the lower
		and upper bounds for $h$ on a compact neighborhood of $K$.
		
		The ball construction in \cite[Lemma~2.1 and (2.3)]{JW} still works
		here. For every $R>0$ the centers of closed balls of radius $R$ in
		$\Omega$ form
		\[
		\Omega_R=\{(X,t):t>\max_{|Y|\leq R}
		(h(X+Y)+\sqrt{R^2-|Y|^2})\}.
		\]
		The maximum exists by upper semicontinuity. For any compact
		$K\subset\mathbb R^{d-1}$, all points $(X,t)$ with $X\in K$ and
		\[
		t>R+\max_{\operatorname{dist}(Y,K)\leq R}h(Y)
		\]
		belong to $\Omega_R$. In particular, depths tend to infinity as
		$t\to\infty$ locally uniformly in $X$. We can join two centers in
		$\Omega_R$ by going up, crossing above the segment joining their
		projections and coming down. We now fix $R$ as in \eqref{eqn:5-3}.
		For any $z\in\Omega_R$, Lemma~\ref{lem:2-2} provides a positive
		solution between $w_z$ and one.
		
		Suppose $u\geq w_z$ for one such center. Since $u>0$ on the sphere, any point of
		contact in the closed ball lies in its interior. In the ball we have
		\[
		(-\Delta+L)(u-w_z)\geq f(u)-f(w_z)+L(u-w_z)\geq0,
		\qquad L=\max_{[0,1]}|f'|.
		\]
		By the strong minimum principle and strict inequality on the sphere, $u>w_z$
		throughout the closed ball. By compactness, the comparison persists
		for nearby centers. It also passes to limits in $\Omega_R$ by continuity.
		Since $\Omega_R$ is connected, $u\geq w_z$ for every center there. In particular, $u(x)\geq1/2$ whenever $\delta(x)>R$.
		For $s>0$ let $m_s=\inf_{\delta(x)>s}u(x)$ and
		$m_\infty=\lim_{s\to\infty} m_s\geq1/2$.
		We choose $x_j$ with $\delta(x_j)>j$ and $u(x_j)\leq m_j+1/j$.
		On each fixed ball $B_L(0)$, for $j>L$ we have
		\[
		\delta(x_j+y)>j-L,\qquad u(x_j+y)\geq m_{j-L}.
		\]
		Interior estimates yield a subsequential limit on the whole space that
		is at least $m_\infty$ and attains this value at zero. At that minimum we have
		$f(m_\infty)\leq0$, so $m_\infty=1$.
		
		Conversely, suppose $u(x_j)\to1$. Interior and boundary estimates
		in the uniform charts yield $|\nabla u|\leq M$. If $\delta_j=\delta(x_j)$
		stays bounded along a subsequence, choose $y_j\in\partial\Omega$
		with $|y_j-x_j|=\delta_j$. We may assume
		\[
		y_j-x_j\to y,\qquad \delta_j\to |y|=r>0,
		\]
		since $u(x_j)\leq M\delta_j$. Every compact subset of $B_r(0)$ lies
		in $B_{\delta_j}(0)$ for all large $j$. There a subsequence of
		$u(x_j+\cdot)$ converges locally in $C^2$ to a solution $U\leq1$
		with $U(0)=1$. By the strong maximum principle, $U\equiv1$ on
		$B_r(0)$. But for each $0<\lambda<1$,
		\[
		1=U(\lambda y)
		=\lim_j u(x_j+\lambda(y_j-x_j))
		\leq M(1-\lambda)r ,
		\]
		which is impossible as $\lambda\uparrow1$. Hence $\delta_j\to\infty$.
		The same maximum principle on the whole space implies that
		$u(x_j+\cdot)\to1$ locally uniformly. Since $\max w_{x_j}=1/2$,
		we have $u\geq w_{x_j}$ for large $j$, as required.
	\end{proof}
	
	\subsection{The stress tensor and decay in the plane}
	
	For the rest of this section we assume $d=2$. We use $(x,t)$ for the horizontal
	and vertical coordinates. For a positive Dirichlet solution we define
	\[
	S_u=\left(u_xu_t,\ \tfrac12(u_t^2-u_x^2)+F(u)\right),\qquad
	E=|\nabla u|^2+F(u).
	\]
	The vector $S_u$ is the vertical column of the stress tensor
	with potential $-F$ \cite{Alikakos,AF}. Integrating such columns
	along sections leads to Hamiltonian identities \cite{Gui}.
	Here we integrate along a curve that meets the boundary. On the
	boundary of a uniformly smooth epigraph we define $b=-\nu_t\geq0$ and $d\mu=b|\nabla
	u|^2\,dS$.
	
	\begin{lemma}\label{lem:6-1}
		We have
		\[
		\operatorname{div}S_u=0,\quad |S_u|\leq E,\qquad
		S_u\cdot\nu=-\tfrac12 b|\nabla u|^2\quad\text{on }\partial\Omega .
		\]
		Horizontal projection sends $b\,dS$ to Lebesgue measure. If $u$ is
		low, then
		\begin{equation}\label{eqn:6-3}
			u\leq C(1+\delta)^{-a},\qquad
			E\leq C(1+\delta)^{-2-2a}.
		\end{equation}
	\end{lemma}
	\begin{proof}
		The terms $u_xu_{xt}$ cancel in the divergence, leaving
		$u_t(\Delta u+f(u))=0$. The vector $S_u-(0,F(u))$ has length
		$|\nabla u|^2/2$. By substituting $\nabla u=(\partial_\nu u)\nu$ and $F(0)=0$,
		we obtain the stated normal component. Upward invariance implies $\nu_t\leq0$.
		The Jacobian of the horizontal projection on the boundary is $|\nu_t|=b$. Each
		regular value $x$ has exactly one preimage. At a transverse crossing, the
		points immediately above the boundary lie inside the epigraph and those
		immediately below lie outside, so the crossing occurs at $h(x)$. By Sard's
		theorem and the area formula, for every nonnegative Borel function $\psi$ we
		have
		\begin{equation}\label{eqn:6-4}
			\int_{\partial\Omega}\psi\,b\,dS
			=\int_{\mathbb R}\psi(x,h(x))\,dx .
		\end{equation}
		
		For \eqref{eqn:6-3} we use the interior estimate of Souplet
		\cite[Theorem~2, (4.2)--(4.4)]{Souplet}. Pol\'a\v{c}ik, Quittner and
		Souplet \cite{PQS} established earlier decay estimates by means
		of Liouville theorems. Since $m=\sup u<1$,
		we may replace the reaction by the continuous function
		\[
		g(s)=
		\begin{cases}
			f(s),&0\leq s\leq m,\\
			f(m)(s/m)^p,&s>m .
		\end{cases}
		\]
		It is positive for $s>0$. For every $\lambda>0$, by
		\eqref{eqn:1-4} and the formula above, we have
		\[
		\lim_{s\downarrow0}\frac{g(\lambda s)}{g(s)}
		=\lambda^p
		=\lim_{s\to\infty}\frac{g(\lambda s)}{g(s)} .
		\]
		These limits verify regular variation at both ends. In dimension
		two the upper Sobolev exponent in the cited theorem is infinite,
		and condition (4.2) there requires no monotonicity. Since
		$-\Delta u=g(u)$, by \eqref{eqn:6-1} and that estimate we have
		\[
		c u(x)^{p-1}\leq\frac{g(u(x))}{u(x)}
		\leq\frac{C}{\delta(x)^2}.
		\]
		For $\delta(z)=4r\geq4$, let $v(y)=r^a u(z+ry)$ on $B_2$.
		There $\delta(z+ry)\geq2r$. Since $ap=a+2$, we have
		\[
		0<v(y)\leq C,\qquad
		0\leq-\Delta v(y)=r^{a+2}f(r^{-a}v(y))\leq Cv(y)^p\leq C.
		\]
		Interior $W^{2,4}$ estimates and Sobolev embedding yield
		\[
		r^a u(z)+r^{a+1}|\nabla u(z)|
		=v(0)+|\nabla v(0)|\leq C .
		\]
		At depths at least four, the decay bounds follow from $F(u)\leq Cu^{p+1}$ and
		$a(p+1)=2a+2$. At smaller depths we use uniform interior and Dirichlet
		estimates in fixed charts. This proves \eqref{eqn:6-3}.
	\end{proof}
	
	\subsection{A closed contour in the plane}
	
	We choose line segments whose length near the boundary is controlled. By
	\eqref{eqn:6-3}, the integrals of the stress tensor along these segments are
	bounded, so $\mu$ is finite. A sharper estimate on the same segments will show
	that this measure vanishes.
	
	\begin{lemma}\label{lem:6-2}
		On every uniformly smooth planar epigraph of a finite function,
		each solution has supremum one.
	\end{lemma}
	\begin{proof}
		Suppose there is a low solution. The boundary is a single ordered curve, even
		if it contains vertical segments. Indeed, by the proof of
		Proposition~\ref{prop:6-1}, horizontal projection is proper. The part of the
		boundary above $x$ is the closed interval $[\liminf_{y\to x}h(y),h(x)]$, where
		the lower limit includes $y=x$. If the boundary were disconnected, its two
		parts would project to disjoint closed sets covering the real line. The unit
		tangent $(-\nu_t,\nu_x)$ orients the curve so that the horizontal coordinate is
		nondecreasing. We will enclose a compact arc of this curve with at most five
		line segments inside the epigraph.
		
		\proofstep{Horizontal cuts.}
		For large $R$ we need two horizontal cuts at heights $T_+\in[R,2R]$ and
		$T_-\in[-2R,-R]$. For $k\geq1$ we define $H_k(x)=\max_{|y-x|\leq k}h(y)$. This
		maximum is upper semicontinuous because $h$ is upper semicontinuous and the
		interval is a translate of a fixed compact interval. If the interval $I\subset
		[-2R,2R]$ lies in the epigraph at height $t$, the length of the part at depth
		at most $k$ is bounded by
		\[
		L_k(t)=2k+\int_{-2R}^{2R}{\bf1}_{[H_k(x),H_k(x)+k]}(t)\,dx .
		\]
		Indeed, for points farther than $k$ from the ends, the horizontal neighborhood
		of radius $k$ lies in the interval. At such points $H_k(x)\leq t$. If the depth
		is at most the specified radius, comparison with a nearest boundary point
		yields $H_k(x)\geq t-k$. For either interval $J=[R,2R]$ or $[-2R,-R]$, Fubini's
		theorem yields
		\[
		\frac1R\int_J L_k(t)\,dt
		\leq 2k+\frac1R\int_{-2R}^{2R} k\,dx=6k.
		\]
		We require that for every dyadic $k=2^j$, $j\geq0$, the chosen heights satisfy
		\[
		L_k(T_\pm)\leq C_1 k^{3/2}.
		\]
		By Chebyshev's inequality the excluded fraction of each interval is at most
		$(6/C_1)\sum_{j\geq0}2^{-j/2}<1$ for sufficiently large $C_1$.
		For $K=2^m$ with $m\geq0$, on any such interval $I$ at either height we have
		\[
		\int_{I\cap\{\delta>K\}} E\,dx
		\leq C\sum_{j=m}^\infty 2^{-j(2+2a)}L_{2^{j+1}}(T_\pm)
		\leq C K^{-1/2-2a}.
		\]
		Here we used \eqref{eqn:6-3} on each layer $2^j<\delta\leq2^{j+1}$. At depth
		at most one, the length is bounded by $L_1(T_\pm)$ and $E$ is bounded. The
		integral over the whole interval is therefore uniformly bounded.
		
		\proofstep{Vertical cuts.}
		On $[R,2R]$ we choose a maximizer $x_0$ of
		\[
		H(x)-10|x-3R/2|,\qquad H=\min(T_+,\max(T_-,h)).
		\]
		By comparison with the value at $3R/2$, we have $10|x_0-3R/2|\leq T_+-T_-\leq4R$.
		The point $x_0$ is therefore at least $R/10$ from each end. For $H(x_0)<t<T_+$
		we define $s=t-H(x_0)$. If $|y-x_0|<s/40\leq R/10$, then maximality and the
		triangle inequality imply
		\[
		H(y)\leq H(x_0)+10|y-x_0|
		<H(x_0)+s/4=t-3s/4<T_+ .
		\]
		On this interval the upper truncation is inactive. Hence
		$h(y)\leq H(y)<t-s/40$ and $B_{s/40}(x_0,t)$ lies in the epigraph. The
		bound $\delta(x_0,t)\geq s/40$ shows that the energy integral along this side is
		at most
		\[
		C\int_0^\infty(1+s/40)^{-2-2a}\,ds .
		\]
		We choose the left side by reflection.
		
		\proofstep{A bound for the boundary integral.}
		On the right we follow the top segment from $x=0$. We stop at the first point
		with $h\geq T_+$ if we reach it at or before the chosen side. In this case the
		cut ends on the boundary. Otherwise we descend to $H(x_0)=\max(h(x_0),T_-)$. If
		$h(x_0)<T_-$, we continue along the bottom to the left until we reach the first
		point with $h\geq T_-$. Such a point exists because $h(0)>T_-$ for large $R$. We
		repeat this construction on the left by reflection. Upper semicontinuity
		ensures that $\{h\geq T_\pm\}$ is closed, so each stop is well defined.
		
		At a jump, the endpoint of the cut lies on the vertical boundary segment
		because it is a limit of points from the open interval. We join the endpoints
		by the ordered boundary arc between them. At either end we include only the
		part of the vertical segment needed to reach the cut. Each cut lies in
		$\Omega$ except at its contact with the wall.
		The top and bottom cuts have different heights, and the two bottom cuts
		stay on opposite sides of $x=0$. The resulting curve is simple and closed.
		Every point outside $\overline\Omega$ lies on a downward ray that
		misses the contour. It belongs to the unbounded component.
		
		By smoothness, every boundary point is a limit of exterior points. The bounded
		open component therefore lies inside the epigraph, and the two outer normals
		agree along the boundary arc. For fixed $A>0$ and all large $R$, we have
		\[
		T_-<\inf_{[-A,A]}h\leq \sup_{[-A,A]}h<T_+,\qquad A<R .
		\]
		Both ends of the arc lie outside $|x|\leq A$, one on either side.
		By the ordering of the boundary the arc contains the whole part above
		$[-A,A]$.
		
		We denote the boundary arc by $\Gamma_R$ and the union of the cuts by
		$\Sigma_R$. By the divergence theorem and Lemma~\ref{lem:6-1}, we have
		\begin{equation}\label{eqn:6-5}
			\frac12\mu(\Gamma_R)
			=\int_{\Sigma_R} S_u\cdot\nu\,dS
			\leq\int_{\Sigma_R}E\,dS\leq C ,
		\end{equation}
		where $\nu$ points out of the bounded region on each cut. If a segment meets
		the boundary tangentially, we remove a small disk around the point of contact
		before applying the divergence theorem. Small circles meet both regular arcs
		transversely. Indeed, the distance from the junction, as a function of
		arclength along either arc, has one-sided derivative one at the junction. The
		extra integral has absolute value at most $2\pi r\sup E$ on a circle of radius
		$r$ and tends to zero with the radius. Since the arcs eventually contain every
		compact boundary patch, we conclude that $\mu(\partial\Omega)<\infty$.
		
		\proofstep{Limits along the cuts.}
		We claim that $E\to0$ uniformly on the cuts. Otherwise there would be points
		$q_j$ on the cuts tending to infinity with $E(q_j)$ bounded away from zero as
		$R_j\to\infty$. The decay estimate bounds their depths. We translate the
		domains and solutions so that $q_j$ becomes the origin. The signed distance
		functions, positive inside, are $1$-Lipschitz and bounded at zero. Along a
		subsequence they converge locally uniformly to a function $D_*$.
		At each zero of $D_*$, we can find boundary points of the translated domains
		converging to that zero. The common chart radius and uniform $C^{2,\gamma}$
		bounds allow us to extract rotated graphs converging in $C^2$ on smaller
		charts. Locally, $D_*$ vanishes precisely on the limiting graph and has
		opposite signs on the two sides. On the interior side,
		uniform local Dirichlet $W^{2,4}$ estimates apply
		because the solutions and $f(u)$ are bounded. After straightening the
		graphs, compact embedding yields $C^1$ convergence up to the boundary
		on smaller charts along a subsequence. Interior estimates and a diagonal
		choice on compact subsets yield a classical limit $u_*$ on $\{D_*>0\}$
		with zero trace.
		
		Let $D$ be the component containing the origin, or the one adjacent to it if
		the origin is a boundary point. In either case $\partial D\ne\varnothing$.
		Indeed, if $D_*(0)>0$, let $y_j$ be a nearest point on the translated
		boundary. Along a subsequence $y_j\to y$ with $|y|=D_*(0)$. Since the
		signed distance $D_j$ is $1$-Lipschitz and $D_j(y_j)=0$, we have
		\[
		D_j(\lambda y_j)=(1-\lambda)|y_j|
		\quad(0\leq\lambda\leq1),\qquad
		D_*(\lambda y)=(1-\lambda)|y|.
		\]
		Hence $[0,y)\subset D$ and $y\in\partial D$.
		By the lower bound for $E(q_j)$, the limiting solution on $D$ has either a
		nonzero value or a nonzero gradient at the origin. It is positive by the strong
		minimum principle and its supremum is at most $\sup u<1$.
		
		The translated boundary measure tends to zero on each fixed ball. Indeed, for
		every $L>0$ we have
		\[
		\mu(B_L(q_j))\leq
		\mu(\mathbb R^2\setminus B_{|q_j|-L})\longrightarrow0.
		\]
		The normals, gradients and arclength elements converge on each smaller boundary
		patch. Therefore $(-\nu_t)|\nabla u_*|^2$ vanishes there. By Hopf's lemma,
		$\nu_t=0$ on $\partial D$. Every point of $\partial D$ lies on a vertical
		line contained in $\partial D$. Indeed, the intersection with the vertical
		line is closed and it is open in that line by the local graph description.
		If $I$ is the projection of $D$ onto the horizontal axis, then $I$ is an
		open interval. A vertical line meeting $D$ cannot meet $\partial D$, so
		$D=I\times\mathbb R$. The boundary is nonempty, and the half-plane case
		contradicts Proposition~\ref{prop:6-1} since $\sup_D u_*<1$. Only a strip
		of finite width remains possible.
		
		For a strip, no horizontal ray from $(0,\tau)$ with fixed $\tau$ can
		lie in $\{D_*\geq0\}$. Indeed, $0\in\overline I$, and the limiting charts
		have $D_*<0$ immediately outside each wall. A ray crosses such an
		exterior region even if it starts on a wall. Hence no sequence of
		horizontal segments in the translated closed epigraphs starting at
		$(0,\tau_j)$ with $\tau_j$ bounded can have lengths tending to infinity.
		Otherwise a subsequence with fixed direction and $\tau_j\to\tau$ would
		yield such a ray by local uniform convergence of the signed distances.
		
		On the top segment, the distance toward $x=0$ must tend to infinity along this
		sequence. Indeed, for bounded $x$ the depth tends to infinity as
		$T_+\to\infty$. On a vertical side, if $T_+-t$ stays bounded along a
		subsequence, the top segment directly above extends at least $R$ toward
		the middle. On a bottom segment, if the distance to the chosen side
		tends to infinity, we again obtain a horizontal ray.
		
		In the remaining cases, after reflection if needed, we have
		$q_j=(x_j,t_j)$ with
		\[
		|x_j-x_{0,j}|\leq C,\qquad t_j\geq H(x_{0,j}),\qquad
		T_+-t_j\longrightarrow\infty ,
		\]
		where $x_{0,j}$ is the chosen right side. On a bottom segment we use
		$H(x_{0,j})=T_-$. For fixed $\rho>0$ and all large $j$, the depth
		estimate on the side and the Lipschitz bound for signed distance yield
		\[
		D_j(0,\rho)\geq
		\delta(x_{0,j},t_j+\rho)-|x_j-x_{0,j}|
		\geq \rho/40-C .
		\]
		If $\ell$ is the width of $I$, then $D_*(0,\rho)\leq\ell$ because a wall
		lies at distance at most $\ell$ from $(0,\rho)$. Passing to the limit
		and choosing $\rho>40(C+\ell)$ yields a contradiction. These cases also
		cover the endpoints and prove the claim.
		
		\proofstep{Vanishing of the boundary integral.}
		We split each horizontal segment at a fixed dyadic depth $K$. The integral over
		the shallow part tends to zero by uniform convergence and the length bound $C_1
		K^{3/2}$. The integral over the deeper part is uniformly small for large $K$.
		On each vertical side we extend the integrand by zero to all $s>0$,
		where $s=t-H(x_0)$. The bound $C(1+s/40)^{-2-2a}$ permits dominated
		convergence. The total contribution of the cuts therefore tends to zero.
		
		If $K_0$ is the compact part of the boundary above $[-1,1]$, then by Hopf's
		lemma $m_0=\min_{K_0}|\nabla u|>0$. For large $R$, by \eqref{eqn:6-4} we
		have
		\[
		\frac12\mu(\Gamma_R)\geq
		\frac{m_0^2}2\int_{K_0}b\,dS=m_0^2>0.
		\]
		This contradicts \eqref{eqn:6-5}.
	\end{proof}
	
	\subsection{The planar comparison}
	
	\begin{theorem}\label{thm:6-1}
		In dimension two there is exactly one solution for every $\beta>1$
		on every uniformly smooth epigraph of a finite function.
	\end{theorem}
	
	\begin{proof}
		Existence follows from Proposition~\ref{prop:6-1}.
		If $h$ is continuous and $\beta\leq2$, uniqueness follows directly from
		\cite[Theorem~1.1(i)]{JW}, since $f(s)\geq (A/2)s^2$ near zero. In the
		comparison of Ji and Wang, their growth bound (1.5) enters only
		through their interior lower bound (2.1). For every $\beta>1$,
		Lemma~\ref{lem:6-2} and Proposition~\ref{prop:6-1} imply that every
		solution satisfies
		\[
		0<u<1,\qquad \lim_{R\to\infty}\inf_{\delta>R}u=1 .
		\]
		For continuous $h$ we can now apply the argument in
		\cite[Proposition~2.2 and the proof of Theorem~1.1(i)]{JW}.
		We explain the changes needed when $h$ has jumps.
		
		\proofstep{Vertical translates.}
		Fix a ball $\overline{B_R(z)}\subset\Omega$ as in \eqref{eqn:5-3}.
		Its barrier $w_z$ belongs to $C_c^1(\Omega)$ and vanishes near
		$\partial\Omega$. Every solution lies between $w_z$ and one by
		Proposition~\ref{prop:6-1}. Lemma~\ref{lem:2-2} therefore yields
		the least and greatest solutions $u,v$ among all positive solutions.
		As in \cite[(2.5)--(2.11)]{JW}, for $\tau>0$ we compare with
		\[
		U_\tau(y)=u(y+\tau e_2),\qquad
		V_\tau(y)=
		\begin{cases}
			v(y-\tau e_2),& y\in\Omega+\tau e_2,\\
			0,& y\in\Omega\setminus(\Omega+\tau e_2).
		\end{cases}
		\]
		By upward invariance, $U_\tau$ solves the equation in $\Omega$ and
		has nonnegative trace. Local regularity up to the boundary implies
		$U_\tau\in C(\overline\Omega)\cap H^1_{\rm loc}(\overline\Omega)$.
		The shifted ball also lies in $\Omega$, so
		\[
		U_\tau(y)\geq w_{z+\tau e_2}(y+\tau e_2)=w_z(y).
		\]
		By Lemma~\ref{lem:2-2} there is a solution between $w_z$ and $U_\tau$.
		Since $u$ is the least solution, $u\leq U_\tau$.
		
		Since $v\in C(\overline\Omega)\cap H^1_{\rm loc}(\overline\Omega)$
		has zero trace, its extension by zero belongs to
		$C(\mathbb R^2)\cap H^1_{\rm loc}(\mathbb R^2)$. The translate
		$V_\tau$ vanishes on $\partial\Omega$, since $y-\tau e_2\notin\Omega$
		for $y\in\partial\Omega$. For nonnegative $\psi\in C_c^\infty(\Omega)$,
		extended by zero, integration by parts yields
		\[
		\int_\Omega(\nabla V_\tau\cdot\nabla\psi-f(V_\tau)\psi)
		=\int_{\partial\Omega}\psi(y+\tau e_2)\partial_\nu v(y)\,dS(y)
		\leq0 .
		\]
		This holds even along vertical parts of the boundary. By density it
		holds for nonnegative compactly supported $H^1$ tests with zero trace.
		By Lemma~\ref{lem:2-2} there is a solution between $V_\tau$ and one.
		It is positive by the strong minimum principle since $V_\tau\not\equiv0$.
		Hence $V_\tau\leq v$ by the greatest solution property.
		
		For $w=u,v$ we now have $w(y+\tau e_2)\geq w(y)$ for all $y\in\Omega$
		and $\tau>0$. Differentiating the equation and using the limits at
		the ends of each vertical interval, we obtain
		\[
		w_t\geq0,\qquad -\Delta w_t=f'(w)w_t,\qquad
		\int_{h(x)}^\infty w_t(x,t)\,dt=1 .
		\]
		Since $f'(w)$ is bounded and $w_t\not\equiv0$, the strong maximum
		principle yields $w_t>0$ in $\Omega$.
		
		\proofstep{Comparison along a boundary with vertical segments.}
		If $u\ne v$, then $u<v$ by the strong maximum principle. For $w=u,v$ let
		$t_w(x,s)$ be the unique height at which $w=s$ for $0<s<1$. These heights exist
		because the depth tends to infinity with $t$ locally uniformly in $x$.
		Following \cite[(2.14)]{JW}, we define
		\[
		\begin{aligned}
			J(x)&=\int_0^1\!\big[v_x(x,t_v(x,s))-u_x(x,t_u(x,s))\big]\,ds,\\
			G(x)&=\tfrac12(|\nabla v|^2-|\nabla u|^2)(x,h(x)).
		\end{aligned}
		\]
		Local estimates in the uniform charts bound both gradients. By the inverse
		function theorem at positive levels and dominated convergence, $J$ is
		continuous even at a jump of $h$. Hopf's lemma applied to $v-u$ implies $G>0$.
		The function $G$ is measurable and bounded. The proof does not require
		continuity of $G$.
		
		For $\eta\in C_c^\infty(\mathbb R)$, we integrate the divergence of
		$\eta(x)(S_v-S_u)$ below a height $T$ that lies above the graph on
		$\operatorname{supp}\eta$. Since the projection is proper, the region of
		integration is bounded below on this support. By \eqref{eqn:6-4} we obtain
		\[
		\begin{aligned}
			\int_{\Omega\cap\{t<T\}}\eta'(x)(v_xv_t-u_xu_t)\,dx\,dt
			&=-\int_{\mathbb R}\eta(x)G(x)\,dx\\
			&\quad+\int_{\operatorname{supp}\eta}
			\eta(x)(S_v-S_u)(x,T)\cdot e_2\,dx .
		\end{aligned}
		\]
		The vertical segments of the boundary carry weight zero. As $T\to\infty$, both
		solutions tend to one locally uniformly in $x$ and their gradients tend to zero
		by interior estimates. The top integral therefore tends to zero. The
		change of variables $s=w(x,t)$ yields, for $x\in\operatorname{supp}\eta$,
		\[
		\int_{h(x)}^T w_xw_t\,dt
		=\int_0^{w(x,T)}w_x(x,t_w(x,s))\,ds,\qquad
		\int_{h(x)}^\infty |w_xw_t|\,dt\leq\|\nabla w\|_\infty .
		\]
		By dominated convergence we obtain $J'=G$ in distributions.
		In particular, $J$ is locally absolutely continuous
		and strictly increasing, with $\int_{\mathbb R}G\leq2\|J\|_\infty$.
		
		\proofstep{Passage to a limit.}
		We adapt \cite[(2.16)--(2.18)]{JW} by keeping the level $s$ fixed.
		Since $J$ is strictly increasing, at least one of its limits at infinity
		is nonzero. Reflection in $x=0$ replaces $J(x)$ by $-J(-x)$, so we may
		assume $|J(x)|\geq c>0$ for all large positive $x$.
		By upper semicontinuity we can choose a maximizer $x_i$ of $h$ on
		$[i,2i]$. For every fixed $L>0$, by \eqref{eqn:6-4} we have
		\[
		\frac12\int_{\partial\Omega\cap\{|x-x_i|<L\}}
		b\big(|\nabla v|^2-|\nabla u|^2\big)\,dS
		=\int_{x_i-L}^{x_i+L}G(x)\,dx\longrightarrow0 .
		\]
		
		Fix $0<s<1$ and let $q_i^w=(x_i,t_w(x_i,s))$ for $w=u,v$.
		Since $u<v$ and $v_t>0$, we have $t_v(x_i,s)<t_u(x_i,s)$.
		If $M$ bounds both gradients, the zero trace and convergence to one
		at large depths imply $s/M\leq\delta(q_i^w)\leq C_s$.
		From any subsequence we can extract a further subsequence along which
		the pair $(u_i,v_i)=(u,v)(q_i^u+\cdot)$ converges on the limiting component
		$D$ containing zero, as in Lemma~\ref{lem:6-2}. In particular,
		$\partial D\ne\varnothing$, and the limits $U\leq V$ vanish on $\partial D$.
		Since $U(0)=s$, both limits are positive in $D$.
		
		We claim that $U=V$. Otherwise $U<V$ in $D$, and Hopf's lemma implies
		$\partial_\nu V<\partial_\nu U<0$ on $\partial D$. The boundary integrand
		above is nonnegative everywhere by the same lemma for $u,v$. Passing to the
		limit on each compact boundary patch, we obtain
		\[
		(-\nu_t)\big(|\nabla V|^2-|\nabla U|^2\big)=0 .
		\]
		Hence the walls are vertical. As in Lemma~\ref{lem:6-2}, $D$ is a
		half-plane or a strip. Proposition~\ref{prop:6-1} excludes distinct
		solutions in a half-plane. A strip is impossible since
		\[
		h(x)\leq h(x_i)<t_u(x_i,s)\qquad (i\leq x\leq2i).
		\]
		Indeed, a horizontal segment of length at least $i/2$ starts at $q_i^u$
		in one direction, which is excluded by the ray argument in
		Lemma~\ref{lem:6-2}.
		
		To compare the derivatives at the two heights, we need neither a
		bound on their separation nor strict vertical monotonicity of the
		limits. For $r=s/(2M)$ and $y\in B_r(0)$ let
		\[
		W_i(y)=v(q_i^v+y)-u(q_i^u+y),\qquad
		\varepsilon_i=\sup_{B_r(0)}(v_i-u_i).
		\]
		Both arguments lie in $\Omega$. Since $q_i^u$ lies above $q_i^v$,
		upward invariance and $v_t>0$ imply
		\[
		W_i(0)=0,\qquad W_i(y)\leq v_i(y)-u_i(y)\leq\varepsilon_i .
		\]
		By the depth bound, $B_{2r}(q_i^w)\subset\Omega$ for both centers.
		Hence $\overline{B_r(0)}\subset D$ and $\varepsilon_i\to0$ by local
		uniform convergence and $U=V$. Interior Schauder estimates at both
		centers yield $|\partial_{xx}W_i|\leq C_s$ on $B_r(0)$.
		For $0<\rho<r$,
		Taylor's formula yields
		\[
		\rho|\partial_xW_i(0)|-\tfrac12 C_s\rho^2
		\leq\max_{\pm}W_i(\pm\rho e_1)\leq\varepsilon_i.
		\]
		Taking $i\to\infty$ and then $\rho\downarrow0$, we conclude that
		\[
		|v_x(q_i^v)-u_x(q_i^u)|=|\partial_xW_i(0)|\longrightarrow0 .
		\]
		Every subsequence admits this conclusion along a further subsequence.
		The integrand in $J(x_i)$ therefore tends to zero at every $s\in(0,1)$.
		It is bounded by $2M$, so dominated convergence implies $J(x_i)\to0$,
		a contradiction. This proves $u=v$.
	\end{proof}
	
	\section{One epigraph for every power in higher dimensions}\label{sec:7}
	
	We work in $\mathbb R^{n+1}$ with $n=d-1\geq2$ and write $x=(X,t)$.
	The point $X$ is horizontal. Our model is a solution on an annular cylinder that
	decays at both ends. Its vertical translates describe the solution in the different
	rooms. We join the cylinders by narrow passages along the edges of a tree. Each
	cylinder has at least one successor, and changing the relative heights of the
	translates changes the vertical force across each passage.
	
	Dancer \cite{DancerShape} showed how the number of positive
	solutions can depend on the shape of a connected domain close
	to a finite union of balls. In our construction, the rooms
	along each infinite path grow wider. This allows us to find
	solutions of arbitrarily small supremum on one domain.
	
	Although the model depends on the power $p$, the domain can be chosen independently
	of $p$. We use annuli of rational radius and include trees for every such radius in
	our range. Once we know the reaction, we select one tree and choose the heights of
	its translates.
	
	\subsection{A solution in an annular cylinder}
	
	The starting point is a solution on a planar strip. Chen, Chen
	and Wang \cite{CCW} studied symmetry for $-\Delta u+u=g(u)$
	on infinite strips. We obtain symmetry for our pure power
	from a variational problem.
	
	On bounded convex planar domains, Lin \cite{Lin} proved uniqueness
	of a least energy solution of the Lane--Emden equation.
	Damascelli, Grossi and Pacella \cite{DGP} studied the linearized
	equation under symmetry and directional convexity assumptions.
	Two recent preprints prove uniqueness among all positive solutions.
	Chen and coauthors \cite{CLPZZ} treat smooth bounded convex
	planar domains and also prove nondegeneracy. Bartolucci and
	coauthors \cite{BCDT} allow arbitrary bounded convex planar
	domains.
	
	On infinite strips Dancer \cite{DancerStrip} proved a generic
	nondegeneracy result for decaying solutions of
	$-\Delta u=u^p-\lambda u$. For the planar strip with $\lambda=0$
	we need nondegeneracy for every $p>1$. Vertical translation
	produces a nonzero element of the kernel. We show that it spans
	the kernel and that the same property holds on a suitable
	annular cylinder.
	
	\begin{lemma}\label{lem:7-1}
		Let $n\geq2$ and $p>1$. There is a rational $R>20$ with the following
		property. Let $r_\pm=R\pm1$ and $A_R=\{X\in\mathbb R^n:r_-<|X|<r_+\}$.
		On $A_R\times\mathbb R$ there is a positive solution $U$ of
		\[
		-\Delta U=U^p,\qquad U|_{\partial A_R\times\mathbb R}=0
		\]
		which is radial in $X$, even in $t$ and $C^{3,\lambda}$ up to the
		boundary for some $\lambda>0$. The function and its derivatives of
		order at most two decay exponentially as $|t|\to\infty$.
		Every bounded solution of
		\[
		(-\Delta-pU^{p-1})v=0,\qquad v|_{\partial A_R\times\mathbb R}=0
		\]
		is a multiple of $U_t$. Moreover, with $r=|X|$,
		\[
		B(t)=-U_r(r_+,t)>0,\qquad B'(t)<0\quad(t>0).
		\]
	\end{lemma}
	
	\begin{proof}
		\proofstep{A planar strip.}
		On the strip $S=(-1,1)_y\times\mathbb R_t$ we define
		\[
		\mu=\inf\left\{\int_S|\nabla w|^2:
		w\in H^1_0(S),\quad\int_S|w|^{p+1}=1\right\}.
		\]
		We use the Main Theorem of Brasco, Briani and Prinari \cite{BBP}.
		The strip is a proper open subset of the plane and is Steiner
		symmetric in both coordinates. In their notation
		$N=2$, the gradient exponent is $2$ and $2<q=p+1<\infty$.
		By this theorem, there is a nonnegative minimizer $w$. We may choose it even in each
		coordinate and nonincreasing in the absolute value of each coordinate. It decays
		exponentially at infinity. The Euler equation and its normalization read
		\[
		-\Delta w=\mu w^p,\qquad
		W=\mu^{1/(p-1)}w,\qquad -\Delta W=W^p.
		\]
		In particular $\mu>0$, since the nonzero minimizer cannot be constant.
		Since $W$ is bounded, local $W^{2,q}$ estimates for finite $q$
		and Schauder estimates apply up to the two walls. The strong
		maximum principle implies $W>0$.
		Differentiating the equation in $y$ and $t$ shows that $-W_y$ and
		$-W_t$ solve the linearized equation. Each is nonnegative on the
		corresponding half-strip. The lateral condition and decay, respectively, exclude the
		possibility that either vanishes identically there. By the strong maximum principle,
		\[
		W_y<0\quad (y>0),\qquad W_t<0\quad (t>0).
		\]
		
		\proofstep{Estimates at the ends.}
		The same argument applies to the strip and the annular cylinder.
		Suppose $v$ is bounded, has zero lateral data and satisfies
		$-\Delta v=c v$ with $c$ bounded and $c\to0$ uniformly as
		$|t|\to\infty$. We may assume $v\not\equiv0$.
		In the annular cylinder we use $y=|X|-R$. For $0<\nu_0<\theta<\pi/2$ and $T<t<N$,
		let us define
		\[
		P=C\cos(\theta y)\big(e^{-\nu_0(t-T)}+e^{-\nu_0(N-t)}\big).
		\]
		In the annular cylinder we compute
		\[
		\frac{(-\Delta-c)P}{P}
		=\theta^2-\nu_0^2-c+\frac{(n-1)\theta\tan(\theta y)}{R+y}
		\geq\theta^2-\nu_0^2-|c|-\frac{(n-1)\theta\tan\theta}{R-1}.
		\]
		The last term is absent on the strip. If $R$ and $T$ are sufficiently large, then
		the right side is positive. With $C=\|v\|_\infty/\cos\theta$ we have $|v|\leq P$ at
		both ends. For $z=\pm v/P$ we have
		\[
		0=(-\Delta-c)(Pz)=-P\Delta z-2\nabla P\cdot\nabla z
		+z(-\Delta-c)P .
		\]
		At a positive interior maximum of $z$ the right side would be
		positive. Hence $|v|\leq P$ on the slab.
		We let $N\to\infty$ and repeat the argument with the sign of $t$ reversed. This
		yields $|v|\leq C' e^{-\nu_0 |t|}$.
		
		We denote by $I_j(T)$ the part of the strip or cylinder with $|t-T|<j$.
		For every finite $q>n+1$, local interior and boundary estimates yield
		\[
		\|v\|_{W^{2,q}(I_2(T))}
		\leq C_q\big(\|v\|_{L^q(I_3(T))}+\|cv\|_{L^q(I_3(T))}\big)
		\leq C'_q e^{-\nu_0 |T|}.
		\]
		In particular, bounded kernel functions have finite energy.
		For a positive solution with $c=v^{p-1}$, choose
		$0<\lambda<\min\{1,p-1,1-(n+1)/q\}$.
		By the resulting $C^{1,\lambda}$ bound, we have
		\[
		\|\nabla(v^p)\|_{C^{0,\lambda}(I_2(T))}
		\leq C\|v^{p-1}\|_{C^{0,\lambda}(I_2(T))}
		\|\nabla v\|_{C^{0,\lambda}(I_2(T))}
		\leq C'e^{-\nu_0 |T|}.
		\]
		By the Schauder estimates on $I_1(T)$, the same decay holds in $C^{3,\lambda}$.
		
		\proofstep{The strip kernel.}
		We define the linearized operator and its quadratic form by
		\[
		L=-\Delta-pW^{p-1},\qquad
		Q(v)=\int_S\big(|\nabla v|^2-pW^{p-1}v^2\big).
		\]
		The operator has exactly one negative eigenvalue, counted with
		multiplicity. Indeed, $W$ minimizes the Dirichlet integral with
		$\int_S|w|^{p+1}$ fixed at $\int_S W^{p+1}$. Let $v\in H^1_0(S)$
		satisfy $\int_S W^p v=0$. The curve
		\[
		W_s=\left(\frac{\int_S W^{p+1}}{\int_S|W+s v|^{p+1}}\right)^{1/(p+1)}
		(W+s v)
		\]
		has $W_0'=v$, where primes denote derivatives with respect to $s$.
		Since $p+1>2$ and $H^1_0(S)\subset L^{p+1}(S)$, we may
		differentiate the constraint twice. At $s=0$ this yields
		\[
		\int_S \nabla W\cdot\nabla W_0''
		=\int_S W^p W_0''=-p\int_S W^{p-1}v^2.
		\]
		By minimality, we obtain
		\[
		0\leq\left.\frac12\frac{d^2}{ds^2}\int_S|\nabla W_s|^2\right|_{s=0}
		=Q(v),\qquad Q(W)=(1-p)\int_S W^{p+1}<0.
		\]
		The free Dirichlet Laplacian on $S$ has lower bound $\pi^2/4$.
		Its operator domain is $H^2(S)\cap H^1_0(S)$ by the strip
		Dirichlet estimate. Every $L^2$ eigenfunction of the operator with bounded potential
		belongs to $H^2(S)$ and is bounded by the planar Sobolev embedding.
		Multiplication by $W^{p-1}$ is compact from $H^1_0(S)$ to $L^2(S)$
		by Rellich compactness on bounded strips and uniform decay on the tails.
		By invariance of the essential spectrum under relatively compact
		perturbations \cite{Kato}, the essential spectrum of $L$ lies in
		$[\pi^2/4,\infty)$. The min--max principle now proves the claim and
		shows that the eigenvalue zero, with eigenfunction $W_t$, is isolated.
		
		On $t>0$ we define $Z=-W_t$ and on $y>0$ we define $Z=-W_y$. On either half-strip, the ground state
		identity \cite{PT} reads
		\[
		\int\big(|\nabla v|^2-pW^{p-1}v^2\big)
		=\int Z^2|\nabla(v/Z)|^2 .
		\]
		We apply this identity to smooth functions $v_i$ of compact
		support converging in $H^1_0$ to a Dirichlet kernel function $v$
		on the half-strip. On every compact subset $Z$ is bounded below
		by a positive constant, so $v_i/Z\to v/Z$ in local $H^1$.
		The left side tends to zero. Hence $\nabla(v/Z)=0$ and $v/Z$ is
		constant.
		Now $-W_t$ is Dirichlet on the upper half-strip, while $-W_y>0$ at
		$y=1$ by Hopf's lemma. Hence the kernel odd in $t$ is spanned by $W_t$.
		There is no kernel odd in $y$.
		
		It remains to exclude a nonzero kernel function $Y$ even in both variables.
		Since $LY=0$ and $LW=(1-p)W^p$, integration yields $\int_S W^pY=0$. In particular,
		$Y$ changes sign. We show that it has exactly two nodal domains.
		To see this, let $Y_i$ be $Y$ restricted to one nodal domain and zero elsewhere.
		On a positive component we restrict $(Y-\epsilon)_+$ to that component. By decay and
		the lateral condition, this function has compact support in the component. As
		$\epsilon\downarrow0$, dominated convergence for the functions and gradients implies
		$Y_i\in H^1_0(S)$. On a negative component we use $-Y$. Testing $LY=0$ with $Y_i$
		yields $Q(Y_i)=0$.
		If there were three nodal domains, we could choose a nonzero
		linear combination $Z_0$ of $Y_1,Y_2$ orthogonal to the negative
		eigenspace.
		Since $\nabla Y_i=\mathbf1_{\{Y_i\ne0\}}\nabla Y$ almost
		everywhere, the cross term vanishes and $Q(Z_0)=0$.
		On the orthogonal complement of the negative eigenspace the form
		is nonnegative, so the spectral theorem implies $LZ_0=0$. Its vanishing on a third open domain contradicts
		unique continuation for bounded potentials \cite{Aron}.
		
		Let $a=2/(p-1)$ and $\Psi=aW+yW_y+tW_t$. By differentiating the family $\lambda^a
		W(\lambda y,\lambda t)$ at $\lambda=1$, we obtain $L\Psi=0$ in the interior since
		$a+2=ap$. On $y=\pm1$ we have $W=W_t=0$, so $\Psi=\partial_\nu W$. By Green's
		identity,
		\[
		0=\int_S(Y L\Psi-\Psi LY)
		=\int_{\partial S}\partial_\nu W\,\partial_\nu Y .
		\]
		The end terms vanish by exponential decay.
		If $\partial_\nu Y$ vanished on an entire wall, the extension by zero across that
		wall would be a weak solution with bounded potential. By \cite{Aron}, we would have
		$Y=0$.
		Since $\partial_\nu W<0$ and both functions are even in both variables,
		there are $0<t_1<t_2$ where $\partial_\nu Y(1,t_i)$ have opposite signs.
		
		The interior sign of $Y$ near $(1,t_1)$ is also its sign near $(-1,t_1)$.
		It has the opposite sign near $(1,\pm t_2)$. Each sign has only one component. We
		join the two points of each pair by a simple arc whose interior lies in that
		component. We can start and end each arc with a short inward normal segment since
		each open component is polygonally connected and we can remove loops. In a rectangle
		tall enough to contain both arcs, their endpoints alternate on the boundary. By the
		Jordan curve theorem the arcs must cross. This contradiction proves $\ker L=\mathbb
		R W_t$.
		
		\proofstep{From a strip to an annulus.}
		With $\epsilon=1/R$ we seek a solution of the strip equation
		\[
		\mathcal A(\epsilon,u)
		=-u_{yy}-u_{tt}-\frac{(n-1)\epsilon}{1+\epsilon y}u_y-(u_+)^p=0 .
		\]
		We restrict to functions even in $t$ in both $H^2(S)\cap H^1_0(S)$ and $L^2(S)$.
		The map is $C^1$ for $|\epsilon|<1/2$. Indeed $H^2(S)$ embeds into
		$L^\infty(S)$ and the derivative of $(s_+)^p$ is uniformly continuous
		on bounded intervals. A modulus $\omega$ for this derivative bounds
		the $L^2$ remainder by $\omega(\|v\|_\infty)\|v\|_2$ for an increment $v$.
		The derivative in $u$ at $(0,W)$ is invertible on these spaces by the
		kernel computation, the spectral gap and the Dirichlet $H^2$ estimate.
		The implicit function theorem provides an even solution $U_R$ for
		all sufficiently large $R$, depending continuously on $1/R$.
		We have $U_R\to W$ in $H^2$ and uniformly. We multiply the
		equation by $(1+y/R)^{n-1}$ and test the divergence form with
		$U_R^-=\max\{-U_R,0\}$. We obtain
		\[
		-\int_S (1+y/R)^{n-1}|\nabla U_R^-|^2
		=\int_S (1+y/R)^{n-1}(U_R)_+^p U_R^-=0 .
		\]
		By the strong maximum principle, $U_R>0$. In the cylinder we define
		$U(X,t)=U_R(|X|-R,t)$.
		For each fixed $R$ the strip Sobolev estimate yields
		\[
		\sup_{I_1(T)}U_R\leq C\|U_R\|_{H^2(I_1(T))}
		\longrightarrow0\qquad (|T|\to\infty),
		\]
		since $U_R\in H^2(S)$. The preceding estimates at the ends
		therefore apply to $U$ and to every bounded solution of the
		linearized equation.
		
		\proofstep{Angular modes.}
		On bounded annuli, nonradial elements of the kernel can lead to
		bifurcation from a radial solution \cite{Garaizar,GGPS}. In the
		annular cylinder we choose $R$ so that no mode of positive degree
		belongs to the kernel.
		
		A spherical harmonic of degree $l$ has eigenvalue
		$\lambda_l=l(l+n-2)$ on $\mathbb S^{n-1}$.
		Let $m=(n-1)/2$ and $g=(1+y/R)^m$. The identity
		\[
		g\left(-\partial_{yy}-\frac{2m}{R+y}\partial_y\right)(g^{-1}v)
		=-v_{yy}+\frac{m(m-1)}{(R+y)^2}v
		\]
		transforms the weighted operator in degree $l$ to
		\[
		L_R(\lambda_l)=-\partial_{yy}-\partial_{tt}-pU_R^{p-1}
		+\frac{m(m-1)+\lambda_l}{(R+y)^2}
		\quad\text{on }L^2(S).
		\]
		The difference $L_R(0)-L$ is a multiplication operator whose norm tends to zero.
		By the strip kernel calculation, the first three min--max values
		of $L$ are $-\kappa,0,c$ with $\kappa,c>0$. Those of $L_R(0)$
		differ by at most $\|L_R(0)-L\|$. Since $g(U_R)_t$
		is a nonzero element of its kernel, $L_R(0)$ has one negative eigenvalue
		$-\kappa_R$ and simple kernel for large $R$. Here $\kappa_R\to\kappa>0$.
		
		By the Rayleigh quotient and the strong maximum principle, we may choose a positive
		eigenfunction for the negative eigenvalue. Simplicity implies that it is even in
		$t$, so the form of $L_R(0)$ is nonnegative on the odd subspace. By odd reflection,
		$g(U_R)_t$ minimizes the Dirichlet Rayleigh quotient on $t>0$.
		Its absolute value is also a minimizer, hence strictly positive
		by the strong maximum principle. The sign of $(U_R)_t$ must be
		negative because $U_R$ is positive and decays at infinity.
		We apply Hopf's lemma at $r=r_+$ to $U$ and to $-U_t$ for $t>0$. We obtain $B>0$ and
		$B'=-U_{rt}<0$ for $t>0$.
		
		For real $\lambda\geq0$ let $\mu_R(\lambda)=\inf\operatorname{spec} L_R(\lambda)$.
		For $h>0$ the Rayleigh quotient yields
		\[
		\frac{h}{(R+1)^2}\leq\mu_R(\lambda+h)-\mu_R(\lambda)
		\leq\frac{h}{(R-1)^2}.
		\]
		The second min--max value is at least $\lambda/(R+1)^2$.
		For $\lambda>0$, a kernel can therefore occur only at the unique zero $b(R)$ of
		$\mu_R$. By the same inequality, we have
		\[
		\kappa_R(R-1)^2\leq b(R)\leq \kappa_R(R+1)^2.
		\]
		For fixed $R$ the bound on increments at radius $R'$ implies
		\[
		\frac{|b(R')-b(R)|}{(R'+1)^2}
		\leq |\mu_{R'}(b(R))-\mu_R(b(R))|
		\leq \|L_{R'}(b(R))-L_R(b(R))\| .
		\]
		The last norm tends to zero as $R'\to R$, since the difference
		is multiplication by a function tending uniformly to zero. It follows that
		$b$ is continuous, and the lower bound for $b(R)$ implies
		$b(R)\to\infty$.
		Its range on every sufficiently large half-line contains an open interval
		avoiding the closed discrete set $\{\lambda_l:l\geq1\}$.
		The inverse image of that open interval contains a rational $R>20$.
		For this $R$, every bounded kernel function is in $L^2$ by the decay
		estimate. Its spherical harmonic coefficients therefore vanish in all
		positive degrees. This leaves only the vertical translation in degree zero.
	\end{proof}
	
	\subsection{The horizontal arrangement of the rooms}
	A \emph{room} is a horizontal annulus. A \emph{passage} is a short
	round tube joining two outer spheres. The arrangement of the rooms in $\mathbb R^n$
	determines the horizontal slices of our smooth epigraph in $\mathbb R^{n+1}$ over a
	long range of heights.
	We use $\langle z\rangle=(1+|z|^2)^{1/2}$.
	
	We enumerate the pairs $(R_j,\eta_j)$ of rational $R_j>20$ and $\eta_j=2^{-l}$,
	where $l\geq10$ is an integer. Each pair occurs infinitely often. Let $E_j$ be the
	unit vector of angle $2^{-j}$ in the first two horizontal coordinates, $j\geq1$. Let
	$N_j$ be the vector obtained by rotating it through $\pi/2$ in this plane. We define
	\[
	K_j=2^{j+20},\qquad D_j=\tfrac32\,2^{m_j},\qquad
	m_j>(K_j+R_j+\eta_j^{-1}+j)^{1000}
	\]
	with strictly increasing integers $m_j$. We can increase the initial
	$m_1$ when a uniform estimate requires it.
	For $i>j$,
	\[
	|E_i-E_j|\geq (2/\pi)(2^{-j}-2^{-i})
	\geq 2^{-j}/\pi>64/K_j+64/K_i .
	\]
	It follows that the spherical caps of Euclidean radius $64/K_j$ about $E_j$ are
	disjoint. Each tree lies well inside its cap of directions.
	
	\proofstep{One tree.}
	We omit the index $j$. The root at level zero has weight one. At each level $k$
	divisible by $K$, including zero, the first vertex of largest weight has two
	children, each of half its weight. Every other vertex has a single child of the same
	weight. At levels without a split all vertices have a single child. We order the
	children according to the order of their parents, keeping the children of a split
	consecutive. Let $\pi_v$ denote the weight of $v$ and $N(k)$ the number of vertices
	at level $k$. Each split halves a largest weight, so the ratio of the largest to the
	smallest weight stays at most two. Since the weights at each level sum to one, we
	obtain
	\[
	\begin{aligned}
		N(0)&=1,\quad N(k)=2+\lfloor(k-1)/K\rfloor\quad(k\geq1),\\
		\frac1{2N(k)}&\leq\pi_v\leq\frac2{N(k)},\qquad
		\sum_{v'\ {\rm child\ of}\ v}\pi_{v'}=\pi_v .
	\end{aligned}
	\]
	The children of $v=(k,i)$, $0\leq i<N(k)$, have indices $i$ or $i+1$
	at level $k+1$. Each nonroot vertex has just one parent.
	
	Let $r_\pm=R\pm1$ and $A_R=\{r_-<|X|<r_+\}$. We define
	\[
	\begin{aligned}
		w_k&=\log(D+k), & L&=2r_++12\eta,\\
		P_v&=D E+Lw_k\big((k-i)E+iN\big), & A_v&=P_v+w_k A_R .
	\end{aligned}
	\]
	Here $N$ without an argument denotes the second unit vector. A room $A_v$ has
	thickness $2w_k$. A large initial distance $D$ separates the scales of the
	smoothing, the passage and the room. For example, $w_k\geq(\log 2)m_j$, so
	\begin{equation}\label{eqn:7-1}
		K+R+\eta^{-1}\leq C w_k^{1/1000},\qquad
		\frac{R}{\eta w_k}\leq Cw_k^{-998/1000},\quad
		\frac{\sqrt{w_k}}{\eta w_k}\leq Cw_k^{-499/1000}.
	\end{equation}
	These bounds are uniform even when $R_j$ is unbounded.
	
	Let $J_k=D+Lkw_k$. In the closed outer ball of $A_v$ we have
	\[
	\left|\frac{X}{|X|}-E\right|
	\leq \frac{2|X-J_k E|}{J_k}
	\leq \frac{2L w_k}{J_k}\left(\sqrt2\,i+\frac{r_+}{L}\right).
	\]
	Since $i\leq1+k/K$ and $Lkw_k/J_k\leq1$, this bound is at most
	\[
	\frac{2\sqrt2}{K}+(2\sqrt2+1)\frac{Lw_k}{J_k}<\frac4K .
	\]
	Indeed $Lw_k/J_k\leq K^{-2}$ for $k\leq K^2$ by the size of $D$,
	and $Lw_k/J_k\leq1/k$ otherwise. The same calculation with
	$r_++1$ in place of $r_+$ places the enlarged balls inside
	the cap of radius $8/K$. These balls contain the passages
	incident to the room for all sufficiently large $m_1$.
	In particular, near a room or its passages,
	\[
	\langle X\rangle\asymp J_k,\qquad
	\log(2+\langle X\rangle)=w_k+O(1+\log L+\log w_k)=(1+o(1))w_k .
	\]
	Here we used $D+k\leq J_k\leq Lw_k(D+k)$.
	All these limits are uniform as $D+k\to\infty$.
	
	\proofstep{Separation.}
	In the coordinates $E,N$ we write $b=(k-i,i)$ and $b'=(l-i',i')$ for two lattice
	points with $l\geq k$. We have
	\[
	\begin{split}
		P_{v'}-P_v&=Lw_l(b'-b)+L(w_l-w_k)b,\\
		|b|(w_l-w_k)&\leq k\log\big(1+(l-k)/(D+k)\big)
		\leq l-k\leq\sqrt2\,|b'-b|.
	\end{split}
	\]
	If $|b'-b|\geq\sqrt2$, the clearance between the outer balls is at least
	\[
	\sqrt2 L(w_l-\sqrt2)-2r_+w_l
	\geq L\big((\sqrt2-1)w_l-2\big)\geq\tfrac14Lw_l .
	\]
	If $|b'-b|=1$, then $l=k+1$ and $b'-b$ is one of the two
	positive coordinate vectors. Since $(k+1)(w_{k+1}-w_k)\leq1$,
	\[
	P_{v'}-P_v=Lw_k(b'-b)+O(L).
	\]
	The unit direction is $E+O(1/w_k)$ or $N+O(1/w_k)$. The gap
	between the poles is
	\begin{equation}\label{eqn:7-2}
		l_e=|P_{v'}-P_v|-r_+(w_k+w_{k+1})
		=12\eta w_k+O(R).
	\end{equation}
	In particular $l_e/(\eta w_k)\to12$ by \eqref{eqn:7-1}.
	Directions to distinct nearest neighbors at one vertex differ by angles
	bounded below. The gap between trees is much larger than a room.
	Indeed for directions $u,u'$ in different caps of radii $8/K_j,8/K_{j'}$,
	\[
	|r u-r'u'|^2=(r-r')^2+rr'|u-u'|^2,\qquad
	|u-u'|\geq c\max\{K_j^{-1},K_{j'}^{-1}\}.
	\]
	The first term controls radii that differ by at least a factor of two, and the
	second controls comparable radii. In both cases we use \eqref{eqn:7-1}.
	Only finitely many rooms meet a compact set since $D_j\to\infty$ and
	$J_k\to\infty$ with $k$ on each tree.
	
	\proofstep{Passages and rounding.}
	We join two outer spheres only if the corresponding vertices form an edge $e$ of the
	tree. The joining tube has radius $h_e=\eta w_k$ and follows the line of centers. At
	one end we take coordinates $(s,z)\in\mathbb R\times\mathbb R^{n-1}$ in units of
	$h_e$, with the origin at the pole and $s$ pointing into the tube. The local model
	consists of the half-space $s<0$ joined to the tube $|z|<1$, $s\geq0$.
	In the $(s,|z|)$ plane we round the corner outwards by a smooth arc from $(0,2)$ to
	$(1,1)$, tangent to both straight rays to all orders. For example, let $\alpha$ be a
	smooth angle increasing from $0$ to $\pi/2$ on $[0,1]$, flat at both ends, with
	$\alpha(1-u)=\pi/2-\alpha(u)$. The arc is defined by
	\[
	(s,|z|)=(0,2)+
	\frac{\displaystyle\int_0^v(\sin\alpha(u),-\cos\alpha(u))\,du}
	{\displaystyle\int_0^1\sin\alpha(u)\,du},\qquad 0\leq v\leq1 .
	\]
	At either end the actual outer sphere has radius $b\geq r_+/\eta$
	in these units. Its local graph is $s=f(z)=-b+\sqrt{b^2-|z|^2}$.
	We map the flat model to this sphere by
	\[
	(s,z)\longmapsto(s+\xi(s)f(z),z)\qquad (|z|<3).
	\]
	We define $\xi$ by convolving $\min\{1,(3/2-|s|)_+\}$ with a smooth even nonnegative
	kernel of integral one supported in $(-1/8,1/8)$. This choice ensures that
	$\xi(0)=1$, $\operatorname{supp}\xi\subset(-2,2)$ and $|\xi'|\leq1$.
	For $|z|\leq3$ we have
	\[
	|f(z)|=\frac{|z|^2}{b+\sqrt{b^2-|z|^2}}\leq\frac9b,\quad
	\|f\|_{C^j}\leq C_j/b,\quad 1+\xi'(s)f(z)>\tfrac12 .
	\]
	The map is invertible, and all local inverse derivatives are uniformly bounded.
	For $2\leq|z|<3$ its wall agrees with the original sphere, so we can
	leave that sphere unchanged outside the chart.
	We reflect this construction at the other end. The tube is straight
	at distances greater than $2h_e$ from both poles. Since
	$10h_e<l_e<14h_e$, every added point lies within $18h_e$ of
	each pole. No third vertex is a nearest lattice neighbor of
	both endpoints. For at least one endpoint the preceding
	clearance estimate separates its ball from the third ball by
	at least $L\max\{w_k,w_{k'}\}/4$, where $k'$ is the level of
	the third vertex. Since $18h_e<w_k/4$, no third room or
	passage disjoint from the two vertices can reach the added
	part. Passages sharing an endpoint are separated by their
	different directions there. Let $\omega$ be the union of the
	resulting horizontal open sets.
	
	\proofstep{Two chart scales.}
	The walls of $\omega$ admit smooth charts of scale $\eta w_k$ near each room of
	level $k$. After rescaling and rotation, the chart radii have a common positive
	lower bound and derivatives of each fixed order have a common upper bound. Indeed,
	the rounded arc is fixed up to the change of coordinates just described. The gap in
	\eqref{eqn:7-2} is at least $10h_e$, even where a passage is absent.
	Changes at distinct poles on the same room are disjoint by the angular separation.
	In units of $h_e$ about a passage midpoint, the gap estimate \eqref{eqn:7-2} and
	the bounds on $f$ imply local smooth convergence as $\eta\to0$ at fixed $R$.
	We denote the limiting domain by $\mathcal N$. With axis pointing toward
	the child it consists of the half-spaces beyond the planes $s=\pm6$
	joined by the unit tube with the specified rounding.
	
	We also need charts at scale $w_k$ near spherical patches away from
	possible contacts. A possible contact is the pole facing any occupied
	nearest lattice neighbor, including one with no joining edge.
	Take units of $w_k$ centered at $P_v$ and fix $R$. Let the other
	center be $be$, $|e|=1$, and the two outer radii be $r=r_+$ and $r'$.
	For $|Y|=r$ and $|Y-re|\geq\delta$, $0<\delta\leq1$, we have
	\[
	|Y-be|-r'
	=\frac{(b-r)^2-(r')^2+(b/r)|Y-re|^2}{|Y-be|+r'}
	\geq c_R\delta^2
	\]
	because $b-r\geq r'$.
	The inner sphere is two units from its outer sphere. All added parts lie within
	$C_R\eta$ of the corresponding poles. For small $\eta$ a ball of radius
	$c'_R\delta^2$ centered on this patch meets only its own sphere. For $\eta$ bounded
	below, the smaller charts already suffice. This proves the assertion for fixed
	$R,\delta$.
	
	\subsection{From the horizontal rooms to a smooth epigraph}
	
	We need the horizontal slices to change very little over the range of heights used
	in the construction. To control the geometry at larger heights, we assign different
	heights to successive shells. For the exterior volume estimate we define
	\[
	\begin{aligned}
		S(X)&=\langle X\rangle^{20}, & \mathcal C&=\{|t|<S(X)\},\\
		s(X)&=\sqrt{\log(2+\langle X\rangle)}, &
		\rho(x)&=\log(e^{B_0}+\langle x\rangle).
	\end{aligned}
	\]
	The constant $B_0\geq1$ is adjustable and has no effect on the domain.
	
	\begin{lemma}\label{lem:7-2}
		There is a smooth epigraph $\mathcal D$ with the following properties.
		\begin{enumerate}
			\item The epigraph is uniformly smooth and asymptotically flat.
			For all $x\in\mathbb R^d$ and all sufficiently large $B_0$,
			\[
			|B_{C_1\rho(x)}(x)\setminus\mathcal D|
			\geq\theta |B_{C_1\rho(x)}(x)|
			\]
			with $C_1,\theta>0$ independent of $B_0$.
			\item In $\mathcal C$ the epigraph agrees with $\omega\times\mathbb R$
			except within horizontal distance $Cs(X)$ of $\partial\omega$.
			In either of the preceding wall charts the actual wall is a perturbation
			tending to zero in scaled $C^3$ at horizontal infinity.
			In particular, when $\eta\to0$ with fixed $R$, rescaling by $\eta w_k$ about a
			passage midpoint yields local $C^3$ convergence to $\mathcal N\times\mathbb R$ for
			vertical centers in the central band.
			\item On the true walls in this band, with outward normal $\nu$,
			\[
			0<-\nu_t\leq C\langle X\rangle^{-1000}.
			\]
		\end{enumerate}
		The estimates in (ii) and (iii) hold also with $S$ replaced by any
		fixed larger multiple at sufficiently large $|X|$.
		Vertical planes through the passage midpoints perpendicular to the
		axes, restricted to the passages, cut $\mathcal D\cap\mathcal C$ into
		cells indexed by the vertices. Each cell consists of the perturbed
		room and its incident half passages between the caps $t=\pm S(X)$.
	\end{lemma}
	
	\begin{proof}
		\proofstep{The horizontal shells.}
		We adjust the sphere of radius $2^l$, $l\geq1$, to cross nearby room
		walls at angles bounded away from zero.
		For each $j$ with $D_j<2^l$, let $\mu_{jl}$ be the midpoint of two successive
		numbers $D_j+Lkw_k$, $k\geq0$, chosen so that it is closest to $2^l$ among these
		midpoints. Either choice works in a tie.
		We choose a smooth cutoff $\chi$ equal to one on $[0,8]$, zero on
		$[16,\infty)$ and between zero and one. For $\vartheta=X/|X|$ in
		$|\vartheta-E_j|\leq16/K_j$ we replace $2^l$ by the radial function
		\[
		b_l(\vartheta)=2^l+\chi(K_j|\vartheta-E_j|)
		\left(\frac{\mu_{jl}}{\vartheta\cdot(E_j+N_j)}-2^l\right).
		\]
		Elsewhere $b_l=2^l$.
		Only finitely many disjoint changes occur on each sphere.
		
		We estimate the change in radius. We have
		\[
		0\leq(k+1)w_{k+1}-kw_k-w_k
		=(k+1)\log(1+(D_j+k)^{-1})\leq1.
		\]
		For the interval containing $2^l$ we have $k\leq2^l$, and
		$|\mu_{jl}-2^l|\leq C L(l+1)$.
		As $m_j<l$ we have $K_j+R_j\leq l^{1/1000}$.
		Hence $L(l+1)2^{-l}=o(K_j^{-1})$ uniformly over these caps.
		The denominator differs from one by at most $16\sqrt2/K_j$.
		Differentiating the cutoff up to order two yields
		\[
		\left|2^{-l}b_l-1\right|\leq C/K_j,\qquad
		2^{-l}|\nabla_{\mathbb S} b_l|\leq C,\qquad
		2^{-l}|\nabla_{\mathbb S}^2 b_l|\leq CK_j .
		\]
		The first bound holds with $C=32$ for large $m_1$ by the
		denominator estimate. Since $K_j\geq2^{21}$, the interfaces
		are nested with gaps comparable to $2^l$.
		The parametrization $\vartheta\mapsto b_l(\vartheta)\vartheta$
		has least tangential stretch at least $b_l\geq2^{l-1}$, and
		its second derivatives in fixed sphere charts are bounded by
		$C2^l(1+l^{1/1000})$. On angular balls of radius
		$c/(1+l^{1/1000})$ the change of differential is therefore
		at most $2^{l-2}$ for small $c$. Projection onto the tangent
		plane provides charts of radius $c'2^l/(1+l^{1/1000})$ with
		uniform scaled second derivative bounds. No distant angular part
		enters a smaller chart, by the identity for $|r u-r'u'|^2$
		above. These radii are much larger than $s(X)$ there.
		A sphere with $2^l<D_j$ does not meet tree $j$ since $2^l\leq2D_j/3$.
		
		\proofstep{Angles at a crossing.}
		Over the rooms, a modified interface is the plane
		$(E+N)\cdot X=\mu_{jl}$. At level $k$ the left side at the center
		is $D+Lkw_k$. Only the two levels defining the midpoint meet the plane.
		In fact its distance from either center at those levels, divided by
		the corresponding width, is
		\[
		\frac{L\big((k+1)w_{k+1}-kw_k\big)}{2\sqrt2\,w_{k+i}}
		=\frac{r_++6\eta+O(R/w_k)}{\sqrt2},
		\qquad i=0,1 .
		\]
		For any other level $l'$, monotonicity of $w_k$ implies
		\[
		\frac{|D+Ll'w_{l'}-\mu_{jl}|}{L}
		\geq
		\begin{cases}
			(l'-k-1)w_{l'}+w_k/2,& l'\geq k+2,\\
			(k-l'+1/2)w_{l'},& l'\leq k-1 .
		\end{cases}
		\]
		In particular the distance exceeds $1.4Lw_{l'}/\sqrt2$, since
		$w_k/w_{k+2}\to1$ uniformly. This is larger than the outer
		radius plus the length of any incident passage.
		The unit plane normal has absolute dot product with either spherical
		normal at a crossing equal to the distance from the center divided
		by the radius. This is at most $0.9$ for both $r_+$ and $r_-$ since $R>20$.
		
		At a passage between the two middle levels the axial component of
		the unit plane normal is $1/\sqrt2+O(1/w_k)$.
		The midpoint of the poles differs from the midpoint of the centers
		by $r_+(w_{k+1}-w_k)/2=o(h_e)$.
		Consequently the plane crosses only the straight part of this tube.
		Indeed the poles are at distance $(6+o(1))h_e$ from their
		midpoint, and the rounded ends extend at most $2h_e$ axially
		and $2h_e$ transversely toward the plane. Their distance from
		the plane is at least
		\[
		\left(\frac{6-2}{\sqrt2}-\frac2{\sqrt2}+o(1)\right)h_e>h_e.
		\]
		On the straight part the normal to the tube is perpendicular to
		the axis. Its absolute dot product with the plane normal is at
		most $1/\sqrt2+o(1)$. All other passages miss the plane by
		the preceding level estimates. These angle bounds, with $0.95$
		in place of $0.9$, also apply when the two faces come within
		$O(s(X))$ of each other. On a sphere this changes the bound
		on the dot product by at most $O(s(X)/(r_-w_k))$, and the
		rounded ends remain out of range since $s(X)=o(h_e)$.
		
		\proofstep{The preliminary step function.}
		We call the innermost region shell zero. Shell $l\geq1$ lies between interfaces $l$
		and $l+1$. On each shell we define
		\[
		T_l=\exp(10^6\,4^l),\qquad
		H(X)=\begin{cases}-T_l & X\in\omega,\\ T_l & X\notin\omega.\end{cases}
		\]
		Since $|X|\leq 2^{l+2}$ on shell $l$, we have
		\[
		\langle X\rangle^2\leq 17\cdot4^l,\qquad
		T_l\geq \exp(10^4\langle X\rangle^2).
		\]
		The preliminary epigraph $E_0$ is defined by $t>H(X)$.
		The values of $H$ on the interfaces do not affect the
		integrals below. Near the
		interface between shells $l$ and $l+1$, write
		\[
		A=\{X\in\omega\},\qquad B=\{X\text{ on the outer side}\},
		\qquad C_j^\pm=\{t>\pm T_j\}.
		\]
		We view these conditions as subsets of space. Away from the
		faces, direct substitution yields
		\[
		E_0=
		\begin{cases}
			A\cap\big(C_l^-\cup(B\cap C_{l+1}^-)\big),&t<0,\\
			A\cup C_{l+1}^+\cup(B^c\cap C_l^+),&t>0 .
		\end{cases}
		\]
		For one shell alone, the two formulas reduce to $A\cap C_l^-$
		and $A\cup C_l^+$. The order of the shell inequalities will
		matter when we smooth the steps.
		
		\proofstep{Smoothing the steps.}
		Let $K_0$ on $\mathbb R^n$ and $j_0$ on $\mathbb R$ be the probability
		densities proportional to $(1+|z|^2)^{-N_*}$ and $(1+t^2)^{-N_*}$,
		respectively, where $N_*=10^5(n+1)$. We define
		\[
		\mathcal K(z,\tau)=K_0(z)j_0(\tau),\quad
		\mathcal K_b(q)=b^{-d}\mathcal K(q/b),\quad
		J_0(u)=\int_{-\infty}^u j_0(\tau)\,d\tau .
		\]
		With $s=s(X)$ we define
		\[
		\begin{aligned}
			V(X,t)&=(\mathcal K_{s(X)}*\mathbf1_{E_0})(X,t)\\
			&=\int_{\mathbb R^n} s^{-n}K_0((X-Y)/s)J_0((t-H(Y))/s)\,dY,\quad
			\mathcal D=\{V>1/2\}.
		\end{aligned}
		\]
		The scale is evaluated at the point $(X,t)$ only.
		For fixed $X$, the limits as $t\to\pm\infty$ are $1$ and $0$,
		respectively. Also,
		\[
		V_t=\int_{\mathbb R^n}s^{-d}K_0((X-Y)/s) j_0((t-H(Y))/s)\,dY>0.
		\]
		It follows that $\mathcal D=\{t>h(X)\}$ for a finite smooth function $h$.
		The domain is connected since any compact horizontal segment is
		contained in the domain after raising it high enough.
		
		We record the derivative bounds needed for large slopes.
		If $k_m(q)=c_m(1+|q|^2)^{-N_*}$ in dimension $m=n$ or $1$, then
		\[
		\nabla\log k_m(q)=\frac{-2N_* q}{1+|q|^2},\qquad
		b\partial_b\log\big(b^{-m}k_m(q/b)\big)
		=-m+\frac{2N_*|q/b|^2}{1+|q/b|^2}.
		\]
		Both expressions are bounded. Repeated differentiation of these rational functions
		yields
		\[
		b^{|\alpha|+j}|\partial_q^\alpha\partial_b^j \mathcal K_b(q)|
		\leq C_{\alpha,j} \mathcal K_b(q).
		\]
		Since $|D^i s|\leq C_i s\langle X\rangle^{-i}$ for $i\geq1$, we can apply the chain
		rule to the convolution and to the positive formula for $V_t$. We obtain
		\begin{equation}\label{eqn:7-3}
			|D^i V|\leq C_i s^{-i}\quad(i\geq1),\qquad
			|D V_t|\leq C V_t/s .
		\end{equation}
		The factor $V_t$ in the second estimate is essential.
		
		On the level $V=1/2$ we claim that
		\begin{equation}\label{eqn:7-4}
			|\nabla V|\geq c/s .
		\end{equation}
		Suppose the bound fails along a sequence $x_i=(X_i,t_i)$ with
		$V(x_i)=1/2$, $|X_i|\to\infty$ and $s_i|\nabla V(x_i)|\to0$,
		where $s_i=s(X_i)$. We examine $E_i'=(E_0-x_i)/s_i$.
		
		On every fixed ball in the rescaled variables, the shell
		interfaces have gaps tending to infinity. Wherever a wall is
		present, its chart radius in these variables tends to infinity
		by \eqref{eqn:7-1}. Each of the individual conditions $A,B$
		therefore converges along a subsequence, away from a possible
		limiting plane, to a half-space, the empty set or the whole
		space. In detail, if the nearest face is at distance $O(s_i)$,
		take its nearest point as origin and let $b_i$ be its chart
		scale. The scaled graph over the tangent plane has height
		bounded by $C(s_i/b_i)|z|^2$ for bounded tangential $z$, with
		$s_i/b_i\to0$. We pass to limits of the normals and the
		rescaled base points. If the distance divided by $s_i$ tends
		to infinity, the condition is constant on each fixed ball for
		large $i$, after passing to a subsequence. The same alternatives hold for the height inequalities. At
		most one of the four horizontal planes at heights $\pm T_l$
		and $\pm T_{l+1}$ can occur in the limit, since
		$\min\{2T_l,T_{l+1}-T_l\}/s_i\to\infty$.
		
		When $t_i/s_i$ stays bounded, only $A$ matters on each fixed
		ball. Otherwise we pass to a subsequence with
		$t_i/s_i\to\pm\infty$ and use the corresponding formula for
		$E_0$. In either case $\mathbf1_{E_i'}$ converges almost
		everywhere to $\mathbf1_{E_\infty}$, where $E_\infty$ is
		obtained by unions and intersections of the limiting conditions.
		By dominated convergence,
		\[
		\int_{E_\infty}\mathcal K(-q)\,dq=\tfrac12 .
		\]
		Hence the limit is neither empty nor full, up to null sets.
		
		The inward normals of the nonconstant half-spaces are linearly
		independent. Indeed at most two horizontal normals occur, with
		absolute dot product at most $0.95$ by the angle estimates, and
		the only possible additional normal is vertical. In the
		positive-height formula we use the inward normal of $B^c$.
		There is a unit vector $e$ with positive dot product with every
		one of these normals, obtained by solving the linear system
		with all right sides one and normalizing. In the direction $e$
		each half-space is an epigraph of an affine function. Unions
		and intersections correspond to minima and maxima, so $E_\infty$
		is a Lipschitz epigraph up to a null set.
		
		At $x_i$ we separate the derivative at a fixed scale
		from the derivative of the scale and obtain
		\[
		s_i\nabla V(x_i)
		=\int_{E_i'}\nabla \mathcal K(-q)\,dq+O(|\nabla s(X_i)|)
		\longrightarrow \int_{E_\infty}\nabla \mathcal K(-q)\,dq.
		\]
		Here the scale derivative bound follows from
		$b|\partial_b\mathcal K_b|\leq C \mathcal K_b$ and $|\nabla s(X_i)|\to0$.
		We write the limit epigraph as $\{z+u e:z\perp e,\ u>g(z)\}$.
		Integration along $e$ yields
		\[
		\int_{E_\infty} e\cdot\nabla \mathcal K(-q)\,dq
		=\int_{e^\perp}\mathcal K(-z-g(z)e)\,dz>0,
		\]
		contrary to the assumed failure. For bounded horizontal points,
		\eqref{eqn:7-4} follows from $V_t>0$ and continuity of $h$.
		In units of $s$, the bounds \eqref{eqn:7-3} and \eqref{eqn:7-4} allow us
		to apply the implicit function theorem with uniform constants. Since $\inf s>0$, the
		resulting smooth charts also include charts of fixed size.
		
		The normalized gradient of the height is
		$\nabla h/\sqrt{1+|\nabla h|^2}=-V_X/|\nabla V|$ on the level.
		Near any such point, we define $G=-V_X/|\nabla V|$. We have
		$|\partial_{X_i}G|\leq2|D^2 V|/|\nabla V|$ and
		$|\partial_t G|\leq2|D V_t|/|\nabla V|$.
		Since $h_i=-V_{X_i}/V_t$, we obtain
		\[
		\left|\partial_{X_i}\big[G(X,h(X))\big]\right|
		\leq\frac{2|D^2V|}{|\nabla V|}
		+\frac{2|D V_t|\,|V_{X_i}|}{|\nabla V|\,V_t}
		\leq C/s(X)\longrightarrow0 .
		\]
		This proves \eqref{eqn:1-5}, even where $|\nabla h|$ is large.
		
		\proofstep{Accuracy in the central band.}
		For $|t|\leq C S(X)$ we compare $V$ with
		\[
		V_0(X)=\int_\omega s^{-n}K_0((X-Y)/s)\,dY .
		\]
		We have, for $0\leq i\leq4$ and $|X|$ sufficiently large,
		\begin{equation}\label{eqn:7-5}
			s^i|D^i(V-V_0)|
			\leq C_i\left(e^{-c\langle X\rangle^2}
			+(s/\langle X\rangle)^{2N_*-n}\right)
			\leq C_i'\langle X\rangle^{-5000}.
		\end{equation}
		Indeed the difference is the convolution with
		$\mathbf1_{E_0}-\mathbf1_{\omega\times\mathbb R}$.
		At $|Y-X|\leq\langle X\rangle/2$ this difference vanishes for
		$|t'|<T_l$ in the shell of $Y$, where
		$T_l\geq\exp(c\langle X\rangle^2)$. The first bound in parentheses follows by
		integrating the vertical tail. Elsewhere we integrate $r^{n-1-2N_*}$ for $r>\langle
		X\rangle/(2s)$ to obtain the second.
		Scaled derivatives obey the same estimates by the kernel bounds.
		At horizontal distance $>Cs$ from the wall, $V_0$ differs from
		$\mathbf1_\omega$ by at most $\int_{|z|>C}K_0(z)\,dz<1/4$
		for large fixed $C$. This proves the assertion about membership.
		On the boundary $\nu=-\nabla V/|\nabla V|$, so
		\[
		0<-\nu_t=V_t/|\nabla V|\leq C\langle X\rangle^{-5000}.
		\]
		
		\proofstep{Convergence of the wall charts.}
		Let $b$ be either wall scale at a horizontal center $P$.
		We measure lengths in units of $b$ and rotate coordinates $(Y,u_n)$ so that
		$\omega$ lies locally above $u_n=f(Y)$ in a chart of fixed radius.
		The $C^5$ norm of $f$ is bounded. In these units let
		$\varepsilon=s(P)/b\to0$ and evaluate $V_0$ at
		$u_n=f(Y)+\varepsilon u$, $|u|\leq C$. Let $\gamma=s(X)/s(P)$ at this point. By the
		derivative bounds for $s$ and the relation $b=o(\langle P\rangle)$, we have
		$\gamma\to1$ locally in $C^3$ and $\partial_u\gamma=O(\varepsilon)$.
		We extend $f$ smoothly outside a smaller chart with uniformly bounded $C^5$ norm.
		Since $K_0$ is radial, the formula for the extended graph is
		\[
		\begin{aligned}
			V_0&=\int_{\mathbb R^{n-1}}\int_{-\infty}^{a(Y,u,z')}
			K_0(z',z_n)\,dz_n\,dz'+o(1),\\
			a(Y,u,z')&=\frac{u}{\gamma}
			+\int_0^1\nabla f(Y-\tau\varepsilon\gamma z')\cdot z'\,d\tau .
		\end{aligned}
		\]
		The error from extending the chart is $o(1)$ through three derivatives. The
		discarded points stay a fixed scaled distance away, so the error in derivatives of
		order $i$ is at most
		$C\varepsilon^{-i}\varepsilon^{2N_*-n}$ for $0\leq i\leq3$.
		The derivatives of $a$ through order three are bounded by
		$C(1+|z'|)^4$. For example,
		\[
		\partial_u a
		=\frac1\gamma-\frac{u\partial_u\gamma}{\gamma^2}
		-\varepsilon\partial_u\gamma\int_0^1
		\tau D^2f(Y-\tau\varepsilon\gamma z')[z',z']\,d\tau .
		\]
		For any derivative of the integral of positive order up to three,
		the differentiated integrand is bounded by the integrable function
		$C(1+|z'|)^{12}(1+|z'|^2)^{-N_*}$. In particular, uniformly on
		bounded $u$,
		\[
		\partial_u V_0
		=\int_{\mathbb R^{n-1}} K_0(z',u+\nabla f(Y)\cdot z')\,dz'+o(1)
		\geq c>0 .
		\]
		For the limit, we use the formula for $a$ on bounded regions of $z'$ and control the
		remaining integral by the integrable tail. For the lower bound we restrict to
		$|z'|\leq1$ and use the uniform bound on $\nabla f$.
		In these coordinates the error \eqref{eqn:7-5} and its first
		three derivatives, including scaled vertical derivatives, are
		$O((1+b/s)^3\langle P\rangle^{-5000})=o(1)$.
		By the membership estimate, the level $1/2$ lies between two fixed values of $u$ of
		opposite signs. The implicit function theorem yields a unique $u$ with bounded $C^3$
		norm in the tangential and scaled vertical variables. It follows that the scaled
		wall displacement $\varepsilon u$ tends to zero in $C^3$.
		This proves (ii). In particular the limiting passage is
		$\mathcal N\times\mathbb R$.
		
		\proofstep{Collars and cuts.}
		We verify that smoothing preserves the specified cells.
		For $P\in\partial\omega$ in tree $j$, we define $b(P)=\eta_j\log(2+\langle
		P\rangle)$, which is comparable to $\eta_j w_k$.
		Let $N(P)$ be the horizontal outer normal.
		The normal coordinates
		\[
		(P,r)\longmapsto P+rN(P),\qquad |r|<\epsilon b(P)
		\]
		are injective for some fixed $\epsilon>0$ and have a uniformly
		bounded inverse differential in physical units. Indeed, in units
		of $b(P)$ there is a single wall chart of fixed radius at $P$.
		In tangent coordinates its normal map has orthogonal differential
		at the origin. The uniform second derivative bounds on the wall
		make this differential vary by at most $1/2$ on a smaller convex
		parameter neighborhood. By integration along segments, the map has a lower Lipschitz
		bound of $1/2$ there. If two normal segments meet, consider the base point with
		larger scale $b$. Both points and both segments lie within distance $2\epsilon b$ of
		that base point, so they lie in the same neighborhood for small $\epsilon$.
		
		By the local $C^3$ estimates and change of coordinates, the true
		wall is a normal graph $P+d(P,t)N(P)$. Its local descriptions agree
		by uniqueness on the normal segments. On $|t|\leq4S(P)$,
		\[
		|d|\leq Cs(P),\quad |\nabla_P d|=o(1),\qquad
		|d_t|=\left|\frac{\nu_t}{\nu_X\cdot N(P)}\right|
		\leq C\langle P\rangle^{-1000}.
		\]
		Here the first two estimates are uniform as the trees recede.
		The last identity follows by taking the scalar product of
		$(d_t N,1)$ with $\nu$.
		
		We choose smooth cutoffs $\chi=1$ near zero, supported in $(-1,1)$,
		and $\psi=1$ on $[-2,2]$, supported in $(-4,4)$.
		At each height we change the normal coordinate to
		\[
		r'=r+\chi\big(r/(\epsilon b(P))\big)\psi(t/S(P))d(P,t).
		\]
		Outside the collars the map is the identity. Since $s(P)/b(P)=o(1)$,
		$\partial_r r'=1+O_\epsilon(s/b)\geq1/2$ and the endpoints are fixed.
		The change of variables is therefore a horizontal diffeomorphism at every height.
		Its differential differs from the identity by at most
		\[
		C_\epsilon\left(|\nabla_P d|+
		(1+|\nabla b|)s/b+s|\nabla S|/S\right)=o(1),
		\]
		using $|D N|\leq C/b$, $|\nabla b|\leq C$ and the inverse chart bound.
		A tube is straight for more than the collar width on either
		side of its midpoint. Its wall normal there has zero axial
		component, so the map preserves the axial coordinate near the
		middle cut. The cut disk stays in its plane and its rim moves
		to the perturbed wall.
		
		We denote the new horizontal point by $X=X(Y,t)$.
		In the collars $S(X)/S(P)=1+o(1)$ since $b(P)=o(\langle P\rangle)$.
		For fixed $Y$ the two cap equations $t\mp S(X(Y,t))=0$ therefore
		have roots near $\pm S(Y)$, and all roots must be there.
		In these neighborhoods $\psi=1$ and
		\[
		\frac{d}{dt}\big(t\mp S(X(Y,t))\big)
		=1\mp\nabla S(X)\cdot X_t
		=1+O(\langle P\rangle^{19-1000})>0 .
		\]
		Each cap is a single smooth graph $t=t_\pm(Y)$ over the
		reference cell. The map carries each reference wall to the
		actual wall between these caps and preserves its interior side.
		The membership estimate outside the collars excludes any other
		changes. If $G_v$ is the horizontal room with its incident half
		passages, the corresponding cell is therefore the image of
		$G_v\times(0,1)$ under
		\[
		(Y,\lambda)\longmapsto (X(Y,t),t),\qquad
		t=(1-\lambda)t_-(Y)+\lambda t_+(Y).
		\]
		This also proves its connectedness.
		
		All the smallness bounds on the trees for this fixed band can be imposed
		by starting with $m_1$ sufficiently large depending on $n$.
		Indeed \eqref{eqn:7-1} and the small-scale chart bounds are uniform
		over the enumeration. The central band estimate away from the trees
		also leaves no extra component in a bounded region.
		For $|Y-X|\leq10s(X)$ and $|X|\geq20s(X)$ we have
		$T_l\geq\exp(2500\langle X\rangle^2)>S(X)+10s(X)$ on the
		shell containing $Y$. Otherwise $|X|<20s(X)$ implies
		$\langle X\rangle<100$ by the formula for $s$. In this range
		we only need
		\[
		T_l\geq T_0=\exp(10^6)>100^{20}+10\sqrt{\log 102}
		>S(X)+10s(X).
		\]
		If this horizontal neighborhood misses $\omega$, the contributions
		to $V$ in the band come only from the tails $|z|>10$ or $|\tau|>10$.
		Their total contribution is less than $1/2$. Indeed, by polar integration for either
		normalized density $k_m$, we have
		\[
		\int |z|^2 k_m(z)\,dz=\frac{m}{2N_*-m-2},\qquad
		\int_{|z|>10}k_m(z)\,dz\leq\frac{m}{100(2N_*-m-2)} .
		\]
		
		\proofstep{Exterior volume.}
		For an arbitrary $x=(X,t)$ let $r=\rho(x)$.
		We choose $C_2>200$ large and take the horizontal ball $B'$ of
		radius $C_2r$ centered at $X+3C_2 r e$. Here $e=X/|X|$ for $X\ne0$
		and $e$ is any unit vector otherwise.
		Throughout this ball $\langle Y\rangle\asymp\langle X\rangle+C_2r$.
		For $|t'-t|<r$ the shell heights near $Y$ satisfy
		\[
		T_l\geq\exp(c\langle Y\rangle^2)\gg e^r+r\geq|t|+r
		\]
		for all sufficiently large $B_0$.
		Indeed $r\geq B_0$ and the same lower bound holds within
		$10s(Y)=o(\langle Y\rangle)$ of $Y$.
		By the tail estimate just proved, each such $(Y,t')$ lies outside
		$\mathcal D$ whenever $\operatorname{dist}(Y,\omega)>10s(Y)$.
		
		Let $b_*=\log(2+\langle X\rangle+C_2 r)$. For large $B_0$ at
		fixed $C_2$ we have $b_*\leq2r$ and
		$s(Y)=O(\sqrt{b_*})=o(b_*)$ uniformly. Nearby rooms have
		$w_k\in[b_*/2,2b_*]$. We claim that each ball of radius $40b_*$
		in $B'$ contains a ball of radius $b_*/2$ outside the indicated
		thickening of $\omega$. If the center is farther than $b_*$
		from $\omega$, take the smaller concentric ball.
		Otherwise find a nearby point $P$ on a room $A_v$. A passage
		requires moving at most one additional width to reach that annulus.
		In particular the center is within $b_*+2w_k$ of $P$.
		Move from $P$ toward $P_v$ by $6w_k$ to $P'$. Since $R>20$,
		\[
		|P'-P_v|+w_k\leq(r_+-5)w_k=(r_- -3)w_k .
		\]
		By the separation bounds, $B_{w_k}(P')$ lies inside the inner hole and is clear of
		all other rooms and passages.
		It contains the required ball, since $w_k\geq b_*/2$ and
		$b_*+9w_k<40b_*$.
		
		We choose a maximal disjoint family of balls of radius $40b_*$
		with centers in the concentric half of $B'$. The doubled balls
		cover that half, so the family has size at least
		$(C_2r/(160b_*))^n$. Each contributes horizontal measure at least
		$|B^n_1|(b_*/2)^n$ outside $\mathcal D$ on every indicated slice.
		Here $B^n_1$ denotes the horizontal unit ball.
		Since $B'\times(t-r,t+r)\subset B_{(4C_2+1)r}(x)$, integration yields
		\[
		|B_{(4C_2+1)r}(x)\setminus\mathcal D|
		\geq 2r\, |B^n_1|(C_2r/320)^n.
		\]
		This proves (i) with $C_1=4C_2+1$ and a positive $\theta$
		independent of $B_0$.
	\end{proof}
	
	\section{Small solutions on the fixed graph}\label{sec:8}
	
	We keep the domain $\mathcal D$ fixed. Vertical translation in each room produces a
	kernel in the limiting linear problem. By removing this direction, we can solve a
	projected linear equation. The corresponding nonlinear problem has one extra
	coefficient per room. We adjust the relative heights of the profiles until all these
	coefficients vanish. Two lengths enter the estimates. A room at level $k$ has width
	of order $w_k$ in the original variables, while its opening has radius $\eta w_k$.
	The identities
	\[
	ap=a+2,\qquad
	-\Delta_x\big[w_k^{-a}U((x-Q_v)/w_k)\big]
	=w_k^{-a-2}U^p((x-Q_v)/w_k)
	\]
	explain the scale of the approximate solution. Here $a=2/(p-1)$ and $Q_v$ denotes
	the center of the translate. We use the equation only inside a straight cylinder
	since the extension by zero across the wall need not satisfy it.
	
	Malchiodi \cite{Malchiodi} adjusted the positions of ground
	states in $\mathbb R^n$ to balance their interactions.
	Berestycki, Graham and Wei \cite{BGW} accounted for the force
	from a Dirichlet boundary in problems with bistable and field
	nonlinearities. Here the interaction between two adjacent rooms
	depends on the difference of their heights. We compute it on
	a section through the middle of the passage.
	
	\subsection{Heights, weights and projections}
	
	We use $n=d-1\geq2$, $p=\beta>1$ and $a=2/(p-1)$, and define
	$\sigma=n-2-2a$. In the nonlinearity we take the positive part
	of a signed argument before raising it to a power.
	
	For $p>1$, let $R$ and $U$ be the rational radius and solution from
	Lemma~\ref{lem:7-1}. We call a tree $j$ with this radius $R$ the active
	tree. All sums and sequences indexed by vertices and edges refer to this tree. Along
	any sequence with $\eta=\eta_j\to0$ we have $j\to\infty$. For each available $\eta$
	we can choose $j$ arbitrarily large. Constants may depend on $R,p,n$ and the fixed
	domain. The estimates as $\eta\to0$ hold uniformly over the choice of tree and the
	offsets below.
	
	Let $0<B_\xi<\infty$ be fixed. The constants and the upper bound on $\eta$ may depend on
	$B_\xi$. We assign each directed edge $e$ an independent offset
	$\xi_e\in[-B_\xi,B_\xi]$. The root has height zero. For a child $v'$ of $v$ at level
	$k+1$ we define
	\[
	t_{v'}=t_v-\xi_e w_k,\qquad Q_v=(P_v,t_v).
	\]
	There is exactly one path to each vertex, so $|t_v|\leq B_\xi k w_k$.
	We specify a continuous function $\tau_\xi$ of $X$ whose values
	track the heights near the active tree. In the horizontal domain
	$\omega$ of Section~\ref{sec:7}, use the value $t_v$ on the
	part of the tree in room $v$. In the passage from $v$ to $v'$ let
	$s_e$ denote the signed distance from the middle plane, positive
	toward $v'$. We use $t_v$ for $s_e\leq-h_e$, $t_{v'}$ for
	$s_e\geq h_e$ and
	\[
	\frac{h_e-s_e}{2h_e}t_v+\frac{h_e+s_e}{2h_e}t_{v'}
	\quad\text{for }|s_e|\leq h_e .
	\]
	Only this last region involves interpolation, and the tube there is straight.
	
	We use the normal coordinates of Lemma~\ref{lem:7-2}. On the
	horizontal wall of the active tree let $b(P)=\eta\log(2+\langle P\rangle)$.
	The proof of that lemma shows that $(P,r)\mapsto P+rN(P)$ is
	injective on $|r|<\epsilon b(P)$ with the same $\epsilon>0$ for
	all the trees. We choose $0<2c<\epsilon$ and define
	\[
	\tau_\xi(P+rN(P))=\tau_\xi(P)\min\left\{1,2-\frac{r}{c b(P)}\right\}
	\qquad (0\leq r\leq2c b(P)).
	\]
	Here $\tau_\xi(P)$ is the value from inside the tree.
	The exterior segments are disjoint by the choice of $c$.
	We use zero elsewhere. On the straight part of each tube
	this extension preserves $s_e$. The wall displacement is
	$O(\sqrt{w_k})=o(\eta w_k)$ by \eqref{eqn:7-1}. Hence throughout
	the central band and its fixed enlargements all points of the
	perturbed tree use the original values or their normal extensions
	with multiplier one. Since $k w_k\leq (D+Lkw_k)/L$, the center
	bounds imply $|\tau_\xi(X)|\leq C_R\langle X\rangle$. On each
	compact subset only finitely many offsets enter the formula,
	so coordinatewise convergence of the offsets implies locally
	uniform convergence of $\tau_\xi$.
	
	For $M=1000$, let us define
	\[
	\begin{aligned}
		\mathfrak d(x)&=\operatorname{dist}(X,\{P_v\})+|t-\tau_\xi(X)|,\quad
		D_0(x)=\mathfrak d(x)/\rho(x),\\
		m_\xi(x)&=\rho(x)^{-a}\left(1+D_0(x)/\Lambda\right)^{-M},\\
		\|z\|_*&=\sup_x |z(x)|/m_\xi(x),\qquad
		\|g\|_{**}=\sup_x \rho(x)^2|g(x)|/m_\xi(x).
	\end{aligned}
	\]
	We choose large constants $B_0,\Lambda$ as specified below and often write
	$m=m_\xi$. The spaces consist of continuous functions on $\mathbb R^d$ with the
	indicated weighted supremum norms. For continuous sources $g$,
	$G_{\mathcal D}g$ denotes the weak solution of $-\Delta z=g$
	with zero Dirichlet data constructed below. We restrict $g$ to
	$\mathcal D$ and extend $z$ by zero outside $\mathcal D$.
	As $j\to\infty$ the weights tend uniformly to zero, even for
	fixed $\eta$. Indeed, if $|x|<D/2$, then $|X-P_v|\geq D/2$ for
	each $v$. At fixed $B_0,\Lambda$ this yields
	\[
	\sup_\xi\|m_\xi\|_\infty
	\leq \bigl(\log(D/2)\bigr)^{-a}
	+B_0^{-a}\left(1+\frac{D}{C\Lambda\log D}\right)^{-M}.
	\]
	The first term bounds the weights when $|x|\geq D/2$.
	
	We extend $U$ by zero in the horizontal variables and define
	\[
	W(x)=\sum_v w_k^{-a}U((x-Q_v)/w_k),\qquad V_1=pW^{p-1}.
	\]
	In a sum over $v$, $k$ denotes the level of $v$. The horizontal
	supports are disjoint. We choose a nonnegative smooth cutoff
	$\chi$ supported in a ball in $A_R\times\mathbb R$ where
	$U_t\ne0$, with $\int\chi>0$. With $Z=\chi U_t$ we have
	$\int ZU_t=\int\chi U_t^2>0$. The function $Z$ is smooth by
	interior regularity since $U>0$. For a bounded sequence
	$c=(c_v)$ and a function $z$ we define
	\[
	\mathcal J c(x)=\sum_v w_k^{-a-2}c_v Z((x-Q_v)/w_k),
	\qquad
	\mathcal M_v z=\int Z(y) w_k^a z(Q_v+w_k y)\,dy .
	\]
	The estimates below also show, for all small $\eta$, that the
	supports of the moment sources lie in $\mathcal D$ and that
	\[
	\|V_1 z\|_{**}\leq C\|z\|_*,\qquad
	\|\mathcal J c\|_{**}\leq C\|c\|_\infty,\qquad
	\|\mathcal M z\|_\infty\leq C\|z\|_* .
	\]
	
	\begin{lemma}\label{lem:8-1}
		On the domain of Lemma~\ref{lem:7-2} the following bounds hold uniformly for small $\eta$ and all offsets.
		\[
		\|G_{\mathcal D}g\|_*\leq C\|g\|_{**},\qquad
		\|W\|_*\leq C,\qquad
		\|W-G_{\mathcal D}(W^p)\|_*=o(1).
		\]
		If $\|h\|_*<\infty$ and $l\in\ell^\infty$, then a unique pair $(v,c)$ satisfies
		\[
		v-G_{\mathcal D}(V_1v+\mathcal J c)=h,\qquad
		\mathcal M v=l,\qquad
		\|v\|_*+\|c\|_\infty\leq C(\|h\|_*+\|l\|_\infty).
		\]
		For a fixed active tree and sufficiently small $\eta$, the inverse is continuous on
		bounded sets of data. We use locally uniform convergence for the functions and
		coordinatewise convergence for the sequences and offsets.
	\end{lemma}
	
	\begin{proof}
		\proofstep{From a local bound to a global estimate.}
		Let $C_1,\theta$ be as in Lemma~\ref{lem:7-2}.
		We define $B_x=B_{C_1\rho(x)}(x)$, and for $x\in\mathcal D$ let $I_x$ be the connected component
		of $B_x\cap\mathcal D$ containing $x$.
		The ratio $\rho(y)/\rho(x)$ for $y\in B_x$ approaches one uniformly as $B_0$
		increases, since $|\nabla\rho|\leq e^{-B_0}$.
		On $I_x$ we claim that
		\[
		|\mathfrak d(y)-\mathfrak d(x)|
		\leq C_R'\rho(x)+o(1)\mathfrak d(x)
		\]
		as $j\to\infty$ at fixed $B_0$.
		We need only estimate the difference of the heights $\tau_\xi$. This difference
		vanishes if $B_x$ misses their horizontal support. Otherwise $|x|\to\infty$
		uniformly because the support moves to infinity in the horizontal direction and
		$\rho=o(|x|)$.
		
		If $|t|>\langle X\rangle^2$, the height functions throughout $B_x$ are bounded by
		$C_R(\langle X\rangle+C_1\rho(x))=o(|t|)$, and $\mathfrak d(x)\geq (1-o(1))|t|$.
		If $|t|\leq\langle X\rangle^2$, then $|X|\to\infty$ and $B_x$
		lies in the central band. Every active cell meeting $B_x$
		has $|X-P_v|\leq C_1\rho(x)+C_R w_k$ and
		\[
		\log(2+\langle X\rangle)=(1+o(1))w_k,\qquad
		\tfrac12 w_k\leq \rho(x)\leq 3w_k .
		\]
		Indeed $\rho(x)=O(\log(2+\langle X\rangle))$ as $|X|\to\infty$
		at fixed $B_0$. Moving a distance $C_1\rho(x)$ therefore changes
		$\log(2+\langle X\rangle)$ by $o(1)$, and we can apply the
		horizontal position estimates in Section~\ref{sec:7}.
		All such centers lie in a ball of radius $C'_R\rho(x)$ and
		have pairwise separation at least $c_R\rho(x)$. Comparison of
		volumes bounds the number of cells independently of $B_0$ and $j$.
		
		By Lemma~\ref{lem:7-2}, a path in $I_x$ can pass from
		one cell to another only across a middle cut. The cells visited along the
		path contain a simple chain joining its endpoints, and the
		number of links is bounded by the number of cells. On every
		link, $|t_v-t_{v'}|\leq B_\xi w_k\leq 2B_\xi\rho(x)$.
		The half passages at either end add at most two such changes.
		It follows that the oscillation of $\tau_\xi$ on $I_x$ is at
		most $C'_R\rho(x)$. On a component belonging to another tree,
		$\tau_\xi$ vanishes by angular separation. It matters here that
		we compare points in one component. The heights in two nearby
		rooms separated by a wall may differ by much more than $\rho(x)$.
		
		We can choose $B_0$, $\Lambda$ and $j$ sufficiently large, in this order, so that
		\[
		(1-\theta)\sup_{I_x}m\leq (1-\theta/2)m(x).
		\]
		To verify this choice, let $\epsilon=C_1e^{-B_0}<1/2$ and denote the uniform $o(1)$
		in the bound on $\mathfrak d$ by $\epsilon_j$. For $y\in I_x$ we have
		\[
		\frac{\rho(y)}{\rho(x)}\in[1-\epsilon,1+\epsilon],\qquad
		D_0(y)\geq\frac{(1-\epsilon_j)D_0(x)-C'_R}{1+\epsilon}.
		\]
		In particular
		\[
		\frac{\Lambda+D_0(y)}{\Lambda+D_0(x)}
		\geq \frac{1-\epsilon_j-C'_R/\Lambda}{1+\epsilon}
		\geq 1-\epsilon-\epsilon_j-C'_R/\Lambda .
		\]
		We may take $\theta\in(0,1)$. With the order of choices above,
		\[
		\frac{m(y)}{m(x)}
		\leq(1-\epsilon)^{-a}
		\left(1-\epsilon-\epsilon_j-C'_R/\Lambda\right)^{-M}
		<\frac{1-\theta/2}{1-\theta}.
		\]
		For a Dirichlet solution $z$ of $-\Delta z=g$ the restriction of $|z|$ to $I_x$, extended by
		zero within $B_x$, satisfies $-\Delta|z|\leq |g|\mathbf1_{I_x}$ in distributions.
		Indeed, the part of the component boundary inside $B_x$ lies on
		$\partial\mathcal D$. For $\varepsilon>0$ we approximate
		$(|s|-\varepsilon)_+$ by smooth convex functions $\psi$ that
		vanish near zero and satisfy $|\psi'|\leq1$. In $I_x$ we have
		\[
		-\Delta\psi(z)=\psi'(z)g-\psi''(z)|\nabla z|^2\leq |g|.
		\]
		Near the wall $\psi(z)$ vanishes, so the inequality extends by
		zero. Passing to the limit and letting $\varepsilon\downarrow0$
		proves the assertion. The same argument applies to zero
		extensions from bounded subdomains. Let
		$M_x=\sup_{I_x}|g|$. Since the sum of the zero extension and $M_x|y-x|^2/(2d)$ is
		subharmonic in $B_x$, the mean value inequality yields
		\[
		|z(x)|\leq\frac{|I_x|}{|B_x|}\sup_{I_x}|z|
		+\frac{C_1^2\rho(x)^2}{2d} M_x .
		\]
		By $|I_x|\leq(1-\theta)|B_x|$ and the weight comparison, we obtain
		\begin{equation}\label{eqn:8-1}
			\frac{|z(x)|}{m(x)}
			\leq (1-\theta/2)\sup_{I_x}\frac{|z|}{m}
			+ C\sup_{I_x}\frac{\rho^2|g|}{m}.
		\end{equation}
		Choose radii $R_N\uparrow\infty$ that are regular values of
		$|x|$ on $\partial\mathcal D$. Such radii exist by Sard's theorem.
		The open sets $D_N=\mathcal D\cap B_{R_N}$ have Lipschitz boundary
		since the two smooth faces meet transversely. On $H^1_0(D_N)$ the
		gradient norm is equivalent to the $H^1$ norm by Poincar\'e's
		inequality. The source is bounded on $D_N$ and
		\[
		\left|\int_{D_N}g\psi\right|
		\leq C_N\|g\|_{L^2(D_N)}\|\nabla\psi\|_{L^2(D_N)} .
		\]
		By the Lax--Milgram theorem there is a unique $z_N\in H^1_0(D_N)$
		satisfying
		\[
		\int_{D_N}\nabla z_N\cdot\nabla\psi=\int_{D_N}g\psi
		\qquad(\psi\in H^1_0(D_N)).
		\]
		The function $z_N$ is continuous up to the boundary. Indeed, after
		subtracting the Newtonian potential of $g\mathbf1_{D_N}$, we can
		apply the exterior cone criterion to the harmonic remainder.
		For the zero extension $z_N$ of each solution, \eqref{eqn:8-1} yields
		\[
		\tfrac{\theta}{2}\|z_N\|_*\leq C\|g\|_{**}.
		\]
		On every fixed patch the artificial boundary eventually disappears. Local interior
		and boundary estimates yield a limit with zero trace. Uniqueness follows from
		\eqref{eqn:8-1}. For a fixed active tree, suppose the offsets converge
		coordinatewise and the data converge locally uniformly with uniformly bounded norms.
		Since the weights converge locally uniformly, compactness and uniqueness imply
		locally uniform convergence of the solutions.
		
		If $D_0(x)\to\infty$, then $D_0(y)\to\infty$ uniformly for
		points reached in any fixed number of steps $x\mapsto y\in I_x$.
		Indeed, the estimate above implies $D_0(y)\geq cD_0(x)-C$ at
		each step. For $x\in\mathcal D$ let $A_0=\{x\}$,
		$A_{i+1}=\bigcup_{y\in A_i}I_y$ and $\kappa=1-\theta/2$.
		For $z=G_{\mathcal D}g$, iteration of \eqref{eqn:8-1} yields
		\begin{equation}\label{eqn:8-2}
			\frac{|z(x)|}{m(x)}
			\leq \kappa^N\|z\|_*+
			C\sum_{i=1}^N\kappa^{i-1}\sup_{A_i}\frac{\rho^2|g|}{m}.
		\end{equation}
		For a bounded family in $\|\cdot\|_{**}$, suppose $\rho^2|g|/m$
		tends uniformly to zero as $D_0\to\infty$. For fixed $N$ the sum
		tends uniformly to zero as $D_0(x)\to\infty$. Letting $N\to\infty$
		now proves the same decay for $|z|/m$. This implication also
		holds with $|x|$ in place of $D_0(x)$ on a fixed tree, since
		$|y|\geq|x|-C_1\rho(x)$ for $y\in I_x$ and $\rho(x)=o(|x|)$.
		
		If $X\in A_v$, let $T=(t-t_v)/w_k$. The position estimates and
		$|t_v|\leq B_\xi k w_k$ imply
		\[
		c w_k\leq\rho(x)
		\leq \log\big(C_R(D+Lkw_k)(1+|T|)\big)
		\leq C w_k(1+|T|).
		\]
		Since $\tau_\xi(X)=t_v$ there, we also have
		$D_0(x)\leq (r_++|T|)w_k/\rho(x)\leq C(1+|T|)$.
		By the decay estimate for some $\lambda>0$ in Lemma~\ref{lem:7-1}, we have
		\[
		\frac{W}{m}\leq C(1+|T|)^{a+M}e^{-\lambda|T|},\qquad
		\rho^2 V_1\leq C(1+|T|)^2e^{-(p-1)\lambda|T|}.
		\]
		Both quantities tend uniformly to zero at large $D_0$.
		Their product is $p\rho^2 W^p/m$.
		For $y\in\operatorname{supp}Z$, $Q_v+w_k y$ is at least $c_Z w_k$
		from the unperturbed annular walls, whereas the wall displacement
		is $o(w_k)$. Its height is bounded by $(B_\xi k+C_Z)w_k$, much
		less than the cap heights. It therefore lies inside the cell of $v$.
		On this support $\rho\asymp w_k$, $D_0\leq C$ and
		$m\asymp w_k^{-a}$, so
		\[
		\frac{\rho^2|\mathcal J c|}{m}
		\leq C w_k^{2+a}w_k^{-a-2}\|Z\|_\infty\|c\|_\infty,\qquad
		|\mathcal M_v z|\leq C\|Z\|_1\|z\|_* .
		\]
		This proves all three operator bounds.
		
		\proofstep{Limits at bounded $D_0$.}
		Let $\eta\to0$ along a sequence of points $x=(X,t)$ with bounded $D_0$.
		We choose a center $P_v$ nearest to $X$. Our origin is $\bar Q=(P_v,t)$
		and our unit of length is $w_k$.
		The point $x$ has bounded coordinates in these units.
		In fact $|t|\leq C_R\langle X\rangle+O(\rho(x))$ and $|X-P_v|=O(\rho(x))$.
		It follows that $|X|\to\infty$, $|t|=O(\langle X\rangle)$ and $\rho(x)/w_k\to1$ by the
		center comparisons.
		Within any fixed distance in these units, we stay in the
		central band and $\rho/w_k\to1$. Indeed $|P_v|\asymp D+Lkw_k$,
		so both $w_k=o(|P_v|)$ and $\log\langle P_v\rangle=(1+o(1))w_k$.
		
		In each fixed rescaled ball, only finitely many rooms can occur,
		uniformly over the sequence. They belong to the active tree
		by the angular separation in Section~\ref{sec:7}. For two of
		these rooms, write $b=(k-i,i)$ and $b'=(l-i',i')$ with $l\geq k$.
		The separation estimate reads
		\[
		|P_{v'}-P_v|\geq L(w_l-\sqrt{2})|b'-b|.
		\]
		Since their widths are comparable to the same local value of
		$\rho$, the index difference $|b'-b|$ stays bounded. Hence
		$|l-k|=O(1)$, $w_l/w_k\to1$, and
		\[
		\frac{P_{v'}-P_v}{w_k}
		=L\frac{w_l}{w_k}(b'-b)+O_R\left(\frac{|l-k|}{w_k}\right)
		\longrightarrow 2r_+(b'-b)
		\]
		in the $E,N$ coordinates for each fixed index difference.
		Taking a diagonal subsequence, we may assume the occupied
		relative indices are fixed in each bounded lattice region.
		The limiting open annular cylinders have disjoint interiors
		but their closures may touch.
		
		The caps escape and the passages collapse to the vertical lines of tangency.
		Convergence is smooth through order two on boundary patches away from these lines, by
		Lemma~\ref{lem:7-2}.
		For each room that meets the ball, we also take a limit in the extended real line of
		its relative height $(t_{v'}-t)/w_k$.
		If this limit is finite, the rescaled amplitude $w_k^aW$ in that cylinder converges to the
		corresponding translated $U$.
		Otherwise its limit is zero, by exponential decay.
		
		The profile convergence is locally uniform after zero extension
		since the profiles vanish on the walls. Heights of rooms with
		no common edge need not stay within bounded distance in these units.
		
		For $z=G_{\mathcal D}g$ with $\|g\|_{**}$ uniformly bounded,
		let $z_k(y)=w_k^a z(\bar Q+w_k y)$, suppressing the sequence
		index. These functions and their sources are locally bounded
		uniformly, since
		\[
		|z_k(y)|+w_k^{a+2}|g(\bar Q+w_k y)|
		\leq C\big((w_k/\rho)^a+(w_k/\rho)^{a+2}\big).
		\]
		Here $\rho$ is evaluated at $\bar Q+w_k y$. By interior
		estimates and the wall charts, a subsequence converges locally
		uniformly in the open cylinders and up to their smooth walls
		away from contacts. The limit has zero trace on these patches.
		
		Near a point on such a line, we extend the absolute value of the
		limit in each cylinder by zero. We denote the limit by $z$.
		The extension satisfies $-\Delta |z|\leq C$ off the line.
		The line is removable for this bounded subsolution inequality.
		Let $r$ be the distance to the line and let $\chi$ be a smooth
		function equal to zero on $(-\infty,-2]$ and one on $[-1,\infty)$,
		with $0\leq\chi\leq1$. For $0<\epsilon<e^{-1}$ we define
		$L=|\log\epsilon|$ and $\chi_\epsilon(r)=\chi((\log r)/L)$.
		The derivatives vanish outside $\epsilon^2<r<\epsilon$ and satisfy
		\[
		|\nabla\chi_\epsilon|\leq \frac C{rL},\qquad
		\Delta\chi_\epsilon=
		\frac{\chi''((\log r)/L)}{r^2L^2}
		+\frac{(n-2)\chi'((\log r)/L)}{r^2 L}.
		\]
		For a nonnegative smooth test $\psi$ of compact support, the error
		from differentiating the cutoff in $\Delta(\chi_\epsilon\psi)$ is
		bounded after integration against $|z|$ by
		\[
		C_\psi\int_{\epsilon^2}^{\epsilon}
		\left(\frac1{rL}+\frac1{r^2 L^2}+\frac{n-2}{r^2 L}\right)r^{n-1}\,dr
		\leq\frac{3C_\psi}{L}.
		\]
		Indeed $r^{n-1}\leq r$ for $r<1$, and the last term vanishes for
		$n=2$. For $n>2$ its integral is
		$(\epsilon^{n-2}-\epsilon^{2n-4})/L$. Letting $\epsilon\downarrow0$
		proves the distributional inequality across the line.
		At each wall point, the exterior of the individual smooth cylinder occupies a fixed
		fraction of every sufficiently small ball. The mean value inequality implies that
		the solution tends to zero at the wall. More precisely, let $S(r)$ denote the
		supremum on a ball of radius $r$ centered at the wall point. At points within $r/4$
		of the center, we use balls of radius $3r/4$ to obtain $S(r/4)\leq(1-c)S(r)+Cr^2$.
		Iterating this inequality proves the assertion. We only need the inequality at
		interior points.
		
		We now return to the sequence. The zero extensions converge
		almost everywhere. If $y_k\to y_0$ and $y_0$ lies on a line of contact,
		then for fixed small $r>0$ the mean value inequality yields
		\[
		\limsup |z_k(y_k)|
		\leq \frac{1}{|B_r|}\int_{B_r(y_0)} |z|\,dy+Cr^2 .
		\]
		Indeed the moving ball indicators converge almost everywhere and
		all the integrands on a larger fixed ball are bounded. The
		right side tends to zero with $r$ by the continuity just proved.
		The zero extensions therefore converge locally uniformly even at
		the contacts. Whenever the sources converge locally uniformly in
		the open cylinders, the limit satisfies the corresponding equation
		there in distributions. The limit is bounded on each whole cylinder,
		since the local bound above has the same limit for every fixed $y$.
		
		We apply this argument to $G_{\mathcal D}(W^p)$. On each cylinder the limit equals
		the corresponding profile, which may be zero. Indeed, the difference is a bounded
		harmonic function with zero Dirichlet data on a straight cylinder with bounded
		cross-section. To see why it vanishes, choose a transverse ball containing the
		closed annulus and let $\phi$ be its positive first eigenfunction with eigenvalue
		$\lambda$.
		After multiplication by a fixed constant,
		$\phi(X)\cosh(\sqrt\lambda\,t)/\cosh(\sqrt\lambda\,N)$ dominates either sign at $t=\pm N$
		and on the lateral wall.
		
		Comparison as $N\to\infty$ proves the equality. Together with the estimate for large
		$D_0$, this proves the claimed $o(1)$ bound in the weighted norm since $w_k^a m(x)$
		is bounded below at the chosen points of bounded $D_0$.
		
		\proofstep{The projected equation.}
		We prove the bound with an arbitrary subset of selected rooms.
		Only their terms enter $V_1$ and $\mathcal J$, and we impose
		their moment equations. The domain and weights stay fixed.
		If the bound failed, there would be examples with $\eta\to0$,
		$\|v\|_*+\|c\|_\infty=1$ and $\|h\|_*+\|l\|_\infty\to0$.
		For points of bounded $D_0$ we apply the preceding compactness
		argument to $v-h$. The term $w_k^a h(\bar Q+w_k y)$ tends to
		zero uniformly on each fixed ball. We may also assume, after
		taking a diagonal subsequence, that the selection of rooms is
		fixed on each bounded lattice region and each corresponding
		coefficient has a limit.
		
		In a selected room of level $m'$ with finite relative height,
		we may translate to its own center $Q_{v'}$ and use $w_{m'}$
		as the unit of length, since $w_{m'}/w_k\to1$. Write
		$v_j(y)=w_{m'}^a v(Q_{v'}+w_{m'}y)$ in these units. On compact
		subsets of its annular cylinder, the scaled source for the
		equation of $v-h$ is exactly
		\[
		p U^{p-1}v_j+c_{v'}Z ,
		\qquad \int Z v_j=l_{v'} .
		\]
		Here $a(p-1)=2$ and the supports of all other summands miss
		this compact subset. Passing to the limit yields
		\[
		(-\Delta-pU^{p-1})v_*=c_* Z,\qquad \int Z v_*=0 ,
		\]
		with zero Dirichlet data.
		In any other cylinder the limit is a bounded harmonic function with zero Dirichlet
		data.
		The trace vanishes continuously on the whole smooth annular wall,
		including the former contacts. The source is bounded. Local boundary
		$W^{2,r}$ estimates therefore hold on smaller finite slabs for each
		finite $r>1$. To see this at a contact, subtract a local Dirichlet
		solution with the same bounded source and zero data. The remainder
		is harmonic with continuous zero values on the lateral patch.
		In a selected cylinder with finite relative height, the Sobolev
		embedding for $r>d$ yields $v_*\in C^{1,\mu}_{\rm loc}$ for
		$0<\mu<1-d/r$. Since $U>0$ in the interior,
		$pU^{p-1}v_*+c_*Z$ is locally $C^{0,\mu}$. The interior Schauder
		estimate yields $v_*\in C^{2,\mu}_{\rm loc}$, so the equation
		holds classically.
		
		We use $U_t$ as a test after introducing a cutoff.
		We take $\chi_N(t)=\chi(t/N)$ with $\chi$ smooth, one on
		$[-1,1]$ and zero off $[-2,2]$. With
		$\mathcal L=-\Delta-pU^{p-1}$, integration by parts yields
		\[
		\begin{aligned}
			c_*\int Z\chi_N U_t
			&=\int v_*\mathcal L(\chi_N U_t)\\
			&=-\int v_*(2\chi_N' U_{tt}+\chi_N''U_t)\longrightarrow0 .
		\end{aligned}
		\]
		The lateral traces of both factors are zero. The last integral is
		$O(\|v_*\|_\infty e^{-cN})$ by exponential decay. It follows that $c_*=0$ since
		$\int ZU_t>0$. By Lemma~\ref{lem:7-1} and the moment condition, $v_*=0$. To
		see that the coefficients tend to zero uniformly, suppose we could choose one vertex
		in each selected family with coefficient bounded away from zero.
		
		We fix $y_*\in\operatorname{supp}Z$ and apply the compactness argument at $x_v=Q_v+w_k
		y_*$. By separation, its horizontal coordinate belongs to the annulus with nearest
		center $P_v$. Its local height is $t_v$, and $D_0(x_v)$ remains bounded because
		$\rho(x_v)/w_k\to1$. We shift the vertical origin by the fixed scaled displacement
		to center the rescaling at $Q_v$ with relative height zero. The center itself lies
		in the hole and need not have bounded $D_0$. By the preceding test the limiting
		coefficient must vanish, a contradiction.
		
		The coefficients therefore converge uniformly to zero. Applying the same argument at
		arbitrary points of bounded $D_0$ shows that $v/m$ tends uniformly to zero on sets
		of bounded $D_0$.
		For $D_0\to\infty$, apply \eqref{eqn:8-2} to $v-h$.
		Here $\rho^2 V_1\to0$ and the sources in $\mathcal J c$ vanish
		at large $D_0$, so $(v-h)/m\to0$. Together with $\|h\|_*\to0$
		this contradicts the normalization.
		
		For a fixed finite subset of $N$ rooms, write $X_*$ for the
		weighted space of functions. The projected map on
		$X_*\times\mathbb R^N$ differs from the identity by
		\[
		(v,c)\longmapsto
		\big(-G_{\mathcal D}(V_1 v)-G_{\mathcal D}\mathcal J c,\,
		\mathcal M v-c\big).
		\]
		The terms involving $\mathcal J$ or taking values in
		$\mathbb R^N$ have finite rank. For the truncated potential,
		$\rho^2 V_1\to0$ as $|x|\to\infty$ by exponential decay and
		the finiteness of the subset. Hence for $\|v\|_*\leq1$,
		\[
		\frac{\rho^2|V_1 v|}{m}\leq \rho^2 V_1,\qquad
		\sup_{\|v\|_*\leq1}\frac{|G_{\mathcal D}(V_1 v)(x)|}{m(x)}
		\longrightarrow0
		\]
		by \eqref{eqn:8-2}. Local elliptic compactness and positivity
		of $m$ on compact subsets now imply compactness in $X_*$.
		The bound already proved implies injectivity. Surjectivity
		follows from the Fredholm alternative.
		
		We exhaust the tree by increasing finite subsets and extend the
		coefficient sequences by zero. A diagonal subsequence of $v-h$
		converges locally uniformly and the coefficients converge
		coordinatewise. Every compact subset meets only finitely many
		summands in the sources. These sources converge locally uniformly
		with bounded $\|\cdot\|_{**}$ norms, so their Dirichlet inverses
		converge locally uniformly by the continuity proved above.
		For each fixed vertex the moment integral has compact support
		and its equation holds eventually. All equations pass to the
		limit, and the norm bound follows by taking pointwise limits.
		
		For fixed small $\eta$ and a fixed tree, the same argument
		applies to convergent data with bounded norms and coordinatewise
		convergent offsets. Indeed each moment integral now uses a
		convergent sequence of translates with a common compact support
		bound. Uniqueness identifies all subsequential limits and
		proves the stated continuity.
	\end{proof}
	
	\subsection{The nonlinear equation with moment constraints}
	
	\begin{lemma}\label{lem:8-2}
		We use the domain of Lemma~\ref{lem:7-2} and the active tree, weights and
		fixed bound $B_\xi>0$ of Lemma~\ref{lem:8-1}.
		Let $W=W_\xi$ be the approximate solution and let $C_*$ exceed
		the uniform bound on $\|W\|_*+1$.
		Let $P$ be locally Lipschitz, zero on negative arguments, and satisfy
		\[
		|P(s)-(s_+)^p|\leq\delta(s_+)^p\quad
		(|s|\leq C_*\sup_\xi\|m_\xi\|_\infty),\qquad 0\leq\delta\leq\eta^{10}.
		\]
		For small $\eta$ there is a continuous map on the convex product
		\[
		\xi\in\prod_e[-B_\xi,B_\xi],\qquad
		\omega_1\in C(\mathbb R^d),\quad \|\omega_1\|_\infty\leq\tau_0
		\]
		where $\tau_0>0$ is fixed and small. We use the product topology for the offsets and
		locally uniform convergence for the functions. For each choice of offsets the map
		sends $\omega_1$ to a function $\widehat\omega_1$ in the same ball.
		The image of this function component is relatively compact.
		We define $u=W+m_\xi\omega_1$ and
		$\widehat u=W+m_\xi\widehat\omega_1$. The function $\widehat u$
		is zero off $\mathcal D$, and its gradient on $\overline{\mathcal D}$
		depends continuously on the inputs in the locally uniform topology.
		Whenever $\widehat\omega_1=\omega_1$, some coefficients $c$ satisfy
		\[
		-\Delta u=P(u)+\mathcal J c,\qquad
		\mathcal M(u-W)=0,\qquad
		\|u-W\|_*+\|c\|_\infty=o(1).
		\]
		For $P(s)=(s_+)^p$ there is a unique fixed point in this ball for each $\xi$. We
		denote its corresponding solution by $u^0$.
		For general $P$, every such fixed point satisfies $\|u-u^0\|_*+\|c-c^0\|_\infty\leq C\delta$
		at those same offsets.
	\end{lemma}
	
	\begin{proof}
		On the fixed domain of Lemma~\ref{lem:7-2} we write $v=u-W$ and use
		Lemma~\ref{lem:8-1} to solve for $(\widehat v,\widehat c)$ with right sides
		\[
		h=G_{\mathcal D}\big(P(u)-V_1 v\big)-W,\qquad l=0.
		\]
		We define $\widehat\omega_1=\widehat v/m_\xi$ and $\widehat u=W+\widehat v$. By the
		projected equation,
		\[
		\widehat u=G_{\mathcal D}\big(P(u)+V_1(\widehat v-v)+\mathcal J\widehat c\big).
		\]
		These formulas determine the function and the coefficients. We will choose the
		offsets by balancing the forces.
		For the pure power we define $N(v)=(W+v)_+^p-V_1v$.
		Let $\alpha=\min(1,p-1)$ and $v_s=v_2+s(v_1-v_2)$. For $\|v_i\|_*\leq\tau_0$ the mean
		value formula yields
		\[
		\begin{aligned}
			N(v_1)-N(v_2)
			&=p(v_1-v_2)\int_0^1
			\big((W+v_s)_+^{p-1}-W^{p-1}\big)\,ds,\\
			\left|(W+v_s)_+^{p-1}-W^{p-1}\right|
			&\leq C |v_s|^\alpha(W+|v_s|)^{p-1-\alpha}
			\leq C\tau_0^\alpha m^{p-1}.
		\end{aligned}
		\]
		For $p<2$ we use the H\"older continuity of $s_+^{p-1}$. For $p\geq2$ we integrate
		its derivative on the positive half-line. Since $a(p-1)=2$, we have
		$\rho^2m^{p-1}\leq1$. Multiplication by $\rho^2/m$ yields $\|N(v_1)-N(v_2)\|_{**}\leq
		C\tau_0^\alpha\|v_1-v_2\|_*$.
		At $v=0$ the right side $G_{\mathcal D}(W^p)-W$ tends to zero
		in the norm $\|\cdot\|_*$ by Lemma~\ref{lem:8-1}. We choose $\tau_0<1$
		small enough that the map $v\mapsto(\widehat v,\widehat c)$ has
		Lipschitz constant less than $1/3$ for the pure power.
		
		The perturbation of the reaction changes the image pair by at
		most $C\delta$ at a fixed input. Indeed $|u|\leq C_* m$, so
		\[
		\frac{\rho^2}{m}|P(u)-u_+^p|
		\leq \delta C_*^p\,\rho^2m^{p-1}\leq \delta C_*^p .
		\]
		We need no estimate on $P'$. For
		$e_\eta=\|G_{\mathcal D}(W^p)-W\|_*=o(1)$, the inverse estimate
		yields
		\[
		\|\widehat v\|_*+\|\widehat c\|_\infty
		\leq Ce_\eta+\tfrac13\|v\|_*+C\delta<\tau_0
		\]
		for small $\eta$. If $\delta=0$, then the contraction mapping theorem ensures a
		unique fixed point. At any fixed point for general $P$, we have
		\[
		\|v-v^0\|_*+\|c-c^0\|_\infty
		\leq\tfrac13\|v-v^0\|_*+C\delta.
		\]
		Moving the first term to the left proves the comparison. The same argument in the
		preceding estimate yields $\|v\|_*+\|c\|_\infty=o(1)$.
		
		At a fixed point $\widehat v=v$, the formula for $\widehat u$
		reduces to $u=G_{\mathcal D}(P(u)+\mathcal J c)$, with
		$\mathcal M(u-W)=0$. The source is locally bounded, so for $q>d$
		the interior $W^{2,q}$ estimate yields
		$u\in C^{1,\mu}_{\rm loc}(\mathcal D)$ for $0<\mu<1-d/q$.
		Since $P$ is locally Lipschitz and $\mathcal J c$ is a locally
		finite sum of smooth functions, $P(u)+\mathcal J c$ is locally
		$C^{0,\mu}$. By the Schauder estimate $u$ is locally
		$C^{2,\mu}$, and $-\Delta u=P(u)+\mathcal J c$ holds classically.
		
		To prove continuity, keep the active tree fixed.
		Every compact set meets only finitely many horizontal supports in $W$, by the center growth
		and the fixed $R$.
		
		Each height involved depends on a finite path of offsets.
		The zero extension of the profile is continuous, hence $W$ varies locally uniformly, as does
		$V_1$.
		The same holds for $m_\xi$ by the collar construction.
		If the data converge, then $P(u)-V_1v$ converges locally uniformly
		and $\|P(u)-V_1v\|_{**}$ remains bounded. The continuity assertions of
		Lemma~\ref{lem:8-1} apply to $G_{\mathcal D}$ and to the projected inverse.
		It follows that $h,\widehat v$ converge locally uniformly and the coefficients
		$\widehat c$ converge coordinatewise.
		
		By the formula for $\widehat u$, local $W^{2,q}$ estimates for any finite $q>d$
		imply local compactness and convergence of the gradients, including in boundary
		charts on the fixed smooth domain. For a fixed tree, $W,m_\xi$ form compact families
		for locally uniform convergence, and $m_\xi$ stays uniformly positive on each
		compact subset. Since $\widehat\omega_1=(\widehat u-W)/m_\xi$,
		the function component has relatively compact image.
	\end{proof}
	
	\subsection{The force on one cell}
	
	We denote the cells of Lemma~\ref{lem:7-2} by $\mathcal R_v$, their true walls by
	$\mathcal W_v$, their two artificial caps by $\mathcal H_v$, and the middle cut of a passage
	by $\Sigma_e$.
	Here $\Sigma_e$ includes only the disk inside the passage.
	Let $\mathbf e$ denote its horizontal unit direction toward the child.
	For the reaction $P$ in Lemma~\ref{lem:8-2}, we define the stress tensor by
	\[
	\mathsf T(u)=\nabla u\otimes\nabla u+
	\left(\int_0^u P(z)\,dz-\tfrac12|\nabla u|^2\right)I .
	\]
	For a function vanishing on the true walls, the vertical force transferred through the
	passage and the net contribution required at a vertex are respectively
	\[
	\begin{aligned}
		F_e(u)&=\int_{\Sigma_e} u_t\,\partial_{\mathbf e}u\,dS,\\
		L_v(u)&=\tfrac12\int_{\mathcal W_v} (-\nu_t)|\nabla u|^2\,dS
		-\int_{\mathcal H_v}(\mathsf T(u)\nu)_t\,dS .
	\end{aligned}
	\]
	Here $\nu$ points out of the cell.
	The signs follow from $\mathsf T(u)\nu=\tfrac12|\nabla u|^2\nu$ on an actual Dirichlet
	boundary.
	We use $L_v$ for this contribution and $L$ for the spacing constant.
	
	\begin{lemma}\label{lem:8-3}
		For the map in Lemma~\ref{lem:8-2}, let $u$ correspond to a fixed point.
		Suppose the offsets satisfy $|\xi_e|\leq B_\xi$ for some fixed $B_\xi>0$. In every
		active cell of level $k$ and for sufficiently small $\eta$, we have the uniform
		estimate
		\[
		|L_v(u)|\leq C w_k^\sigma(D+k)^{-100}.
		\]
		In coordinates $Y=(X-P_v)/w_k$, $T=(t-t_v)/w_k$ and
		$q=w_k^a u$, we also have
		\[
		|q|+\eta|\nabla_{Y,T}q|\leq C(1+|T|)^{-M},\qquad M=1000 .
		\]
		In the central band or any fixed enlargement, this estimate holds
		at points of $\overline{\mathcal D}$ within scaled horizontal distance
		$c\eta$ of the room and its half passages. It also holds
		on the domain side in a fixed horizontal neighborhood of any
		pair of poles joined by a passage.
	\end{lemma}
	
	\begin{proof}
		We use the parameters and weights of Lemma~\ref{lem:8-1}. At a fixed point
		of the map in Lemma~\ref{lem:8-2} we measure distances in units of $w_k$ near
		the cell. We write $Y=(X-P_v)/w_k$, $T=(t-t_v)/w_k$ and $q(Y,T)=w_k^a u(X,t)$.
		Throughout the cell $|Y|\leq C_R$. In the central band and any fixed enlargement, the
		following bounds hold in the perturbed room and its half passages. They also hold in
		small neighborhoods of size $c\eta w_k$ on the domain side of the walls. We have
		\[
		c w_k\leq\rho(x)\leq C w_k,\qquad
		\mathfrak d(x)\geq w_k |T|-C w_k .
		\]
		Indeed $\langle X\rangle\asymp_R D+Lkw_k$ there, $|t|$ is at most a fixed multiple of
		$\langle X\rangle^{20}$, and $|\tau_\xi-t_v|\leq 2B_\xi w_k$ by the interpolation and the
		adjacent width ratios.
		We choose the neighborhoods so small that they avoid unrelated rooms even when there
		is no edge between adjacent rooms. It follows that
		\begin{equation}\label{eqn:8-3}
			|q|\leq C(1+|T|)^{-M},\qquad
			|\nabla q|\leq C\eta^{-1}(1+|T|)^{-M}.
		\end{equation}
		For the derivative, we use charts of radius $c\eta$ as in
		Lemma~\ref{lem:7-2}. The projections are supported at bounded
		scaled heights in the corresponding rooms. In any such
		chart centered at $(Y,T)$ the scaled source satisfies
		\[
		|w_k^{a+2}P(w_k^{-a}q)|+w_k^{a+2}|\mathcal J c|
		\leq C|q|^p+C\mathbf1_{\{|T|\leq C_Z+1\}}
		\leq C'(1+|T|)^{-M}.
		\]
		Here $\mathcal J c$ is evaluated in physical coordinates.
		The reaction estimate uses $ap=a+2$. A chart meeting the
		support of a projection near this cell sees only its own
		vertex, since the support lies at a fixed positive distance
		from the scaled annular walls. On an
		interior or boundary patch, scaling the gradient estimate
		for the Dirichlet problem yields
		\[
		|\nabla q(Y,T)|
		\leq C\left(\eta^{-1}\sup_{\rm patch}|q|
		+\eta\sup_{\rm patch}|\Delta q|\right).
		\]
		This proves the second bound in \eqref{eqn:8-3}. A fixed
		horizontal neighborhood of the two facing poles is disjoint
		from the moment sources when its radius is small enough,
		since $Z$ is supported away from the walls. Only these two rooms
		can enter this neighborhood. The heights differ by at most
		$B_\xi w_k$, and $w_{k+1}/w_k\to1$, so the same estimates apply
		there on the domain side.
		
		The factor in front of a scaled force integral is $w_k^{d-1-2-2a}=w_k^\sigma$.
		A strip of unit scaled vertical length fits in a ball of fixed radius
		in room units. A maximal separated family of chart centers has at most
		$C_R\eta^{-d}$ members, by packing disjoint balls of radius $c\eta$.
		Since each chart has wall area at most $C\eta^{d-1}$, the total scaled area is at
		most $C_R\eta^{-1}$.
		By (iii) of Lemma~\ref{lem:7-2} and \eqref{eqn:8-3}, the wall term is bounded by
		\[
		C w_k^\sigma (D+k)^{-1000}
		\sum_{j\in\mathbb Z}\eta^{-1}\eta^{-2}(1+|j|)^{-2M}
		\leq C' w_k^\sigma\eta^{-3}(D+k)^{-1000}.
		\]
		On the caps $|T|\geq c(D+k)^{18}$ since
		$|t_v|\leq B_\xi k w_k$ and $S(X)\asymp_R (D+Lkw_k)^{20}$.
		The scaled cap area and the scaled primitive satisfy
		\[
		\begin{aligned}
			\int_{\mathcal H_v} w_k^{-n}\,dS
			&\leq C_R(1+(D+Lkw_k)^{19})\leq C_R'(D+k)^{22},\\
			\left|w_k^{2a+2}\int_0^{w_k^{-a}q}P(z)\,dz\right|
			&\leq \frac{1+\delta}{p+1}w_k^{2a+2-a(p+1)}|q|^{p+1}
			\leq C|q|^{p+1}.
		\end{aligned}
		\]
		Here $|\nabla S|\leq20\langle X\rangle^{19}$ and
		$w_k^{19}=\log^{19}(D+k)\leq C(D+k)^3$.
		In particular the cap contribution is at most
		\[
		Cw_k^\sigma(D+k)^{22}
		\bigl[\eta^{-2}(D+k)^{-36M}+(D+k)^{-18M(p+1)}\bigr].
		\]
		Since $\eta^{-1}\leq2(\log D)^{1/1000}$, both contributions satisfy
		the stated bound.
	\end{proof}
	
	\subsection{The junction at the scale of a passage}
	
	For domains joined by a thin tube, Felli and Terracini \cite{FT}
	and Abatangelo, Felli and Terracini \cite{AFTTube} studied
	Dirichlet eigenfunctions near the openings. The latter authors
	also obtained sharp rates of convergence for eigenvalues and
	eigenfunctions under a nondegeneracy assumption \cite{AFTHandle}.
	Here the length and width of a passage shrink together. After
	rescaling, both openings occur in the same limiting domain.
	
	\begin{lemma}\label{lem:8-4}
		In the model $\mathcal N$ of Lemma~\ref{lem:7-2} use coordinates $(s,z)$ with the two
		half-spaces on the left and right of the tube, the midpoint at zero.
		There are positive harmonic functions $\Phi_\pm$ with zero boundary data and
		\[
		\Phi_+-(s)_+=O(1),\qquad \Phi_--(-s)_+=O(1).
		\]
		Every bounded signed harmonic function with zero Dirichlet data on $\mathcal N\times\mathbb
		R$ vanishes.
		The stated growth and boundary conditions therefore determine a unique solution on
		the product with an extra axial variable. The solution is independent of that
		variable. Reflection interchanges the two functions. On $|z|<1$ we define
		\[
		\phi(z)=\Phi_+(0,z)=\Phi_-(0,z),\qquad
		D(z)=\partial_s\Phi_+(0,z)=-\partial_s\Phi_-(0,z).
		\]
		On this disk we have $\phi,D>0$.
	\end{lemma}
	
	\begin{proof}
		In the rounded junction of Lemma~\ref{lem:7-2}, the half-spaces start at $s=\pm6$ and
		the openings in those planes are contained in $|z|\leq2$.
		We show that every bounded harmonic function with zero Dirichlet data on $\mathcal
		N\times\mathbb R$ vanishes. On $s>6$ its trace on the plane $s=6$ is supported in
		$|z|\leq2$, uniformly in the extra coordinate.
		For the comparison we choose a nonnegative smooth function $\psi$
		supported in $|z|\leq3$ and equal to the supremum bound on
		$|z|\leq2$. For $h=s-6>0$ its Poisson extension, constant in
		the extra coordinate, satisfies
		\[
		0\leq c_n\int_{\mathbb R^{n-1}}
		\frac{h\psi(\zeta)}{(h^2+|z-\zeta|^2)^{n/2}}\,d\zeta
		\leq c_n\|\psi\|_1 h^{1-n}.
		\]
		Here $c_n$ normalizes the Poisson kernel to have integral one.
		To justify comparison on $0<h<L$, we add the supremum bound for the function times
		$h/L$ to the majorant and let $L\to\infty$. In a slab $|s-s_0|<L$ with remaining
		coordinates $Y$, we can apply comparison on bounded domains after adding
		\[
		\varepsilon\cos(\lambda(s-s_0))\sum_j\cosh(\lambda Y_j),
		\qquad 0<\lambda L<\pi/2 .
		\]
		This function is positive and harmonic. It grows uniformly as $|Y|\to\infty$. We let
		the transverse truncation radius tend to infinity with the barrier fixed. We can now
		let $\varepsilon\downarrow0$. Since $n\geq2$ the Poisson bound tends to zero at large
		distances from the plane. The same estimate holds on the left. Comparison in the
		slab $|s|<N$ as $N\to\infty$ proves uniqueness.
		
		We intersect a large ball with $\mathcal N$ and solve the Dirichlet problem with
		data $(s-6)_+$ on the spherical boundary and zero on the walls. The data agree at
		the intersections since the walls lie in $|s|\leq6$. At each point of the outer
		sphere we use its exterior cone. Elsewhere the smooth wall admits an exterior cone.
		By the exterior cone criterion, the harmonic solution $v$ is continuous up to the
		entire boundary.
		
		The same positive part is a subsolution and is zero on the walls.
		We define $C_0=\max_{\{s=0\}} v$.
		On the right $v\leq C_0+s$ and on the left $v\leq C_0$ by comparison.
		Since $v\geq0$ and vanishes continuously at the walls, its zero extension is subharmonic
		locally away from the outer sphere.
		The local submean inequality holds in the two open regions and at any wall point the center
		value zero is bounded above by every such average.
		On a ball of fixed radius, for instance four, about a maximizing point of the middle disk, a
		fixed fraction lies outside the tube.
		
		By the mean value inequality, $C_0\leq (1-c)(C_0+4)$. We obtain upper bounds on every
		compact region that are independent of the truncation radius. Interior harmonic
		estimates and local Dirichlet estimates on fixed smooth wall patches allow us to
		choose a diagonal subsequence converging locally uniformly up to the walls.
		Its harmonic limit $\Phi_+$ has zero wall data and lies between $(s-6)_+$ and a constant
		plus $s_+$.
		
		The limit is positive by the lower bound and the strong maximum principle. We denote
		its reflection by $\Phi_-$.
		For $s>0$ the difference $\Phi_+-\Phi_-$ is nonnegative by comparison on the truncated
		region $0<s<N$ for large $N$, since the difference is positive uniformly at $s=N$.
		It is strictly positive inside.
		By Hopf's lemma on the middle disk we have $D>0$, while positivity implies $\phi>0$.
	\end{proof}
	
	\subsection{The sign of the transmitted force}
	
	\begin{lemma}\label{lem:8-5}
		Let $u$ correspond to a fixed point of the map in Lemma~\ref{lem:8-2}.
		Suppose $\eta\to0$ and $\xi_e\to\zeta$ along a sequence of edges
		leaving level $k$, where both the edge and its level may vary with the tree.
		Under these assumptions we have
		\[
		\frac{F_e(u)}{w_k^\sigma\eta^n}\longrightarrow
		\mathcal F(\zeta)=
		\left(\int_{|z|<1}\phi D\,dz\right)
		\int_{\mathbb R}
		(B(T+\zeta)-B(T))(B'(T)+B'(T+\zeta))\,dT .
		\]
		Here $B$ is from Lemma~\ref{lem:7-1} and $\phi,D$ are from
		Lemma~\ref{lem:8-4}. The function $\mathcal F$ is odd and
		positive for $\zeta>0$. For every fixed $B_\xi>0$, the
		normalized forces at $\xi_e=\pm B_\xi$ have opposite signs
		and their absolute values are bounded away from zero uniformly
		in the other offsets. In particular, this holds at $\pm1$ when
		$B_\xi=1$.
	\end{lemma}
	
	\begin{proof}
		We fix $B_\xi>0$ as in Lemmas~\ref{lem:8-1}--\ref{lem:8-3}.
		We begin with the projected solution $u^0$ for the pure power
		at the given offsets.
		In the coordinates of Lemma~\ref{lem:8-3} we choose the horizontal origin at
		the midpoint. The axial coordinate $s$ increases toward the child. The transverse
		horizontal variable is $z$ and the vertical coordinate is $T=(t-t_v)/w_k$.
		
		Until the final comparison we use
		$q(s,z,T)=w_k^a u^0(X,t)$ for the pure power. In a small
		fixed horizontal ball $|(s,z)|<2r_0$, we meet only the two
		facing outer spheres and their connecting passage within the
		enlarged central band. There is no projection source in this
		neighborhood by Lemma~\ref{lem:8-3} and the choice of $Z$.
		Since $s\mapsto(s_+)^p$ is $C^1$, we have
		\[
		-\Delta q=(q_+)^{p-1}q,\qquad
		-\Delta q_T=p(q_+)^{p-1}q_T .
		\]
		The second equation holds in the interior by differentiation.
		The potentials are uniformly bounded by \eqref{eqn:8-3}.
		To cover the full range of heights on the cut, we define
		\[
		H_k=C_R(D+Lkw_k)^{20}/w_k,\qquad h(T)=(1+T^2)^{-1}.
		\]
		We choose $C_R$ large enough that all cut heights lie in $|T|<H_k/2$.
		For $|T|\leq2H_k$ and $|(s,z)|<2r_0$ the central wall estimates hold, by using a fixed
		enlargement of the band.
		All estimates below are uniform for moving edges as $\eta\to0$.
		
		\proofstep{Bounds for the vertical derivative.}
		In this neighborhood the charts have size at least $c\eta$ in scaled coordinates. By
		Lemma~\ref{lem:7-2} and \eqref{eqn:8-3}, we have
		\[
		|q_T|\leq C\eta^{-1}(D+k)^{-1000}(1+|T|)^{-M}
		\]
		on the wall, because the gradient there is normal. Throughout the neighborhood, including its interior, we have
		\[
		|q|+|q_T|\leq C(1+|T|)^{-M}.
		\]
		Let $\chi$ be a cutoff on a slightly larger ball of fixed radius centered at height
		$T_0$. Testing with $\chi^2 q$ and using the zero wall data, we obtain by the
		product rule
		\[
		\int |\nabla(\chi q)|^2
		=\int\chi^2(q_+)^{p+1}+\int q^2|\nabla\chi|^2
		\leq C(1+|T_0|)^{-2M}.
		\]
		This controls $\int |q_T|^2$ on the smaller ball where $\chi=1$.
		We need the following version of the estimate in
		Lemma~\ref{lem:8-1} for nonzero wall values. Denote the scaled
		domain by $D_*$. For $g=q$ or $g=q_T$, let $b\geq0$ bound $|g|$
		on the wall inside the ball. Let $v=(|g|-b)_+$ in $D_*$ and
		extend it by zero. For $\varepsilon>0$, the function
		$v_\varepsilon=(|g|-b-\varepsilon)_+$ vanishes in a neighborhood
		of each wall point by continuity. The interior convex
		truncation inequality therefore extends across the wall without a boundary
		term. Since $-\Delta g=Vg$ with $|V|\leq C$, in the full ball
		we have, in distributions,
		\[
		-\Delta v_\varepsilon
		\leq C|g|\mathbf1_{D_*\cap\{|g|>b+\varepsilon\}}
		\leq C(v+b).
		\]
		For the first inequality we approximate $(s-b-\varepsilon)_+$
		by smooth convex functions whose derivatives increase from zero to
		one on $[b+\varepsilon,b+\varepsilon+1/j]$. We apply the chain
		rule to $s=g$ and $s=-g$, add and let $j\to\infty$.
		As $|v_\varepsilon-v|\leq\varepsilon$, we obtain
		$-\Delta v\leq C(v+b)$. For $g=q_T$ we use the wall bound above.
		The function $(v+b)e^{\sqrt C y}$ is subharmonic in one extra
		variable $y$. On a smaller
		patch with $x_0\in D_*$, the mean value inequality in dimension $d+1$ yields
		\[
		\begin{aligned}
			|q_T(x_0)|&\leq v(x_0)+b
			\leq C_r\int_{B_r(x_0)}(v+b)\\
			&\leq C'_r\left(b+
			\|q_T\|_{L^2(B_r(x_0)\cap D_*)}\right).
		\end{aligned}
		\]
		The radius $r$ is fixed independently of $\eta$, even where the
		ball crosses a wall. The wall bound and the energy estimate
		therefore prove the claimed decay, after shrinking the fixed
		neighborhood if necessary. The argument also covers the end
		heights $T=\pm H_k$.
		
		\proofstep{A bound on the middle disk.}
		For either field $f_1=q,q_T$, we define
		\[
		A_*=\max\left(\eta,\ \sup_{s=0,\ |T|\leq H_k}|f_1|/h(T)\right)
		\]
		where the supremum is over the closed cut of the passage at each
		height in this enlarged band. On $|(s,z)|=r_0$ in the domain,
		$|s|\geq c_R r_0^2$ for small $\eta$. Indeed, the two limiting
		centers are at $s=\pm r_+$. On this sphere the closed parent
		ball satisfies $2r_+s+r_0^2\leq0$, and the closed child ball
		satisfies $-2r_+s+r_0^2\leq0$. Since the rounded part shrinks to
		the origin, we may take $c_R=1/(4r_+)$.
		We choose $\lambda$ with $\lambda^2$ greater than the potential
		bounds plus $\sup|h''/h|+1$. We also require
		$\lambda^2>1+pC^{p-1}$, where $C$ bounds $|q|$ and the
		extensions of the two profiles used below on a fixed initial
		collar. These bounds hold independently of $\eta$ by
		\eqref{eqn:8-3} and Lemma~\ref{lem:7-1}.
		
		With $\lambda$ fixed, we choose $r_0$ so small that $\lambda r_0<\pi/4$. On each
		half of this horizontal ball times $[-H_k,H_k]$, we compare both signs with
		\[
		h(T)\big[A_*\cos(\lambda s)+C_{r_0}\sin(\lambda|s|)\big].
		\]
		In each half, let $J(s)$ be the factor in brackets and $V$ the
		corresponding potential. We have $h''/h=(6T^2-2)/(1+T^2)^2$ and
		\[
		(-\Delta-V)(hJ)=(\lambda^2-V-h''/h)hJ\geq hJ>0 .
		\]
		For comparison we divide by $hJ$. At a positive interior maximum of $f_1/(hJ)$, the
		equation for $f_1$ would imply $0\geq (f_1/(hJ))(-\Delta-V)(hJ)>0$. The same test
		applies to $-f_1$. On the outer side,
		$\sin(\lambda |s|)\geq\sin(\lambda c_R r_0^2)>0$, so we can
		choose $C_{r_0}$ independent of $\eta$. On the end heights,
		$|f_1|/h(T)\leq C H_k^{2-M}=o(\eta)$. The same ratio on
		the walls is at most $C\eta^{-1}(D+k)^{-1000}=o(\eta)$.
		At $s=0$ the comparison follows from the definition of $A_*$.
		
		If $A_*>\eta$, we use the mean value inequality on a ball of radius $4\eta$ about a
		maximizing point on $s=0$. This point stays away from the end heights since for
		$|T|\geq H_k/2$ the decay estimate implies $|f_1|/h(T)=o(\eta)$ uniformly.
		The ball has a fixed fraction outside the passage by the scaled geometry of
		Lemma~\ref{lem:7-2}.
		On it $h(T)/h(T_{\rm center})=1+O(\eta)$, and the comparison bounds $|f_1|/h(T_{\rm
			center})$ by $A_*(1+C\eta)+C\eta$.
		Let $T_c$ be the height of the maximizing point. On the wall in
		this ball $|f_1|\leq b_*=o(\eta)h(T_c)$. The preceding truncation
		with $g=f_1$ and $b=b_*$ yields
		$-\Delta v\leq C(v+b_*)\leq C(A_*+1)h(T_c)$ throughout the ball.
		Writing $x_c$ for its center, we apply the mean value inequality to
		\[
		v(x)+\frac{C(A_*+1)h(T_c)}{2d}|x-x_c|^2 .
		\]
		Since $v=0$ outside the passage, division by $h(T_c)$ yields,
		for some fixed $c>0$,
		\[
		A_*\leq \frac{b_*}{h(T_c)}
		+(1-c)\big((1+C\eta)A_*+C\eta\big)
		+C\eta^2(A_*+1).
		\]
		Since $b_*/h(T_c)=o(\eta)$, this proves $A_*\leq C\eta$.
		Returning to the comparison on both halves, we obtain
		\begin{equation}\label{eqn:8-4}
			|q|+|q_T|\leq C(\eta+|s|)h(T).
		\end{equation}
		
		\proofstep{Matching to the rooms.}
		On the parent side $s<0$, let $Q^-$ denote the unperturbed cylinder solution in
		these units. We write $Q^+$ for the corresponding solution on the child side. Its
		relative width is $\lambda_k'=w_{k+1}/w_k\to1$, its vertical variable is
		$(T+\xi_e)/\lambda_k'$ and its amplitude factor is
		$(\lambda_k')^{-a}$. For the outward continuation across the
		outer sphere in profile coordinates, we use
		\[
		U(r_++b,T)=\sum_{i=1}^4 d_i U(r_+-i b,T),\qquad
		\sum_{i=1}^4d_i(-i)^m=1\quad(0\leq m\leq3)
		\]
		for $b>0$ small. These four equations have a unique solution
		by the Vandermonde determinant. They match all derivatives up
		to order three, including mixed derivatives in $T$.
		The extensions have uniformly bounded $C^{3,\lambda_0}$ norms
		for some $\lambda_0>0$. Their values and first derivatives in
		$T$ decay exponentially.
		
		In each half of our neighborhood, the actual domain extends
		at most $C\eta$ beyond the corresponding outer sphere. Indeed
		the added part of the passage is $O(\eta)$ from that sphere,
		and the wall displacement in room units is $o(\eta)$.
		Writing $Q=Q^\pm$ on the corresponding half, the residuals
		\[
		R_0=-\Delta Q-(Q_+)^p,\qquad
		R_1=-\Delta Q_T-p(Q_+)^{p-1}Q_T
		\]
		vanish up to the original wall by continuity. The uniform
		regularity of the extensions and the H\"older continuity of
		$s\mapsto (s_+)^{p-1}$ on bounded intervals imply
		$|R_0|+|R_1|\leq C\eta^{\min(\lambda_0,p-1,1)}$ throughout
		the actual half region.
		
		In the two halves we claim
		\begin{equation}\label{eqn:8-5}
			|q-Q^\pm|+|q_T-Q^\pm_T|\leq C\eta+o(1)|s| .
		\end{equation}
		The estimate $q-Q^\pm=o(1)$ holds uniformly by Lemma~\ref{lem:8-2} and the
		$O(\eta)$ bound on the extensions outside the rooms. At $s=0$ we use \eqref{eqn:8-4}
		and the same bound. The trace estimates and wall displacement bound each difference
		by $O(\eta)$ on the walls. At the end heights both fields are $o(\eta)$.
		On $|(s,z)|=r_0$ both differences are $o(1)$.
		Indeed unbounded $|T|$ is covered by the derivative decay and the uniform bound on $q_T$
		just proved.
		
		For bounded $T$ the sides stay a fixed positive distance from the contact.
		By Lemma~\ref{lem:7-2} the larger charts have uniform $C^3$ bounds in room
		units and converge to the spherical walls. In smaller charts the equation for the
		pure power has uniformly bounded right side and homogeneous Dirichlet data. After
		straightening the walls, interior and boundary $W^{2,b}$ estimates with $b>d$ imply
		compactness in $C^1$. From any sequence we can choose a subsequence along which the
		center coordinates, width ratios and edge offset converge.
		
		The approximation of the values identifies each limit with the corresponding
		profile. The $T$ derivatives must agree as well. This proves
		uniform convergence on the outer side. Let
		$V_0=p\int_0^1((1-\theta)Q+\theta q)_+^{p-1}\,d\theta$
		and $V_1^*=p(q_+)^{p-1}$. Subtraction yields
		\[
		\begin{aligned}
			(-\Delta-V_0)(q-Q)&=-R_0,\\
			(-\Delta-V_1^*)(q_T-Q_T)
			&=p\big((q_+)^{p-1}-(Q_+)^{p-1}\big)Q_T-R_1 .
		\end{aligned}
		\]
		The right sides are uniformly $o(1)$, even for $1<p<2$, since
		$\sup|q-Q|=o(1)$ and $|Q_T|\leq C$. For either difference,
		we compare both signs with
		\[
		C\eta\cos(\lambda s)+o(1)\big(C_{r_0}\sin(\lambda|s|)-s^2\big).
		\]
		Here the positive coefficient tending to zero is chosen to dominate the side errors and the
		right side, using $|s|\geq c_Rr_0^2$ on the outer side.
		Indeed for $0\leq V\leq\lambda^2-1$ and $s\ne0$,
		\[
		(-\partial_s^2-V)\big(C_{r_0}\sin(\lambda|s|)-s^2\big)
		=(\lambda^2-V)C_{r_0}\sin(\lambda|s|)+2+Vs^2\geq2 .
		\]
		The function in parentheses is nonnegative on the half interval for
		large $C_{r_0}$, and is bounded by $C|s|$ there.
		The same quotient comparison with $\cos(\lambda s)>0$ proves \eqref{eqn:8-5}.
		
		\proofstep{The limit in the passage.}
		For any bounded sequence of heights $T_0$ converging to $T_*$, we consider the
		rescaled functions
		\[
		\eta^{-1}q(\eta s,\eta z,T_0+\eta y),\qquad
		\eta^{-1}q_T(\eta s,\eta z,T_0+\eta y).
		\]
		They are locally bounded by \eqref{eqn:8-4} on domains converging to $\mathcal
		N\times\mathbb R_y$. Since rescaling multiplies the potentials by $\eta^2$, all
		subsequential limits are harmonic by local interior estimates. We check the zero
		boundary data separately for the two functions. For the first function the
		convergence is locally $C^1$ up to the boundary in charts.
		For the second field the wall estimate for $q_T$ yields
		\[
		\eta^{-1}|q_T|\leq C\eta^{-2}(D+k)^{-1000}
		\leq C'(\log D)^{2/1000}D^{-1000}=:\varepsilon_j\longrightarrow0 .
		\]
		On each fixed patch let $C$ bound both the field and the absolute value
		of its Laplacian. We choose an exterior tangent ball of radius $b$ independent of $j$.
		Let $r$ denote the distance to its center. On $b\leq r\leq2b$ we define
		\[
		\begin{aligned}
			I(r)&=\int_b^r \tau^{1-d}\,d\tau,\\
			\Psi_j(r)&=\varepsilon_j+
			\left(C+\frac{3Cb^2}{2d}\right)\frac{I(r)}{I(2b)}
			-\frac{C}{2d}(r^2-b^2).
		\end{aligned}
		\]
		By the formula for the radial Laplacian, $-\Delta\Psi_j=C$.
		The endpoint values are $\varepsilon_j$ and $\varepsilon_j+C$, so
		$\Psi_j\geq\varepsilon_j$ throughout the annulus.
		Comparison bounds both signs of the field by $\Psi_j$ on the part
		of the annulus inside the domain. Since
		$\Psi_j(r)\leq\varepsilon_j+C_b(r-b)$, the limit vanishes on the wall.
		The same bound implies local uniform convergence up to the wall.
		
		In room coordinates the two poles are at $s=\pm\eta b_\eta$, with
		$b_\eta=l_e/(2\eta w_k)=6+O(R/(\eta w_k))\to6$.
		We define $\lambda_k'=w_{k+1}/w_k$ and $\widehat T=(T_0+\xi_e)/\lambda_k'$.
		The radial coordinate on the parent side expands as
		\[
		\sqrt{(r_++\eta(s+b_\eta))^2+\eta^2|z|^2}
		=r_++\eta(s+b_\eta)+O_{\rm loc}(\eta^2).
		\]
		For the child, use $\lambda_k'r_+-\eta(s-b_\eta)$ in place of
		$r_++\eta(s+b_\eta)$ and divide the radius by $\lambda_k'$.
		By the zero wall values and the identity $U_r(r_+,T)=-B(T)$, we have
		\[
		\begin{aligned}
			\eta^{-1} Q^-(\eta s,\eta z,T_0+\eta y)
			&=B(T_0)(-s-b_\eta)+O_{\rm loc}(\eta),\\
			\eta^{-1} Q^+(\eta s,\eta z,T_0+\eta y)
			&=(\lambda_k')^{-a-1}B(\widehat T)(s-b_\eta)+O_{\rm loc}(\eta).
		\end{aligned}
		\]
		The first line applies for $s\leq0$ and the second for $s\geq0$. For $Q^\pm_T$, we
		replace $B$ by $B'$ and include one more factor $(\lambda_k')^{-1}$ on the child
		side.
		
		After division by $\eta$, the error in \eqref{eqn:8-5} at the rescaled point is at
		most $C+o(1)|s|$. The second term tends to zero pointwise, and $C$ is independent of
		the point. The first limit therefore differs from $B(T_*)(-s)_++B(T_*+\zeta)(s)_+$
		by a bounded function on the whole model domain. The second limit satisfies the
		corresponding bound with $B'$. We subtract the linear combinations of $\Phi_\pm$
		with these coefficients.
		
		Both remainders are bounded harmonic functions with zero boundary data on the
		product. The derivative limit may change sign, so we use the uniqueness assertion
		for signed functions in Lemma~\ref{lem:8-4}. The two limits are
		\[
		B(T_*)\Phi_-+B(T_*+\zeta)\Phi_+,\qquad
		B'(T_*)\Phi_-+B'(T_*+\zeta)\Phi_+ .
		\]
		In particular they are independent of the extra variable $y$.
		
		On a patch of radius $c\eta$ centered at height $T$ on the
		middle disk, \eqref{eqn:8-4} yields $|q|+|q_T|\leq C\eta h(T)$.
		Indeed $|s|\leq c\eta$ there and $|h'|\leq h$. Since
		$|\Delta q|\leq |q|^p$ and $q$ vanishes on the wall, the local
		gradient estimate on this scale yields
		\[
		|\partial_s q|\leq C\bigl(\eta^{-1}\eta h(T)
		+\eta(\eta h(T))^p\bigr)\leq C' h(T).
		\]
		Let $E_\eta$ be the part of the cut in the variables $(z,T)$ where
		the transverse room coordinate is $\eta z$. We extend the integrand by
		zero off this set. Since the cut is flat,
		$dS=w_k^n\eta^{n-1}\,dz\,dT$ and each physical derivative
		contributes a factor $w_k^{-a-1}$. Hence
		\[
		\frac{F_e(u^0)}{w_k^\sigma\eta^n}
		=\int_{E_\eta}\frac{q_T(0,\eta z,T)}{\eta}
		\partial_s q(0,\eta z,T)\,dz\,dT .
		\]
		For almost every $(z,T)$ the indicator of $E_\eta$ tends to
		$\mathbf1_{\{|z|<1\}}$. The integrand is bounded by
		$C\mathbf1_{\{|z|<2\}} h(T)^2$. The two limiting factors on the disk are
		\[
		\big(B'(T)+B'(T+\zeta)\big)\phi(z),\qquad
		\big(B(T+\zeta)-B(T)\big)D(z).
		\]
		Dominated convergence proves the limit formula for the pure
		power. Let $B_\zeta(T)=B(T+\zeta)$. By exponential decay and
		integration by parts we obtain
		\[
		\begin{aligned}
			\int_{\mathbb R}(B_\zeta-B)(B'+B_\zeta')\,dT
			&=\int_{\mathbb R}(B_\zeta B'-B B_\zeta')\,dT\\
			&=2\int_{\mathbb R} B'(T)B(T+\zeta)\,dT .
		\end{aligned}
		\]
		By evenness of $B$, we can write the last integral with its
		factor two as
		\[
		2\int_0^\infty B'(T)\bigl(B(T+\zeta)-B(T-\zeta)\bigr)\,dT.
		\]
		This expression is odd in $\zeta$. If $T,\zeta>0$, then
		$T+\zeta>|T-\zeta|$, so the difference is negative. Since
		$B'(T)<0$ there, the integral is strictly positive. By
		Lemma~\ref{lem:8-4} the factor $\int_{|z|<1}\phi D\,dz$ is
		also positive.
		
		For a general reaction $P$, we compare the projected solution with $u^0$ on the same
		domain at the same offsets.
		The weighted difference is $O(\delta)$ by Lemma~\ref{lem:8-2}.
		In the cut neighborhood the horizontal position satisfies $\langle X\rangle\asymp_R D+Lkw_k$
		and $|t|\leq C_R\langle X\rangle^{20}$, hence $c w_k\leq\rho\leq C w_k$.
		Near the cut, a point of the domain lies in one of the two
		rooms, in the passage, or in the outer normal collar where the
		extension has multiplier one. In all three cases the interpolated
		height lies between the two endpoint heights. Hence
		\[
		\mathfrak d\geq |t-\tau_\xi(X)|
		\geq \bigl(|t-t_v|-|t_v-t_{v'}|\bigr)_+
		\geq w_k(|T|-B_\xi)_+ .
		\]
		By the weight formula in Lemma~\ref{lem:8-1},
		$w_k^a m_\xi\leq C(1+|T|)^{-M}$.
		This converts the weighted bound into $C\delta(1+|T|)^{-M}$ for the rescaled values.
		In room coordinates the difference of their right sides is bounded by $C\delta (1+|T|)^{-M}$
		near the cut, by the pure-power Lipschitz bound on bounded intervals and the value bound for
		the perturbation.
		The difference of their gradients on the cut is at most $C\delta\eta^{-1}(1+|T|)^{-M}$ by
		the boundary and interior gradient estimates at scale $\eta$.
		
		Let $E=q_{\rm pert}-q$, where $q_{\rm pert}$ denotes the rescaled perturbed
		solution. The difference of the products is $E_Tq_s+q_TE_s+E_TE_s$. By the preceding
		integral formula,
		\[
		\frac{|F_e(u)-F_e(u^0)|}{w_k^\sigma\eta^n}
		\leq \frac C\eta
		\int_{\mathbb R} h(T)^2
		\left(\frac\delta\eta+\delta+\frac{\delta^2}{\eta^2}\right)dT
		\leq C'\left(\frac\delta{\eta^2}+\frac{\delta^2}{\eta^3}\right)=o(1).
		\]
		Here $\delta\leq\eta^{10}$. We have only used a value estimate
		for the perturbation. All these arguments apply along arbitrary
		sequences of edges and offsets with the specified bounds.
		Taking $\xi_e=B_\xi$ and $\xi_e=-B_\xi$ therefore yields the
		uniform endpoint signs.
	\end{proof}
	
	\subsection{Balancing the forces}
	
	\begin{theorem}\label{thm:8-1}
		For each $d\geq3$ there is a connected, uniformly smooth,
		asymptotically flat epigraph $\mathcal D=\{(X,t):t>h(X)\}$ with
		$\sup_{\mathbb R^{d-1}}|\nabla h|=\infty$ and the following property.
		Let $p>1$ and let $f$ be an admissible reaction with $f(s)\sim A s^p$
		at zero, where $A>0$. For every $\epsilon_0>0$, the Dirichlet problem
		on $\mathcal D$ has uncountably many positive solutions with supremum
		less than $\epsilon_0$. Each of these solutions tends to zero at
		infinity. The same problem also has a solution with supremum one.
	\end{theorem}
	
	\begin{proof}
		\proofstep{Choosing the active tree.}
		We use $B_\xi=1$ throughout and work on the single epigraph
		$\mathcal D=\{(X,t):t>h(X)\}$ of Lemma~\ref{lem:7-2}.
		To make the connecting path explicit, let $(X_i,t_i)\in\mathcal D$,
		$i=1,2$. Since $\{h<c\}$ is the open slice of $\mathcal D$ at height
		$c$, the finite function $h$ is upper semicontinuous. We choose
		\[
		H>\max\left\{t_1,t_2,\max_{X\in[X_1,X_2]}h(X)\right\}.
		\]
		The two vertical segments from $(X_i,t_i)$ to $(X_i,H)$ and the
		horizontal segment at height $H$ form a path in $\mathcal D$.
		
		For $p,f$, we choose a rational $R$ by
		Lemma~\ref{lem:7-1} and define
		\[
		c_f=A^{-1/(p-1)},\qquad P(s)=f(c_f s_+)/c_f .
		\]
		By the power law at zero, $P(s)\sim s^p$ on the positive side.
		For fixed $p$ and $R$, we choose the constants in the weights of
		Lemma~\ref{lem:8-1} and the radius of the ball in Lemma~\ref{lem:8-2}.
		We take a dyadic $\eta$ small enough for the estimates of these
		lemmas and Lemmas~\ref{lem:8-3} and~\ref{lem:8-5} to hold.
		All further smallness conditions on $\eta$ below are uniform
		over the trees with this radius and over all allowed offsets.
		
		Each admissible pair $(R,\eta)$ occurs infinitely often. Along the trees
		with this pair, $\sup_\xi\|m_\xi\|_\infty$ tends to zero. We can therefore
		choose a tree far enough along the sequence that
		\[
		c_f C_*\sup_\xi\|m_\xi\|_\infty<\min(1/2,\epsilon_0)
		\]
		and the relative error in Lemma~\ref{lem:8-2} is at most
		$\delta=\eta^{10}$. This choice requires no rate of convergence in the
		power law. The tree, its cuts and the domain remain fixed for the rest
		of the argument.
		
		\proofstep{Distributing the forces.}
		Let $r$ vary in a small interval $[-r_*,r_*]$ whose size we specify below. For each
		input $(\xi,\omega_1)$ in Lemma~\ref{lem:8-2} we take the image
		$\widehat\omega_1$ and compute $F_e(\widehat u)$ and $L_v(\widehat u)$ as defined in
		Lemma~\ref{lem:8-3}. We define $q_e^*$ recursively in order of increasing
		level by
		\[
		D_v^*= L_v(\widehat u)+\sum_{e\ {\rm in}}q_e^*,
		\qquad q_{(v,v')}^*=\frac{\pi_{v'}}{\pi_v}D_v^*
		\]
		with one adjustment. At the two root edges $e_1,e_2$ we add $r w_0^\sigma\eta^n$ and
		$-r w_0^\sigma\eta^n$, respectively, to the formula for $q_e^*$.
		The incoming sum is empty at the root.
		The outgoing numbers always sum to $D_v^*$.
		We define new offsets by
		\[
		\widehat\xi_e=\Pi_{[-1,1]}\big(\xi_e+q_e^*-F_e(\widehat u)\big),
		\]
		where $\Pi$ denotes projection onto the closed interval.
		
		The joint map has a fixed point. Its domain is a closed convex product in a locally
		convex space. We use locally uniform convergence for the continuous functions and
		coordinatewise convergence for the sequences. By Lemma~\ref{lem:8-2} the
		function component has relatively compact image, and the offset intervals form a
		compact countable product. For convergent inputs the functions
		$\widehat u=W_\xi+m_\xi\widehat\omega_1$ converge locally uniformly.
		Indeed, on each compact region the sum defining $W_\xi$ involves
		only finitely many translates, whose heights depend on finitely
		many offsets. The zero extension of $U$ is continuous. The formula
		for $\tau_\xi$ also uses only finitely many offsets there, so the
		weights converge uniformly on this region. By Lemma~\ref{lem:8-2}
		the gradients converge uniformly on the compact faces of each fixed
		cell. If $|s|,|t|\leq C$ on these faces, then
		\[
		\left|\int_0^s P(z)\,dz-\int_0^t P(z)\,dz\right|
		\leq |s-t|\max_{|z|\leq C}|P(z)|.
		\]
		Hence the stress tensors converge uniformly there. Each $F_e$
		and $L_v$ is continuous, and each $q_e^*$ depends on only finitely
		many of these integrals.
		
		The closed convex hull of the image lies in the same product.
		It is compact by local equicontinuity, the diagonal form of
		Arzel\`a--Ascoli and compactness of the product of intervals.
		The map sends this compact convex hull into itself. By the
		Schauder--Tychonoff theorem \cite{Tychonoff}, it has a fixed point
		there. We need the force estimates only at a fixed point.
		
		\proofstep{Why the projected coordinates are interior.}
		At a fixed point, $\widehat u=u$. Let $v_0,\ldots,v_k=v$
		be the path to the source of an edge $e=(v,v')$. Define
		$\varepsilon_e=1$ if the path from the root to $v'$ begins
		with $e_1$ and $\varepsilon_e=-1$ otherwise. Dividing the
		recursion by the vertex weights, we obtain
		\[
		\frac{q_e^*}{\pi_{v'}}
		=2\varepsilon_e r w_0^\sigma\eta^n
		+\sum_{l=0}^{k}\frac{L_{v_l}(u)}{\pi_{v_l}} .
		\]
		Indeed, each root child has weight $1/2$. At any other step
		the quotient is the incoming quotient plus the local term
		$L_v(u)/\pi_v$. By the weight bounds in Section~\ref{sec:7}
		and Lemma~\ref{lem:8-3},
		\[
		\sum_{l=0}^{k}\frac{|L_{v_l}(u)|}{\pi_{v_l}}
		\leq C\sum_{l\geq0}(1+l/K)w_l^\sigma(D+l)^{-100}.
		\]
		The sum is $o(w_0^\sigma\eta^n)$ uniformly.
		To see both this and the comparison of forces, use
		\[
		1\leq\frac{w_l}{w_0}
		\leq1+\log(1+l/K),\qquad
		C_\sigma^{-1}(1+l/K)^{-1/2}
		\leq \frac{w_l^\sigma}{w_0^\sigma}\leq C_\sigma(1+l/K)^{1/2}.
		\]
		Here $D>K$ and arbitrary fixed powers of the logarithm are dominated by the indicated half
		power.
		After division by $w_0^\sigma$, the sum is at most
		\[
		C_\sigma\sum_{l\geq0}(D+l)^{3/2-100}
		\leq C'_\sigma D^{-97}
		=o(\eta^n),
		\]
		since $\eta^{-n}\leq C_n(\log D)^{n/1000}$.
		Using $\pi_{v'}\leq 2/(1+k/K)$, for an edge leaving level
		$k$ we obtain
		\[
		\frac{|q_e^*|}{\eta^n w_k^\sigma}\leq C_\sigma(2|r|+o(1))(1+k/K)^{-1/2}.
		\]
		We choose $r_*>0$ so that $2C_\sigma r_*<\mathcal F(1)/4$.
		For all sufficiently small $\eta$, the preceding bound is
		less than $\mathcal F(1)/2$ on every edge. By
		Lemma~\ref{lem:8-5}, $F_e/(\eta^n w_k^\sigma)$ is at least
		$3\mathcal F(1)/4$ at $\xi_e=1$ and at most
		$-3\mathcal F(1)/4$ at $\xi_e=-1$. In the former case
		$\xi_e+q_e^*-F_e<1$, and in the latter case
		$\xi_e+q_e^*-F_e>-1$. Projection cannot fix either endpoint.
		Since projection onto $[-1,1]$ has just one preimage at
		each interior value, we have $F_e=q_e^*$ at the fixed point.
		
		\proofstep{Eliminating the projections.}
		We check that $Q_v+w_k\operatorname{supp}Z$ lies in the
		cell of $v$. Its horizontal projection stays at distance at
		least $c_Zw_k$ from the annular walls and cuts for small $\eta$,
		by compact support in $A_R\times\mathbb R$ and the wall estimates
		of Lemma~\ref{lem:7-2}. If $|y_d|\leq C_Z$ on $\operatorname{supp}Z$,
		then each $(X,t)=Q_v+w_k y$ in this support satisfies
		\[
		|t|\leq (k+C_Z)w_k,\qquad
		\langle X\rangle\geq c_R(D+Lkw_k).
		\]
		Since $w_k=\log(D+k)\leq D+k$ and $Lw_k\geq1$, we have
		\[
		\frac{|t|}{S(X)}\leq
		C_{R,Z}\frac{(D+k)^2}{(D+k)^{20}}
		\leq C_{R,Z}D^{-18}<1
		\]
		for large $D$, uniformly in $k$. The support lies between the
		caps, and no support from another vertex enters this cell. Let $u_v(y)=w_k^a u(Q_v+w_k y)$. Since
		$w_k^a m_\xi(Q_v+w_k y)\leq C$ on $\operatorname{supp}Z$,
		Lemma~\ref{lem:8-2} implies
		\[
		\sup_v\sup_{y\in\operatorname{supp}Z}|u_v(y)-U(y)|
		\leq C\|u-W\|_*=o(1).
		\]
		
		For the tensor defined above we have
		\[
		\begin{aligned}
			\sum_{i=1}^d\partial_i\mathsf T_{id}
			&= (\Delta u)u_t+\sum_i u_i u_{it}
			+P(u)u_t-\sum_i u_i u_{it}\\
			&=-(\mathcal J c)u_t .
		\end{aligned}
		\]
		Each cell is bounded by the two caps, the wall and disjoint
		cut faces. At a cut the unit normal $\mathbf e$ is horizontal.
		At an intersection with the wall, $\mathbf e\cdot\nu=o(1)$
		because the reference tube is straight and the scaled wall
		perturbation tends to zero in $C^1$ by Lemma~\ref{lem:7-2}.
		For $V=\alpha\mathbf e+\beta\nu$ there, we obtain
		\[
		|V_X|^2
		=\alpha^2+(1-\nu_t^2)\beta^2+2\alpha\beta\,\mathbf e\cdot\nu
		\geq\tfrac12(\alpha^2+\beta^2),\qquad
		|V_t|\leq C\langle X\rangle^{-1000}|V_X| .
		\]
		The bound also holds for either normal alone. A cap normal
		$(-\nabla S,\pm1)$ cannot lie in this span, since
		$|\nabla S|\leq20\langle X\rangle^{19}$ and the active tree
		lies sufficiently far from the origin.
		
		The defining gradients are linearly independent even at triple intersections. By the
		implicit function theorem we have local orthant charts. The reaction is locally
		Lipschitz, and the moment sources and walls are smooth. By local boundary regularity
		the stress tensor is $C^1$ up to each face, so we may apply the divergence theorem
		on the cell.
		The wall term is nonpositive.
		In fact on a true wall we have $\nabla u=(\partial_\nu u)\nu$, so its contribution is
		\[
		\int_{\mathcal W_v}(\mathsf T\nu)_t\,dS
		=\tfrac12\int_{\mathcal W_v}\nu_t|\nabla u|^2\,dS\leq0 .
		\]
		The outgoing cut normals point in the chosen edge directions.
		The projected source has scale $w_k^{-a-2}$ and $u_t$ has scale $w_k^{-a-1}$.
		Integration over the cell contributes $w_k^{n+1}$.
		The product of these factors is $w_k^{n-2-2a}=w_k^\sigma$. We obtain
		\[
		\sum_{e\ {\rm out}} F_e-\sum_{e\ {\rm in}}F_e-L_v
		=-c_v w_k^\sigma\int Z(y)\,\partial_{y_d}u_v(y)\,dy .
		\]
		The left side is zero because $F_e=q_e^*$ and the outgoing
		prescriptions sum to $D_v^*$. It suffices to control the
		values on the support of $Z$, since
		\[
		\left|\int Z(\partial_{y_d}u_v-U_t)\right|
		=\left|\int(\partial_{y_d} Z)(u_v-U)\right|
		\leq\|\partial_{y_d} Z\|_1\sup_{\operatorname{supp} Z}|u_v-U|=o(1).
		\]
		The bound is uniform in $v$. Since $\int ZU_t>0$, we conclude that $c_v=0$ for every
		vertex. Hence $-\Delta u=P(u)$ with zero boundary data, and
		$P(u)\geq0$ since $c_f|u|<1/2$. The bound $|u|\leq C_*\rho^{-a}$
		implies $u\to0$ at infinity. If $u$ took a negative value, it
		would attain a negative minimum at an interior point, contrary
		to the strong minimum principle. The approximation to the
		positive function $U$ in the root room excludes $u\equiv0$.
		Connectedness now implies $u>0$. By the definition of $P$,
		\[
		-\Delta(c_f u)=c_f P(u)=f(c_f u),\qquad
		\|c_f u\|_\infty\leq c_f C_*\sup_\xi\|m_\xi\|_\infty<\epsilon_0 .
		\]
		
		For a fixed tree the cuts are independent of $r$. Since the two children of the root
		have equal weights,
		\[
		F_{e_1}(u)-F_{e_2}(u)=2r w_0^\sigma\eta^n .
		\]
		This identity distinguishes the solutions for different values of $r$ even if a
		particular $r$ admits several fixed points.
		
		The defining function of $\mathcal D$ is unbounded in both
		directions and has unbounded slope. To see this, take $v=(k,0)$
		in the chosen tree and write
		\[
		P_v=(D+Lkw_k)E,\qquad X_v=P_v+Rw_kE .
		\]
		The point $P_v$ lies in the central hole and $X_v$ lies halfway
		between the two spheres of the annulus. Their distances from
		$\partial\omega$ are at least $w_k$, whereas
		$s(P_v)+s(X_v)=O(\sqrt{w_k})$ since $w_k=\log(D+k)$.
		By Lemma~\ref{lem:7-2}(ii), for large $k$ we have
		\[
		(P_v,S(P_v)/2)\notin\mathcal D,\qquad
		(X_v,-S(X_v)/2)\in\mathcal D .
		\]
		Hence $h(P_v)\geq S(P_v)/2$ and $h(X_v)<-S(X_v)/2$.
		Since $S(P_v)\geq(D+Lkw_k)^{20}$, the mean value theorem yields
		\[
		\sup_{[P_v,X_v]}|\nabla h|
		\geq\frac{h(P_v)-h(X_v)}{|P_v-X_v|}
		\geq \frac{S(P_v)+S(X_v)}{2R w_k}\longrightarrow\infty
		\qquad (k\to\infty).
		\]
		By the ball subsolution in Proposition~\ref{prop:6-1}, there is a solution with
		supremum one on the same domain. This solution differs from all the small solutions
		just constructed.
	\end{proof}
	
	\subsection{Conclusion for the three domain classes}
	
	\begin{proof}[Proof of Theorem~\ref{thm:1-3}]
		Theorem~\ref{thm:5-1} applies to every nonempty compact strongly
		star-shaped obstacle under our boundary assumptions. Its counterexamples use balls, which are star-shaped about
		every interior point. This proves the first assertion, including the endpoint.
		The dilation by $L$ of the unit strip is the strip of Proposition~\ref{prop:5-1}.
		Its two arches prove the second assertion for a fixed reaction and all large $L$.
		
		For $d=2$ we apply Theorem~\ref{thm:6-1}. For $d\geq3$ we use
		Theorem~\ref{thm:8-1} with $\epsilon_0<1$. Uniqueness on the half-space follows
		from Proposition~\ref{prop:6-1}.
		
		In dimension one a finite epigraph is a translated half-line,
		covered by Proposition~\ref{prop:6-1}.
		
		There is no connected exterior of a nonempty compact strongly star-shaped obstacle on the
		line.
	\end{proof}
	
	\section{The energy of a profile on a half-cylinder}\label{sec:9}
	
	For Question~7(i) of \cite[Section~8.5]{BG}, we consider the domain
	$D=\{(y,t):y\in\omega,\ t>\tau(y)\}$ of Theorem~\ref{thm:1-4}.
	Each solution on $D$ approaches an equilibrium $w$ on $\omega$.
	An identity for $E(v)-E(w)$ explains why $w$ must satisfy
	\eqref{eqn:1-7}. The same inequality allows us to construct a solution
	on $D$ with limit $w$.
	
	On the full cylinder, Vega \cite{Vega} studied travelling fronts
	with Dirichlet data on the lateral wall. Muratov and Novaga
	\cite{MN} used the energy of the cross-section to study travelling
	waves by variational methods. Rabinowitz \cite{Rabinowitz}
	constructed solutions joining periodic states and also discussed
	Dirichlet data on strips.
	
	De Regibus and Ruiz \cite[Theorem~1.1]{DR} treated the stationary
	equation on the full cylinder. They considered $C^1$ reactions for which zero
	is an isolated global minimizer of the energy on $H^1_0(\omega)$
	and a positive global minimizer exists. They constructed an
	increasing stationary solution joining zero to the least positive
	global minimizer. Both limits have energy zero.
	
	On a half-cylinder, the choice $v=0$ in \eqref{eqn:1-7} requires
	$E(w)<E(0)=0$. Lemma~\ref{lem:9-2} relates $E(w)$ to the gradient
	on the base.
	
	The choice $\tau=0$ corresponds to a flat base. The theorem also covers
	domains with a rounded lower edge. For example, let $\rho$ be smooth on
	$\overline\omega$, with $0<\rho<1/2$ in $\omega$, $\rho=0$ and
	$|\nabla\rho|>0$ on $\partial\omega$. We define
	\[
	h(t)=
	\begin{cases}
		\exp(-1/t^2) & t<0,\\
		0 & t\geq0 .
	\end{cases}
	\]
	For $y\in\omega$, the condition $\rho(y)>h(t)$ is equivalent to
	$t>\tau(y)$ with $\tau(y)=-(\log(1/\rho(y)))^{-1/2}$.
	Since $h'(t)\ne0$ for $t<0$ and $\nabla\rho\ne0$ on the vertical
	wall, the level surface $\rho(y)=h(t)$ is smooth. The part with
	$t\geq0$ is cylindrical and the part with $t\leq0$ is compact.
	
	\subsection{The limit along the cylinder}
	
	\begin{lemma}\label{lem:9-1}
		Every bounded positive Dirichlet solution $u$ on $D$ satisfies $u_t>0$.
		For some positive equilibrium $w$ on $\omega$,
		\[
		\|u(\cdot,t)-w\|_{C^1(\overline\omega)}
		+\|u_t(\cdot,t)\|_{L^\infty(\omega)}\longrightarrow0
		\qquad (t\to\infty).
		\]
	\end{lemma}
	
	\begin{proof}
		By Lemma~\ref{lem:2-1}, $0<u<1$ in $D$.
		
		We claim that $\nabla u$ is bounded up to the boundary. In uniform
		smooth charts this follows from the local Dirichlet estimates since
		$u$ and $f(u)$ are bounded. For a flat base Lemma~\ref{lem:2-2}
		with barriers zero and one ensures that $u$ is a local weak
		solution up to the edge. We use the odd reflection across $t=0$
		from its proof, with source $g=Cu+f(u)$. Since
		$\widetilde g=C\widetilde u+\widetilde f(\widetilde u)$ for the
		odd extension $\widetilde f$ of $f$, testing with
		$\varphi(y,t)-\varphi(y,-t)$ as there yields
		\[
		-\Delta\widetilde u=\widetilde f(\widetilde u)
		\quad\text{in }\omega\times\mathbb R,\qquad
		\widetilde u=0\quad\text{on }\partial\omega\times\mathbb R .
		\]
		Local $W^{2,p}$ estimates with $p>d$ on this smooth cylinder
		yield the claimed bound.
		
		We apply the moving plane method of Gidas, Ni and Nirenberg
		\cite{GNN} with the comparison on small regions used by Berestycki
		and Nirenberg \cite{BN} and Dancer \cite{Dancer}. See also
		\cite[Section~7.6]{BG}. The cap cut from a curved base can have
		several components, so we use its volume to control the comparison.
		Let us define $D_\lambda=D\cap\{t<\lambda\}$ and
		$u^\lambda(y,t)=u(y,2\lambda-t)$ on $D_\lambda$.
		If $\tau(y)<t<\lambda$, then $2\lambda-t>t>\tau(y)$, so the reflected
		point belongs to $D$. On $\partial D_\lambda$ we have $u\leq u^\lambda$.
		Let $z=(u-u^\lambda)_+$ and $K=\max_{[0,1]}|f'|$.
		Testing the difference of the equations with $z$ yields
		\[
		\int_{D_\lambda}|\nabla z|^2
		=\int_{D_\lambda}(f(u)-f(u^\lambda))z
		\leq K\int_{D_\lambda}z^2 .
		\]
		Indeed, $(z-\varepsilon)_+$ has compact support in $D_\lambda$.
		Since $\nabla u$ is bounded, the difference satisfies
		\[
		\|z-(z-\varepsilon)_+\|_{H^1(D_\lambda)}^2
		\leq \varepsilon^2 |D_\lambda|
		+\int_{\{0<z\leq\varepsilon\}}|\nabla z|^2\longrightarrow0 .
		\]
		This proves $z\in H^1_0(D_\lambda)$, even if the cap is not smooth.
		For $\lambda$ in a bounded interval all the caps lie in one ball.
		We extend $z$ by zero and apply H\"older's inequality on $\{z>0\}$
		and the Sobolev inequality on the ball. We obtain
		\[
		\int_{D_\lambda}z^2
		\leq C|\{z>0\}|^{1-2/p}\int_{D_\lambda}|\nabla z|^2 ,
		\]
		where $p=2d/(d-2)$ if $d>2$ and $p=4$ if $d=2$.
		If $CK|\{z>0\}|^{1-2/p}<1$, then the two inequalities imply
		$\int_{D_\lambda}|\nabla z|^2=0$, so $z=0$.
		
		Since $|D_\lambda|\leq|\omega|(\lambda-\inf \tau)$, comparison holds
		for $\lambda$ just above $\inf \tau$. We define
		\[
		\lambda_*=\sup\{\lambda>\inf \tau:\ u\leq u^\mu\text{ on }D_\mu
		\text{ for every }\inf \tau<\mu\leq\lambda\}.
		\]
		Suppose $\lambda_*<\infty$. By continuity, $u\leq u^{\lambda_*}$
		in $D_{\lambda_*}$. Each component contains a vertical interval
		that reaches the lower graph. At its lower endpoint $u=0$ and
		$u^{\lambda_*}>0$. The strong maximum principle implies
		$u<u^{\lambda_*}$ throughout the component.
		
		We choose a compact subset of the cap whose complement has arbitrarily
		small measure. Strict comparison persists on this compact subset for
		nearby heights. For $\lambda>\lambda_*$ the added slice has measure
		at most $|\omega|(\lambda-\lambda_*)$. The estimate for $\{z>0\}$
		therefore extends comparison beyond $\lambda_*$, a contradiction.
		
		For any two heights above $\tau(y)$, reflection about their midpoint
		shows that $u$ is nondecreasing in $t$. Since $u_t$ solves
		$-\Delta u_t=f'(u)u_t$ and cannot vanish identically, we have
		$u_t>0$ by the strong maximum principle.
		
		The limit $w(y)=\lim_{t\to\infty}u(y,t)$ exists by monotonicity
		and boundedness. On any fixed bounded interval of $t$, the translates
		$u(y,t+s)$ have the same lateral wall for all sufficiently large $s$.
		By interior and boundary estimates they form a relatively compact
		family in $C^1$ on smaller closed slabs. Each limit equals $w(y)$
		independently of $t$. Passing to the limit in the weak equation,
		we obtain $-\Delta_y w=f(w)$ with zero trace and $w>0$ in $\omega$.
		By elliptic regularity $w$ is a classical solution. Since every
		convergent subsequence has the same limit, both asserted norms
		tend to zero.
	\end{proof}
	
	\subsection{An identity for all lower profiles}
	
	For a flat base and $v=w$, the formula below reduces to the
	Hamiltonian identity on a cylinder \cite[Proposition~2.1]{DR}.
	See also Gui \cite{Gui}. To compare $w$ with every
	$v$ between zero and $w$, we use the height at which $u$ takes
	a prescribed value. This calculation is related to the classical
	method of fields of extremals reviewed in
	\cite[Section~1.2]{CEF}.
	
	\begin{lemma}\label{lem:9-2}
		For a solution $u$ with limit $w$, the height $T(y,s)$ is defined by
		$u(y,T(y,s))=s$ for $y\in\omega$ and $0\leq s<w(y)$.
		We define
		\[
		P(y,s)=\nabla_y u(y,T(y,s)),\qquad Q(y,s)=u_t(y,T(y,s)).
		\]
		At $s=w(y)$ we take $P(y,w(y))=\nabla w(y)$ and $Q(y,w(y))=0$.
		For every $v\in H^1_0(\omega)$ with $0\leq v\leq w$ we have
		\begin{equation}\label{eqn:9-1}
			\begin{aligned}
				E(v)+\frac12\int_\omega |\nabla u(y,\tau(y))|^2\,dy
				&=\frac12\int_\omega|\nabla v-P(y,v)|^2\,dy\\
				&\quad+\frac12\int_\omega Q(y,v)^2\,dy .
			\end{aligned}
		\end{equation}
		In particular $w$ satisfies \eqref{eqn:1-7}.
	\end{lemma}
	
	\begin{proof}
		The inverse height exists by Lemma~\ref{lem:9-1}.
		At an interior point of the bottom graph, the gradient points in the
		inward normal direction. By Hopf's lemma,
		\[
		Q(y,0)=\frac{|\nabla u(y,\tau(y))|}{\sqrt{1+|\nabla \tau(y)|^2}}>0.
		\]
		Interior and local boundary regularity imply that $u$ is $C^2$
		up to the open base. By the implicit function theorem, $T$ is $C^1$
		up to $s=0$ locally in $\omega$. For fixed $y$, we have
		$T(y,s)\to\infty$ as $s\uparrow w(y)$, since $u(y,t)<w(y)$
		at every finite height. Lemma~\ref{lem:9-1} therefore proves the
		continuity of $P$ and $Q$ in $s$ at the upper endpoint.
		
		For $s<w(y)$ we differentiate $u(y,T(y,s))=s$ to obtain
		\[
		P_i+QT_{y_i}=0,\qquad QT_s=1 .
		\]
		In particular, $\partial_{y_i}P_i=u_{y_i y_i}-u_{y_it}P_i/Q$,
		$\partial_s P_i=u_{y_it}/Q$ and $\partial_sQ=u_{tt}/Q$.
		With $G=|P|^2+Q^2$ we obtain
		\begin{align*}
			\operatorname{div}_y P
			&=\Delta_y u-Q^{-1}\nabla_y u_t\cdot P,\\
			\tfrac12 G_s
			&=Q^{-1}\nabla_y u_t\cdot P+u_{tt}.
		\end{align*}
		Here all derivatives of $u$ are evaluated at $(y,T(y,s))$.
		Adding the two lines yields
		$\operatorname{div}_y P=-f(s)-G_s/2$.
		
		For $R>\sup\tau$ we define $u_R(y)=u(y,R)$ and $v_R=\min\{v,u_R\}$.
		On each compact $K\subset\omega$, the quantity
		\[
		\min\{u_t(y,t):y\in K,\ \tau(y)\leq t\leq R\}
		\]
		is positive by Hopf's lemma and Lemma~\ref{lem:9-1}. Hence $P,Q$
		and their first derivatives are bounded for $y\in K$ and
		$0\leq s\leq u_R(y)$. We need no lower bound on $Q$ near
		$\partial\omega$ or as $R\to\infty$.
		The Sobolev chain rule for $J_R(y)=\int_0^{v_R(y)}P(y,s)\,ds$ yields
		\begin{equation}\label{eqn:9-2}
			\begin{aligned}
				\operatorname{div}_y J_R
				&=P(y,v_R)\cdot\nabla v_R
				+\int_0^{v_R}\operatorname{div}_y P(y,s)\,ds\\
				&=P(y,v_R)\cdot\nabla v_R-F(v_R)
				-\tfrac12G(y,v_R)+\tfrac12G(y,0).
			\end{aligned}
		\end{equation}
		By the gradient bound in Lemma~\ref{lem:9-1} we have
		\[
		|J_R(y)|\leq C w(y)\leq C'\operatorname{dist}(y,\partial\omega).
		\]
		We choose a cutoff $\eta_\delta$ that vanishes within distance $\delta$
		of the boundary and equals one at distance at least $2\delta$.
		We can require $|\nabla\eta_\delta|\leq C/\delta$.
		Since $\partial\omega$ is smooth, its inner strip $\omega_{2\delta}$
		of width $2\delta$ satisfies $|\omega_{2\delta}|\leq C\delta$. Therefore
		\[
		\left|\int_\omega J_R\cdot\nabla\eta_\delta\right|
		\leq (2C'\delta)(C/\delta)|\omega_{2\delta}|\leq C''\delta .
		\]
		Every term in the last line of \eqref{eqn:9-2} is integrable.
		Testing with $\eta_\delta$ and letting $\delta\downarrow0$
		shows that the integral of the right side is zero.
		
		By Lemma~\ref{lem:9-1}, $u_R\to w$ in $C^1(\overline\omega)$.
		Since $v\leq w$, we have $v_R\uparrow v$ almost everywhere and
		\[
		|\nabla v_R-\nabla v|
		\leq|\nabla u_R-\nabla w|
		+\mathbf1_{\{v>u_R\}}|\nabla w-\nabla v| .
		\]
		The second term tends to zero on $\{v<w\}$ and vanishes almost
		everywhere on $\{v=w\}$, where $\nabla(v-w)=0$ almost everywhere.
		Dominated convergence yields $v_R\to v$ in $H^1(\omega)$.
		The bounded fields $P(y,v_R)$ and $Q(y,v_R)$ converge in $L^2$
		by continuity in $s$. Passing to the limit in the integrated
		identity, we obtain
		\[
		\int_\omega F(v)
		=\int_\omega \left(P(y,v)\cdot\nabla v
		-\tfrac12 G(y,v)+\tfrac12 G(y,0)\right).
		\]
		Substitution in \eqref{eqn:1-6} yields \eqref{eqn:9-1}, since
		\[
		|\nabla v|^2-2P(y,v)\cdot\nabla v+G(y,v)
		=|\nabla v-P(y,v)|^2+Q(y,v)^2 .
		\]
		The bottom integral uses base measure $dy$ because we integrated
		a divergence in $y$.
		
		At $v=w$ the right side of \eqref{eqn:9-1} vanishes. In particular
		\begin{equation}\label{eqn:9-3}
			-2E(w)=\int_\omega |\nabla u(y,\tau(y))|^2\,dy .
		\end{equation}
		Subtracting the identity for $w$ leaves $E(v)-E(w)$ on the left.
		On the set $\{v<w\}$ we have $Q(y,v)>0$, also where $v=0$.
		If $v\ne w$, then this set has positive measure and $E(v)>E(w)$.
	\end{proof}
	
	\subsection{Construction and uniqueness at a fixed limit}
	
	\begin{proof}[Proof of Theorem~\ref{thm:1-4}]
		By Lemmas~\ref{lem:9-1} and \ref{lem:9-2}, every solution
		has a limit that satisfies \eqref{eqn:1-7}. We must show that each
		such limit corresponds to exactly one solution.
		
		\proofstep{Existence for a prescribed limit.}
		Let $w$ be an equilibrium satisfying \eqref{eqn:1-7}. We extend it to
		$D$ by $w(y,t)=w(y)$. For $m<\inf \tau$, $H>\sup \tau$ and $R>H+1$,
		the domain $D_R=D\cap\{t<R\}$ is bounded and Lipschitz.
		Its upper face meets the vertical wall at right angles.
		We prescribe the trace of $V_0(y,t)=\min\{1,(t-H)_+\}w(y)$,
		which equals $w$ on the top and zero elsewhere.
		
		For $0\leq V\leq w$ the energy on $D_R$ is defined by
		\[
		I_R(V)=\int_{D_R}\left(\tfrac12|\nabla V|^2-F(V)\right).
		\]
		To allow variations of either sign, we define for all real $s$
		\[
		g(y,s)=f\big(\min\{w(y),s_+\}\big),\qquad
		\mathcal G(y,s)=\int_0^s g(y,r)\,dr.
		\]
		Let $\mathcal I_R$ denote the functional with $\mathcal G(y,V)$
		in place of $F(V)$ on $V_0+H^1_0(D_R)$. If
		$M=\max_{[0,1]}|f|$, then
		$|\mathcal G(y,s)-\mathcal G(y,r)|\leq M|s-r|$.
		By Poincar\'e's inequality for $V-V_0$ we have
		\[
		\mathcal I_R(V)
		\geq \tfrac12\|\nabla V\|_2^2-M|D_R|^{1/2}\|V\|_2
		\geq \tfrac12\|\nabla V\|_2^2-C_R(1+\|\nabla V\|_2).
		\]
		Any minimizing sequence has a subsequence converging weakly in
		$H^1$ and strongly in $L^2$ to a function $U_R$ with the prescribed
		trace. The potential integral converges by the Lipschitz bound.
		Weak lower semicontinuity of the gradient integral shows that $U_R$
		minimizes $\mathcal I_R$. Since $g$ is bounded and continuous,
		for every $\phi\in H^1_0(D_R)$ we have
		\[
		0=\left.\frac d{dh}\mathcal I_R(U_R+h\phi)\right|_{h=0}
		=\int_{D_R}\bigl(\nabla U_R\cdot\nabla\phi-g(y,U_R)\phi\bigr).
		\]
		
		The negative part is defined by $(U_R)_-=\max\{-U_R,0\}$.
		We test the equation for $U_R$ with $-(U_R)_-$ and the equation
		for $U_R-w$ with $(U_R-w)_+$. Both tests have zero trace since
		$0\leq V_0\leq w$. On $\{U_R<0\}$ we have $g(y,U_R)=f(0)=0$,
		and on $\{U_R>w\}$ we have $g(y,U_R)=f(w)=-\Delta w$. Hence
		\begin{align*}
			\int_{D_R}|\nabla(U_R)_-|^2
			&=-\int_{D_R}g(y,U_R)(U_R)_-=0,\\
			\int_{D_R}|\nabla(U_R-w)_+|^2
			&=\int_{D_R}\big(g(y,U_R)-f(w)\big)(U_R-w)_+=0.
		\end{align*}
		By Poincar\'e's inequality, $0\leq U_R\leq w$. In this range
		$g=f$ and $\mathcal G=F$. It follows that $-\Delta U_R=f(U_R)$ and
		\[
		I_R(U_R)=\mathcal I_R(U_R)
		\leq\mathcal I_R(V_0)=I_R(V_0).
		\]
		
		\proofstep{Passing to the entire half-cylinder.}
		Let $C_{m,R}=\omega\times(m,R)$. We extend $U_R$ by zero below the
		base. Indeed, $U_R-V_0\in H^1_0(D_R)$ extends by zero to an element
		of $H^1_0(C_{m,R})$ by approximation with compactly supported smooth
		functions. The formula for $V_0$ already defines it throughout
		$C_{m,R}$, where it vanishes for $t\leq H$. Adding the two functions
		shows that
		\[
		U_R\in H^1(C_{m,R})\cap L^2((m,R);H^1_0(\omega)).
		\]
		Almost every horizontal slice lies between zero and $w$.
		Since $F(0)=0$, Fubini's theorem yields
		\begin{align}
			I_R(U_R)-(R-m)E(w)
			&=\int_m^R \left(\tfrac12\|\partial_t U_R(\cdot,t)\|_2^2
			+E(U_R(\cdot,t))-E(w)\right)\,dt .\label{eqn:9-4}
		\end{align}
		The integrand is nonnegative by \eqref{eqn:1-7}.
		Since $V_0=w$ above $H+1$, we obtain
		\begin{align*}
			I_R(U_R)-(R-m)E(w)
			&\leq I_R(V_0)-(R-m)E(w)\\
			&=-(H-m)E(w)+\tfrac12\|w\|_2^2
			+\int_0^1\bigl(E(\theta w)-E(w)\bigr)\,d\theta .
		\end{align*}
		We denote the last expression by $C_w$. It is independent of $R$.
		For $m<S<R$, nonnegativity in \eqref{eqn:9-4} yields
		\begin{align*}
			\frac12\int_{C_{m,S}}|\nabla U_R|^2
			&\leq C_w+(S-m)E(w)+\int_{C_{m,S}} F(U_R)\\
			&\leq C_w+(S-m)|\omega|\max_{[0,1]}F ,
		\end{align*}
		where we used $E(w)<0$.
		Since $0\leq U_R\leq1$, the $H^1$ norm on every fixed slab is bounded
		independently of $R$. By a diagonal argument we can choose a subsequence
		that converges weakly in $H^1$ and strongly in $L^2$ on every such
		slab to a function $u$ with $0\leq u\leq w$. Its trace on
		$\partial D\cap\{t<S\}$ is zero by weak continuity of the trace map
		on $D\cap\{t<S\}$ for $S>H$. The extension still vanishes below
		the base. Since $\|f(U_R)-f(u)\|_2\leq\max_{[0,1]}|f'|\,\|U_R-u\|_2$
		on each slab, the weak equations yield $-\Delta u=f(u)$ in $D$.
		Local estimates imply that $u$ is classical in $D$ and continuous
		up to the boundary. For a flat base we use the reflection in
		Lemma~\ref{lem:9-1}.
		
		Let $R_k\to\infty$ denote the chosen subsequence. For $S>H$
		we use weak lower semicontinuity and convergence of the potential
		on $C_{m,S}$. We obtain
		\begin{align*}
			&\int_m^S\!\left(\tfrac12\|u_t(\cdot,t)\|_2^2
			+E(u(\cdot,t))-E(w)\right)dt\\
			&\quad\leq\liminf_{k\to\infty}\int_{C_{m,S}}
			\left(\tfrac12|\nabla U_{R_k}|^2-F(U_{R_k})\right)
			-(S-m)E(w)\leq C_w .
		\end{align*}
		The integrand on the left is nonnegative by \eqref{eqn:1-7}.
		Its integral over $(m,\infty)$ is therefore at most $C_w$.
		If $u\equiv0$, then this integrand would equal $-E(w)>0$ at every
		height. The strong minimum principle now implies $u>0$ in $D$.
		By Lemma~\ref{lem:9-1}, $u$ approaches a profile $w_*\leq w$ and
		the integrand tends to $E(w_*)-E(w)$. Finiteness of the integral
		forces $E(w_*)=E(w)$, so \eqref{eqn:1-7} implies $w_*=w$.
		
		\proofstep{Uniqueness for a prescribed limit.}
		Suppose $u_1,u_2$ have the same limit $w$. Both satisfy $u_i\leq w$
		by monotonicity. The function $w(y)$ solves the equation in $D$
		and has nonnegative boundary values. It is therefore an upper barrier.
		We apply Lemma~\ref{lem:2-2} with lower barrier zero and upper
		barrier $w$. The greatest solution $U$ in this interval satisfies
		\[
		u_i(y,t)\leq U(y,t)\leq w(y)\quad(i=1,2).
		\]
		Both bounds tend to $w(y)$ as $t\to\infty$, so $U$ has the same limit.
		If $U\ne u_i$, then $U-u_i>0$ in $D$ by the strong maximum principle,
		since the difference quotient of $f$ is bounded. At each point
		$(y,\tau(y))$ with $y\in\omega$, Hopf's lemma yields
		\[
		|\nabla U(y,\tau(y))|>|\nabla u_i(y,\tau(y))| ,
		\]
		since both gradients point along the inward normal.
		By \eqref{eqn:9-3} both squared norms integrate to $-2E(w)$
		over $\omega$. This contradiction proves $U=u_1=u_2$.
	\end{proof}
	
	\subsection{Existence and the number of solutions}
	
	\begin{corollary}\label{cor:9-1}
		There is a positive bounded solution on $D$ exactly when
		\[
		\min\{E(v):v\in H^1_0(\omega),\ 0\leq v\leq1\}<0.
		\]
		If there is exactly one positive equilibrium $w$ on $\omega$,
		there is exactly one solution on $D$ when $E(w)<0$ and none otherwise.
		When $f'(0)>\lambda_1(\omega)$, the minimum is always negative.
		Here $\lambda_1(\omega)$ is the first Dirichlet eigenvalue of $-\Delta_y$.
	\end{corollary}
	
	\begin{proof}
		Necessity follows from \eqref{eqn:1-7} with $v=0$.
		For sufficiency, we choose a minimizer $w$ with least $\int_\omega w$
		among all minimizers. Both choices follow by compactness. On the
		constraint we have
		\[
		\tfrac12\|\nabla v\|_2^2\leq E(v)+|\omega|\max_{[0,1]}F .
		\]
		Every minimizing sequence has a subsequence converging weakly in
		$H^1_0$ and strongly in $L^2$. The limit meets the constraint and
		minimizes $E$ by lower semicontinuity. This argument applies also to
		a sequence of minimizers whose integrals approach the infimum of
		those integrals.
		
		We extend $F$ by the constant $F(0)$ below zero and by $F(1)$
		above one. For $v\in H^1_0(\omega)$ let $v^\sharp=\min\{1,v_+\}$.
		With the extended potential we have
		\[
		E(v)-E(v^\sharp)
		=\tfrac12\int_{\{v<0\}\cup\{v>1\}}|\nabla v|^2\geq0 .
		\]
		It follows that $w$ minimizes the extended energy without constraints.
		The extension is $C^1$ since $f(0)=f(1)=0$, so $-\Delta_y w=f(w)$.
		Negative energy excludes $w=0$. Regularity and the strong maximum
		principle imply $0<w<1$ inside. Any other minimizer $v\leq w$
		would satisfy $\int_\omega v<\int_\omega w$, a contradiction.
		This proves \eqref{eqn:1-7}, so Theorem~\ref{thm:1-4} applies.
		If the positive equilibrium is unique and has negative energy,
		it must coincide with the minimizer just constructed.
		
		Let $\phi_1>0$ be a first eigenfunction with $\max\phi_1=1$.
		Since $F(s)=f'(0)s^2/2+o(s^2)$ at zero and
		$\|\nabla\phi_1\|_2^2=\lambda_1(\omega)\|\phi_1\|_2^2$, we have
		\[
		E(\varepsilon\phi_1)
		=\tfrac12\varepsilon^2\bigl(\lambda_1(\omega)-f'(0)\bigr)
		\int_\omega\phi_1^2+o(\varepsilon^2).
		\]
		This is negative for small positive $\varepsilon$ under the stated
		eigenvalue condition.
	\end{proof}
	
	The criterion does not require strict stability.
	Let $w$ be a positive equilibrium satisfying \eqref{eqn:1-7} and
	let $0\ne\phi\in C^\infty_c(\omega)$.
	Since $w$ has a positive minimum on the support of $\phi$,
	$w-\varepsilon|\phi|$ is admissible for small $\varepsilon>0$.
	Testing the equation for $w$ with $|\phi|$ cancels the linear term.
	Since $\bigl|\nabla|\phi|\bigr|=|\nabla\phi|$ almost everywhere, we obtain
	\[
	0\leq\lim_{\varepsilon\downarrow0}
	\frac{2(E(w-\varepsilon|\phi|)-E(w))}{\varepsilon^2}
	=\int_\omega\bigl(|\nabla\phi|^2-f'(w)\phi^2\bigr).
	\]
	This inequality allows the lowest eigenvalue of
	$-\Delta_y-f'(w)$ to be zero. For interior
	estimates that follow from the stability inequality for
	nonnegative reactions, see Cabr\'e, Figalli, Ros-Oton and Serra
	\cite{CFROS}.
	
	The number of solutions on the cross-section is a separate
	question. Berestycki \cite{B81} studied exact counts by following
	branches of solutions of semilinear elliptic problems.
	On an interval we can count the arches directly with
	\eqref{eqn:5-1}. Their energies determine which ones can occur
	as limits on the half-strip.
	
	\begin{proposition}\label{prop:9-1}
		For one fixed reaction there are two intervals of different lengths
		with exactly two positive equilibria on each. The corresponding
		half-strip has exactly one positive bounded solution in one case and
		none in the other.
	\end{proposition}
	
	\begin{proof}
		Fix $a>1$. We use the reaction of Ji and Shuai
		\cite[(1.12)]{JS} on $[0,1]$, with the extension from
		Section~\ref{sec:1}. In detail,
		\[
		f(s)=
		\begin{cases}
			s(1-s)(1+as), & 0\leq s\leq1,\\
			(1+a)(e^{1-s}-1), & s>1 .
		\end{cases}
		\]
		It satisfies \eqref{eqn:1-3} with $f'(0)=1$ and $f'(1)=-(1+a)$.
		By \cite[(1.13)]{JS} we may write the primitive in the form
		\[
		F(s)=\frac{s^2}{2}+\frac{a-1}{3}s^3-\frac a4s^4,\qquad
		\frac{2F(s)}{s^2}=M-\frac a2(s-A)^2
		\]
		for $0<s\leq1$, where
		\[
		A=\frac{2(a-1)}{3a},\qquad M=1+\frac{2(a-1)^2}{9a}.
		\]
		By \eqref{eqn:5-1}, each positive equilibrium on $(0,L)$ is
		determined by its maximum $m\in(0,1)$. With $s=mr$ we obtain
		\begin{align*}
			L=T(m)&=\sqrt{2}\int_0^m\frac{ds}{\sqrt{F(m)-F(s)}}\\
			&=\sqrt{2}\int_0^1 B(m,r)^{-1/2}\,dr,\\
			B(m,r)&=\frac{1-r^2}{2}
			+\frac{a-1}{3}m(1-r^3)-\frac a4m^2(1-r^4).
		\end{align*}
		For $0<m<1$ and $0\leq r<1$, we have
		$B(m,r)=m^{-2}\int_{mr}^m f(s)\,ds>0$.
		Since $B_{mm}=-a(1-r^4)/2<0$, we obtain
		\[
		\partial_{mm}(B^{-1/2})
		=\frac{3B_m^2-2BB_{mm}}{4B^{5/2}}>0 .
		\]
		Integrating the strict convexity inequality in $r$ proves strict
		convexity of $T$. For $0<m\leq m_0<1$ we have $f(s)\geq(1-m_0)s$
		on $[0,m]$, so $B(m,r)\geq (1-m_0)(1-r^2)/2$.
		By dominated convergence, $T$ extends continuously to $T(0)=\pi$.
		At the other endpoint $T(m)\to\infty$ by \eqref{eqn:5-2}.
		We use Ji and Shuai \cite[(1.6)--(1.9), Lemma~2.1]{JS}.
		For a reaction satisfying \eqref{eqn:1-3}, their estimate applies if
		$M=\max_{0<s\leq1}2F(s)/s^2>f'(0)$ and $A\in(0,1)$ realizes
		this maximum. The square above shows that our $A$ is the unique
		maximizer and that $M>1=f'(0)$. Their length is the full width
		of the arch. By \eqref{eqn:5-1} their estimate reads
		\[
		0<T(A)=\sqrt{2}\int_0^A\frac{ds}{\sqrt{F(A)-F(s)}}
		<\frac{\pi}{\sqrt M}<\pi .
		\]
		For $T(A)<L<\pi$, continuity yields one root of $T(m)=L$ in
		$(0,A)$ and one in $(A,1)$. If a third root existed, strict
		convexity would force $T$ at the middle root to be less than $L$.
		Hence there are exactly two arches.
		
		If $T(A)<L<\pi/\sqrt M$, then by Poincar\'e's inequality,
		\[
		E(v)\geq\frac12\left(\frac{\pi^2}{L^2}-M\right)
		\int_0^L v^2
		\quad (v\in H^1_0(0,L),\ 0\leq v\leq1).
		\]
		There is no positive half-strip solution by Corollary~\ref{cor:9-1}.
		
		For $L<\pi$ close to $\pi$ we consider $v(x)=\varepsilon\sin(\pi x/L)$.
		Since $\int_0^\pi\sin^3 t\,dt=4/3$ and
		$\int_0^\pi\sin^4 t\,dt=3\pi/8$, its energy is
		\[
		E(v)=\frac{L\varepsilon^2}{4}\left(\frac{\pi^2}{L^2}-1\right)
		-\frac{4(a-1)L}{9\pi}\varepsilon^3
		+\frac{3aL}{32}\varepsilon^4 .
		\]
		At $L=\pi$ the cubic term dominates the quartic term for
		$0<\varepsilon<\min\{1,128(a-1)/(27a\pi)\}$. With this choice
		$E(v)<0$ for all $L<\pi$ sufficiently close to $\pi$, and we may
		require $L>T(A)$. By Corollary~\ref{cor:9-1} a half-strip solution exists.
		For the arch $w$ with maximum below $A$, we test its equation with $w$ and obtain
		\[
		E(w)=\int_0^L\left(\tfrac12wf(w)-F(w)\right)dx
		=\frac a4\int_0^L w^3(A-w)\,dx>0 .
		\]
		Only the other arch can be a limit.
		Uniqueness follows from Theorem~\ref{thm:1-4}.
	\end{proof}
	
	Berestycki and Graham \cite{BGStrong} constructed weak KPP
	reactions with multiple positive solutions on a bounded domain
	with Dirichlet or Robin data. Here we must also ensure that
	each chosen profile has lower energy than every strictly smaller
	competitor in \eqref{eqn:1-7}.
	
	\begin{proposition}\label{prop:9-2}
		For each cross-section $\omega$ and each integer $N\geq1$, there is
		a smooth reaction satisfying \eqref{eqn:1-3} for which $D$ admits
		at least $N$ positive bounded solutions.
	\end{proposition}
	
	\begin{proof}
		Let $0<a_1<\cdots<a_N=1$. We define $f_1(s)=cs(a_1-s)$ on $[0,a_1]$
		with $ca_1>\lambda_1(\omega)$. For each $f_j$, the energy $E_j$
		is defined by \eqref{eqn:1-6} with $F_j(s)=\int_0^s f_j(r)\,dr$.
		As in Corollary~\ref{cor:9-1}, we minimize $E_1$ over $0\leq v\leq a_1$
		and choose a minimizer $w_1$ of least integral. Since
		$f_1'(0)=ca_1>\lambda_1(\omega)$, the eigenfunction test yields
		$E_1(w_1)<0$. By truncation, the strong maximum principle and the
		zero boundary data, $0<w_1\leq\max_{\overline\omega}w_1<a_1$ in $\omega$.
		
		Suppose $j<N$ and $w_1,\ldots,w_j$ have been constructed.
		We choose $r,r'$ so that
		$\max_{1\leq i\leq j}\|w_i\|_\infty<r<r'<a_j$.
		Let $\zeta$ be a smooth cutoff with $0\leq\zeta\leq1$,
		$\zeta=1$ on $[0,r]$ and $\zeta=0$ on $[r',a_{j+1}]$. We define
		\[
		g(s)=
		\begin{cases}
			\zeta(s)f_j(s)+(1-\zeta(s))(a_{j+1}-s) & 0\leq s\leq r',\\
			a_{j+1}-s & r'<s\leq a_{j+1}.
		\end{cases}
		\]
		The function $g$ is smooth. It is positive on $(0,a_{j+1})$ since
		$f_j(s)>0$ and $a_{j+1}-s>0$ on $[r,r']$.
		
		Let $\chi\in C_c^\infty((a_j,a_{j+1}))$ be nonnegative with integral one.
		For $K>0$ we define $f_{j+1}=g+K\chi$, extending $\chi$ by zero.
		To estimate the new minimum, we choose
		$\psi\in C_c^\infty(\omega)$ with $0\leq\psi\leq1$ and $\psi=1$ on
		a ball $B$. Let $E_g$ denote the energy of $g$. If
		$\sup\operatorname{supp}\chi<\ell<a_{j+1}$, then
		\[
		E_{j+1}(\ell\psi)
		= E_g(\ell\psi)-K\int_\omega\int_0^{\ell\psi(y)}\chi(s)\,ds\,dy
		\leq E_g(\ell\psi)-K|B|.
		\]
		We choose $K>0$ so large that
		$E_g(\ell\psi)-K|B|<\min_{i\leq j}E_i(w_i)$.
		Among minimizers on $0\leq v\leq a_{j+1}$ we take $w_{j+1}$ of
		least integral. The calculation in Corollary~\ref{cor:9-1} applies
		with the upper endpoint $a_{j+1}$ since $f_{j+1}(0)=f_{j+1}(a_{j+1})=0$.
		It yields $0<w_{j+1}<a_{j+1}$ in $\omega$ and the strict energy
		inequality for every smaller competitor.
		Since $f_{j+1}=f_j$ on $[0,r]$, for $i\leq j$ we have
		\[
		f_{j+1}(w_i)=f_j(w_i),\qquad
		E_{j+1}(v)=E_j(v)\quad(0\leq v\leq w_i).
		\]
		All earlier profiles therefore keep their equations and strict
		inequalities, while $E_{j+1}(w_{j+1})<E_{j+1}(w_i)$ for $i\leq j$.
		
		The final reaction $f_N$ agrees near $1$ with a polynomial $p$
		satisfying $p(1)=0$ and $p'(1)<0$. We have $p(s)=1-s$ for $N>1$
		and $p(s)=cs(1-s)$ for $N=1$. For $s>1$ we join $p(s)$ smoothly
		to the constant $-1$ by a convex combination as above. Both are
		negative there. The resulting smooth reaction satisfies
		\eqref{eqn:1-3}. All $N$ profiles satisfy \eqref{eqn:1-7} and
		have distinct energies. By Theorem~\ref{thm:1-4}, they yield $N$
		distinct solutions.
	\end{proof}

	\smallskip
	\noindent\textbf{Declaration of AI usage.}
	ChatGPT 6.3 Astra was used to help explore the proof.
	ChatGPT also helped combine the arguments and edit the exposition.
	The authors take full responsibility for the contents of the paper.


\begin{thebibliography}{999}
		\raggedright
		\fontsize{9.5}{11.5}\selectfont
		\setlength{\itemsep}{3pt plus .2pt}
		
		\bibitem{AFTHandle}
		L.~Abatangelo, V.~Felli and S.~Terracini,
		\emph{On the sharp effect of attaching a thin handle on the spectral
			rate of convergence},
		J.~Funct. Anal. \textbf{266} (2014), 3632--3684.
		
		\bibitem{AFTTube}
		L.~Abatangelo, V.~Felli and S.~Terracini,
		\emph{Singularity of eigenfunctions at the junction of shrinking tubes,
			Part II},
		J.~Differential Equations \textbf{256} (2014), 3301--3334.
		
		\bibitem{ADN}
		S.~Agmon, A.~Douglis and L.~Nirenberg,
		\emph{Estimates near the boundary for solutions of elliptic partial
			differential equations satisfying general boundary conditions. I},
		Comm. Pure Appl. Math. \textbf{12} (1959), 623--727.
		
		\bibitem{Alikakos}
		N.~D.~Alikakos,
		\emph{Some basic facts on the system $\Delta u-W_u(u)=0$},
		Proc. Amer. Math. Soc. \textbf{139} (2011), 153--162.
		
		\bibitem{AF}
		N.~D.~Alikakos and A.~C.~Faliagas,
		\emph{The stress-energy tensor and Pohozaev's identity for systems},
		Acta Math. Sci. Ser. B (Engl. Ed.) \textbf{32} (2012), 433--439.
		
		\bibitem{Amann}
		H.~Amann,
		\emph{Fixed point equations and nonlinear eigenvalue problems in ordered
			Banach spaces},
		SIAM Rev. \textbf{18} (1976), 620--709.
		
		\bibitem{AS}
		S.~N.~Armstrong and B.~Sirakov,
		\emph{Nonexistence of positive supersolutions of elliptic equations
			via the maximum principle},
		Comm. Partial Differential Equations \textbf{36} (2011), 2011--2047.
		Theorem numbers refer to \arxivref{1005.4885v2}.
		
		\bibitem{ASpower}
		S.~N.~Armstrong and B.~Sirakov,
		\emph{Sharp Liouville results for fully nonlinear equations with
			power-growth nonlinearities},
		Ann. Sc. Norm. Super. Pisa Cl. Sci. (5) \textbf{10} (2011), 711--728.
		
		\bibitem{AW}
		D.~G.~Aronson and H.~F.~Weinberger,
		\emph{Multidimensional nonlinear diffusion arising in population genetics},
		Adv. Math. \textbf{30} (1978), 33--76.
		
		\bibitem{Aron}
		N.~Aronszajn,
		\emph{A unique continuation theorem for solutions of elliptic partial
			differential equations or inequalities of second order},
		J.~Math. Pures Appl. (9) \textbf{36} (1957), 235--249.
		
		\bibitem{BMMP}
		C.~Bandle, P.~Mastrolia, D.~D.~Monticelli and F.~Punzo,
		\emph{On the stability of solutions of semilinear elliptic equations
			with Robin boundary conditions on Riemannian manifolds},
		SIAM J.~Math. Anal. \textbf{48} (2016), 122--151.
		
		\bibitem{BCDT}
		D.~Bartolucci, P.~Cosentino, R.~Dutta and P.-D.~Thizy,
		\emph{Uniqueness of positive solutions of the planar Lane--Emden equation
			on bounded convex domains},
		preprint, \arxivref{2612.01713} (2026).
		
		\bibitem{B81}
		H.~Berestycki,
		\emph{Le nombre de solutions de certains probl\`emes semi-lin\'eaires elliptiques},
		J.~Funct. Anal. \textbf{40} (1981), 1--29.
		
		\bibitem{BCN93}
		H.~Berestycki, L.~A.~Caffarelli and L.~Nirenberg,
		\emph{Symmetry for elliptic equations in a half space},
		in \emph{Boundary Value Problems for Partial Differential Equations
			and Applications}, RMA Res. Notes Appl. Math., vol.~29,
		Masson, Paris, 1993, 27--42.
		
		\bibitem{BCNI}
		H.~Berestycki, L.~A.~Caffarelli and L.~Nirenberg,
		\emph{Inequalities for second-order elliptic equations with applications
			to unbounded domains. I},
		Duke Math. J. \textbf{81} (1996), 467--494.
		
		\bibitem{BCN}
		H.~Berestycki, L.~A.~Caffarelli and L.~Nirenberg,
		\href{https://www.numdam.org/item/ASNSP_1997_4_25_1-2_69_0/}{\emph{Further
				qualitative properties for elliptic equations in unbounded domains}},
		Ann. Scuola Norm. Sup. Pisa Cl. Sci. (4) \textbf{25} (1997), 69--94.
		
		\bibitem{BCNL}
		H.~Berestycki, L.~A.~Caffarelli and L.~Nirenberg,
		\emph{Monotonicity for elliptic equations in unbounded Lipschitz domains},
		Comm. Pure Appl. Math. \textbf{50} (1997), 1089--1111.
		
		\bibitem{BGHalf}
		H.~Berestycki and C.~Graham,
		\emph{Reaction--diffusion equations in the half-space},
		Ann. Inst. H. Poincar\'e C Anal. Non Lin\'eaire \textbf{39} (2022), 1053--1095.
		
		\bibitem{BGStrong}
		H.~Berestycki and C.~Graham,
		\emph{The steady states of strong-KPP reactions in general domains},
		J.~Eur. Math. Soc., published online in 2025.
		
		\bibitem{BG}
		H.~Berestycki and C.~Graham,
		\emph{A stable-compact method for qualitative properties of semilinear
			elliptic equations},
		Arch. Ration. Mech. Anal. \textbf{250} (2026), Paper No.~21.
		
		\bibitem{BGW}
		H.~Berestycki, C.~Graham and J.~Wei,
		\emph{Uniqueness and multiplicity for semilinear elliptic problems
			in unbounded domains},
		Ann. PDE \textbf{12} (2026), Paper No.~36.
		
		\bibitem{BHN}
		H.~Berestycki, F.~Hamel and N.~Nadirashvili,
		\emph{The speed of propagation for KPP type problems. I.~Periodic framework},
		J.~Eur. Math. Soc. \textbf{7} (2005), 173--213.
		
		\bibitem{BHNII}
		H.~Berestycki, F.~Hamel and N.~Nadirashvili,
		\emph{The speed of propagation for KPP type problems. II.~General domains},
		J.~Amer. Math. Soc. \textbf{23} (2010), 1--34.
		
		\bibitem{BHR}
		H.~Berestycki, F.~Hamel and L.~Roques,
		\emph{Analysis of the periodically fragmented environment model.
			I.~Species persistence},
		J.~Math. Biol. \textbf{51} (2005), 75--113.
		
		\bibitem{BHRossi}
		H.~Berestycki, F.~Hamel and L.~Rossi,
		\emph{Liouville-type results for semilinear elliptic equations in unbounded
			domains},
		Ann. Mat. Pura Appl. (4) \textbf{186} (2007), 469--507.
		
		\bibitem{BN}
		H.~Berestycki and L.~Nirenberg,
		\emph{On the method of moving planes and the sliding method},
		Bol. Soc. Brasil. Mat. (N.S.) \textbf{22} (1991), 1--37.
		
		\bibitem{BNV}
		H.~Berestycki, L.~Nirenberg and S.~R.~S.~Varadhan,
		\emph{The principal eigenvalue and maximum principle for second-order
			elliptic operators in general domains},
		Comm. Pure Appl. Math. \textbf{47} (1994), 47--92.
		
		\bibitem{BR}
		H.~Berestycki and L.~Rossi,
		\emph{Generalizations and properties of the principal eigenvalue of
			elliptic operators in unbounded domains},
		Comm. Pure Appl. Math. \textbf{68} (2015), 1014--1065.
		
		\bibitem{BF}
		N.~Beuvin and A.~Farina,
		\emph{One-dimensional symmetry results for semilinear equations and
			inequalities on half-spaces},
		Nonlinear Anal. \textbf{264} (2026), Paper No.~113983.
		
		\bibitem{BFS}
		N.~Beuvin, A.~Farina and B.~Sciunzi,
		\emph{Monotonicity for solutions to semilinear problems in epigraphs},
		J.~Math. Pures Appl. (9) \textbf{210} (2026), Paper No.~103868.
		
		\bibitem{BP}
		M.-F.~Bidaut-V\'eron and S.~Pohozaev,
		\emph{Nonexistence results and estimates for some nonlinear elliptic problems},
		J.~Anal. Math. \textbf{84} (2001), 1--49.
		
		\bibitem{Bobrowski}
		A.~Bobrowski,
		\emph{Semigroup-theoretic approach to diffusion in thin layers
			separated by semi-permeable membranes},
		J.~Evol. Equ. \textbf{21} (2021), 1019--1057.
		
		\bibitem{BobrowskiLipniacki}
		A.~Bobrowski and T.~Lipniacki,
		\emph{Robin-type boundary conditions in transition from
			reaction-diffusion equations in 3D domains to equations in 2D domains},
		J.~Differential Equations \textbf{268} (2019), 239--271.
		
		\bibitem{BBP}
		L.~Brasco, L.~Briani and F.~Prinari,
		\emph{Extremals for Poincar\'e--Sobolev sharp constants in Steiner symmetric sets},
		Nonlinear Anal. \textbf{269} (2026), Paper No.~114098.
		
		\bibitem{BO}
		H.~Brezis and L.~Oswald, \emph{Remarks on sublinear elliptic equations},
		Nonlinear Anal. \textbf{10} (1986), 55--64.
		
		\bibitem{CFROS}
		X.~Cabr\'e, A.~Figalli, X.~Ros-Oton and J.~Serra,
		\emph{Stable solutions to semilinear elliptic equations are smooth up to
			dimension $9$}, Acta Math. \textbf{224} (2020), 187--252.
		
		\bibitem{CEF}
		X.~Cabr\'e, I.~U.~Erneta and J.-C.~Felipe-Navarro,
		\emph{A Weierstrass extremal field theory for the fractional Laplacian},
		Adv. Calc. Var. \textbf{17} (2024), 1067--1093.
		
		\bibitem{CSS}
		L.~A.~Caffarelli, M.~Soria-Carro and P.~R.~Stinga,
		\emph{Regularity for $C^{1,\alpha}$ interface transmission problems},
		Arch. Ration. Mech. Anal. \textbf{240} (2021), 265--294.
		
		\bibitem{CSV}
		A.~Calsina, J.~Sol\`a-Morales and M.~Val\`encia,
		\emph{Bounded solutions of some nonlinear elliptic equations in
			cylindrical domains},
		J.~Dynam. Differential Equations \textbf{9} (1997), 343--372.
		
		\bibitem{CCW}
		K.-J.~Chen, K.-C.~Chen and H.-C.~Wang,
		\emph{Symmetry of positive solutions of semilinear elliptic equations
			in infinite strip domains},
		J.~Differential Equations \textbf{148} (1998), 1--8.
		
		\bibitem{CLPZZ}
		H.-G.~Chen, P.~Luo, S.~Peng, F.~Zhong and Y.~Zhou,
		\emph{Uniqueness of positive solutions of the Lane--Emden equation
			in smooth convex planar domains},
		preprint, \arxivref{2611.39692} (2026).
		
		\bibitem{CGLAsymptotic}
		M.~Chen, M.~Grossi and Q.~Li,
		\emph{Asymptotic behavior of solutions to elliptic problems
			with Robin boundary conditions},
		preprint, \arxivref{2604.10139v2} (2026).
		
		\bibitem{CGLUniqueness}
		M.~Chen, M.~Grossi and Q.~Li,
		\emph{Uniqueness and nondegeneracy of positive solutions to
			elliptic equations with Robin boundary conditions},
		preprint, \arxivref{2607.29461} (2026).
		
		\bibitem{CHZ}
		Z.~Cheng, L.-H.~Huang and W.~Zou,
		\emph{Nonexistence of positive solutions stable outside a compact set for
			the Lane--Emden system in a half-space},
		preprint, \arxivref{2611.10421} (2026).
		
		\bibitem{CM}
		D.~Cioranescu and F.~Murat, \emph{A strange term coming from nowhere},
		in \emph{Topics in the Mathematical Modelling of Composite Materials},
		Progr. Nonlinear Differential Equations Appl. \textbf{31},
		Birkh\"auser, Boston, 1997, 45--93.
		
		\bibitem{DGP}
		L.~Damascelli, M.~Grossi and F.~Pacella,
		\emph{Qualitative properties of positive solutions of semilinear elliptic
			equations in symmetric domains via the maximum principle},
		Ann. Inst. H. Poincar\'e C Anal. Non Lin\'eaire
		\textbf{16} (1999), 631--652.
		
		\bibitem{DancerShape}
		E.~N.~Dancer,
		\emph{The effect of domain shape on the number of positive solutions
			of certain nonlinear equations},
		J.~Differential Equations \textbf{74} (1988), 120--156.
		
		\bibitem{Dancer}
		E.~N.~Dancer, \emph{Some notes on the method of moving planes},
		Bull. Austral. Math. Soc. \textbf{46} (1992), 425--434.
		
		\bibitem{DancerStrip}
		E.~N.~Dancer, \emph{Uniqueness and generic non-degeneracy on strips},
		Adv. Nonlinear Stud. \textbf{2} (2002), 133--145.
		
		\bibitem{DancerDaners}
		E.~N.~Dancer and D.~Daners,
		\emph{Domain perturbation for elliptic equations subject to
			Robin boundary conditions},
		J.~Differential Equations \textbf{138} (1997), 86--132.
		
		\bibitem{DanersRobin}
		D.~Daners, \emph{Robin boundary value problems on arbitrary domains},
		Trans. Amer. Math. Soc. \textbf{352} (2000), 4207--4236.
		
		\bibitem{DanersPositive}
		D.~Daners,
		\emph{Inverse positivity for general Robin problems on Lipschitz domains},
		Arch. Math. (Basel) \textbf{92} (2009), 57--69.
		
		\bibitem{DR}
		F.~De Regibus and D.~Ruiz,
		\emph{Monotone heteroclinic solutions to semilinear PDEs in cylinders
			and applications},
		Calc. Var. Partial Differential Equations \textbf{64} (2025),
		Paper No.~111.
		
		\bibitem{Degree}
		K.~Deimling, \emph{Nonlinear Functional Analysis},
		Springer-Verlag, Berlin, 1985.
		
		\bibitem{Dong}
		H.~Dong, \emph{A simple proof of regularity for $C^{1,\alpha}$
			interface transmission problems},
		Ann. Appl. Math. \textbf{37} (2021), 22--30.
		
		\bibitem{DF}
		L.~Dupaigne and A.~Farina,
		\emph{Classification and Liouville-type theorems for semilinear elliptic
			equations in unbounded domains},
		Anal. PDE \textbf{15} (2022), 551--566.
		
		\bibitem{DFP}
		L.~Dupaigne, A.~Farina and T.~Petitt,
		\emph{Liouville-type theorems for the Lane--Emden equation in the
			half-space and cones},
		J.~Funct. Anal. \textbf{284} (2023), Paper No.~109906.
		
		\bibitem{DSS}
		L.~Dupaigne, B.~Sirakov and P.~Souplet,
		\emph{A Liouville-type theorem for the Lane--Emden equation in a half-space},
		Int. Math. Res. Not. IMRN \textbf{2022} (2022), 9024--9043.
		
		\bibitem{ESI}
		A.~El Soufi and S.~Ilias,
		\emph{Domain deformations and eigenvalues of the Dirichlet Laplacian in
			a Riemannian manifold},
		Illinois J.~Math. \textbf{51} (2007), 645--666.
		
		\bibitem{ErnetaSC}
		I.~U.~Erneta and M.~Soria-Carro,
		\emph{Lipschitz regularity for Poisson equations involving measures
			supported on $C^{1,\mathrm{Dini}}$ interfaces},
		Comm. Partial Differential Equations \textbf{49} (2024), 805--831.
		
		\bibitem{Farina}
		A.~Farina,
		\emph{On the classification of solutions of the Lane--Emden equation on
			unbounded domains of $\mathbb R^N$},
		J.~Math. Pures Appl. (9) \textbf{87} (2007), 537--561.
		
		\bibitem{FT}
		V.~Felli and S.~Terracini,
		\emph{Singularity of eigenfunctions at the junction of shrinking tubes,
			Part I},
		J.~Differential Equations \textbf{255} (2013), 633--700.
		
		\bibitem{Fisher}
		R.~A.~Fisher, \emph{The wave of advance of advantageous genes},
		Ann. Eugen. \textbf{7} (1937), 355--369.
		
		\bibitem{Garaizar}
		X.~Garaizar, \emph{A symmetry-breaking problem in the annulus},
		Appl. Anal. \textbf{40} (1991), 211--240.
		
		\bibitem{GNN}
		B.~Gidas, W.-M.~Ni and L.~Nirenberg,
		\emph{Symmetry and related properties via the maximum principle},
		Comm. Math. Phys. \textbf{68} (1979), 209--243.
		
		\bibitem{GS}
		B.~Gidas and J.~Spruck,
		\emph{Global and local behavior of positive solutions of nonlinear elliptic
			equations}, Comm. Pure Appl. Math. \textbf{34} (1981), 525--598.
		
		\bibitem{GSbounds}
		B.~Gidas and J.~Spruck,
		\emph{A priori bounds for positive solutions of nonlinear elliptic equations},
		Comm. Partial Differential Equations \textbf{6} (1981), 883--901.
		
		\bibitem{GT}
		D.~Gilbarg and N.~S.~Trudinger,
		\emph{Elliptic Partial Differential Equations of Second Order},
		Classics in Mathematics, Springer-Verlag, Berlin, 2001.
		
		\bibitem{GGPS}
		F.~Gladiali, M.~Grossi, F.~Pacella and P.~N.~Srikanth,
		\emph{Bifurcation and symmetry breaking for a class of semilinear
			elliptic equations in an annulus},
		Calc. Var. Partial Differential Equations \textbf{40} (2011), 295--317.
		
		\bibitem{Grebenkov}
		D.~S.~Grebenkov,
		\emph{Spectral properties of the Dirichlet-to-Neumann operator
			for spheroids},
		Phys. Rev. E \textbf{109} (2024), Paper No.~055306.
		
		\bibitem{Gui}
		C.~Gui,
		\emph{Hamiltonian identities for elliptic partial differential equations},
		J.~Funct. Anal. \textbf{254} (2008), 904--933.
		
		\bibitem{GH}
		J.-S.~Guo and F.~Hamel,
		\emph{Propagation and blocking in periodically hostile environments},
		Arch. Ration. Mech. Anal. \textbf{204} (2012), 945--975.
		
		\bibitem{HuPapageorgiou}
		S.~Hu and N.~S.~Papageorgiou,
		\emph{Positive solutions for Robin problems with general potential
			and logistic reaction},
		Commun. Pure Appl. Anal. \textbf{15} (2016), 2489--2507.
		
		\bibitem{JS}
		W.~Ji and W.~Shuai,
		\emph{Nonuniqueness for monostable elliptic equations in the complement of
			two balls},
		preprint, \arxivref{2612.18416} (2026).
		
		\bibitem{JW}
		W.~Ji and C.~Wang,
		\emph{Uniqueness and nonuniqueness of positive bounded solutions
			for semilinear Dirichlet problems in epigraphs},
		preprint, \arxivref{2611.40641v2} (2026).
		
		\bibitem{JiWu}
		W.~Ji and S.~Wu,
		\emph{Uniqueness and nondegeneracy of positive bounded solutions for
			semilinear Dirichlet problems in exterior-star domains},
		preprint, \arxivref{2611.19314} (2026).
		
		\bibitem{Kato}
		T.~Kato, \emph{Perturbation Theory for Linear Operators},
		Classics in Mathematics, Springer-Verlag, Berlin, 1995.
		
		\bibitem{KPP37}
		A.~Kolmogoroff, I.~Petrovsky and N.~Piscounoff,
		\href{https://zbmath.org/0018.32106}{\emph{\'Etude de l'\'equation de la diffusion avec croissance de la
				quantit\'e de mati\`ere et son application \`a un probl\`eme biologique}},
		Bull. Univ. \'Etat Moscou S\'er. Int. Sect. A Math. M\'ecan. \textbf{1} (1937), no.~6, 1--25.
		
		\bibitem{KLM}
		V.~Kondratiev, V.~Liskevich and V.~Moroz,
		\emph{Positive solutions to superlinear second-order divergence type
			elliptic equations in cone-like domains},
		Ann. Inst. H. Poincar\'e Anal. Non Lin\'eaire \textbf{22} (2005), 25--43.
		
		\bibitem{LiSouplet}
		Y.~Li and P.~Souplet,
		\emph{Liouville theorem for monotone solutions of the Lane--Emden
			system in a half-space},
		preprint, \arxivref{2611.02113} (2026).
		
		\bibitem{Lin}
		C.-S.~Lin,
		\emph{Uniqueness of least energy solutions to a semilinear elliptic
			equation in $\mathbb R^2$},
		Manuscripta Math. \textbf{84} (1994), 13--19.
		
		\bibitem{LLM}
		V.~Liskevich, S.~Lyakhova and V.~Moroz,
		\emph{Positive solutions to nonlinear $p$-Laplace equations with Hardy
			potential in exterior domains},
		J.~Differential Equations \textbf{232} (2007), 212--252.
		
		\bibitem{LZ}
		M.~Liu and W.~Zou,
		\emph{Uniqueness and nondegeneracy for semilinear Dirichlet problems
			with small drift},
		preprint, \arxivref{2612.27745} (2026).
		
		\bibitem{Malchiodi}
		A.~Malchiodi,
		\emph{Some new entire solutions of semilinear elliptic equations
			on $\mathbb R^n$},
		Adv. Math. \textbf{221} (2009), 1843--1909.
		
		\bibitem{MuellerSurface}
		M.~M\"uller, \emph{On elliptic equations involving surface measures},
		Ann. Sc. Norm. Super. Pisa Cl. Sci. (5) \textbf{26} (2025), 1377--1450.
		
		\bibitem{MN}
		C.~B.~Muratov and M.~Novaga,
		\emph{Front propagation in infinite cylinders. I. A variational approach},
		Commun. Math. Sci. \textbf{6} (2008), 799--826.
		
		\bibitem{NordmannRobin}
		S.~Nordmann,
		\emph{Maximum principle and principal eigenvalue in unbounded domains
			under general boundary conditions},
		preprint, \arxivref{2102.07558} (2021).
		
		\bibitem{PiazzaGrebenkov}
		F.~Piazza and D.~Grebenkov,
		\emph{Diffusion-influenced reactions on non-spherical partially
			absorbing axisymmetric surfaces},
		Phys. Chem. Chem. Phys. \textbf{21} (2019), 25896--25906.
		
		\bibitem{PT}
		Y.~Pinchover and K.~Tintarev,
		\emph{A ground state alternative for singular Schr\"odinger operators},
		J.~Funct. Anal. \textbf{230} (2006), 65--77.
		
		\bibitem{PQS}
		P.~Pol\'a\v{c}ik, P.~Quittner and P.~Souplet,
		\emph{Singularity and decay estimates in superlinear problems via
			Liouville-type theorems, I.~Elliptic equations and systems},
		Duke Math. J. \textbf{139} (2007), 555--579.
		
		\bibitem{QWW}
		Z.~Qian, S.~Wang and J.~Wei,
		\emph{On nonnegative solutions of semilinear elliptic equations in
			half spaces},
		preprint, \arxivref{2612.35068v1} (2026).
		
		\bibitem{Rabinowitz}
		P.~H.~Rabinowitz,
		\emph{Spatially heteroclinic solutions for a semilinear elliptic P.D.E.},
		ESAIM Control Optim. Calc. Var. \textbf{8} (2002), 915--931.
		
		\bibitem{RT}
		J.~Rauch and M.~Taylor,
		\emph{Potential and scattering theory on wildly perturbed domains},
		J.~Funct. Anal. \textbf{18} (1975), 27--59.
		
		\bibitem{RossiStability}
		L.~Rossi,
		\emph{Stability analysis for semilinear parabolic problems in general
			unbounded domains},
		J.~Funct. Anal. \textbf{279} (2020), Paper No.~108657.
		
		\bibitem{KPP}
		L.~Rossi and O.~Tough,
		\emph{Sharp dimension threshold for unique FKPP steady states
			and BBM recurrence},
		preprint, \arxivref{2610.17121} (2026).
		
		\bibitem{Sat}
		D.~H.~Sattinger,
		\href{https://iumj.org/article/2220/}{\emph{Monotone methods in
				nonlinear elliptic and parabolic boundary value problems}},
		Indiana Univ. Math. J. \textbf{21} (1972), 979--1000.
		
		\bibitem{Schaaf}
		R.~Schaaf,
		\emph{Global Solution Branches of Two Point Boundary Value Problems},
		Lecture Notes in Math., vol.~1458, Springer-Verlag, Berlin, 1990.
		
		\bibitem{SciVu}
		B.~Sciunzi and D.~Vuono,
		\emph{Monotonicity and Liouville-type theorems for semilinear elliptic
			problems in the half space},
		preprint, \arxivref{2510.01865} (2025).
		
		\bibitem{Souplet}
		P.~Souplet,
		\emph{Universal estimates and Liouville theorems for superlinear
			problems without scale invariance},
		Discrete Contin. Dyn. Syst. \textbf{43} (2023), 1702--1734.
		The theorem number refers to \arxivref{2202.02955v2}.
		
		\bibitem{SZ}
		S.~Sun and X.~Zhang,
		\emph{Parameter-uniform Robin uniqueness on large dilations},
		preprint, \arxivref{2608.30211v3} (2026).
		
		\bibitem{Tychonoff}
		A.~Tychonoff, \emph{Ein Fixpunktsatz},
		Math. Ann. \textbf{111} (1935), 767--776.
		
		\bibitem{Vega}
		J.~M.~Vega,
		\emph{Travelling wavefronts of reaction-diffusion equations in
			cylindrical domains},
		Comm. Partial Differential Equations \textbf{18} (1993), 505--531.
		
	\end{thebibliography}
\end{document}